\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}
\usepackage{graphicx}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\def\paperTitle{Bounded Gaps Between Primes: An Upper Bound of 16,192 for $H_2$}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Eleanor M. Song for very helpful discussions.}
\and Song Yue
}

\newcommand{\ind}{\mathbf 1}

\renewcommand{\d}{\mathrm{d}} 
\newcommand{\E}{\mathbb E}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\begin{document}

\date{December 22, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
Let $p_n$ denote the $n$th prime and define $H_2:=\liminf_{n\to\infty}(p_{n+2}-p_n)$.
Maynard~\cite{m15} proved that $H_2$ is finite.
Polymath~\cite{p14} obtained the bound $H_2\le398130$.
Stadlmann~\cite[v1]{s23} lowered this bound to $396516$ and then to $396504$ in~\cite[v2]{s23}.
Roeling~\cite{r26} proved that $H_2\le33118$, and Lewulis~\cite{l26} proved that $H_2\le31140$.
Kapila~\cite[v1]{k26} obtained $H_2\le20370$ and improved the bound to $19844$ in~\cite[v2]{k26}. In this paper, we prove that $H_2\le16192$, so there are infinitely many triples of consecutive primes with span at most $16192$.
\end{abstract}

\newpage

\section{Introduction}

What is the least integer $D$ such that $[x,x+D]$ contains at least three primes for infinitely many positive integers $x$?
Let $p_n$ denote the $n$th prime.
For each integer $m\ge1$, define
\[
 H_m:=\liminf_{n\to\infty}(p_{n+m}-p_n).
\]
When $H_m$ is finite, it is the smallest span attained infinitely often by $m+1$ consecutive primes.
The answer to our question is $H_2$.
Write $g_n:=p_{n+1}-p_n$ for the $n$th prime gap.
We have
\[
 H_1=\liminf_{n\to\infty}g_n,\qquad H_2=\liminf_{n\to\infty}(g_n+g_{n+1}).
\]
A bound on $H_1$ allows small gaps to occur in isolation.
To bound $H_2$ by $D$, we need infinitely many indices $n$ for which the two successive gaps $g_n$ and $g_{n+1}$ have sum at most $D$.

For primes greater than $3$, the smallest possible gap is $2$ and the smallest possible span of three primes is $6$.
Indeed, an interval of length $4$ containing three odd primes would contain $p,p+2,p+4$, one of which is divisible by $3$.
A triple of span $6$ has one of the two forms
\[
 (p,p+2,p+6)\qquad\text{and}\qquad(p,p+4,p+6).
\]
The prime tuples conjecture of Hardy and Littlewood~\cite{hl23} predicts infinitely many occurrences of each pattern and hence the equalities $H_1=2$ and $H_2=6$.

By the prime number theorem, the mean of the first $n-1$ gaps is $(p_n-2)/(n-1)\sim\log p_n$.
Goldston, Pintz, and Y{\i}ld{\i}r{\i}m~\cite{gpy09} proved that for every integer $m\ge1$,
\[
 \liminf_{n\to\infty}\frac{p_{n+m}-p_n}{\log p_n}\le(\sqrt m-1)^2,
\]
giving an upper bound of zero for pairs and $3-2\sqrt{2}$ for triples.
Zhang~\cite{z14} proved the absolute bound $H_1<7\times10^7$.
Maynard~\cite{m15} proved that $H_1\le600$ and $H_m\ll m^3e^{4m}$ for every $m\ge1$, establishing in particular that $H_2$ is finite.

A related question asks how many entries of a prescribed tuple can be prime simultaneously.
An increasing tuple of integers $(h_1,\ldots,h_k)$ is admissible if it omits at least one residue class modulo every prime.
For example, $(0,2,6)$ and $(0,4,6)$ are admissible, while $(0,2,4)$ occupies every residue class modulo $3$.
If a translate $(n+h_1,\ldots,n+h_k)$ contains at least three primes, then $[n+h_1,n+h_k]$ contains three consecutive primes.
If this happens for infinitely many $n$, then $H_2\le h_k-h_1$.

Polymath~\cite{p14} proved $H_1\le246$ and $H_2\le398130$.
For pairs of primes, Song and Yue~\cite{sy26_236} proved $H_1\le236$.
The same authors~\cite{sy26_176} lowered this bound to $176$.
Song and Yue~\cite{sy26_168} then proved $H_1\le168$.
Their next paper~\cite{sy26_162} gave $H_1\le162$.
Song and Yue~\cite{sy26} lowered the bound to $158$.
Song and Yue~\cite{sy26b} subsequently proved $H_1\le156$.

For triples, Stadlmann~\cite[v1]{s23} proved $H_2\le396516$.
Stadlmann~\cite[v2]{s23} lowered this bound to $396504$.
Roeling~\cite{r26} proved $H_2\le33118$.
Lewulis~\cite{l26} obtained $H_2\le31140$.
Kapila~\cite[v1]{k26} proved $H_2\le20370$.
Kapila~\cite[v2]{k26} improved the bound to $H_2\le19844$.

\subsection{Our Results}

We state our result as follows.

\begin{theorem}[Informal version of Theorem~\ref{thm:gap}]
\label{thm:intro}
Every admissible $1922$-tuple has infinitely many translates containing at least three primes.
We also have $H_2\le16192$.
\end{theorem}

This improves the bound of Kapila~\cite[v2]{k26} from $19844$ to $16192$.
Thus for some fixed even integer $d$ with $6\le d\le16192$, we have $p_{n+2}-p_n=d$ for infinitely many $n$.

\begin{table}[!ht]
\centering
\begin{tabular}{|l|l|l|l|}
\hline
Year & Authors & Reference & $H_2\le$ \\
\hline
2013 & Maynard & \cite{m15} & Finite \\
2014 & Polymath & \cite{p14} & $398{,}130$ \\
2023 & Stadlmann & \cite[v1]{s23} & $396{,}516$ \\
2023 & Stadlmann & \cite[v2]{s23} & $396{,}504$ \\
2026 & Roeling & \cite{r26} & $33{,}118$ \\
2026 & Lewulis & \cite{l26} & $31{,}140$ \\
2026 & Kapila & \cite[v1]{k26} & $20{,}370$ \\
2026 & Kapila & \cite[v2]{k26} & $19{,}844$ \\
\hline
2026 & This work & Theorem~\ref{thm:intro} & $16{,}192$ \\
\hline
\end{tabular}
\caption{Upper bounds for the limit inferior $H_2$ of the spans of three consecutive primes.}
\label{tab:h2_upper_bounds}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:pre} introduces our notation and proves the auxiliary estimates needed for the sieve.
Section~\ref{sec:previous_work} collects results from earlier work on sieve sums, character sums, and quadrature.
Section~\ref{sec:ordered} constructs upper and lower bounds for the prime indicator and studies their distribution in arithmetic progressions.
Section~\ref{sec:trial} uses a weighted sieve to bound the prime count from below and the contribution of selected pairs of primes from above.
Section~\ref{sec:span} proves our main theorem, using an explicit admissible tuple to obtain $H_2\le16192$.

\section{Preliminary}\label{sec:pre}

We use the results from previous work collected in Section~\ref{sec:previous_work}.

\subsection{The product measure and the marginal integrals}

\begin{definition}\label{def:parameters}
Fix $k\in\{1922,1932\}$ and put $b:=k-1$, $\sigma:=1$ and $\lambda:=0.2713925$.
For a nonnegative vector $t$, put $S(t):=\sum_i t_i$.
\end{definition}

\begin{definition}\label{def:factor}
Put $T:=3400/8192$ and set
\[
 \ell^*:=
 \begin{cases}
 (k,0,0,0,0,0)&k=1922,\\
 (1905,4,4,2,7,10)&k=1932.
 \end{cases}
\]
Write $k_r:=\ell_r^*$ for $0\le r\le5$ and partition $\{1,\ldots,k\}$ into $\mathcal J_0,\ldots,\mathcal J_5$ with $|\mathcal J_r|=k_r$.
For $i\in\mathcal J_r$ put $\epsilon_i:=r$ and call $r$ the type of position $i$.
Put $c_0:=0.128$ for $k=1922$ and $c_0:=0.1285$ for $k=1932$.
In both cases set
\[
 (c_1,\ldots,c_5):=(0.004,0.013,0.0385,0.0705,0.108).
\]
For $r\in\{0,1,2,3,4,5\}$ put $g^{(r)}(t):=\ind_{[0,T]}(t)/(c_r+bt)$ for $t\ge0$, where $b$ is from Definition~\ref{def:parameters}.
Put $\delta_0:=6/25$ and $Z_*(u):=(1+\delta_0)u/(\delta_0 T+u)$.
\end{definition}

\begin{definition}\label{def:trial_words}
For $0\le v<26$ let $N_{v,0},N_{v,1}$ be the two integers in row $v$ of Table~\ref{tab:seed0} or~\ref{tab:seed13}.
Read each from left to right in base $62$ with digits \texttt{0}--\texttt{9}, \texttt{A}--\texttt{Z}, \texttt{a}--\texttt{z} in increasing order.
For $m\ge1$ let $[n]_m$ be the residue of $n$ modulo $2^m$ in $[-2^{m-1},2^{m-1})$.
\end{definition}

\begin{definition}\label{def:trial_digits}
For each $v$ and $e\in\{0,1\}$ start with $n:=N_{v,e}$ from Definition~\ref{def:trial_words}.
Take $j=e,e+2,\ldots,e+6$ for $B$, then $j=e,e+2,\ldots,e+20$ for $C$.
For each entry put $m:=a-\lfloor5j/11\rfloor$, with $a:=29$ for $B$ and $a:=36$ for $C$.
Set the corresponding entry $B_{v,j}$ or $C_{v,j}$ equal to $[n]_m$ and replace $n$ by $\lfloor n/2^m\rfloor$.
\end{definition}

\begin{definition}\label{def:integers}
Put $T_0(x):=1$, $T_1(x):=x$ and $T_{p+1}(x):=2xT_p(x)-T_{p-1}(x)$ for $p\ge1$.
For $0\le v<26$ and $B_{v,p}$ from Definition~\ref{def:trial_digits}, put
\[
 U_v(z):=2^{-26}\sum_{p=0}^7 B_{v,p}T_p(2z-1),\qquad \psi_v(z):=1+z^2U_v(z).
\]
\end{definition}

\begin{definition}\label{def:trial_scales}
For $U_v,\psi_v$ from Definition~\ref{def:integers}, put
\[
 s_v:=\max\{0,\lceil(8/7)\int_0^1 U_v(z)(1+\psi_v(z))\,\d z\rceil\},\qquad
 Y_v(t):=2^{-s_v}\prod_i\psi_v(Z_*(t_i)).
\]
The product is over the positions present in $t$.
\end{definition}

\begin{definition}\label{def:trial_cell_values}
For $C_{v,r}$ from Definition~\ref{def:trial_digits} and $0\le j<4096$ put
\[
 x_j:=\frac{11j-40950}{40950-9j},\qquad
 h_{j,v}:=2^{-57}\sum_{r=0}^{21} C_{v,r}\lfloor 2^{32}T_r(x_j)+1/2\rfloor.
\]
\end{definition}

\begin{definition}\label{def:heights}
Set $e_j:=(4096+j)/8192$ for $0\le j\le4096$.
With $Y_v,h_{j,v}$ from Definitions~\ref{def:trial_scales} and~\ref{def:trial_cell_values}, put
\[
 H_v(s):=\sum_{j=0}^{4095} h_{j,v}\ind_{(e_j,e_{j+1}]}(s),\qquad
 D(t):=\sum_{v=0}^{25} H_v(S(t))Y_v(t).
\]
\end{definition}

\begin{definition}\label{def:edges}
For $k=1932$ prescribe the partition of Definition~\ref{def:factor} by
\[
 \begin{aligned}
 (\epsilon_i)_{i=1}^{14}&:=(1,2,3,3,4,4,4,5,5,5,5,5,5,5),\\
 (\epsilon_{k+1-i})_{i=1}^{13}&:=(1,1,1,2,2,2,4,4,4,4,5,5,5),
\end{aligned}
\]
giving the other positions type zero.
Put
\[
\begin{aligned}
 (q_i)_{i=1}^{19}&:=(21,18,13,13,11,10,9,7,6,6,6,6,6,6,4,4,3,3,2),\\
 \mathcal P_0&:=\{(i,k+1-j):1\le i\le19,\ 1\le j\le q_i\}.
\end{aligned}
\]
For $k=1922$ put $\mathcal P_0:=\emptyset$.
Set $(a_0,\ldots,a_5):=(0,57,43,26,14,4)$ and $\eta_i:=a_{\epsilon_i}/1000$.
For $X_i:=Z_*(t_i)(1-Z_*(t_i))$ put
\[
 R(t):=\sum_{(i,l)\in\mathcal P_0}X_i X_l-\sum_{i=1}^k\eta_i X_i.
\]
Thus $R=0$ for $k=1922$.
\end{definition}

\begin{definition}\label{def:trial}
For $t\in[0,\infty)^k$ put
\[
 F_0(t):=(1-38R(t))D(t)\prod_{i=1}^k g^{(\epsilon_i)}(t_i).
\]
\end{definition}

\begin{definition}\label{def:bands}
Put $m_*:=4060$ and $t_j:=(61476+j)/65536$ for $0\le j\le m_*$.
Set $I_0:=[0,t_0]$ and $I_j:=(t_{j-1},t_j]$ for $1\le j\le m_*$.
\end{definition}

\begin{definition}\label{def:quotient}
For real $U\in L^2([0,\infty)^k)$ of bounded support, put $I(U):=\int U^2$ and let $M_iU$ denote integration in coordinate $i$ over $[0,\infty)$.
For $I(F_0)>0$ and $0\le j\le m_*$, put
$Q_j:=\sum_{i=1}^k\int_{S(t)\in I_j}(M_i F_0(t))^2\,\d t/I(F_0)$.
\end{definition}

\begin{definition}\label{def:law}
For $g^{(r)}$ in Definition~\ref{def:factor}, put $m_{2,r}:=\int_0^T (g^{(r)})^2$ and $f^{(r)}:=(g^{(r)})^2/m_{2,r}$.
For a vector $\ell:=(\ell_0,\ell_1,\ell_2,\ell_3,\ell_4,\ell_5)$ of nonnegative integers put $n:=\sum_{r=0}^5\ell_r$.
Let $\E_\ell$ denote expectation for $n$ independent coordinates of which $\ell_r$ have density $f^{(r)}$ for each $r$.
Write $e^{(r)}$ for the unit vector in position $r$ with indices starting at zero.
For $0\le w\le T$ and integers $0\le p\le13$, set $J_{r,p}(w):=\int_0^w Z_*(u)^p g^{(r)}(u)\,\d u$.
For one type at a time we write $c,g,f,m_2,J_p$ for $c_r,g^{(r)},f^{(r)},m_{2,r},J_{r,p}$, respectively.
\end{definition}

\begin{definition}\label{def:moments}
For a set of omitted positions put $U:=R(t)$ with the corresponding $X_i$ set to zero.
For each omitted position $i$ put $V_i:=\sum_{j\in N_i}X_j-\eta_i$, where $N_i$ consists of its remaining neighbours in $\mathcal P_0$.
For a single omitted position $i$ put $V:=V_i$, so $R=U+X_i V$.
Put $X(u):=Z_*(u)(1-Z_*(u))$ and $P_{v,\tau}(u):=\psi_v(Z_*(u))X(u)^\tau$ for $\tau=0,1$.
For $\epsilon_i=r$ put
\[
 M^{(r)}_{v,\tau}(s):=\int_0^T H_v(s+u)P_{v,\tau}(u)g^{(r)}(u)\,\d u.
\]
On the remaining variables $t$ put
\[
 \mathcal M_i:=\sum_v Y_v(t)((1-38U)M^{(r)}_{v,0}(S(t))-38V M^{(r)}_{v,1}(S(t))).
\]
Define
\[
 D_0^*:=\E_{\ell^*}[(1-38R)^2D(t)^2],\quad
 N_{j,r}:=\frac1{k_r}\sum_{i\in\mathcal J_r}
 \E_{\ell^*-e^{(r)}}[\ind_{S\in I_j}\mathcal M_i^2].
\]
Here $0\le j\le m_*$ and $k_r>0$. In each expectation the variables retain their position labels.
\end{definition}

\begin{lemma}\label{lem:reduction}
If $D_0^*>0$, then
\[
 I(F_0)=D_0^*\prod_{r=0}^5m_{2,r}^{k_r},\qquad Q_j=\sum_{r:k_r>0}\frac{k_r N_{j,r}}{m_{2,r}D_0^*}.
\]
\end{lemma}
\begin{proof}
In Definition~\ref{def:trial}, replacing each $(g^{(r)})^2$ by $m_{2,r}f^{(r)}$ gives the first equality.
Fix $i$ with $\epsilon_i=r$.
Insertion of $u$ adds $u$ to $S$ and multiplies $Y_v$ by $\psi_v(Z_*(u))$.
Since $R=U+X(u)V$, integration gives $M_iF_0(t)=\mathcal M_i\prod_{a\ne i}g^{(\epsilon_a)}(t_a)$.
Summing the squared integrals over $S\in I_j$ and $i\in\mathcal J_r$ gives
$k_r N_{j,r}(\prod_{u=0}^5 m_{2,u}^{k_u})/m_{2,r}$.
Sum over $r$ and divide by $I(F_0)$.
\end{proof}

\subsection{Transforms and tail estimates}

\begin{definition}\label{def:weighted}
Set $\mathcal C:=\{(v,w):0\le v\le w<26\}$.
For $\alpha=(v,w)\in\mathcal C$ put $Y_\alpha:=Y_vY_w$.
Use the law of Definition~\ref{def:law} with $\ell=\ell^*$ or $\ell=\ell^*-e^{(r)}$ for $k_r>0$.
For $k=1932$ put
\[
\begin{aligned}
 \mathcal R:=\{&(0,1),(0,2),(1,1),(1,2),(1,3),\\
 &(1,4),(1,5),(2,2),(2,3),(2,4),\\
 &(2,5),(3,4),(3,5),(4,4),(4,5)\}.
\end{aligned}
\]
Orient the pairs of $\mathcal P_0$ by increasing type, breaking ties by increasing index.
An oriented pair $(i,l)$ belongs to the class $\mathcal P_\omega$ with $\omega:=(\epsilon_i,\epsilon_l)$.
Set $n_\omega:=|\mathcal P_\omega|$.
For each $i\le19$ count the types among the last $q_i$ positions and pair them with $\epsilon_i$.
In the order of $\mathcal R$ this gives
\[
 (n_\omega)_{\omega\in\mathcal R}=(22,7,3,6,6,13,24,3,6,13,24,8,6,11,2).
\]
Their sum is $154=\sum_i q_i$, so every pair is counted.
For $\omega=(a,r)$ and $(i,l)\in\mathcal P_\omega$ omit $i,l$ and use
$\ell:=\ell^{(a,r)}:=\ell^*-e^{(a)}-e^{(r)}$.
Put $V:=V_i$ and $W:=V_l$ as in Definition~\ref{def:moments}.
Then $R=U+X_i V+X_l W+X_i X_l$, with $U$ as in Definition~\ref{def:moments}.
\end{definition}

\begin{definition}\label{def:weights_extra}
For $k=1932$ use the following monomials $\theta$, in the indicated order.
With no omission take $1,R,R^2$.
With one omission take $1,U,V,U^2,UV,V^2$.
With two omissions append $W,UW,W^2,VW$ to this last list.
For $k=1922$ take only $\theta=1$.
In addition to the product law, average uniformly over the omitted position in $\mathcal J_r$ or over the omitted pair in $\mathcal P_\omega$ when applicable.
Write $\E_\ell^\circ$ for this average including the product law.
In quantities indexed by $n$ we suppress $\ell$, $\theta$ and the omission class when these are understood.
\end{definition}

\begin{definition}\label{def:transforms}
For $z\in\mathbb C$ and integers $0\le j\le26$, set $\mu_j(z):=\int_0^TZ_*(t)^j e^{zt}f(t)\,\d t$ using Definition~\ref{def:law}.
Write $\mu_{r,j}$ for $\mu_j$ with $f=f^{(r)}$.
For $\alpha=(v,w)$ in Definition~\ref{def:weighted} put
\[
 \Phi_{\alpha,n}(z):=\E_\ell^\circ[\theta Y_\alpha(t)e^{zS(t)}],\qquad
 b_{\alpha,p}:=[u^p](\psi_v(u)\psi_w(u)).
\]
For a remaining position $i$ and $0\le l\le2$ set
\[
 G_{i,l}:=\sum_{p=0}^{18} b_{\alpha,p}
 \sum_{j=0}^l(-1)^j\binom lj\mu_{\epsilon_i,p+l+j}(z).
\]
\end{definition}

\begin{proposition}\label{prop:moment_transform}
For each omission write $\theta=\sum_h c_h\prod_i X_i^{h_i}$ over the remaining positions.
Then $\Phi_{\alpha,n}(z)$ is the average over omissions of
\[
 2^{-s_v-s_w}\sum_h c_h\prod_i G_{i,h_i}.
\]
\end{proposition}
\begin{proof}
We have $h_i\le2$ and $\sum_i h_i\le4$ by Definition~\ref{def:weights_extra}.
The integral of $\psi_v(Z_*(t_i))\psi_w(Z_*(t_i))X_i^l e^{zt_i}$ against $f^{(\epsilon_i)}$ is $G_{i,l}$ by the binomial theorem.
Independence gives the formula.

We give the evaluation when every $G_{i,0}$ is nonzero.
Put
\[
 G:=\prod_i G_{i,0},\qquad x_i:=G_{i,1}/G_{i,0},\qquad
 h_i:=G_{i,2}/G_{i,0}-x_i^2 .
\]
After removing $G$, a monomial has value obtained by replacing $X_i$ by $x_i$ and $X_i^2$ by $x_i^2+h_i$.
Denote this linear operation by $\mathcal L$.

Let $E'$ consist of the edges remaining in $\mathcal P_0$, and let $N_i$ be the remaining neighbours of $i$.
Put $\gamma_i:=\sum_{j\in N_i}x_j-\eta_i$ for any position $i$.
With $U=R$ if there is no omission, we have
\[
 \begin{aligned}
 \mathcal L(U)&=\sum_{(i,l)\in E'} x_i x_l-\sum_{i\ {\rm remaining}}\eta_i x_i,\\
 \mathcal L(U^2)&=\mathcal L(U)^2+\sum_{i\ {\rm remaining}} h_i \gamma_i^2+\sum_{(i,l)\in E'}h_i h_l.
\end{aligned}
\]
For an omitted position $i$ we have
\[
\begin{aligned}
 \mathcal L(V_i)&=\gamma_i,\qquad
 \mathcal L(V_i^2)=\gamma_i^2+\sum_{j\in N_i}h_j,\\
 \mathcal L(U V_i)&=\mathcal L(U)\gamma_i+\sum_{j\in N_i}h_j \gamma_j .
\end{aligned}
\]
For two omitted positions $i,l$ we have $\mathcal L(V_i V_l)=\gamma_i \gamma_l$ since their neighbour sets are disjoint.
Indeed, writing $X_j=x_j+(X_j-x_j)$, a term linear in a centered variable has value zero and its square contributes $h_j$.
In the square of $U$ the centered linear terms have coefficients $\gamma_j$ and the centered quadratic terms are indexed by $E'$.
This gives the displayed formulas. Multiplying by $2^{-s_v-s_w}G$ and averaging gives the desired transform.
\end{proof}

\begin{definition}\label{def:small_coordinates}
For the remaining coordinates in Definition~\ref{def:weighted} and $0\le w\le T$ put
$Y(w):=\sum_{i:t_i<w}t_i$.
\end{definition}

\subsection{Admissibility and sieve weights}

\begin{definition}\label{def:admissible}
An increasing integer tuple is admissible if it misses a residue class modulo every prime.
Fix an admissible $k$-tuple $\mathcal H:=(a_1,\ldots,a_k)$ with $k$ as in Definition~\ref{def:parameters}.
Write $\mathrm{DHL}[k,3]$ for the assertion that every such tuple has infinitely many translates containing at least three primes.
\end{definition}

\begin{definition}\label{def:scale}
For real $X$ tending to infinity, set $W_X:=\prod_{p\le\log\log\log X}p$ over primes,
$\xi_X:=\varphi(W_X)\log X/W_X$ and $D_X:=X/(W_X\xi_X^k)$.
Here $\varphi$ is Euler's totient and $\log_X t:=\log t/\log X$ for $t>0$.
\end{definition}

\begin{definition}\label{def:progression}
For $\mathcal H$ and $W_X$ from Definitions~\ref{def:admissible} and~\ref{def:scale}, choose $\nu_X$ modulo $W_X$ with $(\nu_X+a_i,W_X)=1$ for all $i$.
Put $\mathcal N_X:=\{n\in\mathbb Z:X\le n<2X,\ n\equiv\nu_X\bmod W_X\}$.
\end{definition}

\begin{lemma}\label{lem:scale_growth}
A class as in Definition~\ref{def:progression} exists and $W_X=(\log\log X)^{1+o(1)}$.
For fixed $u>0$, the number of primes in $[X^u,X^{2u}]$ tends to infinity.
\end{lemma}
\begin{proof}
For each $p\mid W_X$ choose the negative of a missing residue of $\mathcal H$ and combine the choices by the Chinese remainder theorem.
The prime number theorem gives $\sum_{p\le y}\log p\sim y$ and $\#\{p\le y\}\sim y/\log y$ as $y\to\infty$.
Setting $y:=\log\log\log X$ in the first estimate and exponentiating gives the asserted size of $W_X$.
Subtracting the two prime counts at $X^{2u}$ and $X^u$ gives an asymptotic of $X^{2u}/(2u\log X)$, which tends to infinity.
\end{proof}

\begin{definition}\label{def:selberg_factors}
For a real smooth compactly supported function $H$ on $[0,\infty)$ and positive integers $d,m$, set
$a_{H,X}(d):=\mu(d)H(\log_X d)$ and $\Lambda_{H,X}(m):=\sum_{d\mid m}a_{H,X}(d)$,
where $\mu$ is the M\"obius function.
\end{definition}

\begin{definition}\label{def:pairing}
Fix an integer $r\ge1$ and functions $F_j,G_j$ as in Definition~\ref{def:selberg_factors} supported in $[0,s_j],[0,t_j]$, respectively, for $1\le j\le r$.
Put $c_r:=\prod_{j=1}^r\int_0^\infty F'_j(u)G'_j(u)\,\d u$.
\end{definition}

\begin{definition}\label{def:coprime_sum}
For $d,e\in\mathbb N^r$, write $l_j:=[d_j,e_j]$ for the least common multiple of $d_j,e_j$.
A star on the sum over $d,e$ requires the $l_j$ to be pairwise coprime and each coprime to $W_X$ from Definition~\ref{def:scale}.
\end{definition}

\begin{lemma}\label{lem:box_density}
For $n\in\{b,k\}$, on any bounded box in $[0,\infty)^n$ with positive side lengths, finite sums of products of smooth one-variable functions supported in the respective sides are dense in $L^2$.
\end{lemma}
\begin{proof}
Finite linear combinations of rectangle indicators are dense on the box.
Approximate each interval indicator by smooth functions between $0$ and $1$ supported in its interior and converging pointwise there to $1$.
Their products converge in $L^2$ to the rectangle indicator by dominated convergence.
\end{proof}

\subsection{Distribution estimates}

\begin{definition}\label{def:lists}
In a possibly empty list of primes, count lengths $\log_X p$ with multiplicity as in Definition~\ref{def:scale}. Write $v$ for the total and $A(y)$ for the sum of lengths at least $y$.
Call the list extended if all lengths are at most $0.15$, $v\le0.2852$, $A(0.057)\le0.1869$ and
$A(y)+1.5y\le\max(v,0.23977,0.21479+y)$ for $10^{-9}\le y<0.057$.
\end{definition}

\begin{definition}\label{def:moduli}
For $d\in[0.52497,0.5704]$ let $\mathcal Q^*(d)$ consist of all squarefree divisors of $W_Xd_1d_2$, where $d_1,d_2$ are the products of two extended lists of Definition~\ref{def:lists} with combined length at most $d$, as in Song and Yue~\cite[Definitions~4.42--4.44, 4.112 and~4.136]{sy26}.
\end{definition}

\begin{definition}\label{def:discrepancy}
For a finitely supported function $f$ on the integers, let $\Delta_q(f,a)$ be the sum of $f$ on the unit class $a\bmod q$ minus the mean of these sums over all unit classes modulo $q$.
Write $\tau(q)$ for the divisor count.
\end{definition}

\begin{definition}\label{def:unit_lists}
For a fixed integer $C\ge1$ choose at most $C$ units modulo each prime $p$, using the same choices for all moduli.
For squarefree $q$, let $\mathcal A(q)$ consist of the classes reducing to those choices at every $p\mid q$.
An empty maximum is zero.
\end{definition}

\begin{definition}\label{def:distribution}
Write $f\in\mathcal E_C(d)$ if for all fixed $D,A>0$, uniformly in the choices of Definition~\ref{def:unit_lists},
$\sum_{q\in\mathcal Q^*(d)}\tau(q)^D\max_{a\in\mathcal A(q)}|\Delta_q(f,a)|\ll_{D,A,C}X(\log X)^{-A}$.
Allow $f$ and the lists to depend on $X$.
\end{definition}

\begin{definition}\label{def:shifted_lists}
For the tuple of Definition~\ref{def:admissible}, write $f\in\mathcal E_i^*(d)$ for the same bound with the sole choice $\nu_X+a_i$ at $p\mid W_X$ and all nonzero choices $a_i-a_j$, $j\ne i$, at $p\nmid W_X$.
Constants may depend on the fixed shifts.
\end{definition}

\begin{definition}\label{def:levels}
For $0\le j\le m_*$ use $t_j$ from Definition~\ref{def:bands}.
Put $d_j:=(\lceil 2708836(1+t_j+18/65536)\rceil+39)/10^7$.
In particular $d_0=0.5250641$, $d_{1574}=0.5315700$, $d_{1575}=0.5315742$, $d_{1654}=0.5319007$, $d_{1705}=0.5321115$, $d_{1706}=0.5321156$ and $d_{4060}=0.5418456$.
For a fixed integer $h$ put $I_h^*:=[X+h,2X+h)$ and $\pi_h:=\ind_{\mathbb P\cap I_h^*}$.
A sequence $f$ has mass $\mu_f$ if $\sum_m f(m)=(\mu_f+o(1))X/\log X$.
\end{definition}

\begin{definition}\label{def:five}
For $0\le j\le1705$ put
\[
 A_j:=
 \begin{cases}
 0.30004+4\max(d_j-0.5,0.025)&0\le j\le1574,\\
 0.300012+4(\max(d_j,0.531578)-0.5)&1575\le j\le1586,\\
 0.4268826&1587\le j\le1654,\\
 0.30+4(d_j+0.0000002-0.5)-0.000721&1655\le j\le1705.
 \end{cases}
\]
Let $\Psi_{h,j}$ be $\pi_h$ minus $24$ times the indicator of squarefree integers $m\in I_h^*$ with five prime factors such that $\log_m(pp')<A_j$ for every pair of distinct prime factors $p,p'$.
For the second choice put
\[
 t^\dagger_j:=\max(0.53085,d_j+0.0000002),\quad
 A'_j:=\begin{cases}
 \min(A_j,0.2987042+4(t^\dagger_j-0.5))&1000\le j\le1704,\\
 A_j&\text{otherwise}.
 \end{cases}
\]
Let $\Psi'_{h,j}$ use $A'_j$ in place of $A_j$ in the same definition.
\end{definition}

\begin{lemma}\label{lem:enlarge}
For $0.5295\le t\le0.543$, let $\mathcal D(t)$ consist of the squarefree integers $b_0c$ with $b_0\in\mathcal Q^*(t-0.0000002)$, all prime factors of $c$ at most $X^\epsilon$ for $\epsilon:=10^{-9}$, and $t-10^{-7}\le\log_X(b_0c)\le t$.
Let $f$ be supported on $[X/2,3X]$ with $|f|\le X^{o(1)}$.
If the estimate of Definition~\ref{def:distribution} holds on $\mathcal D(t)$ for every fixed list size, then $f\in\mathcal E_C(t-0.0000002)$.
\end{lemma}
\begin{proof}
We use the enlargement argument of Song and Yue~\cite[Lemmas~4.49 and~4.63]{sy26}.
Fix $b_0$ and put $Y:=X^t/b_0$.
We have $X^{0.00000019}\le Y\le X^{0.543}$ for large $X$ by Lemma~\ref{lem:scale_growth}.
Put $l:=\lceil(\log_X Y)/\epsilon\rceil$ and $Z:=Y^{1/l}$.
Then $190\le l\le543000000$ and $X^{0.9\epsilon}\le Z\le X^\epsilon$.
Choose $l$ distinct primes coprime to $b_0$ in $[(1-1/(2l))Z,Z]$.
By the prime number theorem and $l=O(1)$ there are $\gg Y/(\log X)^{543000000}$ different products $c$.
Each lies in $[Y/2,Y]$, giving $b_0c\in\mathcal D(t)$.

Adjoin one independent uniform unit to each prime list.
For a maximizing class modulo $b_0$, sum over its unit lifts modulo $b_0c$.
The sum of the discrepancies equals that of $f\ind_{(\cdot,c)=1}$ modulo $b_0$.
Removing the coprimality condition costs $O(X^{1-0.8\epsilon}/b_0)$ for both the sum and the mean, since each prime $p\mid c$ exceeds $X^{0.89\epsilon}$ and $pb_0<X$.
The sum of the discrepancies over the lifts is bounded in absolute value by $\varphi(c)$ times the expected maximum over the enlarged lists.
Average over the products $c$ and use $\varphi(c)\le Y$.
On summing over $b_0$, a modulus $b_0c$ occurs at most $\tau(b_0c)$ times.
The assumed bound with list size $C+1$ absorbs this divisor and the fixed logarithmic power.
The sum of the errors has a power saving by dyadic summation of Lemma~\ref{lem:divisor_moments}.
\end{proof}

\begin{lemma}\label{lem:late_smooth}
For $0.53158\le t\le0.542999$ take the convolution of Lemma~\ref{lem:one_group} with $\log_X N\ge2t-0.7499994$.
It belongs to $\mathcal E_C(t-0.0000002)$ for each fixed $C$.
\end{lemma}
\begin{proof}
Take $q\in\mathcal D(t)$ in Lemma~\ref{lem:enlarge} and put $\theta:=\log_X q$ and $\eta_0:=10^{-7}$.
Divide the prime factors of $q$ between parts of lengths
\[
 2\theta-1+2.5\eta_0,\qquad 1-\theta-2.5\eta_0.
\]
Place all primes of length at least $0.057$ in the second part.
Their combined length is at most $2\cdot0.1869$ by Definition~\ref{def:lists}, whereas the second part has length above $0.457$.
Place the remaining primes in decreasing order.
If a prime of length $10^{-9}<y<0.057$ does not fit in either part, both unused lengths are less than $y$.
For the two lists with sums $A_1(y),A_2(y)$ we then have
\[
 \theta<A_1(y)+A_2(y)+y
 \le\max\{t-0.0000002,0.52497,0.49999+y\}-2y<\theta,
\]
where the first step follows since the assigned lengths and the failing prime contribute to the two sums, the second follows from Definition~\ref{def:lists} and the bounds on the individual and combined lengths, and the third follows from $\theta\ge t-10^{-7}$.
Any later failure leaves less than $2\cdot10^{-9}$ unused.
Thus the product in the first part gives the divisor in Lemma~\ref{lem:smooth_divisor}, since $2\cdot10^{-9}<\eta_0/2$.
Also $2\theta-3/4+5\eta_0\le2t-0.7499995$.
The convolution is bounded by $X^{o(1)}$ by the divisor bounds.
Apply Lemma~\ref{lem:smooth_divisor} and then Lemma~\ref{lem:enlarge}.
\end{proof}

\begin{lemma}\label{lem:late_bilinear}
Let $0.53158\le t\le0.542999$ and put $a:=0.30+4(t-0.5)+0.000004$.
For the coefficients of Lemma~\ref{lem:bilinear_tool} with $a-10^{-6}\le\gamma:=\log_X N\le1/2$, the convolution supported in $[X/2,3X]$ belongs to $\mathcal E_C(t-0.0000002)$ for every fixed $C$.
\end{lemma}
\begin{proof}
We extend the argument of Song and Yue~\cite[Lemmas~4.153--4.154 and~4.176]{sy26}.
For each modulus in $\mathcal D(t)$ of Lemma~\ref{lem:enlarge}, fix a representation by the two original lists and the added factors.
For a modulus of exponent $\theta\in[t-10^{-7},t]$, put $\lambda':=2\theta-1$ and $\delta:=10^{-7}$.
The four prescribed lengths are
\[
 (\gamma-2\lambda'-9\delta,\ 2\lambda'+6.5\delta,\
 1/2-\gamma+0.75\delta,\ \lambda'/2+1.75\delta).
\]
The first length is at least $0.300002$ and the second exceeds $0.12615$. The first three sum to $0.499999825$.
The large primes of length at least $0.057$ have total at most $0.3738$.
If there are at most three, put the largest two, or all if fewer, in the first part since each is at most $0.15$.
If a third prime occurs, two of the three come from the same list.
Hence the third largest has length at most $0.1869/2=0.09345$ and fits in the second part.
With at least four, assign each large prime to one of the lists.
Each list has at most three large primes.

If one list has three, its two smallest have sum at most $2\cdot0.1869/3$ and fit in the second part.
The remaining total is at most $0.3738-2\cdot0.057=0.2598$.
Otherwise both lists have two.
If a larger one from either list fits in the second part, the remainder has total at most $0.1869+0.09345$.
If neither fits, the two smaller ones have total below $0.3738-2\cdot0.12615$, and the two larger ones fit in the first part.
Insert smaller primes in decreasing order in any part with enough space.
At a failure with $10^{-9}<y<0.057$ let $A_1(y),A_2(y)$ be the two sums of Definition~\ref{def:lists}.
The assigned length is at most $A_1(y)+A_2(y)-y$.
Every unused space is below $y$, and the fourth is at most $\lambda'/2+1.75\delta$.
Hence
\[
 \theta<A_1(y)+A_2(y)+3y,\qquad
 0.499999825<A_1(y)+A_2(y)+2y .
\]
The sum of the two maxima in Definition~\ref{def:lists} is at most $\max(t-0.0000002,0.52497,0.49999+y)$, since each list has total at most $0.2852$.
The first two alternatives contradict the first inequality and the third contradicts the second.
At a failure with $y\le10^{-9}$ put all remaining factors into the first part.
The unused spaces then have total below $4\cdot10^{-9}$ before this assignment, so every partial sum differs from its target by at most $4\cdot10^{-9}$.
For the four products $b_1,\ldots,b_4$ take $r:=b_1b_2$, $q:=b_3b_4$, $u:=b_2$ and $v:=b_4$.
The differences $\gamma-\log_X r$, $\log_X u-2\lambda'$ and $\log_X v-\lambda'/2$ are within $4\cdot10^{-9}$ of $2.5\delta$, $6.5\delta$ and $1.75\delta$, respectively.

Choose one split for each modulus.
Divide $r,q,r/u,v$ into dyadic ranges and let $R,Q,D,V$ denote their scales.
Within a block choose a single divisor of size $D$ for each $r$ and one of size $V$ for each $q$.
Only divisibility and the dyadic ranges enter Lemma~\ref{lem:bilinear_tool}.
We take $c_0:=\delta/10$.
The exponent of $R$ is $\gamma-e+o(1)$ with $e:=\gamma-\log_X r\in[2\delta,3\delta]$ and $RQ\ge X^{0.53}$ for large $X$.
The exponents of $RQ^2,Q$ are at most $2t-a+13\delta+o(1)$ and $t-a+13\delta+o(1)$, respectively, below $0.651,0.126$.

In the notation of Lemma~\ref{lem:bilinear_tool} put
\[
 h:=\lambda'+e,\quad
 \rho:=\log_X u-2\lambda'-e,\quad \xi':=2\log_X v-\lambda'-e .
\]
We have $3\delta\le\rho\le5\delta$ and $0.2\delta\le\xi'\le1.8\delta$.
The exponents of $H,V^2,D$ are $h,h+\xi',\gamma-2h-\rho$ up to $o(1)$.
Thus $J=O(1)$ since $\xi'<\rho$.
The exponent of $K$ is $1-2\gamma+4h+\xi'+\rho+o(1)$.
The four exponents in the maximum of that lemma are, up to $o(1)$,
\[
 -\xi',\quad -\rho,\quad
 4h-2\gamma+1/2+(\xi'+\rho)/2,\quad
 10h-5\gamma+3/2+(3\xi'+5\rho)/2 .
\]
Since $\gamma\ge0.30+2\lambda'+30\delta$, the last two are at most $-0.1+(-60+12+3.4)\delta$ and $(-150+30+15.2)\delta$ up to $o(1)$.
All four are below $-c_0$.
Lemma~\ref{lem:bilinear_tool} therefore applies on each block.

To insert the maxima, choose one unit uniformly and independently from each nonempty prime list.
For a squarefree modulus $b_0$ with a nonempty list the reciprocal probability of a maximizing class is at most $\tau(b_0)^{\log_2 C}$.
For $\tau(b_0)\le(\log X)^B$ this and the divisor weight cost fixed logarithmic powers.
For the remaining moduli we use a pointwise bound.
Write $f:=\alpha*\beta$, so that $|f(m)|\ll(\log X)^A\tau(m)^A$ for some fixed $A$ by the coefficient bounds.
For $m\le3X$ we have
\[
 \tau(m)^A\ll_A\sum_{d\mid m,\ d\le X^{1/4}}\tau(d)^{10A}.
\]
Indeed at most four prime factors counted with multiplicity exceed $X^{1/4}$.
Group the remaining factors successively into products at most $X^{1/4}$, starting a new product only when necessary.
Each two consecutive products together exceed $X^{1/4}$, so there are at most ten products.
Submultiplicativity and the largest divisor count among them give the bound, including $d=1$ for the empty list.

For a unit class modulo $b_0$ only $d$ coprime to $b_0$ can occur.
For each such $d$ there are $O(X/(db_0))$ multiples in the class since $db_0\le X^{1/4+0.543}$.
The same holds for the mean over the unit classes.
Dyadic summation of Lemma~\ref{lem:divisor_moments} thus gives
\[
 |\Delta_{b_0}(f,a_0)|\ll(X/b_0)(\log X)^{O_A(1)}
\]
for every unit $a_0$.
When $\tau(b_0)>(\log X)^B$, insert $\tau(b_0)(\log X)^{-B}$ and apply Lemma~\ref{lem:divisor_moments} again.
Taking $B$ sufficiently large and absorbing the logarithmic number of blocks gives the estimate on $\mathcal D(t)$.
Lemma~\ref{lem:enlarge} now proves the assertion.
\end{proof}

\subsection{A local estimate for the cubic sum}

\providecommand{\tr}{\operatorname{tr}}
\begin{definition}\label{def:cubic_local}
For a prime $p$ put $G_p:=\widehat{\mathbb F_p^\times}$ and $e_p(t):=\exp(2\pi i t/p)$.
We write character groups additively, so $(x+y)(t)=x(t)y(t)$ and $0$ is the trivial character.
For $t\in\mathbb F_p^\times$ put
\[
 L_p(t):=\frac1p\sum_{abc=t}e_p(a+b+c),\qquad K_p(t):=L_p(t)+\frac1{p(p-1)}.
\]
For $C\in\mathbb F_p^\times$ and $z,y\in\mathbb F_p^\times$ with $z\ne1$ put $w:=y(z-1)^3/C$.
Define $B_C(x,h)$ by the character expansion
\[
 \ind_{z\ne1} K_p(z/w)\overline{K_p(1/w)}
 =\sum_{x,h\in G_p} B_C(x,h)x(z)h(y),
\]
with the function on the left zero at $z=1$. Put $P_C(x,h):=p B_C(x,h)$.
\end{definition}

Take $\ell\ne p$ prime and fix an identification of $\overline{\mathbb Q}_\ell$ with $\mathbb C$.
Write $\mathcal L_h$ for the Kummer sheaf with trace function $h$.
At both zero and infinity we specify tame characters by the restriction of $\mathcal L_h$ in the coordinate $z$.

\begin{definition}\label{def:kl}
For $2\le n\le4$ and $z\ne0$ put
\[
 \mathrm{Kl}_n(z):=p^{-(n-1)/2}\sum_{x_1\cdots x_n=z}e_p(\sum_i x_i).
\]
Use $\mathrm{Kl}_2(0):=-p^{-1/2}$. In particular $\mathrm{Kl}_3(z)=L_p(z)$.
Over $\mathbb F_{p^v}$ replace $p$ in the normalization by $p^v$, use the additive character induced by the trace and lift multiplicative characters by the norm.
\end{definition}

\begin{definition}\label{def:mellin}
On $\mathbb G_m$ take perverse sheaves with no geometric shifted Kummer subobject or quotient.
Use middle multiplicative convolution as tensor product.
Write $d(N):=\chi_c(\mathbb G_m,N)$ for the geometric compactly supported Euler characteristic and $r(N)$ for the generic rank in degree $-1$.
Write $t_N(z)$ for the alternating trace of geometric Frobenius on the stalk at $z$ and set
\[
 T_N(x):=\sum_{z\in\mathbb F_p^\times}\overline{x(z)}t_N(z).
\]
For a direct sum of shifted middle extensions and punctual sheaves call $x$ good if, after the ordinary twist by $\mathcal L_{-x}$, there are no inertia invariants at zero or infinity in any summand.
\end{definition}

\begin{lemma}\label{lem:mellin_mean}
Take a bounded number of geometrically irreducible objects $F_i$ of Definition~\ref{def:mellin} pure of weight zero, with bounded $r(F_i)$ and $d(F_i)$.
For $N:=\bigoplus_i F_i$, let $V_i$ be the representation of $F_i$ and $G$ the geometric group of $N$ as in Lemma~\ref{lem:mellin_group}.
Let $V$ be a tensor product of a bounded number of $V_i$ and their duals, with repetition allowed.
Denote by $T(x)$ the corresponding product of the $T_{F_i}(x)$, using complex conjugation for duals.
Then
\[
 \E_{x\in G_p}[T(x)]=\tr[\mathrm{Frob}_p\mid V^G]+O(p^{-1/2}),
\]
where the invariant space corresponds to an object supported at $1$.
All finite group averages are uniform.
\end{lemma}
\begin{proof}
Let $M$ be the object corresponding to $V$.
We first bound its generic rank.
Suppose two geometric simple factors are shifted middle extensions of generic ranks $r,r'$ and dimensions $d,d'$.
In Lemma~\ref{lem:gen_rank}, for generic $a$ the singularities of the two sheaves in $\mathbb G_m$ are disjoint, so the ordinary tensor product there is a middle extension.
At each such point its rank drop and Swan conductor are those of the singular factor multiplied by the rank of the other.
At each end its Swan conductor is at most $r'$ times the first Swan conductor plus $r$ times the second.
Indeed the break on a tensor product of two break spaces is at most the larger break, since every higher ramification group acting trivially on both acts trivially on their tensor product.
Thus the compactly supported convolution has generic rank at most $r'd+rd'$ by Lemma~\ref{lem:gen_rank}, and the same holds for its image.
A punctual geometric simple factor just translates the other factor.
Ranks are unchanged on taking duals. Since dimensions multiply and every geometric simple constituent has positive dimension, induction gives $r(M)\ll1$.

There are $O(1)$ characters bad for some $F_i$, since at either end the number for each summand is at most its generic rank.
On the others $T(x)=T_M(x)$ by Lemma~\ref{lem:mellin_trace}, since the eigenvalues have absolute value one.
Both functions are bounded on the exceptions by the same lemma.
Character orthogonality gives $\E_x[T_M(x)]=t_M(1)$.
The contribution of the nonpunctual geometric summands is $O(r(M)/\sqrt p)$ by the stalk weight bound in Lemma~\ref{lem:mellin_trace}.
Summands permuted without fixed summand have trace zero.
The punctual part at $1$ is precisely the geometric unit part for convolution, giving the claimed trace by Lemma~\ref{lem:mellin_group}.
\end{proof}

\begin{definition}\label{def:finite_sums}
Let $k_0$ be a finite field of odd characteristic and take $\ell:=2$. Write $k$ for a finite extension of $k_0$ and $q$ for its cardinality.
We use functions of $a\in(k^\times)^d$ of the form
\[
 F_k(a):=q^e\sum_{z\in V_a(k)}
 \psi(f(a,z))\prod_{i=1}^m\chi_i(g_i(a,z)).
\]
Here $e$ is an integer, $V$ is given by polynomial equalities and inequations over $k_0$, $V_a$ denotes its fiber, and $f,g_i$ are rational functions defined on $V$ with the $g_i$ nonvanishing there.
The characters are an additive character $\psi$ and multiplicative characters $\chi_i$ of $k_0$, lifted by the trace and norm respectively.
We also allow finite sums of these functions with integer coefficients.
The bounds on the data are bounds on the numbers of terms, variables, conditions and characters, the degrees of all polynomials including numerators and denominators, $|e|$ and the absolute values of the integer coefficients.
\end{definition}

\begin{lemma}\label{lem:finite_norm}
In Definition~\ref{def:finite_sums} with $d=1$, let $b$ be an integer.
Suppose that as $[k:k_0]\to\infty$,
\[
 S_k:=\sum_{a\in k^\times}|F_k(a)|^2=o(q^b).
\]
Then $S_k\ll q^{b-1}$ over all extensions including $k_0$, with the implied constant depending only on the bounds on the data.
\end{lemma}
\begin{proof}
We first allow constants depending on the field and the functions.
Put $q_0:=|k_0|$ and $n:=[k:k_0]$.
For distinct nonzero complex numbers $\lambda_i$, if $\sum_i c_i\lambda_i^n=o(R^n)$ for $R>0$, then $c_i=0$ for $|\lambda_i|\ge R$.
Indeed consecutive values starting at $n$ determine the $c_i\lambda_i^n$ by a fixed invertible Vandermonde matrix.

At any closed point of degree $r$, use the extensions of degrees divisible by $r$.
The trace at such a point is $o(q^{b/2})$ by the hypothesis.
After cancellation of equal eigenvalues every remaining eigenvalue has absolute value at most $q_0^{r(b-1)/2}$ by the preceding observation and the integral weights of Lemma~\ref{lem:finite_tools}.
In particular the finitely many points outside the open set in that lemma contribute $O(q^{b-1})$.
On the open set all terms of weights at least $b$ may be dropped since their total trace vanishes at every point over every extension.

Write the part of weight $b-1$ on the open set $U$ as $\sum_i m_i t_{i,k}$, where $t_{i,k}$ is the trace of $\mathcal F_i$ and the $\mathcal F_i$ are pairwise nonisomorphic irreducible lisse sheaves over $k_0$.
The terms of smaller weights have absolute value $O(q^{(b-2)/2})$.
Hence
\[
 \sum_{a\in U(k)}|\sum_i m_i t_{i,k}(a)|^2=o(q^b).
\]
For $W_{ij}:=H^2_c(U_{\overline{k}_0},\mathcal F_i\otimes\mathcal F_j^\vee)$ we have
\[
\begin{aligned}
 q^{-b}\sum_{a\in U(k)} t_{i,k}(a)\overline{t_{j,k}(a)}
 &=q^{-1}\sum_{a\in U(k)}t_{\mathcal F_i\otimes\mathcal F_j^\vee,k}(a)\\
 &=q^{-1}\tr[\mathrm{Frob}_{k_0}^n\mid W_{ij}]+O(q^{-1/2}),
\end{aligned}
\]
where the first step follows from purity and the second step follows from Lemma~\ref{lem:perverse} since the sheaf in the tensor product has weight zero and the degree one cohomology has weights at most one.

The eigenvalue $q_0$ occurs on $W_{ij}$ precisely when there is a nonzero morphism $\mathcal F_i\to\mathcal F_j$ over $k_0$.
Indeed by the duality in Lemma~\ref{lem:perverse} this is equivalent to a nonzero Frobenius fixed vector among the geometric morphisms.
Thus it occurs exactly when $i=j$.
In the sum of the normalized traces with coefficients $m_i m_j$, the coefficient of $1^n$ is at least $\sum_i m_i^2$.
This sum of traces tends to zero, so the Vandermonde argument gives $m_i=0$ for every $i$.
It follows that $S_k=O(q^{b-1})$.

Expanding the absolute square and conjugating the characters gives an expression for $S_k$ as in Definition~\ref{def:finite_sums} with $d=0$ and bounded data.
In the power sum of Lemma~\ref{lem:finite_tools} every base of absolute value greater than $q_0^{b-1}$ therefore cancels, by the same Vandermonde argument.
The uniform bound on the number of terms now proves the assertion.
\end{proof}

\begin{lemma}\label{lem:cubic_mean}
For a prime $p$, write $P:=P_1$ as in Definition~\ref{def:cubic_local}.
For units $a,d$ modulo $p$ put
\[
 U(x,w;a,d):=\E_{h,v\in G_p}[P(x,h)\overline{P(x+2v,h+v)}P(x+2v,w+v)h(a)v(d)] .
\]
Then uniformly in $a,d$ we have $\E_{x,w\in G_p}[|U(x,w;a,d)|^2]\ll p^{-2}$.
\end{lemma}
\begin{proof}
Assume $p>3$ and write $m:=p-1$.
For $s\in\mathbb F_p^\times$ define the matrix
\[
 V_s(x,y):=m^{-1}\sum_{2h=x+y}P(x,h)h(s).
\]
In the product at $x,y$ below write the internal indices as $2h-x,x+2v$.
The three summation variables are $h,h+v,w+v$ with $2w=x+y$.
This gives
\[
 (V_{as/d}V_{s/d}^*V_s)(x,y)
 =m^{-1}\sum_{2w=x+y}w(s)U(x,w;a,d).
\]
Averaging the squared Hilbert--Schmidt norm over $s$ therefore gives $\E_{x,w}[|U(x,w;a,d)|^2]$ by character orthogonality.

Use the same unitary transformations on every $V_s$, multiplying on the two sides by the matrices with entries $m^{-1/2}x(a)$ and $m^{-1/2}y(b)$ respectively.
The new entries for $a\ne b$ are
\[
 \begin{aligned}
 m^{-2}\sum_{x,h}P(x,h)x(a/b)h(sb^2)
 &=\frac{p}{m^2}K_p(\frac{a}{s(a-b)^3})
                  \overline{K_p(\frac{b}{s(a-b)^3})},
 \end{aligned}
\]
by substituting $z:=a/b$, $y:=sb^2$ in Definition~\ref{def:cubic_local}.
The diagonal entries are zero.

For a finite extension $k$ of $\mathbb F_p$ of size $q$, let $A_s$ be the matrix given by the same formula on $k^\times$, with scalar $1/q$ and both $K_p$ replaced by $\mathrm{Kl}_3$ over $k$.
At $q=p$ the change from the transformed $V_s$ has Hilbert--Schmidt norm $O(p^{-1})$ by the entry bound.
Each matrix has Hilbert--Schmidt norm $O(1)$, so replacing all three factors in a matrix product changes its Hilbert--Schmidt norm by $O(p^{-1})$ at most.

For fixed $a,s$ the product of the two Kloosterman sums in row $a$ is the trace on $b\ne0,a$ of the tensor of two pullbacks of $\mathcal K_3$ from Lemma~\ref{lem:kloosterman_tool}, dualizing the second.
Both pullbacks have bounded conductor and geometric group $\mathrm{SL}_3$.
Indeed the two rational maps are separable of degree three and induce finite index subgroups on suitable opens, and the breaks at the pole $b=a$ are one by Lemma~\ref{lem:kloosterman_tool}.
The kernel of the projection of their joint geometric group to the first factor projects onto the second factor.
Its image is normal and contains a nontrivial unipotent from $b=0$ since only the second factor is ramified there.
This gives the whole second group by simplicity modulo the center.
Thus the tensor is geometrically irreducible.

The tensor is ramified at $a$.
Otherwise wild inertia on each factor would act by scalars, since tensoring two invertible matrices gives the identity only when both are scalar.
A pro-$p$ group has trivial image in the center of $\mathrm{SL}_3$ for $p>3$, contradicting the positive break.
For two different row indices $a,a'$ the sheaves, even with different parameters $s,s'$, are therefore geometrically nonisomorphic by ramification at $a$.
Lemma~\ref{lem:fourier_tools} bounds the inner product of the rows of these matrices by $O(q^{-3/2})$, allowing the bounded number of omitted arguments.
For equal indices the entry bound gives $O(q^{-1})$ for the inner product.
Consequently each row of $A_u A_v^*$ has squared norm $O(q^{-2})$ for any parameters $u,v$.
Also $\|A_s\|_{\rm op}^4\le\sum_{a,b}|(A_s A_s^*)(a,b)|^2=O(q^{-1})$.
Hence every row of $A_u A_v^* A_s$ has squared norm $O(q^{-5/2})$.
Fix a row index in $\mathbb F_p^\times$.
By expansion the entries of this row have the form in Definition~\ref{def:finite_sums}, with the singular arguments excluded by inequations and with an additive character lifted by trace.
Lemma~\ref{lem:finite_norm} with $b:=-2$ gives squared norm $O(p^{-3})$ uniformly for this row over $\mathbb F_p$.
Summing over the rows proves the required squared Hilbert--Schmidt bound $O(p^{-2})$.
\end{proof}

\subsection{Three smooth factors}

\begin{definition}\label{def:cubic_data}
Use the scale convention of Song and Yue~\cite[Definitions~4.4 and~4.8]{sy26}, so all scales and moduli are polynomially bounded in $X$.
Write $U\ll_\circ V$ for $|U|\le X^{o(1)}V$.
For squarefree $b$ put
\[
 K_b(t):=\prod_{p\mid b}K_p(t/(b/p)^3)
\]
on units, with $K_p$ from Definition~\ref{def:cubic_local}. Set this to zero on a fraction with either entry a nonunit.
Take $H_1,H_2,H_3,M\ge1$ and put $H:=H_1H_2H_3$, $Z:=HM$.
Let $w$ be the Dirichlet convolution of three sequences $w_i(n/H_i)\ind_{(n,d_i)=1}$ for fixed positive integers $d_i$ and smooth weights of fixed compact support in $(0,\infty)$ with every fixed derivative $\ll_\circ1$.
Let $\alpha$ be supported on $m\asymp M$ with $|\alpha_m|\ll_\circ1$.
For $R,Q\ge1$, $R\le r<2R$, $Q\le q<2Q$, $r>1$ and $rq$ squarefree, take units $a_{rq}$ with $a_{rq}\equiv a_r\bmod r$ and put
\[
 T_{r,q}:=\sum_{h,m}w(h)\alpha_m K_{rq}(a_{rq}h/m).
\]
The weights and coefficients are independent of $r,q$.
\end{definition}

\begin{definition}\label{def:determinant}
For fixed $r$ and $(h,m)=1$ put $b_q(h,m):=w(h)\alpha_m K_r(a_r h/(q^3m))$.
Take $W$ smooth, nonnegative, at least one on $[1,2]$ and supported in $[1/2,3]$.
For two coprime pairs $(h,m),(h',m')$ write $D:=hm'-h'm$ and put
\[
 D_r:=\sum_{q\ge1,\ (q,r)=1}qW(q/Q)\sum_{q\mid D}b_q(h,m)\overline{b_q(h',m')},
\]
where the inner sum is over the two pairs.
For $D\ne0$ set $t:=D/q$, $g:=(h,|t|)$, $l:=(m,|t|)$ and $j:=t/(gl)$.
Use $(h,m)=(gu,lv)$, $(h',m')=(gu',lv')$, $H':=H/g$, $M':=M/l$, $Z':=H'M'$ and $D':=uv'-u'v$.
\end{definition}

\begin{definition}\label{def:det_characters}
For $D\ne0$ put $z:=uv'/(u'v)$, $y:=v'v^3(u')^2$.
At $p\mid r$ write $e:=\operatorname{ord}_p(j)$, so $e=0$ is allowed.
Expand the product of the two local $K_p$ factors, the second conjugated, with the condition $p^e\Vert D'$, in characters $x(z)h_0(y)$ modulo $p^{e+1}$ and $p$, respectively.
At $p^e\Vert j$ with $e\ge1$ and $p\nmid r$ use the uniform average of $x(z)$ modulo $p^e$.
The four characters acting on $u,u',v,v'$ are
\[
 x,\qquad -x+2h_0,\qquad -x+3h_0,\qquad x+h_0,
\]
with $h_0=0$ outside $r$. Extend every character, including the principal character, by zero on nonunits. Test principality on each argument after taking the product over primes.
\end{definition}

\begin{lemma}\label{lem:cubic_average}
Let $b$ be squarefree, $G:=\prod_{p\mid b}G_p$, $m:=|G|$, $P:=\prod_{p\mid b}P_1$ with one factor at each prime, and $M_i\le M$ for $i=1,2$.
Let $a_i(n)\ll_\circ1$ be supported at scales $M_i$, independent of the modulus $n_0$ and character $\psi\bmod n_0$ below.
For $t\in G$ set
\[
 g_1(t):=\sum_n a_1(n)t(n)\overline{\psi(n)},\qquad
 g_2(t):=\sum_n a_2(n)t(n)\psi(n).
\]
For a unit $C$ modulo $b$, possibly depending on $n_0,\psi$, define
\[
 V(x,y):=m^{-1}\sum_{2h=x+y}P(x,h)\overline{h(C)}
             g_1(-x+3h)g_2(x+h).
\]
For $L\ge1$ put
\[
 \|V\|_0:=\sup_{|f_1|,|f_2|\le1}m^{-1}|\sum_{x,y} V(x,y)f_1(x)f_2(y)|,\qquad
 \mathcal N:=L^{-1}\sum_{n_0\asymp L,\ (n_0,b)=1}
 \frac1{\varphi(n_0)}\sum_{\psi\bmod n_0}\|V\|_0.
\]
Then
\[
 \mathcal N\ll_\circ b^{-1/3}\sqrt{M_1M_2}(1+M/L^{1/3}).
\]
\end{lemma}
\begin{proof}
Write $n_0=kf$ where $f$ is the conductor of $\psi$.
At fixed $k$ impose $(n,k)=1$ in each $a_i(n)$ and use the primitive character $\chi$ modulo $f$ in the sums.
Put $F:=L/k$ and write
\[
\begin{aligned}
 T(x,h)&:=P(x,h)g_1(-x+3h)g_2(x+h),\\
 S(x,w)&:=\E_{h,v}[T(x,h)\overline{T(x+2v,h+v)}T(x+2v,w+v)].
\end{aligned}
\]
In the product $VV^*V$ at $x,y$ write the two internal indices as $2h-x$ and $x+2v$, respectively.
The three summation variables are $h,h+v,w+v$ with $2w=x+y$.
Indeed if the three variables are $h,h',h''$, we recover $v=h'-h$ and $w=h''-v$.
Hence
\[
 (VV^*V)(x,y)=m^{-1}\sum_{2w=x+y}\overline{w(C)}S(x,w).
\]
It follows that
\[
 \|V\|_0^6\le \|V\|_{\rm op}^6
 =\|VV^*V\|_{\rm op}^2\le\sum_{x,y}|(VV^*V)(x,y)|^2
 \le 2^{\omega(b)}\E_{x,w}[|S(x,w)|^2],
\]
where the first step follows by Cauchy--Schwarz, the second by singular value decomposition, the third by the Hilbert--Schmidt bound and the fourth by Cauchy--Schwarz on the at most $2^{\omega(b)}$ choices of $w$.
The upper bound is independent of $C$.

Expand the six sums in $S$ in the three pairs of arguments $(n_1,n_2),(n'_1,n'_2),(n''_1,n''_2)$ in order.
Only arguments coprime to $b$ occur.
Put
\[
\begin{aligned}
 A&:=n_2n'_1n''_2, & B&:=n_1n'_2n''_1,\\
 a&:=(n_1/n'_1)^3 n_2/n'_2, & d&:=(n''_1/n'_1)(n''_2/n'_2)^3
\end{aligned}
\]
with $a,d$ interpreted modulo $b$.
Each summand is $\chi(A)\overline{\chi(B)}$ times a coefficient independent of $f,\chi$ of absolute value at most $X^{o(1)}|U(x,w;a,d)|$, with $U$ given by the product of the local averages in Lemma~\ref{lem:cubic_mean}.
Indeed the factors containing $h,v$ apart from the three $P$ terms are $h(a)v(d)$, with all other character values of modulus one.
By that lemma and independence over primes, $\E_{x,w}[|U(x,w;a,d)|^2]\ll_\circ b^{-2}$.

Group the expansion by $D:=(A,B)$, writing the corresponding sum as $S_D$.
It vanishes unless $(D,f)=1$.
For these $f$ use the reduced arguments $A/D,B/D$.
There are $O((M_1M_2)^3/D^2)$ possible pairs and each has $\ll_\circ1$ preimages by the divisor bound.
For fixed $D$ apply Lemma~\ref{lem:rationals} to these pairs, dropping the restriction $(D,f)=1$ after reduction in the nonnegative upper bound.
Their height is $O(M^6)$.
Averaging the squared coefficients over $x,w$ gives
\[
 \sum_{f\asymp F}\sum_{\chi\bmod f}^{*}\E_{x,w}[|S_D(x,w)|^2]
 \ll_\circ(F^2+M^6)(M_1M_2)^3/(D^2b^2).
\]
The triangle inequality in this joint Euclidean norm and harmonic summation give the same bound for $S$ with $D$ replaced by one.
Thus the sixth moment bound and H\"older's inequality over $O(F^2)$ characters give
\[
 \sum_{f\asymp F}\sum_{\chi\bmod f}^{*} \|V\|_0
 \ll_\circ F^2 b^{-1/3}\sqrt{M_1M_2}(1+M/F^{1/3}).
\]
Summing with weights $\ll_\circ L^{-2}$ over $k\ll L$ proves the result since $\sum_{k\ge1} k^{-5/3}<\infty$.
\end{proof}

\begin{lemma}\label{lem:cubic}
In Definition~\ref{def:cubic_data}, if $R^{2/3}Z\le Q^2$, $R^2M^3Z^2\le Q^5$ and $R^4M\le Q$, then
\[
 \sum_{r,q}|T_{r,q}|^2\ll_\circ RQ^2Z .
\]
\end{lemma}
\begin{proof}
We extend the argument of Song and Yue~\cite[Theorem~4.97]{sy26}.
The determinant reduction in Lemma~\ref{lem:determinant} uses only Cauchy--Schwarz on the primitive classes $[h:m]$ modulo $q$, the second moment of $K_q$ and the indicated changes of variables.
The local expansions, partial sums in $j$ and separated weights of Lemma~\ref{lem:det_tools} use no upper bound on $RZ/Q^2$.
In particular the separation uses $|j|Q/Z'\ll1$ and the smooth sum bound uses Lemma~\ref{lem:dirichlet}.

We bound $D_r$ by $O(Q^2Z X^{o(1)})$.
It suffices to treat $D\ne0$ at fixed $g,l$ with bound $\ll_\circ Q^2Z'$, since $Z'=Z/(gl)$.
The weight is $QW_2(D'/(jQ))$.
On the part principal on both $u,u'$, use the partial sums of Lemma~\ref{lem:det_tools} over each signed interval $J\le |j|<2J$.
The remaining weight $QW_2(D'/(jQ))/|j|$ has supremum and total variation $O(Q/J)$ and requires $|D'|\ll JQ$.
At fixed $u,v,v'$ there are $O(1+JQ/M')=O(JQ/M')$ choices of $u'$ since $M'\ll Q$.
Thus partial summation costs $\ll_\circ(Q/J)H'(M')^2 JQ/M'=Q^2Z'$.

For exactly one principal character on $u,u'$ we may take it on $u$ by interchanging the pairs and reversing $j$.
Then $x=0$ at every prime, so the character on $u'$ has conductor dividing $r$.
The absolute coefficient sum is $\ll_\circ\sqrt R/|j|$ by Lemma~\ref{lem:det_tools} and $n/\varphi(n)\le\tau(n)$.
Fix $v,v'$ and separate the weight.
If $|\xi|>X^\epsilon$ both smooth sums are $\ll_\circ\sqrt{H'}$.
Otherwise bound the sum on $u$ by $O(H'X^{o(1)})$ and that on $u'$ by $O(R^3X^{3\epsilon+o(1)})$ using $|\zeta|\le X^\epsilon$.
Since $\epsilon$ is arbitrary, summation over $j$ gives $\ll_\circ Q\sqrt R H'(M')^2(1+R^3)\ll_\circ Q^2 Z'$ by $R^4M\le Q$.

Now both characters on $u,u'$ are nonprincipal.
Use M\"obius inversion with $d\mid(u,v)$ and $d'\mid(u',v')$, so $(dd',gljr)=1$ by the separate unit conditions.
Put $M_1:=M'/d$ and $M_2:=M'/d'$.
Fix the sign of $j$ and write $|j|=j_1 n_0$, with all primes of $j_1$ dividing $r$ and $(n_0,r)=1$.
There are $\ll_\circ1$ choices of $j_1$.
Indeed for any $\epsilon>0$ the count up to $Y$ is at most
$Y^\epsilon\prod_{p\mid r}(1-p^{-\epsilon})^{-1}\le Y^\epsilon(1-2^{-\epsilon})^{-\omega(r)}$,
and $Y\ll Z'/Q$ is polynomially bounded.

Fix $j_1$, put $r_1:=(r,j_1)$ and $b:=r/r_1$, and use a dyadic range $L\le n_0<2L$ with $L\ll Z'/(j_1Q)$.
For $p\mid r_1$ fix the full characters of Definition~\ref{def:det_characters}.
The absolute values of their coefficients are independent of $n_0$.
In fact for $e:=\operatorname{ord}_p(j)\ge1$ the local function is supported on $z=1+p^e B\bmod p^{e+1}$ with $p\nmid B$ and there equals
\[
 |K_p(\frac{a_r g(j/p^e)^3}{l(r/p)^3y B^3})|^2 .
\]
This follows from $D'=u'v(z-1)$ and $q=D'/j$.
Changing $n_0$ from one to its current value replaces $y$ by $y/n_0^3$ and multiplies each coefficient by $\overline{h_{0,p}(n_0^3)}$.
Thus summing the absolute weights of these choices costs $\ll_\circ r_1$ by Lemma~\ref{lem:det_tools}.
At the primes of $n_0$ the expansion gives a uniform average over $\psi\bmod n_0$.

The separated weights can be taken with a common integrable majorant throughout this range.
Indeed set $\delta:=j_1 LQ/Z'\ll1$ and use logarithmic coordinates
$w:=\log(uv'/(u'v))$, $t:=\log(u'v/Z')$.
With fixed smooth cutoffs on their bounded ranges, the function
$W_2(Z'\exp(t)(\exp(w)-1)/(jQ))$ is supported on $|w|\ll\delta$ and has derivatives of orders $i,k$ in $w,t$ bounded by $O_{i,k}(\delta^{-i})$.
Thus the Fourier transform in these variables is bounded for every fixed $A$ by
\[
 O_A(\delta(1+\delta|\xi|)^{-A}(1+|\zeta|)^{-A}),
\]
by integration by parts.
The phase in Fourier inversion is $(uv')^{i\xi}(u'v)^{i(\zeta-\xi)}(Z')^{-i\zeta}$.
We may restrict to polynomial frequencies with arbitrary power saving.
The integral of the majorant is bounded for $A>1$.

At fixed frequencies the two smooth sums depend on the characters $x,h$ modulo $b$ through $x,-x+2h$ respectively, where $h$ denotes the component of $h_0$.
Set each sum to zero where its full character is principal.
By Lemma~\ref{lem:det_tools} their supremum norms are $\ll_\circ\sqrt{H'/d}$ and $\ll_\circ\sqrt{H'/d'}$.
The remaining two sums have the form $g_1(-x+3h),g_2(x+h)$ of Lemma~\ref{lem:cubic_average}.
Indeed after division by $d,d'$ the other character factors, imaginary powers and coprimalities are independent of $n_0$, since the unit conditions there are imposed by $\psi$.
The restriction $(n_0,dd'r_1)=1$ may be dropped in the nonnegative norm bound.
The factors modulo $b$ from $d,d'$ multiply to $h((dd')^3)$.
Moreover $P_{C_p}(x_p,h_p)=\overline{h_p(C_p)}P_1(x_p,h_p)$ by scaling $y$ in Definition~\ref{def:cubic_local}.
The combined phase is therefore $\overline{h(C)}$ for an allowed unit $C$ in Lemma~\ref{lem:cubic_average}.

The normalization from summing in $x,h$ with the coefficients $B_{C_p}$ is $\varphi(b)^2/b\le b$ times the normalized bilinear form there.
Consequently the cost at fixed $g,l,d,d',j_1,L$ is
\[
 \ll_\circ Qr_1 b \frac{H'}{\sqrt{dd'}} L\mathcal N ,
\]
including the absolute frequency integral.
By Lemma~\ref{lem:cubic_average} this costs
\[
\begin{aligned}
 &\ll_\circ Q\frac{Z'}{dd'}r_1 b^{2/3}(L+ML^{2/3})\\
 &\ll_\circ Q\frac{Z'}{dd'}R^{2/3}(Z'/Q+M(Z'/Q)^{2/3})\\
 &\ll_\circ Q^2\frac{Z'}{dd'},
\end{aligned}
\]
where the first step uses $H'\sqrt{M_1M_2}=Z'/\sqrt{dd'}$, the second step uses $r_1b\asymp R$, $L\ll Z'/(j_1 Q)$ and $r_1\le j_1$, and the third follows from $Z'\le Z$, $R^{2/3}Z\le Q^2$ and $R^2M^3Z^2\le Q^5$.
Sum harmonically over $d,d'$ and over the $\ll_\circ1$ remaining choices.

This proves the required bound on $D_r$.
Sum over $r$ and apply the coprime reduction of Lemma~\ref{lem:determinant}.
For each common divisor $d$ the scale conditions persist up to fixed factors, and the square root of the bound is $\ll_\circ \sqrt R Q\sqrt Z/d$.
The triangle inequality and harmonic summation finish the proof.
\end{proof}

\begin{lemma}\label{lem:transfer}
Use the family $\mathcal D(t)$ in Lemma~\ref{lem:enlarge} at an exponent $t\in[0.5315,0.53745]$.
Take a convolution of a coefficient of length $M:=X^w$ and three smooth factors of lengths $N_i$, at scales $MN_1N_2N_3\asymp X$ with the bounds of \cite[Definition~2.2]{sy26} and support in $[X/2,3X]$.
Suppose $0\le w\le0.145$ and $N_i\le X^{0.450}$.
In a dyadic range for conductors $f>X^{0.4998}$ with a coherent choice, fix the complementary divisor $d$ of the enlarged modulus and $l_i\mid d$.
Put $F_*\asymp f$, $m:=l_1l_2l_3$ and take $f=rq$ with $r\asymp R>1$ and $q\asymp Q$.
The contribution of each frequency range is bounded by
\[
 X^{o(1)}\frac{X}{\varphi(d)M m F_*^2}\sum_{r,q}|T_{r,q}|,
 \qquad Z\ll X^{1.5\cdot10^{-6}}F_*^3 m M^2/X ,
\]
using at most $X^{o(1)}$ ranges and sums as in Definition~\ref{def:cubic_data}, up to arbitrary power saving.
\end{lemma}
\begin{proof}
We give the frequency reduction of Song and Yue~\cite[Lemmas~3.638--3.642]{sy26b} for the indicated range of $w$.
For a primitive $\chi\bmod f$ impose coprimality to $d$ in the coefficient and expand it in the three smooth sums by M\"obius inversion.
For the terms $l_i\mid n_i$ use Lemma~\ref{lem:quad_tools}, giving the factors
\[
 \frac{\chi(l_i)N_i\tau_f(\chi)}{l_i f}
 \sum_{h_i\ne0}\overline{\chi(h_i)}\widehat W_i(h_iN_i/(l_i f)).
\]
Retain dyadic ranges of $|h_i|$ at scales $1\le H_i\ll X^{5\cdot10^{-7}}l_iF_*/N_i$ by rapid decay, using a smooth partition.
In particular $F_*/N_i\gg X^{0.0498}$.
For fixed signs put $\sigma:=\operatorname{sgn}(h_1h_2h_3)$.
For squarefree $f>1$, character orthogonality gives
\[
 \frac1{\varphi(f)}\sum_{\chi\bmod f}^*\tau_f(\chi)^3\overline{\chi(y)}
 = f K_f(y).
\]
Indeed at $p$ removing the principal character adds $1/(p-1)$ to the unrestricted normalized sum, and the local Gauss sums acquire factors $\chi_p(f/p)$ by the Chinese remainder theorem.

Let $a_f$ denote the chosen unit modulo $f$.
For each coefficient index $n$ use $y:=\sigma a_f|h_1h_2h_3|/(mn)$, using the zero convention on nonunits.
For fixed $d,l_i$, the unit $a_{rq}:=\sigma a_f/m$ has fixed reduction modulo $r$ for each $r$ by coherence.
Use the same primewise choices for omitted pairs and the unit one on primes dividing $d$.
To remove the dependence of the three Fourier weights on $f$, regard their product as $G(f/F_*)$ on $[1,2]$ and use
\[
 G(f/F_*)=G(1)+\int_1^2\ind_{s\le f/F_*}G'(s)\,\d s .
\]
Each derivative term replaces one weight by its derivative multiplied by its argument and a bounded scalar.
All fixed derivatives in $|h_i|/H_i$ are $\ll_\circ1$ by the Schwartz bounds.
Thus one may take absolute values after summation over the characters and then drop the remaining restrictions on the moduli.
The resulting bound has factor $O(N_1N_2N_3/(\varphi(d)m F_*^2))$ and $Z=MH_1H_2H_3$ satisfies the asserted bound by multiplication of the three cutoffs.
\end{proof}

\begin{lemma}\label{lem:three}
For $0.53158\le t\le0.53745$ put $a:=0.30+4(t-0.5)+0.000004$ and
\[
 w_*:=\min\{0.145,(1-t-8(2t-1)/3-0.000010)/2,(9-15t)/7-0.000003\}.
\]
For a convolution as in Lemma~\ref{lem:transfer} with $N_iN_l\ge X^{1-a-o(1)}$ for distinct $i,l$ and $0\le w\le w_*$, the sequence belongs to $\mathcal E_C(t-0.0000002)$ for every fixed $C$.
\end{lemma}
\begin{proof}
We check the exponent range in the argument of Song and Yue~\cite[Lemmas~3.638--3.642]{sy26b}.
Fix a coherent choice.
The principal character cancels in the discrepancy.
For conductors $1<f\le X^{0.4998}$ write the enlarged modulus as $df$.
Every primitive character modulo $f$ induces a character modulo $df$ by restricting to integers coprime to $d$.
In a dyadic block $f\asymp F_*$ at fixed $d$, the contribution is at most
$X^{o(1)}\sqrt{X(F_*^2+M)}/\varphi(d)$.
Indeed the three smooth sums have product $\ll_\circ\sqrt{X/M}$ by the smooth character estimate of Lemma~\ref{lem:det_tools} applied to the convolution of the three factors.
The coefficient sum satisfies the mean square bound in Lemma~\ref{lem:quad_tools}.
Cauchy--Schwarz gives the stated block bound since the total weight is $O(F_*)$.
Hence the block contributes $\ll_\circ X^{0.9998}/\varphi(d)$ since $M\le X^{0.145}$ and $F_*\le X^{0.4998}$.
For the large conductors, the placement of a divisor of the conductor is verified below.
Here $w_*\le0.145$ and $N_i\le X^{a+o(1)}\le X^{0.450}$ by the other two lengths and $MN_1N_2N_3\asymp X$.

Write $\theta:=\log_X(df)$, $\nu:=\log_X f$, $U:=\theta-\nu$ and $\epsilon:=10^{-9}$, so $t-10^{-7}\le\theta\le t$.
For $\nu>0.4998$ take $y_0:=2\theta-1-3U/4+0.000002$.
There is a divisor of $df$ of exponent within $2\epsilon$ of $y_0$.
Indeed $0.039<y_0<0.075$ and $\theta-y_0>0.46$.
In the placement of \cite[Lemma~4.100]{sy26} the primes of lengths at least $0.057$ have total at most $0.3738$ and go in the larger part.
Place the remaining primes in decreasing order.
For a failure at length $y$ with $\epsilon<y<0.057$ the assigned total including that prime, plus $y$, would exceed $\theta$.
It is at most $\max(t-0.0000002,0.52497,0.49999+y)-2y<\theta$ by the two list conditions as in \cite[Lemma~4.153]{sy26}.
Any later failure leaves at most $2\epsilon$ space.

Take $r$ to be the greatest common divisor of the chosen divisor and $f$ and put $s':=\log_X r$.
We have
\[
 2\nu-1+0.0000019< y_0-U-2\epsilon\le s'\le y_0+2\epsilon,
\]
where the first step follows by substitution and $U\ge0$, the second step follows since at most the divisor $d$ is lost, and the third step follows from the upper endpoint of the placement.
Also $s'>0.0075$ since $y_0-U=(\theta+7\nu)/4-1+0.000002$, $\theta\ge0.5315799$ and $\nu>0.4998$.
We have $5s'+w-\nu\le9t-5+0.145+0.000011<0$ by substitution since the coefficient of $U$ is negative.
This gives $R^4 M\le Q$.
For the two remaining hypotheses of Lemma~\ref{lem:cubic} we have
\[
\begin{aligned}
 \log_X(R^{2/3}Z/Q^2)
 &\le (8/3)s'+\nu+\log_X m+2w-1+0.0000015+o(1)\\
 &\le (8/3)(2t-1)+t+2w-1+0.00000684+o(1)\\
 &\le -0.00000316+o(1),\\
 \log_X(R^2 M^3 Z^2/Q^5)
 &\le 7s'+\nu+2\log_X m+7w-2+0.000003+o(1)\\
 &\le 15t-9-U/4+7w+0.000017014+o(1)\\
 &\le -0.000003986+o(1),
\end{aligned}
\]
where in each calculation the first step follows from Lemma~\ref{lem:transfer} with $RQ\asymp F_*$, the second follows by substituting the upper bound on $s'$, $\nu=\theta-U$, $m\le d^3$ and $\theta\le t$, and the third follows from the respective bounds on $w$ and $U\ge0$.
For the contribution $E_d$ of a fixed range there, we have
\[
\begin{aligned}
 (\varphi(d)|E_d|/X)^2
 &\le X^{o(1)} F_* RQ^2Z/(M^2m^2F_*^4)\\
 &\ll X^{1.5\cdot10^{-6}+o(1)}F_*^2/(XRm)\\
 &\ll X^{-0.0000004+o(1)},
\end{aligned}
\]
where the first step follows from Cauchy--Schwarz over $O(F_*)$ moduli and Lemma~\ref{lem:cubic}, the second step follows from the bound on $Z$ and $RQ\asymp F_*$, and the third step follows from the lower bound on $s'$.
Choose just one splitting for each modulus.
For fixed $d$ there are $X^{o(1)}$ divisor and scale choices.
Summation over $d$ costs $\sum_{d\le X}1/\varphi(d)\ll(\log X)^{O(1)}$ by Lemma~\ref{lem:divisor_moments}.
This also sums the small conductors.
We have a fixed power saving for each coherent choice on $\mathcal D(t)$.
For the maxima in the lists and the divisor weights use the averaging and truncation in the proof of Lemma~\ref{lem:late_bilinear}.
The pointwise divisor bound used there holds also for the present convolution, since its coefficients are divisor-bounded.
Lemma~\ref{lem:enlarge} proves the assertion.
\end{proof}

\subsection{Products of local incidence matrices}

We use a shorter range in one of the two groups in Lemma~\ref{lem:late_bilinear}.
For this purpose we estimate a sum of incidence matrices over a frequency window.
We first work at one prime.

\begin{definition}\label{def:inc_op}
For an odd prime $p$ put $\psi:=e_p$ and $\phi_t(x):=\psi(tx)$ for $x,t\in\mathbb F_p$ in this subsection.
Use the norm $\|f\|_2^2:=\E_x[|f(x)|^2]$ and write $\|A\|$ for the induced matrix norm.
Use ordinary matrix multiplication.
For $a\in\mathbb F_p^\times$ and $u,v\in\mathbb F_p$ put
\[
 A_{u,v}(s,t):=p^{-3/2}\sum_{E\ne0,j}
 \psi(\frac{a}{E(j+sE)}-\frac{a}{E(j+tE)}+uE+vj),
\]
with zero summand at a pole.
\end{definition}

\begin{definition}\label{def:ft_tool}
Use middle extension sheaves on $\mathbb A^1$ pure of weight zero on the lisse open.
The conductor is the generic rank plus the number of geometric singularities on $\mathbb P^1$ plus the sum of the Swan conductors.
Write $\mathcal L_{\psi(tx)}$ for the Artin--Schreier sheaf with trace $\phi_t(x)$.
It has break one at infinity for $t\ne0$ and is lisse on $\mathbb A^1$.
Use the normalized Fourier transform
\[
 \widehat f(z):=-p^{-1/2}\sum_{x\in\mathbb F_p}\psi(xz)f(x)
\]
and the opposite sign in the character for its inverse.
\end{definition}

\begin{lemma}\label{lem:inc_matrix}
In Definition~\ref{def:inc_op} we have $\|A_{u,v}\|\ll1$ for $(u,v)\ne(0,0)$ and $\|A_{0,0}\|\ll\sqrt p$.
For $v\ne0$ put $c:=u/v$.
In coordinates $s-c,t-c$ the matrix differs by $O(p^{-1/2})$ in operator norm from
\[
 J C_v J,\qquad
 Jf(s):=\ind_{s\ne0} f(1/s),\qquad
 C_v f(s):=p^{-1/2}\sum_{t\ne s}\mathrm{Kl}_3(\frac{-av^2}{s-t}) f(t).
\]
Here $Jf(0):=0$.
\end{lemma}
\begin{proof}
In the basis $(\phi_x)_x$ the entry in row $x$ and column $y$ is
\[
 p^{-1/2}
 \sum_{E\ne0,\ vE=y-x}\psi(uE)
 \mathrm{Kl}_2(-ax/E^2)\mathrm{Kl}_2(-ay/E^2).
\]
Indeed set $k:=j+sE$, $l:=j+tE$ in the two transforms.
Summing over $j$ imposes the displayed relation and the sums over $k,l$ give the two real Kloosterman sums, including the convention at zero.
For $v=0$ the matrix is diagonal.
The bound for $u=0$ follows from Lemma~\ref{lem:kloosterman_tool}.
For $u\ne0$ and $x\ne0$, the squared Kloosterman sum as a function of $E$ is the trace of a bounded conductor sheaf tame at infinity, by Lemma~\ref{lem:kloosterman_tool}.
It has no constituent isomorphic to $\mathcal L_{\psi(-uE)}$.
Lemma~\ref{lem:fourier_tools} gives the bound, and for $x=0$ it follows directly.

Suppose $v\ne0$.
Taking $j+cE$ as the new variable gives $A_{u,v}(s,t)=A_{0,v}(s-c,t-c)$.
It suffices to consider $u=0$.
Let $\chi$ be the quadratic character and put $G(\eta):=\sum_{x\ne0}\eta(x)\psi(x)$ with the additive notation of Definition~\ref{def:cubic_local} for multiplicative characters.
Set
\[
 P(s,t):=\sum_{j\ne0}\psi(a(t-s)/j^2+vj).
\]
For $st(s-t)\ne0$ write $d:=1/s-1/t$.
We claim
\[
 p^{3/2}A_{0,v}(s,t)=p\mathrm{Kl}_3(-av^2/d)-P(s,t).
\]
The terms with $j=0$ give $-1+\chi(ad)G(\chi)$.
For $j\ne0$ put $E=j\alpha$, including $\alpha=0$ after combining the two fractions and subtracting $P(s,t)$.
The equation $(1+\alpha s)(1+\alpha t)=(t-s)y$ has $1+\chi(1+4y/d)$ roots.
Only $y\ne0$ occurs and the combined fraction is $a/(yj^2)$.
The constant term in the root count gives one after summing in $y,j$.
Setting $r:=d/y$ in the other term leaves
\[
 k(d):=p^{-1}\sum_{j,r\ne0}\chi(r(r+4))\psi(ar/(dj^2)+vj)
\]
with multiplier $p$.

We check $k(d)=\mathrm{Kl}_3(-av^2/d)-p^{-1}G(\chi)\chi(ad)$.
Write $J_0(\eta,\mu):=\sum_x\eta(x)\mu(1-x)$, extending all characters by zero.
For $\eta\notin\{0,\chi\}$,
\[
\begin{aligned}
 \sum_{d\ne0}\eta(d) k(d)
 &=p^{-1}\eta(-4av^2)\chi(-1)G(-\eta)G(-2\eta)J_0(\eta+\chi,\chi)\\
 &=p^{-1}\eta(-av^2)G(-\eta)^3 .
\end{aligned}
\]
The first step follows by summing first in $d$, then in $j$ and setting $r=-4x$.
For the second step use
\[
 J_0(\eta+\chi,\chi)=G(\eta+\chi)G(\chi)/G(\eta),\qquad
 G(-2\eta)G(\chi)=\eta(1/4)G(-\eta)G(-\eta+\chi).
\]
Indeed $J_0(\mu,\nu)=G(\mu)G(\nu)/G(\mu+\nu)$ when $\mu+\nu\ne0$ by grouping the product according to the sum of the arguments.
Counting the solutions of $4x(1-x)=y$ gives $J_0(\mu,\mu)=\mu(1/4)J_0(\mu,\chi)$ for $\mu\ne0$, giving the second identity for $\mu=-\eta$.
Use also $G(\mu)G(-\mu)=\mu(-1)p$ for $\mu\ne0$ by orthogonality.
For $\eta=0,\chi$ the first line gives $-1/p,\chi(a)G(\chi)/p$, respectively, since $J_0(\chi,\chi)=-\chi(-1)$ and $J_0(0,\chi)=-1$.
The transform of $\mathrm{Kl}_3(-av^2/d)$ is $p^{-1}\eta(-av^2)G(-\eta)^3$ for every $\eta$ by expansion.
This proves the formula for $k$ by inversion and gives the claim.

On $s=t\ne0$ the unnormalized sum is $1=-P(s,t)$.
With exactly one of $s,t$ zero the root equation is linear and the sum is $1-P(s,t)$.
At $(0,0)$ it is $1-p$.
The norm of $P$ is at most $2p$, since in the additive basis each frequency receives contributions from at most two values of $j$.
The remaining exceptional entries have sum of squared absolute values $O(p^2)$.
Division by $p^{3/2}$ proves the approximation.
Finally the multiplier of $C_v$ on $\phi_x$ for $x\ne0$ is $\mathrm{Kl}_4(av^2 x)$ by expansion, and at zero it is $-p^{-3/2}$.
Lemma~\ref{lem:kloosterman_tool} proves the norm bound.
\end{proof}

\begin{definition}\label{def:trace_class}
For a finite set $S\subseteq\mathbb F_p$ use sums of boundedly many of the following functions with bounded complex coefficients.
\begin{itemize}
 \item traces of geometrically irreducible middle extension sheaves as in Definition~\ref{def:ft_tool}, of bounded conductor and lisse off $S$ on the affine line,
 \item $\sqrt p\ind_{x=s}$ for $s\in S$.
\end{itemize}
Denote this class by $\mathcal V(S)$.
We allow the bounds to depend on the fixed number of operations.
\end{definition}

\begin{lemma}\label{lem:trace_step}
For $v\ne0$, $A_{u,v}$ maps $\mathcal V(S)$ into $\mathcal V(S\cup\{u/v\})$ up to an error of norm $O(p^{-1/2})$.
\end{lemma}
\begin{proof}
Each function in Definition~\ref{def:trace_class} has bounded norm.
By Lemma~\ref{lem:inc_matrix} it suffices to work with $JC_vJ$ after translation.
Under $J$ the nonzero exceptional points are inverted, and zero is added to the exceptional set.
Indeed on the units this is ordinary pullback and the value at zero can be removed by adding a multiple of the indicated point mass.
Thus it suffices to check that $C_v$ preserves $\mathcal V(S)$ up to the stated error.

The point mass at $s$ gives the trace of $\mathrm{Kl}_3(-av^2/(x-s))$ off $s$, with change at $s$ of bounded size upon taking the middle extension.
An additive character is an eigenvector with bounded eigenvalue.
Take any remaining trace $f$ of a sheaf $F$.
By Lemma~\ref{lem:fourier_tools} we have the irreducible Fourier transform $\widehat F$.
The Fourier transform of $C_v f$ is the product of $\widehat f(z)$ with $\mathrm{Kl}_4(-av^2 z)$ off zero by the multiplier calculation.
Form the tensor product there and take the middle extension from the common lisse open.
The conductor stays bounded, since the ranks and the number of singular points are bounded and breaks in a tensor product are at most the maximum of the two largest breaks.
The change on the bounded number of omitted points is bounded pointwise, so its norm is $O(p^{-1/2})$ also after Fourier inversion.

For clarity, on decomposing a pure sheaf geometrically it suffices to take the geometrically irreducible constituents fixed up to isomorphism by Frobenius.
The other isotypic components are permuted without fixed points and contribute zero to the trace at rational points.
On a fixed isotypic component choose a Frobenius action on the irreducible factor and write the action on its multiplicity space as a matrix.
Absorb one of its eigenvalues in the action on the irreducible factor.
The resulting factor is pure of weight zero and the remaining eigenvalue ratios have modulus one by purity.
Thus the coefficients in the trace decomposition are bounded by the multiplicities.

For any geometric $s\notin S$ the breaks of $\widehat F\otimes\mathcal L_{\psi(-sz)}$ at infinity are all at least one by Lemma~\ref{lem:fourier_tools} applied to the inverse transform.
They stay at least one on tensoring with the fourth Kloosterman sheaf by Lemma~\ref{lem:kloosterman_tool}, since its break is $1/4$.
The same holds for every constituent.
A constituent of the form $\mathcal L_{\psi(tz)}$ must therefore have $t\in S$ and gives a point mass there under inversion.
All remaining constituents give middle extensions lisse off $S$ by Lemma~\ref{lem:fourier_tools}.
This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:matrix_products}
Let $1\le n\le16$, $v_i\ne0$ and take $u_i/v_i$ distinct in $\mathbb F_p$ for $1\le i\le n$.
Every entry of $A_{u_1,v_1}\cdots A_{u_n,v_n}$ in the basis $(\phi_x)_x$ is $O(p^{-1/2})$.
Any factor may be replaced by its adjoint.
\end{lemma}
\begin{proof}
We have $A_{u,v}^*=A_{-u,-v}$, leaving $u/v$ unchanged.
Apply Lemmas~\ref{lem:inc_matrix} and~\ref{lem:trace_step} successively to $\phi_y$, starting at the right and stopping before the first factor.
The result lies in $\mathcal V(\{u_i/v_i:2\le i\le n\})$ up to $O(p^{-1/2})$ in norm.
We take its inner product with $A_{u_1,v_1}^*\phi_x$.
The error is admissible by the norm bound.
For $x=0$ the latter vector itself has norm $O(p^{-1/2})$ by the additive basis formula and $\mathrm{Kl}_2(0)=-p^{-1/2}$.

For $x\ne0$ first take the translation parameter to be zero and put $B:=-av_1^2$.
The additive basis formula gives, up to sign, the normalized Fourier transform in $z$ of
\[
 \mathrm{Kl}_2(\frac{Bx}{(z-x)^2})\mathrm{Kl}_2(\frac{Bz}{(z-x)^2})
 \qquad(z\ne0,x),
\]
with the term at $x$ omitted.
Replacing the function by the trace of the middle extension changes the transform by $O(p^{-1/2})$ pointwise.

The two pullbacks have bounded conductor by Lemma~\ref{lem:kloosterman_tool} and have geometric group $\mathrm{SL}_2$ since both maps are separable of degree two, so over suitable open sets they restrict the monodromy to a subgroup of finite index.
Their joint geometric group contains $\mathrm{SL}_2\times\mathrm{SL}_2$ by the normal subgroup argument in Lemma~\ref{lem:cubic_mean}.
At $z=0$ the first factor is lisse and the second has a nontrivial unipotent block.
Thus the tensor product is geometrically irreducible of rank four.
At infinity both factors are tame since the arguments tend to zero.
Lemma~\ref{lem:fourier_tools} gives a geometrically irreducible Fourier transform of bounded conductor singular at zero, since the breaks before the transform are zero at infinity.
Translation moves this singularity to $u_1/v_1$ and multiplication by a scalar of modulus one does not affect the bound.
This point is outside the exceptional set of the preceding vector.
Thus none of its sheaf constituents is geometrically isomorphic to the Fourier transform.
Lemma~\ref{lem:fourier_tools} proves the estimate for the traces, and the point masses satisfy it by the pointwise bound on the Fourier transform.
\end{proof}

\subsection{Columns of products in the additive basis}

Through Lemma~\ref{lem:mixed_complete} work over all finite extensions $k$ of a fixed finite field $k_0$ of odd characteristic, with $q:=|k|$.
Use a nontrivial additive character lifted by trace.
Definitions~\ref{def:inc_op}, \ref{def:ft_tool} and~\ref{def:trace_class} and Lemmas~\ref{lem:inc_matrix}, \ref{lem:trace_step} and~\ref{lem:matrix_products} apply with the field and its size so changed.
Indeed their proofs use additive and multiplicative orthogonality, the quadratic root count and the same sheaf estimates over $k$.
All function norms here use uniform probability.

\begin{lemma}\label{lem:ft_blocks}
For $F$ as in Lemma~\ref{lem:ft_weights}, the unipotent blocks of $\widehat F$ at zero of size greater than one have sizes $e+1$, with one occurrence for each unipotent block of $F$ at infinity of size $e$.
\end{lemma}
\begin{proof}
The projective middle extension has no global geometric section by irreducibility and exclusion of the trivial sheaf.
The exact sequence for the point at infinity gives
\[
 0\longrightarrow F_{\bar\eta}^{I_\infty}
 \longrightarrow H^1_c(\mathbb A^1_{\bar k},F)
 \longrightarrow H^1(\mathbb P^1_{\bar k},j_*F)\longrightarrow0,
\]
where $\bar\eta$ is a geometric generic point.
By Lemma~\ref{lem:ft_weights} the strictly negative weights of the transformed stalk at zero are precisely $-e$, giving the result by the same lemma.
\end{proof}

\begin{lemma}\label{lem:irreducible_column}
Let $P$ be a product as in Lemma~\ref{lem:matrix_products} with one to four factors in the additive basis.
Fix $y\in k_0^\times$.
There is a geometrically irreducible middle extension of bounded conductor pure of weight zero on its lisse open, with trace $f_k$, such that for a fixed sign $\sigma$,
\[
 \|\sqrt q\,P(\cdot,y)-\sigma f_k\|\ll q^{-1/2}
\]
over all extensions.
It is lisse on $\mathbb A^1-\{0,y\}$ and has nonscalar inertia at zero.
The same holds with rows in place of columns.
\end{lemma}
\begin{proof}
We first work in the original coordinates and apply the factors to $\phi_y$ from right to left.
As in Lemma~\ref{lem:trace_step} we use $JC_vJ$ about the new center $u/v$.
We show inductively that after each step the result up to sign and the stated error is a single geometrically irreducible middle extension trace.
We require that its sheaf be lisse off the centers already used, with rank greater than one.

In the coordinate centered at $u/v$, let $G$ be the middle extension after the first inversion $J$.
It is lisse at infinity since the center is new.
Put $r:=\operatorname{rank}G$, $h:=\operatorname{drop}_0 G$ and $d:=\operatorname{rank}\widehat G$.
In the first step $G$ has rank one and break one at zero since $y\ne0$.
At later steps $r>1$ by induction.
Thus $G$ is never an additive character.
The transform $\widehat G$ is lisse off zero by Lemma~\ref{lem:fourier_tools}.
At zero it has $r$ blocks of size two by Lemma~\ref{lem:ft_blocks}.
Their contribution to the drop is already $r$, the full drop by Lemma~\ref{lem:ft_weights}.
In particular $d\ge2r$ and inertia is unipotent with every remaining block of size one.

Write $T$ for the middle extension of $\widehat G$ tensored on the units with the pullback of $\mathcal K_4$ under $z\mapsto-av^2z$.
We show that $T$ is geometrically irreducible.
In the joint geometric group the kernel of projection to the first factor maps to a normal subgroup of $\mathrm{Sp}_4$ by Lemma~\ref{lem:wild_kl}.
If this kernel is finite, the joint Lie algebra injects into the first endomorphism algebra and surjects onto $\operatorname{Lie}(\mathrm{Sp}_4)$.
The logarithm $N$ of a joint tame generator at zero lies in the joint Lie algebra since the generator is unipotent.
In the first representation $N^2=0$, so $(\operatorname{ad}N)^3=0$ on the joint Lie algebra.
In the second representation $N$ has a single block of size four by Lemma~\ref{lem:kloosterman_tool}.
On $\operatorname{Lie}(\mathrm{Sp}_4)$, identified with the symmetric square of the standard representation by the symplectic form, its third adjoint power is nonzero.
Indeed on the square of a cyclic vector $w$ it gives $2w(N^3w)+6(Nw)(N^2w)$ in the symmetric algebra.
This contradicts surjectivity.
Thus the kernel contains the entire second factor since $\mathrm{Sp}_4$ is connected with simple Lie algebra.
The two irreducible representations therefore give an irreducible tensor product.

Let $H$ be the inverse Fourier transform of $T$.
At zero $T$ has $d$ unipotent blocks, one of size four for each size-one block of $\widehat G$ and two of sizes three and five for each size-two block.
Indeed on the tensor product of blocks of sizes two and four the logarithm is the sum of the logarithms on the two factors.
It has a two-dimensional kernel and nilpotency index five, as is seen on Jordan bases.
By Lemma~\ref{lem:ft_blocks} applied from $H$ to $T$, the unipotent blocks at infinity on $H$ all have size at least two and total dimension $4d-d=3d$.
Hence $\operatorname{rank}H\ge3d$.
After inversion and translation, lissity away from the centers follows exactly as in Lemma~\ref{lem:trace_step}.
The signed trace calculation there now involves only single irreducible sheaves.
At each inversion or middle extension, changing bounded values at boundedly many points costs $O(q^{-1/2})$ in norm, preserved up to constants by Lemma~\ref{lem:inc_matrix} and Fourier isometry.
All conductors stay bounded by the same calculation as in that proof.

We also show that $H$ has a nonzero inertia invariant at zero.
For the breaks $b$ at infinity of $\widehat G$ the sum of $\max(0,1-b)$ with multiplicity is $h$ by Lemma~\ref{lem:ft_weights} for the inverse transform.
In the tensor product defining $T$, each part of break different from $1/4$ acquires the larger of its break and $1/4$ by Lemma~\ref{lem:kloosterman_tool}.
The part of break $1/4$ contributes $3/4$ per dimension to $h$ and at most four per original dimension to the corresponding sum for $T$.
Consequently
\[
 \operatorname{drop}_0 H\le16h/3\le8d/3<3d,
\]
where the first step follows from the inverse drop formula with the two break estimates, and the second follows from $h\le r\le d/2$.
After the last inversion and translation the resulting sheaf has a nonzero invariant at infinity and rank greater than one.
Its Fourier transform, reflected to give the additive coefficients multiplied by $\sqrt q$ up to sign, has a unipotent block of size at least two at zero by Lemma~\ref{lem:ft_blocks}.
This proves the asserted approximation and nonscalar inertia.

For lissity off $0,y$ we use a second induction.
For a single factor the kernel $\sqrt q\,A_{u,v}(x,t)$ in the additive basis for $xt(x-t)\ne0$ is
\[
 K(x,t):=\psi(c(t-x))\mathrm{Kl}_2(Cx/(t-x)^2)\mathrm{Kl}_2(Ct/(t-x)^2),
 \qquad c:=u/v,\quad C:=-av^2 .
\]
In particular at $t=y$ this is a lisse trace in $x$ off $0,y$.
For a longer product take the preceding trace $f_k$ for the shorter product.
The new column multiplied by $\sqrt q$ agrees up to sign and $O(q^{-1/2})$ in norm on $x\ne0,y$ with
\[
 q^{-1/2}\sum_{t\ne0,y,x} K(x,t) f_k(t).
\]
This follows from the operator bound of Lemma~\ref{lem:inc_matrix} on the old error and the entry bound of Lemma~\ref{lem:matrix_products} on omitted terms.

On the $t$-line punctured at $0,y,x,\infty$ the sheaf for $K$ is geometrically irreducible by the two pullbacks in the proof of Lemma~\ref{lem:matrix_products}.
It is tame at zero, lisse at $y$, and at infinity it is a fixed additive character times a tame representation.
At $t=x$ each pullback has wild characters with principal parts
$\pm2\sqrt{Cx}/(t-x)$ by Lemma~\ref{lem:wild_kl}.
Indeed the local square root of $Ct$ may be chosen with constant term $\sqrt{Cx}$.
Thus there are two tame directions and two of break one in the product since the characteristic is odd.
The sheaf for $f_k$ is lisse at $x$.
The sum of the Swan conductors after tensoring with this sheaf is therefore constant as $x$ varies outside $0,y$.
Lemma~\ref{lem:swan_family} gives lisse compact direct images there.
Degrees zero and two vanish by Lemma~\ref{lem:perverse}, since the two geometric irreducibles cannot be dual on the $t$-line by their different inertia at $x$.
The normalized degree-one trace has weights at most zero by the same lemma.

In either induction step the new irreducible column sheaf must occur geometrically on a dense open in the lisse trace just obtained, in weight zero.
Indeed the normalized mean square of its trace tends to one by Lemma~\ref{lem:fourier_tools}.
Its correlation with a trace with no such constituent tends to zero by the same lemma after decomposition as in Lemma~\ref{lem:trace_step}, with smaller weights contributing $o(1)$.
This would contradict the norm approximation.
Thus the column sheaf is lisse away from $0,y$ since each constituent of the lisse sheaf extends there.
Taking adjoints and duals gives the row assertion.
\end{proof}

\subsection{Complete averages with two translations}

\begin{lemma}\label{lem:plane_sheaf}
For a product $P$ as in Lemma~\ref{lem:irreducible_column} with four factors, on a dense open of the $(x,y)$-plane there is a geometrically irreducible lisse sheaf $W$ pure of weight zero such that up to a fixed sign
\[
 \sqrt q\,P(x,y)=t_{W,k}(x,y)+O(q^{-1/2}).
\]
Here $t_{W,k}$ denotes its trace and constants may depend on $k_0$ and $P$.
For all but finitely many fixed geometric $y$ the restriction in $x$ agrees geometrically on its domain with the column sheaf of Lemma~\ref{lem:irreducible_column}.
The corresponding statement holds for fixed $x$.
\end{lemma}
\begin{proof}
On the units $P(x,y)$ has the form of Definition~\ref{def:finite_sums}.
Indeed expand the four matrices and the two changes of basis, giving the integer power $q^{-7}$.
Multiplication by $\sqrt q$ amounts to a constant twist of weight one.
Thus on a dense open we have a virtual sum of pure irreducible lisse traces of integral weights by Lemma~\ref{lem:finite_tools}.
Terms of positive weight cancel at each closed point by the Vandermonde argument of Lemma~\ref{lem:finite_norm}, since the entries after normalization are bounded over every extension by Lemma~\ref{lem:matrix_products}.
Terms of negative weight contribute $O(q^{-1/2})$.

The sum of the squared absolute values on this open divided by $q^2$ tends to one.
Indeed each nonzero column has normalized mean square $1+O(q^{-1/2})$ uniformly by Lemmas~\ref{lem:irreducible_column} and~\ref{lem:fourier_tools}, applied with the column parameter in the current field.
Only $O(q)$ points are omitted.
Write the weight-zero part as $\sum_i m_i t_{W_i,k}$ with nonzero integer coefficients and pairwise arithmetically nonisomorphic irreducible sheaves.
As in Lemma~\ref{lem:finite_norm}, the normalized second moment is up to $o(1)$ a sum with coefficients $m_i m_j$ of Frobenius traces on the duals of the geometric morphism spaces from $W_i$ to $W_j$.
Here one uses Lemma~\ref{lem:perverse} in top degree four.
These eigenvalues have modulus one since the morphism spaces are subspaces of pure weight-zero fibers after a finite extension.
The coefficient of the constant power is at least $\sum_i m_i^2$ by Schur's lemma.
The Vandermonde argument gives exactly one term $W$ with coefficient $\pm1$.
Its geometric endomorphism space is one-dimensional since any further eigenvalues would contribute with positive multiplicities.
This proves geometric irreducibility by semisimplicity.

On each fixed nonzero geometric column meeting the open, pass to a finite extension defining the column.
Over all further extensions its trace on the line agrees up to sign with that in Lemma~\ref{lem:irreducible_column} with error tending to zero in norm.
The same second moment argument on the line shows geometric irreducibility of the restriction and the nonvanishing of the correlation gives geometric isomorphism.
The row assertion follows identically.
\end{proof}

\begin{lemma}\label{lem:two_translations}
Take two products $P_1,P_2$ as in Lemma~\ref{lem:plane_sheaf}, with distinctness of centers required within each product.
For $v_1,v_2$ distinct nonzero scalars set
\[
 P_{i,u}(x,y):=P_i(x,y)\psi(u(y-x)/v_i).
\]
Uniformly in the data and $b\in k$ we have for every $\epsilon>0$
\[
 \|\E_u[\psi(bu)P_{1,u}P_{2,u}]\|\ll_\epsilon q^{-1/2+\epsilon}.
\]
\end{lemma}
\begin{proof}
Write $M$ for the average.
Its entry at $x,z$ is $P_1(x,y)P_2(y,z)$, where
\[
 y:=\alpha x+\beta z+c,\qquad
 \alpha:=v_2/(v_2-v_1),\quad \beta:=-v_1/(v_2-v_1),\quad
 c:=-bv_1v_2/(v_2-v_1),
\]
by additive orthogonality.
In particular $\alpha,\beta\notin\{0,1\}$.
Every entry is $O(1/q)$ by Lemma~\ref{lem:matrix_products}.

First fix all parameters over $k_0$ and show $\|M\|=o(1)$ as the extension degree grows.
Let $W_i$ be given by Lemma~\ref{lem:plane_sheaf} for the respective products.
Use the pure weight-zero sheaf
\[
 E(x,z):=W_1(x,y)\otimes W_2(y,z)
\]
on a dense open in the $(x,z)$-plane, using the two indicated affine changes of coordinates.
We show that even on smaller dense opens there is no nonzero geometric morphism
\[
 E(x,z)\longrightarrow U(x)\otimes V(z)
\]
for irreducible geometric lisse sheaves $U,V$ on open subsets of the corresponding lines.
Such a morphism would give a nonzero morphism
\[
 W_1(x,y)\otimes U(x)^\vee\longrightarrow W_2(y,z)^\vee\otimes V(z).
\]
Both sides are geometrically irreducible.
Indeed, on a general fixed $x$ fiber the first $W_1$ is irreducible by Lemma~\ref{lem:plane_sheaf} since $\beta\ne0$.
Any invariant subspace on this fiber is thus the whole first factor tensored with a subspace of the fiber of $U^\vee$ by Schur's lemma.
Stability under the entire geometric fundamental group forces this subspace to be invariant under the fundamental group of the base.
The projection onto that group is surjective, as can be seen by restricting to a general constant-$z$ line and using that a connected finite \'etale cover of a smooth connected curve stays connected on removing finitely many points.
This proves the first irreducibility and the second follows by fixing $z$.

Consequently the morphism is an isomorphism.
Restrict to a general line of constant $y$ and consider inertia at $x=0$.
By Lemmas~\ref{lem:plane_sheaf} and~\ref{lem:irreducible_column} the first factor on the left has nonscalar inertia there.
Tensoring with a nonzero representation cannot give trivial inertia, since two invertible matrices whose tensor product is the identity are scalar.
On the right, $z=(y-c)/\beta$ at $x=0$ is outside $\{0,y\}$ and the singularities of $V$ for all but finitely many $y$.
The same two lemmas give trivial inertia on the right, a contradiction.

Extend $t:=t_{E,k}$ by zero and put $L(x,z):=t(x,z)/q$.
Up to a fixed sign $M$ differs from $L$ by $O(q^{-1/2})$ in Hilbert--Schmidt norm by Lemma~\ref{lem:plane_sheaf} and the entry bound on the $O(q)$ exceptional points.
We have
\[
 \|L\|^4\le\tr[(LL^*)^2]
 =q^{-4}\sum_{x,x',z,z'}t(x,z)\overline{t(x,z')}t(x',z')\overline{t(x',z)}
 =o(1),
\]
where the first step follows from positivity, the second follows by expanding the trace, and the third follows from Lemma~\ref{lem:perverse} on the common open in four variables as we now verify.
By purity the two conjugates use dual sheaves.
Weights in degrees below eight contribute $O(q^{-1/2})$ after normalization.
A nonzero top group would give a nonzero geometric map of the tensor product to the constant sheaf.
Restrict to general fixed geometric $x',z'$.
The map stays nonzero since it is a morphism of local systems, and would give a nonzero map from $E(x,z)$ into
\[
 E(x,z')\otimes E(x',z)\otimes E(x',z')^\vee .
\]
The last factor is constant and the other two are geometrically semisimple by purity over a finite extension.
This contradicts the preceding exclusion.

Finally discard the row and column at zero at cost $O(q^{-1/2})$ in norm.
On the remaining indices write $M_h$ for the alternating product of $h$ copies of the restricted matrix and its adjoint starting with the matrix.
We claim that each row has squared Euclidean norm $O_h(q^{-h})$ uniformly.
For $h=1$ use the entry bound.
Inductively, right multiplication by a matrix of norm $o(1)$ gives $o(q^{1-h})$ over all extensions for every fixed nonzero row index.
Each row as a function of the remaining column index is of the form in Definition~\ref{def:finite_sums} with bounded data depending only on $h$.
Indeed the two products have four factors each, the averaging and changes of basis have integral total powers of $q$, and conjugation negates the additive phase.
Taking the field of the data and the row index as initial field, Lemma~\ref{lem:finite_norm} with exponent $1-h$ gives the claim including over that field itself.
Summing over the rows bounds the squared Hilbert--Schmidt norm of $M_h$ by $O_h(q^{1-h})$.
Its operator norm is the $h$-th power of that of the restricted matrix.
Choosing $h\ge1/(2\epsilon)$ proves the result.
\end{proof}

\subsection{Exceptional parameters for complete sums}

Use the notation of Definition~\ref{def:finite_sums}.
At a closed point, take its residue field as initial field and call the point exceptional if the values over the successive extensions do not tend to zero.
Equivalently the power sum of Lemma~\ref{lem:finite_tools}, after cancellation of equal bases, has a term of weight at least zero by the Vandermonde argument of Lemma~\ref{lem:finite_norm}.
Its weight will mean the largest weight left, taken to be $-\infty$ for the empty sum.
Weights are bounded above in terms of the data by the trivial pointwise estimate and the same argument.

\begin{lemma}\label{lem:rare}
For nonnegative $F_k(a,b)$ in Definition~\ref{def:finite_sums} suppose
\[
 \sum_{a,b} F_k(a,b)=o(q^2)
\]
over the successive extensions.
In the initial field, outside a bounded set of $a$, there are only boundedly many exceptional $b$ at each $a$.
Both bounds depend only on the bounds on the data.
\end{lemma}
\begin{proof}
For a bounded signed power sum with integer multiplicities, every remaining base has modulus at most one, and the Ces\`aro mean of its squared modulus tends to the sum of the squared multiplicities at modulus one, by geometric summation.

First record a consequence of the second moment calculation in Lemma~\ref{lem:finite_norm}.
On a dense open in $d$ variables write the virtual sum of Lemma~\ref{lem:finite_tools} using pairwise nonisomorphic pure irreducible lisse sheaves and suppose its largest weight is $m$.
The Ces\`aro mean over the extension degree of
\[
 q^{-d-m}\sum_{\text{open}}|F_k|^2
\]
tends to a number at least one.
Indeed after normalization only weight $m$ and degree $2d$ can contribute, by Lemma~\ref{lem:perverse}.
The top group gives the same dual geometric morphism spaces as in Lemma~\ref{lem:finite_norm}.
Averaging retains exactly the constant powers, whose coefficient is at least the sum of squared multiplicities at weight $m$.
This applies on any smaller dense open.
Also $|F_k|\ll q^{m/2}$ there, with uniform constant depending only on the data.
First use the trace bound by the ranks with a possibly larger constant.
Then at each point use the Vandermonde argument and the uniform number of terms of Lemma~\ref{lem:finite_tools} in dimension zero.
Thus the largest weight for our two-variable function must be negative, since otherwise the displayed average would tend to zero by the hypothesis and nonnegativity.
The zero virtual sum is allowed throughout.

Consider any one-variable function with bounded data for which on some dense open the values are $O(q^{-1/2})$ over all extensions, allowing a field-dependent constant.
Its exceptional points are finite.
Their total degree is bounded uniformly, as we prove by descending induction on the weight $j\ge0$.
Suppose all exceptional points of weight greater than $j$ have been omitted, with bounded total degree.
On the remaining points the sum of the squared absolute values is $O(q^j)$ with a possibly field-dependent constant, using the bound on the open and finiteness of its complement.
This estimate is uniform by Lemma~\ref{lem:finite_tools} in dimension zero and the Vandermonde argument, since the omitted points are removed by a polynomial inequation of bounded degree.

Divide by $q^j$.
A closed point of degree $r$ and weight $j$ contributes zero unless the extension degree is divisible by $r$.
At multiples of $r$ the contribution is $r$ times the squared modulus of a normalized signed power sum with integer multiplicities and at least one unit base.
All $r$ conjugate values agree since the functions are defined over the initial field.
By the initial observation the mean contribution along those multiples is at least $r$ and the mean over all degrees is at least one.
Hence both the number of such closed points and each of their degrees are uniformly bounded.
This proves the induction and the one-variable assertion.

Apply this assertion on vertical lines of constant $a$ over the initial field.
It suffices to bound the set $E$ of those $a$ for which a nonnegative highest weight $m_a$ occurs on a dense open of the line in the lisse decomposition.
On horizontal lines with $b$ in any extension $k$, outside finitely many geometric values of $b$, the open of the two-variable calculation cuts out a dense open.
Taking $k$ as initial field, the one-variable assertion bounds the number of exceptional $a$ there by a uniform constant.

Omit also the finitely many $b$ outside the chosen opens on any of the lines from $E$.
For each remaining $b$ we have
\[
 \sum_{a\in E} q^{-m_a}|F_k(a,b)|^2\ll 1+|E|/q .
\]
Indeed use the uniform open bound at the boundedly many exceptional $a$, and the dimension-zero bound $O(q^{-1/2})$ at the others.
Sum over the remaining $b$, divide by $q$ and take the Ces\`aro mean over extension degrees.
The vertical second moment calculation gives a lower bound $|E|$.
This proves the lemma.
\end{proof}

\subsection{The moving singularity}

We use a fact about varying the tangent of a curve through a ramification divisor.
All geometric points in the following discussion are over an algebraic closure of a finite field.

\begin{lemma}\label{lem:tangent}
Let $L$ be lisse on a dense open in the $(z,v)$-plane.
Suppose that on every line $v=v_0$ for general $v_0$ it has nontrivial inertia at $z=0$.
On curves through $(0,v_0)$ parametrized by $v$ with $z'(v_0)=c$, the restriction has nontrivial inertia there for $(v_0,c)$ in a dense open of the plane.
\end{lemma}
\begin{proof}
Shrink to an open neighborhood of a general part of the line $z=0$ on which only this line is deleted.
Take a finite quotient of the representation detecting nontrivial inertia on one of the specified constant-$v$ lines there.
Such a quotient exists by reduction of a stable lattice modulo a power of its maximal ideal.
Normalize the neighborhood in the corresponding finite \'etale Galois cover.

We give the local details for this surface argument.
The normalization is finite, since over a normal affine ring integral elements are contained in the trace-dual lattice of a field basis of integral elements, by separability.
The finite algebra is locally free over the plane.
Indeed at a closed point with regular parameters $z,v-v_0$ on the plane, multiplication by $v-v_0$ is injective modulo $z$ in the normal algebra.
To see this, if $(v-v_0)b$ is divisible by $z$, then $b/z$ is integral at each prime of height one since no such prime contains both parameters.
Hence it belongs to the normal algebra by its description as the intersection of its localizations at primes of height one.
Thus the algebra modulo $z$ is free over the local ring of the line, a discrete valuation ring.
Lifting a basis gives generators by Nakayama's lemma and any relation has all coefficients divisible by $z$.
Division by $z$ and repetition show that the relation is zero.

The determinant of the trace pairing vanishes exactly at the non-\'etale fibers.
Indeed over an algebraically closed field the nilradical lies in the radical of the pairing, and a product of fields has nondegenerate trace pairing.
The determinant vanishes at the point detected by the chosen line since an \'etale cover would have trivial local inertia there.
It is nonzero off $z=0$, so it vanishes along the whole divisor, being locally a single equation.
Thus the map is ramified above a general point of this line, at every point above it by Galois transitivity.
The normalization is smooth at these points after shrinking the line since a normal surface is regular in codimension one and the field is perfect.
Every differential there has image of dimension at most one in the tangent plane, by the Jacobian criterion.

A curve with trivial inertia would admit a lift from the formal disc to the normalization.
Indeed the pulled back Galois cover splits over the punctured disc, and the lift extends by finiteness.
The tangent vector $(c,1)$ would be in one of the indicated images, leaving at most one value of $c$ per point upstairs.
These exceptional pairs lie in a proper closed subset after taking closure, since the rank condition is algebraic and the parameter space of points upstairs has dimension one.
This proves the lemma.
\end{proof}

Fix a nonzero $\kappa\in k_0$.
For $v\ne0$ take the four-factor product
\[
 P_v(u):=\prod_{i=1}^4 A_{u+t_i,v}^{\epsilon_i},\qquad
 t_i\in k_0,\qquad \epsilon_i\in\{1,*\},
\]
with distinct $t_i$ in the given order.
Write $F_v(z,x):=\sqrt q\,P_v(0)(z,x)$ in the additive basis.
For $v\ne0,-\kappa$ put
\[
 z:=\frac{(v+\kappa)x-vy+bv(v+\kappa)}{\kappa},\qquad
 G_k(x,y,b,v):=\overline{F_v(z,x)}F_{v+\kappa}(z,y).
\]
Set $G_k:=0$ at the two excluded values and put
\[
 Q_k(x,y,b,r):=q^{-1/2}\sum_v G_k(x,y,b,v)\psi(rv).
\]
Use the same geometric generic point of the $r$-line throughout, with $I_\infty^{(1)}$ the upper ramification group at one.
Its invariants form the sum of the break spaces of breaks strictly below one.

\begin{lemma}\label{lem:mixed_plane}
On a dense open of the $(x,y,b,r)$-space there is a geometrically irreducible lisse sheaf $W$ pure of weight zero such that for a fixed sign $\sigma$,
\[
 Q_k=\sigma t_{W,k}+O(q^{-1/2}).
\]
Extending its trace $t_{W,k}$ by zero, we have also
\[
 \E_{x,y,b,r}[|Q_k-\sigma t_{W,k}|^2]\ll q^{-1/2}.
\]
For general geometric $x$, then general $b$ and then general $y$, the restriction of $W$ in $r$ contains on $I_\infty^{(1)}$ the character of the Artin--Schreier sheaf $\mathcal L_{\psi(v_0r)}$ for a root $v_0$ of
\[
 b v_0^2+(x-y+b\kappa)v_0+\kappa x=0.
\]
Constants may depend on the field of definition and the data.
\end{lemma}
\begin{proof}
The functions $F_v(z,x)$ agree on a dense open up to sign and $O(q^{-1/2})$ with the trace of a geometrically irreducible lisse sheaf $L(z,x,v)$ pure of weight zero.
This is the proof of Lemma~\ref{lem:plane_sheaf} with $v$ included as a variable.
Indeed the entries still have bounded data after removing $\sqrt q$, the second moment normalized by $q^3$ still tends to one by summing over $v$, and the top degree is now six.
For each nonzero fixed $x,v$ whose $z$-line meets the open, the restriction in $z$ agrees geometrically with the column sheaf of Lemma~\ref{lem:irreducible_column} by the same correlation argument.
In particular the inertia at zero is nonscalar.

For general fixed $x$ apply Lemma~\ref{lem:tangent} to the endomorphism sheaf of $L(z,x,v)$, since nonscalar inertia acts nontrivially there.
At a root $v_0$ as in the statement,
\[
 y=x+b\kappa+bv_0+\kappa x/v_0,\qquad
 z'(v_0)=b v_0/\kappa-x/v_0 .
\]
For general $b$ and then general $y$ the pair $(v_0,z'(v_0))$ is outside the exceptional closed set for either root.
Indeed $(b,v_0)\mapsto (v_0,bv_0/\kappa-x/v_0)$ is birational and the excluded curve has nondense image in $(b,y)$.
Thus the first factor in
\[
 L(z,x,v)^\vee\otimes L(z,y,v+\kappa)
\]
has nonscalar inertia there on the $v$-line, and the tensor product has nontrivial inertia.
Both sheaves are defined on a nonempty open of that line, since for general fixed $v,x,y$ the variable $b$ makes $z$ unrestricted.
On the common open the trace of the tensor product approximates $G_k$ to $O(q^{-1/2})$ by purity and the approximation for $F_v$.

Fix such $x,b,y$ over a finite extension.
Some geometric irreducible constituent $J$ of the tensor product, taken with middle extension, is singular at $v_0$, hence is not an additive character.
The correlation of $Q_k$ in $r$ with the trace of $\widehat J$ does not tend to zero over extensions of a sufficiently large finite field.
Indeed enlarge the field to fix all geometric isotypic components of the tensor product and use the decomposition in Lemma~\ref{lem:trace_step}.
Over extensions of degree $n$ the coefficient of $J$ in its trace is a nonempty sum of powers $\lambda_i^n$ with $|\lambda_i|=1$.
The correlation of $G_k$ in $v$ with the trace of $J$ is this coefficient up to $O(q^{-1/2})$ by Lemma~\ref{lem:fourier_tools}, as $G_k$ is bounded by Lemma~\ref{lem:matrix_products}.
The assertion follows by Parseval and the Vandermonde argument.
It holds also on deleting finitely many $r$, since $Q_k=O(\sqrt q)$ trivially.

On the other hand
\[
 \sum_{x,y,b,r}|Q_k|^2
 =\sum_{v\ne0,-\kappa}\sum_{z,x,y}|F_v(z,x)F_{v+\kappa}(z,y)|^2
 =q^4+O(q^{7/2}),
\]
where the first step follows by Parseval and the change from $b$ to $z$, and the second follows by applying the row estimate in Lemma~\ref{lem:irreducible_column} and Lemma~\ref{lem:fourier_tools} at each $z\ne0$, with $z=0$ estimated trivially.
On a dense open $Q_k$ is a virtual sum of pure irreducible lisse traces of integral weights by Lemma~\ref{lem:finite_tools}, since $Q_k/\sqrt q$ has the prescribed form on the units and we may twist by the constant $\sqrt q$.
A positive highest weight is impossible by the normalized second moment calculation of Lemma~\ref{lem:rare}.
The weight-zero part cannot vanish either, by the preceding nonvanishing correlation on a general $r$-line meeting this open.

The normalized second moment on the open is at most $1+O(q^{-1/2})$.
As in Lemma~\ref{lem:plane_sheaf}, now in top degree eight, the Ces\`aro mean gives just one irreducible term $W$ with coefficient $\pm1$.
The eigenvalues on its geometric endomorphism space have modulus one.
There is a subsequence of degrees along which their powers tend simultaneously to one, by compactness of a finite product of circles applied to differences of powers.
The same upper bound forces the dimension of this space to be one, giving geometric irreducibility.
Thus the normalized second moment on the open is $1+O(q^{-1/2})$, leaving $O(q^{-1/2})$ outside as required.
On the open the approximation follows by the weight bound on the remaining terms.

The restriction of $W$ on the general $r$-line contains $\widehat J$ geometrically by the correlation and Lemma~\ref{lem:fourier_tools}.
Applying the same lemma to the inverse transform gives a break below one at infinity for $\widehat J\otimes\mathcal L_{\psi(-v_0r)}$, proving the inertia assertion.
\end{proof}

\begin{lemma}\label{lem:no_separation}
On no dense open is there a nonzero geometric morphism
\[
 W(x,y,b,r)\longrightarrow U(x,b,r)\otimes V(y,b,r)
\]
for lisse sheaves $U,V$ on dense opens of the indicated spaces.
\end{lemma}
\begin{proof}
Such a morphism is injective by geometric irreducibility, which persists on a smaller dense open since a connected finite \'etale cover of a smooth connected variety stays connected on restriction.
Write $m,n$ for the respective ranks of $U,V$.
Take $mn+1$ distinct general nonzero geometric $x$, then a common general $b\ne0$, and finally any $y$ outside a common finite set, so all the relevant $r$-lines meet the open and Lemma~\ref{lem:mixed_plane} applies.
Thus $U_x\otimes V_y$ contains the character $\chi_v$ of $\mathcal L_{\psi(vr)}$ on $I_\infty^{(1)}$ for a root $v$ as in that lemma.
Here $U_x,V_y$ denote the representations at the given parameters.
These characters are distinct for distinct parameters since a nonzero difference gives break one by Definition~\ref{def:ft_tool}.
The representations are semisimple since wild inertia has finite image, being pro-$p$ in a compact $\ell$-adic matrix group with an open pro-$\ell$ subgroup.

Number the irreducible summands of each $U_x,V_y$.
For each $(x,y)$ choose indices $(i,j)$ with $U_{x,i}\simeq V_{y,j}^\vee\otimes\chi_v$, by tensor duality and Schur's lemma.
Only finitely many lists of pairs, one per row, are possible.
Thus one list occurs for infinitely many $y$, and two distinct rows $x,x'$ in this list have the same pair.
For those $y$ with corresponding roots $v,v'$ we have
\[
 U_{x,i}\simeq U_{x',i}\otimes\chi_{v-v'}.
\]
Only finitely many such characters occur in $U_{x,i}\otimes U_{x',i}^\vee$.
Thus some difference $d:=v-v'$ occurs infinitely often, giving the rational identity
\[
 x+b\kappa+bv+\kappa x/v=x'+b\kappa+b(v-d)+\kappa x'/(v-d)
\]
since infinitely many $y$ give infinitely many $v$.
The pole at zero forces $d=0$, and its residue forces $x=x'$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:mixed_complete}
Use the product above over $k_0=\mathbb F_p$, setting $A_{0,0}$ to zero and using the same four-factor formula also at $v=0$.
Outside $O(1)$ values of $b$ and for all but $O(1)$ values of $r$ for each remaining $b$, for every $h$ and $\epsilon>0$ we have
\[
 \|\E_{u,v}[\psi(-bu+(r+bh/\kappa)v)P_v(u)^*P_{v+\kappa}(u+h)]\|
 \ll_\epsilon p^{-1+\epsilon}.
\]
The bounds including the counts are uniform in the data.
\end{lemma}
\begin{proof}
The terms with $v=0,-\kappa$ cost $O(1/q)$ in norm over any extension by Lemma~\ref{lem:inc_matrix}.
Otherwise the entry at $z,x$ of $P_v(u)$ in the additive basis is $P_v(0)(z,x)\psi(u(x-z)/v)$, also with adjoints among the factors.
Hence the average over $u$ at $x,y$ selects $z$ with
\[
 (z-x)/v+(y-z)/(v+\kappa)=b .
\]
This is precisely the $z$ defining $G_k$ and gives $(y-z)/(v+\kappa)=(y-x-bv)/\kappa$.
Thus apart from the diagonal unitary factors coming from $\psi(h(y-x)/\kappa)$ the remaining double average is $q^{-1/2}M$, with $M(x,y):=Q_k(x,y,b,r)/q$.
At each fixed admissible $v$, Lemma~\ref{lem:two_translations} bounds the single average by $O_\epsilon(q^{-1/2+\epsilon})$.
In particular $\|M\|\ll_\epsilon q^\epsilon$.

Put $Z_k(b,r):=\tr[(MM^*)^2]$, so $\|M\|^4\le Z_k(b,r)$.
For fixed data we claim $\E_{b,r}[Z_k(b,r)]=o(1)$ over extensions.
Take $L(x,y):=\sigma t_{W,k}(x,y,b,r)/q$ as in Lemma~\ref{lem:mixed_plane}, so $\|L\|=O(1)$.
For the Hilbert--Schmidt norm we have
\[
 \|MM^*-LL^*\|_{\rm HS}\le (\|M\|+\|L\|)\|M-L\|_{\rm HS}.
\]
The average of the square of the left side is $O_\epsilon(q^{-1/2+2\epsilon})$ by Lemma~\ref{lem:mixed_plane}.
Thus it suffices to show that the mean of $\tr[(LL^*)^2]$ tends to zero.
Writing $t(x,y):=t_{W,k}(x,y,b,r)$, this mean is
\[
 \E_{x,y,x',y',b,r}[t(x,y)\overline{t(x,y')}t(x',y')\overline{t(x',y)}].
\]
Apply Lemma~\ref{lem:perverse} on the common open in six variables.
By purity the conjugates use dual sheaves, and degrees below twelve contribute $O(q^{-1/2})$.
A nonzero top group would give a nonzero geometric map from the tensor product to the constant sheaf.
Restrict to general fixed geometric $x',y'$.
The map stays nonzero since it is a morphism of local systems and would give a nonzero map from $W(x,y,b,r)$ to
\[
 W(x,y',b,r)\otimes W(x',y,b,r)\otimes W(x',y',b,r)^\vee .
\]
Absorbing the last factor into the first contradicts Lemma~\ref{lem:no_separation}.
This proves the claim.

By expansion $Z_k$ has the form of Definition~\ref{def:finite_sums} with bounded data, since conjugation negates the phases and the fourth power clears half-integral exponents.
Lemma~\ref{lem:rare} on the units gives $\|M\|=o(1)$ over extensions for parameters in the initial field with the stated exceptions, including $b=0$ and $r=0$ among them.

Let $M_j$ be the alternating product of $j$ copies of $M$ and its adjoint starting with $M$, with $M_0$ the identity.
Inductively every row has squared Euclidean norm $O_j(q^{-j})$ uniformly.
Indeed the case $j=0$ is immediate.
At each further step right multiplication by a matrix of norm $o(1)$ gives $o(q^{1-j})$ over extensions for every fixed row index.
The row multiplied by $q^{j/2}$ has bounded data as in Definition~\ref{def:finite_sums} since $\sqrt q M=Q_k/\sqrt q$ entrywise.
Using the field of the row index as initial field, apply Lemma~\ref{lem:finite_norm} with exponent one to the nonzero columns.
At column zero the same bound for the squared entry follows by the Vandermonde argument and integral weights of Lemma~\ref{lem:finite_tools} in dimension zero.
This gives the induction including over the initial field.
Summing over rows gives $\|M\|^{2j}\le\|M_j\|_{\rm HS}^2\ll_j q^{1-j}$.
Choosing $j\ge1/(2\epsilon)$ proves the result.
\end{proof}

\subsection{The incidence estimate}

\begin{definition}\label{def:window}
Let $q$ be squarefree and $a$ a unit modulo $q$.
For a function $F$ on $\mathbb Z/q\mathbb Z$ put
\[
 I F(E,j):=\sum_{z\bmod q}F(z)\exp(2\pi i\frac{a/(Ej+E^2z)}q),
\]
where division in the numerator is modulo $q$ and a nonunit denominator gives a zero summand.
Use a smooth nonnegative weight on $(l,j)$ of the form
\[
 W((l-l_0)/D_1,(j-j_0-\tau l)/D_2),\qquad E:=c+bl,
\]
where $b$ is a unit modulo $q$, $W$ has fixed compact support and bounded derivatives of every fixed order, and $D_1,D_2\ge1$.
Write $U:=q/D_1$, $V:=q/D_2$.
All scales are polynomially bounded in $X$ and we use $\ll_\circ$ from Definition~\ref{def:cubic_data}.
\end{definition}

\begin{definition}\label{def:crt_matrix}
For $q=m_1m_2m_3 B$ write $\mathcal A_{u,v}$ for the tensor product over $p\mid q$ of the matrices $A_{b_pu,c_pv}$ of Definition~\ref{def:inc_op}, with fixed units $a_p,b_p,c_p$ at each prime.
Use the same formula at $p=2$.
Write $\mathcal A^0_{u,v}$ for the product with the local matrix replaced by zero whenever both frequencies are zero modulo that prime.
Allow any factor of the modulus to be one.
\end{definition}

\begin{lemma}\label{lem:shift_inc}
In Definition~\ref{def:crt_matrix} take $q=m_1m_2m_3 B$, $U,V\ge1$ and put
\[
 w:=\min(U,V),\qquad W:=1+B/w,\qquad
 Z:=\frac{1}{\sqrt B}+\frac{W^2}B+\frac{Wm_3}{\sqrt B\,w},
\]
\[
 \mathcal R_q:=(m_1/w)^{1/2}+(m_2/w)^{1/4}+(m_3/w)^{1/4}+Z^{1/8}.
\]
For real $\alpha,\beta,\tau$ and a Schwartz function $f$ with uniformly bounded Schwartz seminorms we have
\[
 \frac1{UV}\|\sum_{u,v\in\mathbb Z}
 \exp(2\pi i(\alpha u+\beta v))f((u+\tau v)/U,v/V)\mathcal A^0_{u,v}\|
 \ll_\circ \mathcal R_q.
\]
\end{lemma}
\begin{proof}
Products of at most eight modified matrices have norm $\ll_\circ1$ by Lemma~\ref{lem:inc_matrix}.
We may suppose $m_i\le w$ and $W\le\sqrt B$ by absolute summation.
Write $L_i:=\lfloor w/m_i\rfloor$ and $L:=L_3$.
At step $i$ take the uniform average over translations $\delta$ given by
\[
 \begin{cases}
 (m_i h,0)&0\le h<L_i,\quad i=1,2,\\
 (m_3(h-\lfloor\tau k\rfloor),m_3 k)&0\le h,k<L,\quad i=3 .
 \end{cases}
\]
Their sizes in $u+\tau v,v$ are $O(w)$.

Write $s:=(u,v)$.
Factor the current product as $P(s)\otimes Q(s)$ on $m_i$ and the remaining parts of the modulus.
The first factor is invariant under these translations.
Denote the current scalar weight by $\omega(s)$ and put
\[
 T(s):=\E_\delta[\omega(s+\delta)Q(s+\delta)].
\]
For $\rho(s):=(1+(u+\tau v)^2/U^2+v^2/V^2)^{-2}$ the squared norm of the current sum divided by $(UV)^2$ is bounded by
\[
 (UV)^{-2}\|\sum_s \rho(s)P(s)P(s)^*\|\,\|\sum_s T(s)^*T(s)/\rho(s)\|
 \ll_\circ (UV)^{-1}\|\sum_s T(s)^*T(s)/\rho(s)\|.
\]
The first bound follows by factoring a block row with entries $\sqrt{\rho(s)}P(s)\otimes1$ and block column with entries $1\otimes T(s)/\sqrt{\rho(s)}$, and the second from $\sum_s \rho(s)\ll UV$.
Expanding and translating gives an average of normalized norms for products
$Q(s)^*Q(s+\delta'-\delta)$, with weight
$\overline{\omega(s)}\omega(s+\delta'-\delta)/\rho(s-\delta)$.
The linear phase cancels up to a constant and the new weights are still uniformly Schwartz in the scaled coordinates.

The first two differences are $(m_i h_i,0)$, $|h_i|<L_i$, each with probability at most $1/L_i$.
The third is $(m_3 H,m_3 K)$ with $|K|<L$, $|H+\tau K|\le2L$ and probability at most $1/L^2$ per pair.
Let $T_i$ denote the multiset of sums $\sum_{j=1}^i\epsilon_j m_j h_j$ with $\epsilon_j\in\{0,1\}$ for $i=1,2$.
The final product $S(u,v)$ on $B$ has local factors
\[
 P_{c_pv}(b_pu)^*P_{c_p(v+m_3 K)}(b_pu+b_p m_3 H)
\]
with offsets $b_p t$ for $t\in T_2$ in the notation of Lemma~\ref{lem:mixed_complete}.

Put $d_0:=(B,2)$.
For $i=1,2$ let $d_i$ collect the primes in $B$ where $T_i$ has a collision, including also $d_0$.
For fixed previous differences the event $d_i/d_{i-1}=d$ has probability $\ll_\circ1/d+1/L_i$ by the Chinese remainder theorem since each such prime imposes boundedly many classes for $h_i$.

Among primes of $B/d_2$ dividing $K$, let $D$ collect those where $T_2$ and its translate by $m_3 H$ meet.
Write $A$ for the product of all other primes of $B/d_2$ dividing $K$.
For $e(t):=\exp(2\pi i t)$ take the normalized coefficients
\[
 S_b(v):=\E_{u\bmod B}[S(u,v)e(-bu/B)],\qquad
 S_{b,c}:=\E_{v\bmod B}[S_b(v)e(cv/B)] .
\]
Among the primes of $B/(d_2 D A)$ let $E$ collect the exceptions for $b$ in Lemma~\ref{lem:mixed_complete}, and among the rest let $R$ collect the exceptions for $c-bH/K$.
Here we apply that lemma with the appropriate unit multipliers.
Indeed if $s_p$ is the Chinese remainder multiplier at $p$, then the local frequencies are $s_pb/b_p,s_pc/c_p$, the shifts are $h=b_pm_3H,\kappa=c_pm_3K$, and the parameter $r$ there is
\[
 (s_p/c_p)(c-bH/K).
\]
In particular, for fixed $K$, each prime in $E$ imposes boundedly many classes for $b$, and for fixed $K,b$ each prime in $R$ imposes boundedly many classes for $Kc-bH$ independently of $H$.

We have
\[
 \|S_b(v)\|\ll_\circ\sqrt{\frac{d_2D\gcd(B,v(v+m_3K))}B},\qquad
 \|S_{b,c}\|\ll_\circ\frac{d_2D\sqrt{AER}}B.
\]
For the first bound disregard the primes in the numerator.
On the others where $K$ is nonzero use Lemma~\ref{lem:two_translations}.
Where $K$ is zero all eight centers are distinct and translate together, so the single complete coefficient retains only one entry in each row and column by orthogonality.
Apply Lemma~\ref{lem:matrix_products}.
For the second bound use Lemma~\ref{lem:mixed_complete} outside $d_2 D A E R$ and average the single bound locally at primes of $A E R$, since there are at most two exceptional residues for $v$.

We give the summed bound over the last difference.
Poisson summation in $u$ limits the integer frequencies to $|b|\le W X^\epsilon$, with an arbitrary power saving for each fixed $\epsilon>0$.
Each $b$ costs at most
\[
 \ll_\circ\sqrt{d_2D/B}
\]
in the normalized sum.
Indeed the partial Fourier weight divided by $U$ is $\ll (1+|v|/V)^{-2}$, and the average of $\sqrt{\gcd(B,v(v+m_3K))}$ with this weight and normalization $1/V$ is
$\ll_\circ 1+\sqrt B/V$ by summing $\sqrt f(1/f+1/V)$ over $f\mid B$ with at most two choices per prime.
This suffices since $\sqrt B\le w$.
Alternatively also complete in $v$.
Then each $b$ costs at most a constant times the sum of $\|S_{b,c}\|$ over $|c+\tau b|\le W X^\epsilon$ with the same power saving.
Indeed for the final scaled Schwartz weight $f_1$ the coefficient at these integer frequencies after division by $UV$ is
$\widehat f_1(-bU/B,(c+\tau b)V/B)$ by the substitution $u+\tau v$.
All estimates below absorb $X^{O(\epsilon)}$ since $\epsilon$ is arbitrary.

If $D>L$ the probability of that divisor is $\ll_\circ L^{-2}$, since $K=0$ and $H$ lies in boundedly many classes per prime.
Use the trivial normalized bound.
For $D\le L$ and $K=0$, the probability at each $D$ is $\ll_\circ1/(DL)$.
The single bound summed over $b$ gives total $\ll_\circ d_2 W/(\sqrt B L)$ after averaging.
Henceforth take $K\ne0$, so $D A\le |K|<L$.
There are $\ll L/(DA)$ choices for $K$ and $\ll_\circ L/D$ for $H$.
Use the single bound at $b=0$ and when $E\ge W$, costing $\ll_\circ d_2/\sqrt B$ after averaging, since for each such $E$ there are $\ll_\circ1$ frequencies $b$.

For $b\ne0$, $E<W$ and $R<W$, there are $\ll_\circ W/E$ choices of $b$ and $\ll_\circ W/R$ choices of $c$ for each difference and the given divisors.
Thus for each $D,A,E,R$ the complete estimate costs after averaging
\[
 \ll_\circ\frac{d_2D\sqrt{AER}}{B}\frac{W^2}{ER}\frac1{D^2A}
 \ll \frac{d_2W^2}B .
\]
Finally suppose $R\ge W$ with $E<W$ and $b\ne0$.
At fixed $K,b$ the integer $Kc-bH=K(c+\tau b)-b(H+\tau K)$ has size $O(LW X^{2\epsilon})$.
Thus it has $\ll_\circ 1+LW/R$ possible values.
At each value, distinct solutions for $H,c$ have their $H$ coordinates spaced by at least $|K|/\gcd(b,K)$.
This gives $\ll L\gcd(b,K)/|K|$ choices.
We can drop the classes of $b$ for this count, since
\[
 \sum_{0<|b|\le W X^\epsilon}\gcd(b,K)\ll_\circ W,\qquad
 \sum_{0<|K|<L,\ DA\mid K}\frac1{|K|}\ll_\circ\frac1{DA},
\]
by summation over divisors and harmonic summation respectively.
The averaged contribution is therefore
\[
 \ll_\circ \frac{d_2D\sqrt{AER}}{B}\frac W{L D A}(1+LW/R)
 \ll d_2(\frac W{\sqrt B L}+\frac{W^2}B),
\]
where the first term uses $ER\le B$ and the second uses $E\le R$.

Summation over the divisors and the trivial bound give $\ll_\circ\min(1,d_2 Z)+L^{-2}$ before the last square root.
For $0<\gamma\le1$ the sum of $\min(1,Yd^\gamma)$ over divisors of $B$ with weights $1/d+\eta$ is $\ll_\circ\min(1,Y)+\eta$ since $d^{\gamma-1}\le1$.
Take the square root and average over $h_2$.
Take a square root again, average over $h_1$ and take the final square root.
The divisor estimate applies with $\gamma=1/2,1/4$ at the two steps.
This proves the estimate.
\end{proof}

\begin{lemma}\label{lem:strong_window}
Use Definition~\ref{def:window} with $q=m_1m_2m_3 B$ and $U,V\ge1$.
Then with $\mathcal R_q$ from Lemma~\ref{lem:shift_inc} we have
\[
 \sum_{l,j}W((l-l_0)/D_1,(j-j_0-\tau l)/D_2)|IF(c+bl,j)|^2
 \ll_\circ (D_1D_2+q^{3/2}\mathcal R_q)\sum_{z\bmod q}|F(z)|^2 .
\]
\end{lemma}
\begin{proof}
Complete both row variables by Poisson summation.
With the convention $\widehat W(s,t):=\int W(x,y)\exp(-2\pi i(sx+ty))\,\d x\,\d y$, the matrix of the completed quadratic form, up to transposition, is
\[
 \frac{q^{3/2}}{UV}\sum_{u,v\in\mathbb Z}
 \omega(u,v)\widehat W((u+\tau v)/U,v/V)\mathcal A_{u,v}
\]
with a linear phase $\omega$ from the translations of the rows.
Indeed $l\mapsto c+bl$ is bijective on residues, and each additive character factors over $p\mid q$ with a unit multiplier.

The term at $(0,0)$ costs $\ll_\circ q^2/(UV)=D_1D_2$.
For fixed $\epsilon>0$ truncate to $|v|\le VX^\epsilon$, $|u+\tau v|\le UX^\epsilon$ with arbitrary power saving by rapid decay.
We may absorb $X^{O(\epsilon)}$ since $\epsilon$ is arbitrary.
Group the nonzero pairs by $g:=(q,u,v)$.
Local factors over $g$ are constant of norm $\ll_\circ\sqrt g$, and the rest give the modified matrices for $q/g$ in the variables $u/g,v/g$ with changed unit multipliers.
These matrices vanish if the common divisor is larger than $g$.

For $v=0$, $u\ne0$ the count at fixed $g$ is at most $2UX^\epsilon/g$, giving $\ll_\circ X^\epsilon/V$ after division by $UV$ before the factor $q^{3/2}$.
For $v\ne0$ the count is $O(X^{2\epsilon}(U/g+1)V/g)$.
If $g>\min(U,V)$ this gives $\ll_\circ X^{2\epsilon}(1/U+1/V)$ after including the norm and dividing by $UV$.
For $g\le\min(U,V)$ restore the full Schwartz weight with the same power saving.
Include the origin in each such sum, since its term vanishes for $g<q$ and costs $O_\circ(D_1D_2)$ for $g=q$.
Apply Lemma~\ref{lem:shift_inc} with lengths $U/g,V/g$, replacing each modulus factor $m_i,B$ by its quotient by the greatest common divisor with $g$.
The expression $\mathcal R_q$ increases by at most a factor $g$, since $W$ there increases by at most $g$ and $Z$ by at most $g^3$.
The two lengths and the local norm supply $g^{-3/2}$ after normalization.
Summing over $g\mid q$ proves the estimate.
\end{proof}

\begin{lemma}\label{lem:reduction_inc}
Use the data and scale assumptions of Lemma~\ref{lem:bilinear_tool} up to the definition of $H,K,J$.
Write $\Delta:=D$, $V_*:=V$ in that lemma.
Suppose $H/V_*^2$, $\Delta H^2/N$ and $HV_*^2/\Delta$ save fixed powers of $X$, and $J\ll_\circ1$.
For the conclusion of Lemma~\ref{lem:bilinear_tool} it suffices to have the following bounds for the windows of Definition~\ref{def:window} with $D_i\ll_\circ\Delta$.
The modulus $q$ is squarefree and divides
\[
 r_1 a_1 a_2 b_1 b_2 b_3 b_4,\qquad
 r_1\ll_\circ R/\Delta,\quad a_i\ll_\circ Q/V_*,\quad b_i\ll_\circ V_* .
\]
If in the original splits the quotient of $r$ by its chosen divisor has no prime factor above $X^{0.09345}$, we can require the same of $r_1$.
If every chosen divisor of size $V_*$ has prime factors at most $X^{0.0002}$, we can require this bound for each $b_i$.
For each fixed $y>0$ any common upper bound on the sum of the lengths at least $y$ in these divisors can also be required of each $b_i$.
If every quotient of $r$ by its chosen divisor contains at most two primes above $X^{0.04151}$ this can also be imposed on $r_1$.
Alternatively, if all original factors at scale $Q$ have their prime factors at most $X^{0.04151}$, this can also be imposed on both $a_i$.
For each such window bound the weighted sum of squares by
$X^{o(1)}(D_1D_2+P)\sum_z|F(z)|^2$ for a common $P$ satisfying
$PH^2/(N\Delta)\le X^{-c_1}$ for some fixed $c_1>0$.
\end{lemma}

\begin{proof}
We use the reduction of Song and Yue~\cite[Section~3.61, Lemmas~3.850, 3.857, 3.859, 3.861, 3.863 and proofs of Lemmas~3.864--3.865]{sy26}.
In the notation of \cite[Definitions~3.851--3.862]{sy26}, $H$ here is $H_0$ there.
The dispersion step uses the initial scale conditions and the first two Cauchy inequalities give the diagonal cost $H_0/S_*$ with $S_*:=V_*^2$.
For a nonzero frequency, the modulus $q'$ of \cite[Lemma~3.863]{sy26} divides $r_1a_1a_2[b,b']$, where brackets denote the least common multiple and the four factors of $bb'$ are the $b_i$ above.
Each divisor used to define a $b_i$ loses at most the common modulus $q_0$ on passing to the coprime part, so $a_i\ll_\circ Q/V_*$.
The $a_i$ divide the original factors of size $Q$ since the dispersion step only removes primes from these factors.
Each $b_i$ divides one of the chosen divisors of size $V_*$ by \cite[Definitions~3.851--3.852]{sy26}, so inherits the bounds on its prime factors and on the sum of their lengths above any given threshold.
The small primes moved in the dispersion step cost $X^{o(1)}$.
For each enlarged $r$ keep one of the original divisors $d$ of size $\Delta$.
The new $r_1=r/d$ acquires only primes at most $\exp((\log X)^{1/3})$, giving both assertions about its prime factors.

More explicitly, denote the small truncation exponent there by $\epsilon$, the energy by $C_w$ and the common divisor of $b,b'$ by $v$.
The bound on the squared input norm in the proof of \cite[Lemma~3.864]{sy26} uses $H^2\Delta/N$ with a fixed saving, and $N\le M X^{o(1)}$.
For the row variables in \cite[Lemma~3.863]{sy26}, write $E$ in its fixed class modulo $q_0$.
The step $q_0$ is a unit modulo $q'$.
On one interval of center $\tau$ for $j/e$, we have $e=tE$ and $|j-\tau tE|\ll\Delta/(wJ_f)$ in the notation of \cite[Lemma~3.864]{sy26}.
Hence Definition~\ref{def:window} applies with
\[
 D_1:=\Delta/(wtq_0),\qquad D_2:=\Delta/(wJ_f).
\]
Indeed $wt\le |y|$, $|y|q_0\ll X^{\epsilon+o(1)}HS_*/v$ and $1\le J_f\ll X^{\epsilon+o(1)}J$ by the frequency cutoff and the definition of $J_f$.
Thus both lengths exceed one for small enough $\epsilon$ by the saving on $HV_*^2/\Delta$.
There are $O(J_f)$ intervals and their areas sum to $O((\Delta/w)^2)$.
Thus replacing the remaining window terms by $P$ gives for the positive sum in \cite[Definition~3.860]{sy26}
\[
 U_w\ll X^{O(\epsilon)+o(1)}\kappa^2(Nw/\Delta)C_w((\Delta/w)^2+P).
\]
For the reduced sum $T$ of \cite[Definition~3.855]{sy26} it follows that
\[
\begin{aligned}
 \frac{|T|^2}{(\Delta q_0\kappa vN)^2}
 &\ll X^{o(1)}\frac{\sum_w U_w/w}{(q_0\kappa vN)^2}\\
 &\ll X^{O(\epsilon)+o(1)}
 \frac{(\Delta^2+P)\sum_w C_w}{q_0^2 v^2N\Delta}\\
 &\ll X^{O(\epsilon)+o(1)}\frac{(\Delta^2+P)H^2}{N\Delta},
\end{aligned}
\]
where the first step follows by Cauchy--Schwarz as in \cite[Lemma~3.861]{sy26}, the second follows by substitution and the third follows from $\sum_w C_w\ll X^{O(\epsilon)+o(1)}v H^2/q_0$ in \cite[Lemma~3.859]{sy26}.
Here $\kappa$ is the common divisor in \cite[Definition~3.846]{sy26}.
These bounds only require the stated power savings since $\epsilon$ can be arbitrarily small.
In particular the original bound on $JK^{3/2}$ is not needed in the reduction.

\end{proof}

\begin{definition}\label{def:smallmod}
Put $A_q(y):=\sum_{p\mid q,\ \log_X p\ge y}\log_X p$, with $p$ prime.
Let $\mathcal Q_0^*(d)$ consist of the moduli in $\mathcal Q^*(d)$ with every prime factor below $X^{0.1127}$ and
\[
 \begin{aligned}
 A_q(0.0000042)&\le d-0.00021,& A_q(0.000034)&\le d-0.0125,\\
 A_q(0.057)&\le0.372,&
  A_q(y)+2y+0.043&\le d\quad(0.0002\le y<0.057).
 \end{aligned}
\]
Write $\mathcal E_{C,0}(d)$ and $\mathcal E_{i,0}^*(d)$ for Definitions~\ref{def:distribution} and~\ref{def:shifted_lists} on this family.
For $0.53085\le t\le0.542999$ put
\[
 \lambda_0:=2t-1,\qquad a(t):=0.30+2\lambda_0-0.0012958.
\]
\end{definition}

\begin{lemma}\label{lem:inc_scale}
Use Definition~\ref{def:smallmod} and the windows of Lemma~\ref{lem:reduction_inc} with all prime factors of $r_1$ at most $X^{0.09345}$ and all prime factors of each $b_i$ at most $X^{0.0002}$.
For an integer $b$ write $A_b(y)$ for the sum in Definition~\ref{def:smallmod} with $b$ in place of $q$.
Suppose also that for each $b_i$ we have
\[
 A_{b_i}(0.000034)\le\log_X V_*-0.010,\qquad
 A_{b_i}(0.0000042)\le\log_X V_*-0.00010 .
\]
Put $\gamma:=\log_X N$ and $z:=0.3+2\lambda_0-\gamma$.
Suppose $a(t)-10^{-6}\le\gamma\le0.30+2\lambda_0+0.000003$ and
\[
\begin{aligned}
 \Delta&\le X^{0.30-z}, & X^{0.4+2z-o(1)}&\le K\le X^{0.402596+o(1)},\\
 V_*^2&\le X^{\lambda_0+0.0000005}, &
 Q/V_*&\le X^{0.2-2\lambda_0+z+0.0000003+o(1)},\\
 R/\Delta&\le X^{2\lambda_0+0.000001},&
 K^{3/2}H^2/(N\Delta)&\le X^{5z+0.000005}.
\end{aligned}
\]
Then the window bounds in Lemma~\ref{lem:reduction_inc} hold.
\end{lemma}
\begin{proof}
Take $P:=K^{3/2}X^{-5z-0.000006}$. Then $PH^2/(N\Delta)\le X^{-0.000001}$ by the last hypothesis.
The product of the seven upper bounds for the factors of $q$ is $RQ^2 V_*^2/\Delta=K$ up to $X^{o(1)}$.
Put $l:=\log_X(K/q)$, so $l\ge-o(1)$.
We have $-0.000003\le z\le0.0012968$.

If $l\ge0.005$, use the unrestricted window bound
\[
 \ll_\circ (D_1D_2+\sqrt q(D_1+D_2)+q^{3/2})\sum_y |F(y)|^2 .
\]
This follows from the completion in Lemma~\ref{lem:strong_window} without taking differences.
For $v\ne0$, counting multiples of $g$ in the two ranges costs $O(X^{2\epsilon}(U/g+1)V/g)$ before the norm factor $\ll_\circ\sqrt g$.
The terms with $v=0$ are as before.
This works for all positive $U,V$.
Here $q^{3/2}\le K^{3/2}X^{-0.0075}$ and $\sqrt q(D_1+D_2)\ll_\circ K^{3/2}X^{-0.099}$, both admissible.

Now let $l<0.005$.
We have
\[
 q\ge X^{0.394994-o(1)},\qquad \min(U,V)\ge X^{0.1+3z-l-o(1)},
\]
where the first bound follows from $q=KX^{-l}$ and $z\ge-0.000003$, and the second follows from $D_i\ll_\circ\Delta\le X^{0.30-z}$ and the lower bound for $K$.
For $m_1,m_2,m_3,B$ in Lemma~\ref{lem:strong_window} take the respective capacities in exponent
\[
 (M_1,M_2,M_3,L):=(0.090908,0.077926,0.077926,0.155852).
\]
Assign each prime of $q$ to one of the seven factors it divides and keep the same names for the resulting divisors.
Put $a_1,a_2$ in $m_2,m_3$ respectively.
Indeed their exponents are at most $0.201298-2\lambda_0\le0.077898$ for large $X$.
The exponent of $r_1$ is at most $2\lambda_0+0.000002\le0.172$.
Insert the primes of $r_1$ in decreasing order in the first available part among $m_1,B$.
At failure with length $y$ both parts would have unused lengths below $y$, giving
\[
 0.172>M_1+L-y,\qquad y>0.07475.
\]
Here $B$ must already contain a prime since $y\le0.09345$.
If $m_1$ is empty then $y>M_1$ and $2y>0.172$.
Otherwise each part contains a prime of length at least $y$, impossible since $3y>0.172$.
Insert the primes of all $b_i$ together in decreasing order in the first available part among the four.
At a failure with length $y$, let $T_y$ be the sum of the lengths of the primes already placed and the failing prime.
We would have
\[
 0.402612=M_1+M_2+M_3+L<T_y+3y,
\]
where the inequality follows since all four unused lengths are less than $y$ before inserting the prime.
For $y<0.0000042$ this contradicts $T_y\le0.402596+o(1)$.
For $0.0000042\le y<0.000034$ every inserted prime from the $b_i$ has length at least $0.0000042$, so $T_y\le\log_X K-4\cdot0.00010+o(1)$ by the four bounds in the hypothesis.
This also contradicts the displayed inequality.
For $0.000034\le y\le0.0002$ the corresponding bound is $T_y\le\log_X K-4\cdot0.010+o(1)$, again impossible.
In particular $\log_X B\ge0.394994-M_1-M_2-M_3-o(1)>0.147$.

Put $u:=0.1+3z$.
At $z=0.0012968$ and hence throughout the range by the slopes,
\[
\begin{aligned}
 \min\{(u-M_1)/2,(u-M_2)/4,(u-M_3)/4,0.147/16,u/8,\\
 (2u-L)/8,(2u-L/2-M_3)/8\}
 \ge 5z+0.000007 .
\end{aligned}
\]
Thus $\mathcal R_q\ll_\circ X^{-5z-0.000007+l}$ by the bound on $w:=\min(U,V)$, since $m_3\le w$ for large $X$ and
\[
 Z\ll B^{-1/2}+1/w+B/w^2+\sqrt B\,m_3/w^2 .
\]
Since $q^{3/2}=K^{3/2}X^{-3l/2}$, this proves the estimate with the same $P$.
\end{proof}

\begin{lemma}\label{lem:gain}
Let $0.53085\le t\le0.542999$ and take $a(t)$ as in Definition~\ref{def:smallmod}.
For the coefficients $\alpha,\beta$ of Lemma~\ref{lem:bilinear_tool} with $a(t)-10^{-6}\le\gamma:=\log_X N\le1/2$, the convolution $\alpha*\beta$ supported on $[X/2,3X]$ belongs to $\mathcal E_{C,0}(t-0.0000002)$ for each fixed $C$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:enlarge} with initial family $\mathcal Q_0^*(t-0.0000002)$.
The proof there applies directly, since the added primes have lengths at most $10^{-9}$.
Use the four target lengths and the notation $\theta,\lambda',\delta,e,h,\rho,\xi'$ of the proof of Lemma~\ref{lem:late_bilinear}.

Write $F,S,T$ for the first three lengths. We have $F\ge0.2987032-9\delta>0.298702$ since $\gamma\ge a(t)-10^{-6}$ and $\lambda'\le\lambda_0$.
Also $S>0.118$ since $\theta\ge0.53085-\delta$.
Each prime has length below $0.1127$.
We require every prime in the second part to have length at most $0.09345$ and every prime in the fourth part to have length below $0.0002$.

Consider the primes of length at least $0.057$.
Their total length is at most $0.372$ by Definition~\ref{def:smallmod}.
Assign each such prime to one of the two original lists containing it.
Each list contains at most three by Definition~\ref{def:lists}.
For at most three primes in total put the largest two, or all if fewer, in the first part.
A third largest prime has length at most $0.1869/2$ by the two list bounds, so put it in the second part.
If there are at least four and one list has three, put its middle prime in the second part.
Its length is at most $0.09345$ and the sum with the smallest is at most $0.1246$.
For $S\ge0.1246$ put the smallest there too, and otherwise put it in the third part if possible.
When both have been placed the remaining total is at most $0.372-2\cdot0.057=0.258$ and fits in the first part.
If the smallest has not been placed, the middle prime has length greater than $T$.
All remaining primes then fit in the first part since $F+T=0.499999825-S>0.3753$.

In the remaining case each list has two.
Of the two smaller primes, one from each list, put the larger in the second part.
Its length is at most $0.09345$.
If the total of the four lengths is $T'$, the length removed is at least $(T'-2\cdot0.1127)/2$.
Thus the remaining total is at most $(0.372+2\cdot0.1127)/2=0.2987$ and fits in the first part.

Insert the remaining primes in decreasing order, using only the first three parts until the length drops below $0.0002$.
Write $q'$ for the original modulus before enlargement.
At a failure with length $0.0002\le y<0.057$ we would have
\[
 0.499999825<A_{q'}(y)+2y\le t-0.0000002-0.043\le0.4999988,
\]
where the first step follows since the assigned length is at most $A_{q'}(y)-y$ and each of the first three unused lengths is less than $y$, the second step follows from Definition~\ref{def:smallmod}, and the third step follows from $t\le0.542999$.
For lengths below $0.0002$ use all four parts, trying the fourth last.
The failure argument of Lemma~\ref{lem:late_bilinear} applies since all previous lengths have been assigned.
Write $T_4:=\theta-0.499999825$ for the fourth target length and $v$ for its product.
If a prime of length at least $0.000034$ enters this part, then when the last such prime enters, the first three parts together have unused length less than $3\cdot0.0002$.
Consequently
\[
 A_v(0.000034)\le t-0.0000002-0.0125-0.499999825+3\cdot0.0002
 <T_4-0.011 ,
\]
where the first step follows from Definition~\ref{def:smallmod} for $q'$ and the decreasing order of insertion, and the second follows from $\theta\ge t-10^{-7}$.
The bound holds also if no such prime enters since $T_4>0.03$.
If any prime with length in $[0.0000042,0.000034)$ enters the fourth part, the same argument at the last such prime gives
\[
 A_v(0.0000042)\le t-0.0000002-0.00021-0.499999825+3\cdot0.000034
 <T_4-0.000107 .
\]
Otherwise the first bound applies unchanged.
Since $\log_X V_*$ differs from $T_4$ by at most $4\cdot10^{-9}+o(1)$, these estimates give both additional bounds in Lemma~\ref{lem:inc_scale}.
Take $r,q,u,v$ as in that proof and retain a choice of the divisor $r/u$ for each $r$ and of $v$ for each $q$ within each dyadic block.
These choices give the required prime factor bounds in Lemma~\ref{lem:reduction_inc}.

Take the dyadic scales $R,Q,\Delta,V_*$ for $r,q,r/u,v$.
The initial scale conditions in Lemma~\ref{lem:bilinear_tool} hold with $c_0=\delta/10$ as before.
In particular $R\le NX^{-c_0}$ and $RQ\ge X^{0.529}$ for large $X$.
The exponents of $Q,RQ^2$ are at most $t-\gamma+3\delta+o(1),2t-\gamma+3\delta+o(1)$ respectively, below $0.113,0.642$.
We have $3\delta\le\rho\le5\delta$, $0.2\delta\le\xi'\le1.8\delta$ and $\lambda_0\le h\le\lambda_0+3\delta$.
Consequently $H/V_*^2,\Delta H^2/N$ have exponents $-\xi',-\rho$ up to $o(1)$, and $J=O(1)$.
Moreover $HV_*^2/\Delta\le X^{-0.1267}$ since $h,h+\xi'\le0.086$ and $\log_X\Delta>0.298702$.

When $\gamma\ge0.30+2\lambda_0+0.000003$ the four exponents in Lemma~\ref{lem:bilinear_tool} are below $-c_0$ by the calculation in Lemma~\ref{lem:late_bilinear}.
Indeed this calculation only uses the indicated intervals and $\gamma\ge0.30+2\lambda'+30\delta$.
This proves the coherent estimate in that case.

Otherwise, for $z$ in Lemma~\ref{lem:inc_scale}, the exponents of $\Delta,V_*^2,Q/V_*,R/\Delta$ are, up to $o(1)$,
\[
 \gamma-2h-\rho,\quad h+\xi',\quad
 \theta-\gamma+e-(h+\xi')/2,\quad 2h+\rho-e .
\]
Their upper bounds in that lemma follow from the indicated intervals and $\theta\le t$.
Also
\[
 0.4+2z-o(1)\le\log_X K=1-2\gamma+4h+\xi'+\rho+o(1)\le0.402596+o(1),
\]
where the first step follows from $h\ge\lambda_0$ and positivity of $\xi',\rho$, the second step follows from $K=RQ^2V_*^2/\Delta$, and the third step follows from $2z+18.8\delta\le0.002596$.
Finally
\[
\begin{aligned}
 \log_X(K^{3/2}H^2/(N\Delta))
 &=10h-5\gamma+3/2+(3\xi'+5\rho)/2+o(1)\\
 &\le5z+45.2\delta+o(1)<5z+0.000005,
\end{aligned}
\]
where the first step follows by substituting the exponents of $K,H,\Delta$, the second follows from the upper bounds on $h,\xi',\rho$, and the last follows from $\delta=10^{-7}$.
Lemmas~\ref{lem:inc_scale} and~\ref{lem:reduction_inc} give the coherent estimate.
The insertion of maxima and divisor weights is the same as in the proof of Lemma~\ref{lem:late_bilinear}.
This proves the assertion by enlargement.
\end{proof}

\subsection{Two smooth factors}

\begin{definition}\label{def:quad_data}
For primes $p$ and squarefree $b$ put, on units,
\[
 K^{(2)}_p(y):=\mathrm{Kl}_2(y)-\frac{1}{\sqrt p(p-1)},\qquad
 K^{(2)}_b(y):=\prod_{p\mid b}K^{(2)}_p(y/(b/p)^2).
\]
Give these functions value zero on fractions having a nonunit entry.
Use Definitions~\ref{def:cubic_data} and~\ref{def:determinant} with two smooth factors in $w$, $H:=H_1H_2$, $K^{(2)}$ in place of $K$ and $q^2$ in place of $q^3$ in $b_q$.
In particular
\[
 T^{(2)}_{r,q}:=\sum_{h,m}w(h)\alpha_m K^{(2)}_{rq}(a_{rq}h/m).
\]
\end{definition}

\begin{lemma}\label{lem:quad_weights}
For $w$ in Definition~\ref{def:quad_data} the square root estimate of Lemma~\ref{lem:det_tools} holds.
If $\chi$ has conductor $f>1$, we also have
\[
 |\sum_{(u,d)=1}w(cu)\chi(u)u^{i\xi}|
 \ll_\circ f(1+|\xi|)^4
\]
for polynomially bounded positive integers $c,d$, frequency $\xi$ and character modulus.
\end{lemma}
\begin{proof}
For the square root estimate of Lemma~\ref{lem:det_tools} adjoin a third smooth weight at scale one supported in $(1/2,3/2)$ with value one at one.
For the other bound allocate $c$ to the two factors of $w$ in order.
For $n_1n_2=cu$ take $c_1:=(n_1,c)$ and $c_2:=c/c_1$.
Writing $n_i=c_i u_i$ imposes $(u_1,c_2)=1$ and $u=u_1u_2$.
All other coprimality restrictions are separate on $u_1,u_2$.
Pass to the primitive character of conductor $f$ and impose the extra coprimalities by M\"obius inversion.
This leaves $\ll_\circ1$ products of two sums, each over one variable at a reduced scale $Y$, with weights $W(y):=w_i(y)y^{i\xi}$ up to unit scalars.
For either sum the bound is
\[
 \ll_\circ \frac{Y}{\sqrt f}(1+|\xi|)^2
 \sum_{h\ne0}(1+|h|Y/f)^{-2}
 \ll_\circ \sqrt f(1+|\xi|)^2 ,
\]
where the first step follows from Lemma~\ref{lem:quad_tools} with two integrations by parts in the Fourier transform and the second follows by integral comparison.
Multiplying gives the assertion.
\end{proof}

\begin{definition}\label{def:quad_local}
For $C\in\mathbb F_p^\times$ use $G_p,e_p$ from Definition~\ref{def:cubic_local}.
On $z,y\in\mathbb F_p^\times$ define $B_C^{(2)}(x,h)$ by
\[
 \ind_{z\ne1} K_p^{(2)}(zt)\overline{K_p^{(2)}(t)}
 =\sum_{x,h\in G_p} B_C^{(2)}(x,h)x(z)h(y),
 \qquad t:=\frac C{y(z-1)^2},
\]
with the left side zero at $z=1$.
Extend characters by zero at zero, including the trivial character.
Put $P_C^{(2)}(x,h):=pB_C^{(2)}(x,h)$ and
\[
 G(a):=\sum_{u\ne0}a(u)e_p(u),\qquad g(a):=G(a)/\sqrt p,\qquad
 J(a,b):=\sum_u a(u)b(1-u).
\]
\end{definition}

\begin{lemma}\label{lem:quad_mellin}
Uniformly in $p,C,x,h$ we have
\[
 P_C^{(2)}(x,h)
 =\overline{h(C)}g(h)^4g(x-h)^2g(-x)^2
 +O(p^{-1/2}+\ind_{\{x=h=0\}}).
\]
In particular $P_C^{(2)}(x,h)\ll1$ and
$\sum_h|B_C^{(2)}(0,h)|\ll p^{-1/2}$.
\end{lemma}
\begin{proof}
Write $m:=p-1$ and $L:=\mathrm{Kl}_2$.
We have $G(0)=-1$ and $G(a)G(-a)=a(-1)p$ for $a\ne0$ by character orthogonality.
For $a+b\ne0$,
$J(a,b)=G(a)G(b)/G(a+b)$ by grouping the two Gauss sum variables by their sum.
Also $J(a,-a)=-a(-1)$ for $a\ne0$ by the change of variable $u/(1-u)$.

For $h=0$ we have
\[
 P_C^{(2)}(x,0)=-\frac{p^2}{m^3}\sum_{z\ne0,1}\overline{x(z)}.
\]
Indeed $\sum_t a(t)K_p^{(2)}(t)$ is $G(a)^2/\sqrt p$ for $a\ne0$ and zero for $a=0$.
Thus for $z\ne0,1$ the correlation over nonzero $t$ is $-p/m$ by orthogonality.
The displayed expression is $O(1)$ for $x=0$ and $O(p^{-1})$ otherwise.

Suppose $h\ne0$ and put $S_h(z):=\sum_{t\ne0}h(t)L(zt)\overline{L(t)}$.
Changing $y$ to $t$ gives
\[
 P_C^{(2)}(x,h)=
 \frac{p\overline{h(C)}}{m^2}\sum_{z\ne0,1}\overline{x(z)}(2h)(z-1)S_h(z)
 +O(p^{-1/2}).
\]
The error comes from replacing $K_p^{(2)}$ by $L$, since their difference is $O(p^{-3/2})$ and $|L|\le2$ by Lemma~\ref{lem:kloosterman_tool}.
For $z\ne0,1$ we obtain
\[
\begin{aligned}
 S_h(z)
 &=\frac1p\sum_{w,b\ne0}e_p(b(w-1))
       \sum_{t\ne0}h(t)e_p(\frac{t(z-w)}{bw})\\
 &=\frac{G(h)}p\sum_{w\ne0} h(w)\overline{h(z-w)}
       \sum_{b\ne0}h(b)e_p(b(w-1))\\
 &=\frac{G(h)^2}p\sum_{w\ne0}h(w)\overline{h((z-w)(w-1))},
\end{aligned}
\]
where the first step follows by expanding the two Kloosterman sums with first variables $bw,b$, the second by evaluating the Gauss sum in $t$ and the third by evaluating the one in $b$.
Both inner sums vanish at zero frequency since $h\ne0$.
With $w:=1+(z-1)u$ it follows that
\[
 (2h)(z-1) S_h(z)=g(h)^2\sum_{u\ne0,1}h(\frac1u+\frac z{1-u}).
\]
Extending the $z$ sum to include $1$ adds $J(-h,-h)$ to the double character sum before the factor $g(h)^2$.
This costs $O(\sqrt p)$ by the Jacobi sum identities, also when $2h=0$.
The extended sum is
\[
\begin{aligned}
 \sum_{z\ne0}\overline{x(z)}\sum_{u\ne0,1}h(\frac1u+\frac z{1-u})
 &=\overline{x(-1)}J(x-h,-x)J(-x,h)\\
 &=p g(h)^2g(x-h)^2g(-x)^2,
\end{aligned}
\]
where the first step follows by taking $-zu/(1-u)$ as the variable in the $z$ sum.
For $x\ne h$ the second follows by inserting both Gauss quotients and pairing opposite characters at $h$ and $x-h$.
This includes $x=0$ with $G(0)=-1$.
For $x=h$ the two sides of the second identity are one by $J(0,-h)=-1$ and $J(-h,h)=-\overline{h(-1)}$.
Substitution and $p^2/m^2=1+O(p^{-1})$ prove the formula.
When $x=0$ and $h\ne0$, the main term has absolute value $1/p$, so summing after division by $p$ proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:quad_difference}
Put $k(h):=g(h)^4$ for $h\in G_p$.
If $u,v\in G_p$ are both nonzero, then uniformly in $c\in\mathbb F_p^\times$,
\[
 |\E_{h\in G_p}[h(c)k(h)\overline{k(h+u)k(h+v)}k(h+u+v)]|
 \ll p^{-1/2}.
\]
\end{lemma}
\begin{proof}
For $a\in G_p$ put
$F_a:=(\mathcal K_4\otimes\mathcal L_a)(1/2)[1]$,
where the constant twist has Frobenius scalar $p^{-1/2}$.
This is a geometrically irreducible object of Definition~\ref{def:mellin} pure of weight zero, by Lemma~\ref{lem:kloosterman_tool}.
In particular its positive break at infinity rules out a shifted Kummer constituent.
It has $r(F_a)=4$ and $d(F_a)=1$ by Lemma~\ref{lem:gen_rank}, since the four breaks at infinity are $1/4$ and it is tame at zero.
By expanding $\mathrm{Kl}_4$ we have
\[
 T_{F_a}(x)=p^{-1/2}\sum_{t\ne0}(a-x)(t)\mathrm{Kl}_4(t)=k(a-x).
\]
Here the sign from the shift cancels the sign in the trace of $\mathcal K_4$.
Let $Q_c$ be the punctual object at $c$ with Frobenius scalar one, so $T_{Q_c}(x)=\overline{x(c)}$.

In the category of Lemma~\ref{lem:mellin_group} for the direct sum of $F_0,F_{u+v},F_u,F_v,Q_c$, let $M$ correspond to the tensor product of the five representations, dualizing the third and fourth.
Its representation is one-dimensional.
Write $\gamma_0$ for the Frobenius class at the trivial character in Lemma~\ref{lem:mellin_trace}.
On $F_0$ it has an eigenvalue of absolute value $p^{-2}$, from the single unipotent block of size four at zero.
On $F_a$ for $a\ne0$ its eigenvalue has absolute value one, since the tame character at zero is then nontrivial and there are no invariants at infinity.
On $Q_c$ it also has absolute value one.
Thus on $M$ its eigenvalue has absolute value $p^{-2}$ if $u+v\ne0$ and $p^{-4}$ if $u+v=0$.
This uses only $u,v\ne0$ and allows $u=v$.

It follows that $M$ cannot be punctual.
Indeed one may include $M$ in the direct sum without changing the generated category, and on a pure punctual summand of weight zero all eigenvalues of this class have absolute value one by Lemma~\ref{lem:mellin_trace}.
The geometric invariant space is therefore zero, since otherwise this one-dimensional representation would correspond to an object supported at $1$ by Lemma~\ref{lem:mellin_mean}.
Apply that lemma with $x:=-h$ to obtain the claimed bound.
\end{proof}

\begin{lemma}\label{lem:quad_cs}
Let $b$ be squarefree, $G:=\prod_{p\mid b}G_p$, and choose $C_p\in\mathbb F_p^\times$ for every $p\mid b$.
For any four functions $f_1,f_2,g_1,g_2$ on $G$ and any $\epsilon>0$ we have
\[
\begin{aligned}
 &|\sum_{x,h\in G}(\prod_{p\mid b}B_{C_p}^{(2)}(x_p,h_p))
 f_1(x)f_2(-x+h)g_1(-x+2h)g_2(x+h)|\\
 &\qquad\ll_\epsilon b^{7/8+\epsilon}
 \|f_1\|_\infty\|f_2\|_\infty\|g_1\|_2\|g_2\|_2,
\end{aligned}
\]
where the norms use uniform probability measure.
\end{lemma}
\begin{proof}
Write $I$ for the average over $x,h$ of the product in the sum with $B_{C_p}^{(2)}$ replaced by $P_{C_p}^{(2)}$.
Apply Cauchy--Schwarz in the directions $(2,1)$ and $(-1,1)$ with respective differences $u,v$.
For each direction $(a,1)$ write the current product as $F W$ where $F$ is the factor to remove with all its earlier translates.
It is constant in that direction.
Averaging $W$ along that direction first gives
\[
 |\E[FW]|^2\le\E[|F|^2]\E[W(x,h)\overline{W(x+az,h+z)}],
\]
where the bound follows by Cauchy--Schwarz and expansion of the squared average, with $z$ the difference of two independent uniform translates.
Earlier differences are held fixed during translation and included in the expectations.
The first removes $g_1$ at squared cost $\|g_1\|_2^2$.
The second removes both copies of $g_2$ at squared cost
\[
 \E_{x,h,u}[|g_2(x+h)|^2|g_2(x+h+3u)|^2]
 \le3^{\omega(b)}\|g_2\|_2^4
\]
since multiplication by three has at most $3^{\omega(b)}$ preimages.

For fixed $u,v$, the four copies of $f_1$ depend only on $x$ and the four copies of $f_2$ only on $y:=h-x$.
At a prime $p\mid b$ suppress the local subscripts, put $m:=p-1$, $P:=P_C^{(2)}$ and form the matrix
\[
 V_{x,y}:=\frac1m P(x,h)\overline{P(x+2u,h+u)P(x-v,h+v)}
                 P(x+2u-v,h+u+v),\qquad h:=x+y.
\]
Its norm is $O(1)$ by Lemma~\ref{lem:quad_mellin}.
If $u,v\ne0$ we claim $\|V\|\ll p^{-1/2}$.
Replacing all four factors by the main terms of that lemma changes each entry by $O(p^{-1/2}/m)$ except at at most four entries where the change is $O(1/m)$.
Indeed at each shift the pair of arguments vanishes for a unique $(x,y)$.
The Hilbert--Schmidt norm of the change is $O(p^{-1/2})$.
The factors involving $C$ cancel, and those involving $g(-x)$ or $g(x-h)$ and their shifts give two diagonal multipliers of norm at most one.
The remaining matrix is
\[
 \frac1m k(x+y)\overline{k(x+y+u)k(x+y+v)}k(x+y+u+v).
\]
After reflection in $y$ it acts by convolution.
Its operator norm is the largest absolute normalized Fourier coefficient of the kernel, bounded by Lemma~\ref{lem:quad_difference}.
This proves the claim.

The remaining average at fixed $u,v$ is a bilinear form with matrix $\bigotimes_{p\mid b} V_p$ divided by $|G|$.
Each exceptional event $u_p=0$ or $v_p=0$ has probability $O(1/p)$.
Hence for an absolute constant $K$,
\[
\begin{aligned}
 |I|^4
 &\le3^{\omega(b)}
 (\|g_1\|_2\|g_2\|_2\|f_1\|_\infty\|f_2\|_\infty)^4
 \E_{u,v}[\prod_{p\mid b}\|V_p\|]\\
 &\le(3K)^{\omega(b)}b^{-1/2}
 (\|g_1\|_2\|g_2\|_2\|f_1\|_\infty\|f_2\|_\infty)^4,
\end{aligned}
\]
where the first step follows from the two applications of Cauchy--Schwarz and the operator norm bound for the bilinear form, and the second follows from independence and the local norm estimates.
Taking fourth roots and multiplying by $|G|^2/b\le b$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:quadratic}
In Definition~\ref{def:quad_data}, suppose $R^{7/8}Z\le Q^2$ and $R^{7/8}M\le Q$.
Then
\[
 \sum_{r,q}|T^{(2)}_{r,q}|^2\ll_\circ RQ^2Z.
\]
\end{lemma}
\begin{proof}
By character orthogonality at a prime and the Chinese remainder theorem we have, for squarefree $b>1$,
\[
 K^{(2)}_b(y)=\frac{1}{\sqrt b\,\varphi(b)}
 \sum_{\chi\bmod b}^{*}\tau_b(\chi)^2\overline{\chi(y)}.
\]
Indeed the principal character at $p$ contributes $1/(\sqrt p(p-1))$ before subtraction, and the local factors in $\tau_b(\chi)$ are $\chi_p(b/p)\tau_p(\chi_p)$ for the components $\chi_p$.
Thus $K^{(2)}_p$ has mean zero on units and sum of squares of absolute values $p(p-2)/(p-1)$ by Lemma~\ref{lem:quad_tools}.
Lemma~\ref{lem:kloosterman_tool} gives $|K^{(2)}_p|\le3$.

The reduction of Lemma~\ref{lem:determinant} applies with Definition~\ref{def:quad_data}.
Indeed for $(h,m)=1$ the factor modulo $q$ is $K^{(2)}_q(a_{rq}h/(r^2m))$.
Its squared norm on primitive classes $[h:m]$ is at most $q$ by the local second moments.
Cauchy--Schwarz over the classes gives the bound by $D_r$ since equality of classes is $q\mid D$ and the sum over such pairs is nonnegative for every $q$ coprime to $r$.
The diagonal $D=0$ costs $\ll_\circ Q^2 Z$ as the pairs then coincide.
For $D\ne0$ use the change of variables in Lemma~\ref{lem:determinant}.
It suffices to prove the bound $\ll_\circ Q^2 Z'$ for fixed $g,l$ since $Z'=Z/(gl)$.

Write $z:=uv'/(u'v)$ and $y:=v'v^2u'$.
For $p\mid r$ set $e:=\operatorname{ord}_p(j)$ and $C_p:=a_r g/(l(r/p)^2)\bmod p$.
Expand the two local factors, the second conjugated, with $p^e\Vert D'$ in characters $x(z)h_0(y)$ modulo $p^{e+1}$ and $p$ respectively.
For $p^e\Vert j$ with $p\nmid r$ and $e>0$ take the uniform average of $x(z)$ modulo $p^e$ to impose $p^e\mid D'$.
With $h_0=0$ outside $r$, the four characters on $u,u',v,v'$ are
\[
 x,\qquad -x+h_0,\qquad -x+2h_0,\qquad x+h_0.
\]
Use the convention on nonunits in Definition~\ref{def:det_characters}.

At $p\mid r$, $p\nmid j$, the local function vanishes at $z=1$ and otherwise equals
\[
 K^{(2)}_p(zt_p)\overline{K^{(2)}_p(t_p)},\qquad
 t_p:=C_pj^2/(y(z-1)^2),
\]
since $D'=u'v(z-1)$ and $q=D'/j$.
The coefficients are $B^{(2)}_{C_pj^2}(x,h_0)$ of Definition~\ref{def:quad_local}.
For $p\mid r$ and $e>0$ the function is supported on $z=1+p^e b\bmod p^{e+1}$ with $b$ a unit modulo $p$.
There it equals
\[
 |K^{(2)}_p(C_p(j/p^e)^2/(yb^2))|^2.
\]
The density of this support is $p^{-e}$, so the coefficient square sum is $O(p^{-e})$.
The absolute sum is $O(p)$ by Cauchy--Schwarz over at most $p^{e+2}$ coefficients.
For fixed $h_0$ the coefficients agree on extensions of a fixed restriction of $x$ to the kernel of reduction modulo $p^e$.
When $x=0$ the substitution $y\mapsto y/b^2$ in the coefficient sum shows that $2h_0=0$ is necessary.
Each of these at most two coefficients is $O(p^{-e})$.

For both characters on $u,u'$ principal we must have $x=h_0=0$ at every prime.
Put $A_p:=p(p-2)/(p-1)^2$.
At $p\mid r$ the local coefficient is $A_p/p^e$ if $e>0$ by the support density and the mean square.
It is $-A_p/(p-1)$ if $e=0$, since at fixed $t_p$ the sum over all $z$ is zero before deleting $z=1$.
Put $n:=uu'vv'$ and assume $(n,r)=1$.
The coefficient including the unit conditions at $j$ and multiplied by $|j|$ is
\[
 \ind_{(j,n)=1}
 \prod_{p\mid r}A_p
 \prod_{p\mid j,\ p\nmid r}(1-1/p)^{-1}
 \frac{\sum_{d\mid(r,j)}d\mu(r/d)}{\varphi(r)} .
\]
Its partial sums in $j$ of either sign are $\ll_\circ1$.
Indeed expand the first indicator by M\"obius inversion and the second product as
$\sum_{b\mid j,\ (b,r)=1}\mu^2(b)/\varphi(b)$.
These two expansions have total absolute coefficient sum $\ll_\circ1$ by the divisor bound and $b/\varphi(b)\le\tau(b)$.
They restrict $j$ to multiples of an integer coprime to $r$.
After imposing $d\mid j$ the interval length terms cancel since $\sum_{d\mid r}\mu(r/d)=0$ for $r>1$.
The rounding errors cost at most $\sum_{d\mid r}d/\varphi(r)\ll_\circ1$.
As in the proof of Lemma~\ref{lem:cubic}, on $J\le|j|<2J$ the remaining weight $QW_2(D'/(jQ))/|j|$ has supremum and total variation $O(Q/J)$ and requires $|D'|\ll JQ$.
At fixed $u,v,v'$ there are $O(JQ/M')$ choices of $u'$ since $M'\ll Q$.
Partial summation therefore costs $\ll_\circ Q^2 Z'$.

For the other terms separate $W_2(D'/(jQ))$ by Lemma~\ref{lem:det_tools} at fixed $j$.
Keep $|\zeta|\le X^\epsilon$ with any fixed $\epsilon>0$.
Suppose exactly one character on $u,u'$ is principal.
We may take this to be $u$ since interchanging the pairs and negating $j$ conjugates the product and changes $(z,y)$ to $(1/z,zy)$.
Thus $x=0$ everywhere, and the other three characters are $h_0,2h_0,h_0$ with $h_0$ nonprincipal modulo $r$.
Write $B_j(h_0)$ for the product of the coefficients with $x=0$.
We have
\[
 \sum_{h_0\bmod r}|B_j(h_0)|
 \ll_\circ \frac{(r,j)^{1/2}}{\sqrt R\,|j|}.
\]
Indeed Lemma~\ref{lem:quad_mellin} gives $O(p^{-1/2})$ for $p\mid r$, $p\nmid j$.
The two possible coefficients at each $p\mid(r,j)$ cost $O(p^{-e})$ and the remaining $p^e\Vert j$ contribute $1/\varphi(p^e)$.
For $0\le\delta\le1$ and $J\ge1$ we have
\[
 \sum_{1\le j\le J}(r,j)^\delta\le J\sum_{a\mid r}a^{\delta-1}\ll_\circ J ,
\]
where the first step follows by counting multiples of $a$ and the second follows from the divisor bound.
Thus the sum of the absolute coefficients over all allowed $j$ is $\ll_\circ R^{-1/2}$ by dyadic summation.

Fix $v,v'$ and retain the coprimalities in the two smooth sums.
For $|\xi|>X^\epsilon$ both sums are $\ll_\circ\sqrt{H'}$ by Lemma~\ref{lem:quad_weights}.
Otherwise the sum over $u$ is $\ll_\circ H'$ and that over $u'$ is $\ll_\circ R X^{4\epsilon}$ by the same lemma, since its conductor divides $r$ and $|\zeta-\xi|\le2X^\epsilon$.
The total cost is
\[
 \ll_\circ Q R^{-1/2} H'(M')^2(1+R X^{4\epsilon})
 \ll_\circ X^{4\epsilon} Q^2 Z',
\]
where the first step follows by summing the absolute coefficients and the second follows from $R^{7/8}M\le Q$.
We may take $\epsilon$ arbitrarily small.

When both characters on $u,u'$ are nonprincipal impose $(u,v)=(u',v')=1$ by M\"obius inversion with divisors $d,d'$ respectively.
Both divisors are coprime to $gljr$ by the separate unit conditions.
Put $r_1:=(r,j)$ and $r_2:=r/r_1$.
At each $p\mid r_1$ fix $h_0$ and the restriction of $x$ to the kernel modulo $p^e$.
Choosing one extension identifies the others with all twists by characters modulo $p^e$, with equal coefficients.
Together with the primes of $j$ outside $r$ this gives a uniform average over characters $\psi$ modulo $|j|$.
The sum of the absolute weights of the fixed choices costs $\ll_\circ r_1$ by the local absolute sums.

At each $\psi$ apply Lemma~\ref{lem:quad_cs} at $b:=r_2$ to the four separated sums after division by $d,d'$.
Indeed their dependence on the two characters modulo $r_2$ is through the four forms in that lemma.
The factors from division can be kept in the functions as unit phases.
Set each smooth sum equal to zero when its full character is principal.
The two supremum norms are then $\ll_\circ\sqrt{H'/d}$ and $\ll_\circ\sqrt{H'/d'}$ by Lemma~\ref{lem:quad_weights}.
The two remaining variables carry the opposite twists $-\psi,\psi$.
At scales $M_1:=M'/d$, $M_2:=M'/d'$ the joint mean squares over $\psi$ and characters modulo $r_2$ are $\ll_\circ M_i(1+M_i/(r_2|j|))$ by orthogonality.
Indeed $(r_2,j)=1$ and the other factors of absolute value at most one do not affect the bound by counting congruent pairs.

The cost for fixed $j,d,d'$ after integration is
\[
\begin{aligned}
 &\ll_\circ Q r_1 r_2^{7/8}\frac{H'}{\sqrt{dd'}}
      \sqrt{M_1M_2}(1+M'/|j|)\\
 &=Q r^{7/8}(r,j)^{1/8}\frac{Z'}{dd'}(1+M'/|j|),
\end{aligned}
\]
where the first step follows by Cauchy--Schwarz in $\psi$ with the preceding norm bounds and the second follows by substitution.
Summing gives
\[
 \ll_\circ Q R^{7/8} Z'(Z'/Q+M')\ll_\circ Q^2 Z',
\]
where the first step follows by harmonic summation and the divisor estimate above with $\delta:=1/8$ and $0<|j|\ll Z'/Q$, and the second follows from the scale hypotheses.

Sum over $g,l$ and then $r$ to get the bound for coprime pairs.
For $(h,m)=d$ the terms with $(d,rq)>1$ vanish.
Divide by $d$ and allocate it to the two smooth factors as in Lemma~\ref{lem:quad_weights}.
This gives $\ll_\circ1$ sums with scales $H/d,M/d$ satisfying the same hypotheses up to constants.
A nonempty reduced scale below one is bounded below by a positive constant and can be taken at one by adjusting the fixed support.
The restriction $(d,rq)=1$ can be dropped after squaring each sum.
The Euclidean norm for this $d$ is $\ll_\circ\sqrt R Q\sqrt Z/d$, so the triangle inequality and harmonic summation prove the result.
\end{proof}

\begin{lemma}\label{lem:two}
Let $0.5315\le t\le0.542$.
Take the convolution of a coefficient at scale $M:=X^w$ and two smooth factors at scales $N_1,N_2$ with the bounds of \cite[Definition~2.2]{sy26}.
Suppose the convolution is supported in $[X/2,3X]$ and
\[
 MN_1N_2\asymp X,\qquad N_i\le X^{0.49},\qquad
 0\le w\le 2-3t+(2t-1)/16-0.000005.
\]
Then it belongs to $\mathcal E_C(t-0.0000002)$ for every fixed $C$.
\end{lemma}
\begin{proof}
Fix a coherent choice of units on the family $\mathcal D(t)$ of Lemma~\ref{lem:enlarge}.
Write the convolution as $\alpha*W_1(\cdot/N_1)*W_2(\cdot/N_2)$.
In the character expansion of the discrepancy the principal character cancels.
For each other character write the modulus as $df$ with $f>1$ the conductor.
Thus $(d,f)=1$ and the inducing primitive character modulo $f$ is restricted to arguments coprime to $d$.
Put $\alpha_d(n):=\alpha_n\ind_{(n,d)=1}$.

For $f\le X^{0.4998}$ use a dyadic block $F\le f<2F$ at fixed $d$.
The two smooth sums have product $\ll_\circ\sqrt{X/M}$ by Lemma~\ref{lem:quad_weights}.
The total weight $1/\varphi(f)$ over the primitive characters and these $f$ is $O(F)$.
The cost for this block is
\[
 \ll_\circ\frac{\sqrt{X/M}}{\varphi(d)}\sqrt{F}\,
 \sqrt{(F^2+M)M/F}
 \ll_\circ \frac{X^{0.9998}}{\varphi(d)},
\]
where the first step follows by Cauchy--Schwarz with Lemma~\ref{lem:quad_tools} on $\alpha_d$ and the second follows from $M\le X^{0.410}$ and $F\le X^{0.4998}$.

For $f>X^{0.4998}$ write $\theta:=\log_X(df)$, $\nu:=\log_X f$, $U:=\theta-\nu$ and $\eta:=10^{-9}$.
Put
\[
 y_0:=2\theta-1-16U/23+0.000002 .
\]
There is a divisor of $df$ of exponent within $2\eta$ of $y_0$.
Indeed $0.04<y_0<0.085$ and $\theta-y_0>0.45$.
Put the primes of lengths at least $0.057$ in the part of length $\theta-y_0$ since they have total length at most $0.3738$.
Place the remaining primes in decreasing order as in Lemma~\ref{lem:three}.
At a failure of length $\eta<y<0.057$ the assigned total including this prime, plus $y$, would exceed $\theta$.
By Definition~\ref{def:lists} it is at most
$\max(t-0.0000002,0.52497,0.49999+y)-2y<\theta$.
Any later failure leaves at most $2\eta$ unused.

Choose one such divisor for each $df$ and $f$.
Take $r$ to be its greatest common divisor with $f$, $q:=f/r$ and $\lambda:=\log_X r$.
Then
\[
 2\nu-1+0.0000019< y_0-U-2\eta\le\lambda\le y_0+2\eta,
\]
where the first step follows by substitution and $U\ge0$, the second follows since at most the factor $d$ is lost, and the third follows from the choice of divisor.
Also $\lambda>0.009$ since $y_0-U=(7\theta+39\nu)/23-1+0.000002$.

Fix $d$ and dyadic ranges of scales $F,R,Q$ for $f,r,q$.
Remove coprimality to $d$ in each smooth sum by M\"obius inversion with $l_i\mid d$ and put $L:=l_1l_2$.
For $\chi$ primitive modulo $f$, Lemma~\ref{lem:quad_tools} gives
\[
 \sum_{l_i\mid n} W_i(n/N_i)\chi(n)
 =\frac{\chi(l_i)N_i\tau_f(\chi)}{l_i f}
 \sum_{h_i\ne0}\overline{\chi(h_i)}\,\widehat W_i(h_i N_i/(l_i f)).
\]
Use smooth dyadic ranges for $|h_i|$ with scales
\[
 1\le H_i\ll X^{5\cdot10^{-7}} l_i F/N_i .
\]
The omitted tails have arbitrary power saving by rapid decay, since $F/N_i\gg X^{0.0098}$.
To remove the dependence of the weights on $f$, write the product of the two Fourier weights as $G(f/F)$.
Use
\[
 G(f/F)=G(1)+\int_1^2\ind_{s\le f/F}G'(s)\,\d s .
\]
Differentiation replaces one Fourier weight by a bounded scalar times its argument times its derivative.
On the dyadic intervals all fixed derivatives in $|h_i|/H_i$ of the resulting weights are $\ll_\circ1$ by the Schwartz bounds, uniformly in $s$.
Only a restriction on the moduli remains.

For fixed signs put $\sigma:=\operatorname{sgn}(h_1h_2)$ and let $a_f$ be the coherent unit modulo $f$.
At a coefficient argument $n$ the character factor is
$\chi(Ln)\overline{\chi(\sigma a_f|h_1h_2|)}$.
Summing against $\tau_f(\chi)^2/\varphi(f)$ over the primitive characters gives
\[
 \sqrt f\,K^{(2)}_f(\sigma a_f|h_1h_2|/(Ln))
\]
by the expansion in the proof of Lemma~\ref{lem:quadratic}.
The unit $a_{rq}:=\sigma a_f/L$ is fixed modulo $r$ for each $r$ by coherence and $(d,f)=1$.
For omitted pairs use the same local choices at primes outside $d$ and the unit one at primes dividing $d$.
After the separation just given the weights and $\alpha_d$ are independent of $r,q$.

For each separated sum let $E_d$ denote its contribution.
We have
\[
 \begin{aligned}
 |E_d|&\ll \frac{N_1N_2\sqrt F}{\varphi(d)L F^2}
 \sum_{r,q}|T^{(2)}_{r,q}|,\\
 Z&\ll X^{10^{-6}}F^2 L M^2/X,
 \end{aligned}
\]
where the first bound follows by taking absolute values after combining the two Poisson factors with the primitive character sum and dropping the restrictions on the pairs, and the second follows from the frequency cutoffs and $MN_1N_2\asymp X$.
The scale hypotheses of Lemma~\ref{lem:quadratic} hold since
\[
\begin{aligned}
 \log_X(R^{7/8}Z/Q^2)
 &\le (23/8)\lambda+\log_X L+2w-1+10^{-6}+o(1)\\
 &\le (23/8)(2t-1)+2w-1+0.000006756+o(1)\\
 &< -0.000003,\\
 \log_X(R^{7/8}M/Q)
 &=(15/8)\lambda+w-\nu+o(1)\\
 &\le (11/4)t-15/8+w-7U/23+0.000003754+o(1)\\
 &< -0.0039,
\end{aligned}
\]
where the first step in each calculation follows from the scale relations $RQ\asymp F$, $R\asymp r$ and the bound on $Z$ when needed, the second follows from $\lambda\le y_0+2\eta$, $\nu=\theta-U$, $L\le d^2$ and $\theta\le t$, and the third follows from the upper bound on $w$ and $t\ge0.5315$.

Consequently
\[
\begin{aligned}
 (\varphi(d)|E_d|/X)^2
 &\ll \frac{F}{M^2L^2F^3}\sum_{r,q}|T^{(2)}_{r,q}|^2\\
 &\ll_\circ \frac{FRQ^2Z}{M^2L^2F^3}\\
 &\ll_\circ X^{10^{-6}}\frac{F^2}{XRL}\\
 &\ll_\circ X^{-0.0000009},
\end{aligned}
\]
where the first step follows by Cauchy--Schwarz over $O(F)$ pairs with $MN_1N_2\asymp X$, the second follows from Lemma~\ref{lem:quadratic}, the third follows from the bound on $Z$ with $RQ\asymp F$, and the fourth follows from $\lambda>2\nu-1+0.0000019$ and $L\ge1$.

The bound is uniform in the integral over $s$ and there are $\ll_\circ1$ divisor and scale choices at each $d$.
Summing over $d$ costs $\sum_{d\le X}1/\varphi(d)\ll_\circ1$ by Lemma~\ref{lem:divisor_moments}.
This also sums the small conductors.
For a modulus $b$ with nonempty lists the independent uniform choices in the proof of Lemma~\ref{lem:late_bilinear} attain a maximizing class with probability at least $\tau(b)^{-\log_2 C}$.
The fixed power saving absorbs the reciprocal probability and the divisor weights by the divisor bound.
The convolution is $\ll_\circ1$ pointwise, so Lemma~\ref{lem:enlarge} proves the assertion.
\end{proof}

\section{Tools from previous work}\label{sec:previous_work}

\subsection{Admissible tuples and Selberg sums}

Sutherland~\cite{s13} gives a $1959$-tuple of diameter $16584$ that is admissible in the sense of Definition~\ref{def:admissible}.

\begin{lemma}[Polymath~{\cite[Theorem~20(i)]{p14}}]\label{lem:selberg_mass}
In Definitions~\ref{def:progression} and~\ref{def:pairing}, if $r=k$ and $\sum_j(s_j+t_j)<1$, then
\[
 \sum_{n\in\mathcal N_X}\prod_{j=1}^k
 \Lambda_{F_j,X}(n+a_j)\Lambda_{G_j,X}(n+a_j)
 =D_X(c_k+o(1)).
\]
\end{lemma}

\begin{lemma}[Polymath~{\cite[Lemma~30]{p14}}]\label{lem:selberg_totient}
For the functions in Definition~\ref{def:pairing}, the sum of Definition~\ref{def:coprime_sum} satisfies
\[
 \sum_{d,e\in\mathbb N^r}^{*}
 \prod_{j=1}^r\frac{a_{F_j,X}(d_j)a_{G_j,X}(e_j)}{\varphi(l_j)}
 =\xi_X^{-r}(c_r+o(1)).
\]
\end{lemma}

\subsection{Distribution in arithmetic progressions}

\begin{lemma}[Alp\"oge~\cite{alp26}, Slijep\v{c}evi\'c~{\cite[Theorem~1.1]{sli26}}, Sutherland~{\cite[Item~3]{s26}}]\label{lem:dirichlet}
For every Dirichlet character $\chi$ modulo an integer $q\ge1$, we have $L(s,\chi)\ne0$ for $\Re s>1/2$, except at the pole $s=1$ when $\chi$ is principal.
\end{lemma}

The nonvanishing used in \cite[Lemmas~4.3 and~4.9]{sy26} is given by Lemma~\ref{lem:dirichlet}.
We use $\mathcal E_C(d)$ from Definition~\ref{def:distribution} and the notation for intervals and mass from Definition~\ref{def:levels}.

\begin{lemma}[Song and Yue~{\cite[Lemma~4.114]{sy26}}]\label{lem:one_group}
For $0.52497\le d\le0.5704$, take a convolution of a coefficient at scale $M$ and a smooth factor at scale $N$ as in \cite[Definitions~2.2 and~4.6]{sy26}, supported in $[X/2,3X]$ with $MN\asymp X$.
If $\log_X N\ge2d-0.74997$, the convolution belongs to $\mathcal E_C(d)$ for any fixed $C$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemmas~4.36, 4.153--4.154 and~4.176]{sy26}}]\label{lem:convolutions}
For $0.525\le t\le0.54$ take the two groups of \cite[Lemma~4.65]{sy26} with their coefficient, support and Siegel--Walfisz conditions.
If the smaller scale exponent is between $0.30+4(t-0.5)+0.000030$ and $1/2$, their convolution belongs to $\mathcal E_C(t-0.000002)$ for any fixed $C$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemma~3.642]{sy26b}}]\label{lem:middle_three}
For a coefficient of exponent $0\le w\le0.139481$ and three smooth factors of scales $N_1,N_2,N_3$ as in \cite[Definition~3.636]{sy26b}, assume $N_iN_l\ge X^{1-0.42632-o(1)}$ for all distinct $i,l$.
Their convolution belongs to $\mathcal E_C(0.531570)$ for every fixed $C$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemmas~4.69--4.73 and proof of Lemma~4.157]{sy26}}]\label{lem:five_tool}
At the cutoff $0.40004\le a\le0.42604$, use the signed combination of the three counts of \cite[Definitions~4.67--4.68]{sy26}, with roughness exponent $1-2a-0.00002$.
This function is the prime indicator minus $24$ times the five-prime indicator of Definition~\ref{def:five} with cutoff $a$.
Its mass $\nu$ satisfies $1-\nu\le (5a-2)^4/(720(1-2a)(a/2)^4)$.
The rough factor expansion in \cite[Lemmas~4.72--4.73]{sy26} reduces the distribution estimate to the one-group, two-group and three-factor estimates there.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[proof of Lemma~3.890, Lemmas~4.177--4.179 and Theorem~4.180]{sy26}}]\label{lem:expansion}
For the short tests of \cite[Definitions~4.170--4.175]{sy26}, one can remove the exclusion of balanced subsets modulo the shifted discrepancy estimate.
With the primes of a marked set fixed, the expansion of the remaining rough factor consists of parts of exponent at most $\sigma+o(1)$ and one smooth factor.
Here $\sigma$ is the roughness parameter in \cite[Definition~4.170]{sy26}.
The coefficient and grouping conditions for Lemmas~\ref{lem:one_group} and~\ref{lem:convolutions} hold at the crossings in \cite[proof of Theorem~4.180]{sy26}.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[proof of Lemma~4.71 and Definitions~4.115--4.116]{sy26}}]\label{lem:mass_law}
Fix $r\ge2$.
For squarefree $m\in I_h^*$ with exactly $r$ prime factors in increasing order, put $u_i:=\log_m p_i$.
Let $G$ be bounded and piecewise constant on a finite polyhedral partition of the ordered simplex with $u_1$ bounded away from zero, and zero elsewhere.
Then $G(u)$ has mass
\[
 \int_{0<u_1<\cdots<u_r,\ \sum_i u_i=1}
 \frac{G(u)}{u_1\cdots u_r}\,\d u_1\cdots\d u_{r-1},
\]
where the sequence is zero outside the specified integers.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemma~2.32]{sy26}}]\label{lem:divisor_moments}
For each fixed $D>0$, $\sum_{m\le X}\tau(m)^D\ll_D X(\log X)^{O_D(1)}$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemma~3.845]{sy26}}]\label{lem:bilinear_tool}
Fix $c_0>0$.
Let $\alpha,\beta$ be divisor-bounded coefficients at scales $M,N$ with $MN\asymp X$, $X^{c_0}\le N\le X^{1/2}$ and $\beta$ having the Siegel--Walfisz property of \cite[Definition~2.3]{sy26}.
For each squarefree modulus in a family $\mathcal D$ choose one splitting $rq$, with $r\asymp R$, $q\asymp Q$ and
\[
 R\le NX^{-c_0},\qquad Q\le N,\qquad RQ^2\le X^{1-c_0},\qquad RQ\ge X^{1/2+c_0}.
\]
Choose one divisor of $r$ of size $D$ for each $r$ and one divisor of $q$ of size $V$ for each $q$, up to constant factors.
Put $H:=RQ^2/M$, $K:=MHV^2/D$ and $J:=1+HV^2D/N$.
If
\[
 \max\{H/V^2,DH^2/N,JK^{1/2}H^2/N,JK^{3/2}H^2/(ND)\}\le X^{-c_0},
\]
then for every fixed $A>0$ and every coherent class $a$ we have
\[
 \sum_{b_0\in\mathcal D}|\Delta_{b_0}(\alpha*\beta,a)|\ll_A X(\log X)^{-A}.
\]
Here a coherent class uses one fixed unit at each prime.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Definition~2.3 and proof of Lemma~3.890]{sy26}}]\label{lem:prime_interval}
Fix $c_0>0$.
For $X^{c_0}\le N\le X$ and any interval $J\subseteq[N,2N]$, the coefficient $\ind_{\mathbb P\cap J}$ at scale $N$ has the Siegel--Walfisz property of Lemma~\ref{lem:bilinear_tool}, uniformly in $J$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Theorem~4.7]{sy26}}]\label{lem:smooth_divisor}
Fix $0<\eta_0<10^{-3}$ and take the convolution of Lemma~\ref{lem:one_group} at scales $M,N$.
Consider the squarefree moduli $q$ with $\theta:=\log_X q\in[0.52,0.592]$ for which there is a divisor $r$ satisfying
\[
 2\theta-1+2\eta_0\le\log_X r\le2\theta-1+3\eta_0,\qquad
 \log_X N\ge2\theta-3/4+5\eta_0.
\]
The sum in Definition~\ref{def:distribution} over these moduli is $O(X^{1-\eta_0/2})$ for each fixed $C,D$.
\end{lemma}

\subsection{Character sums and determinant estimates}

\begin{lemma}[Young~{\cite[Theorem~1.3]{y24}}]\label{lem:rationals}
Let $A,B\ge1$, let $a,b$ range over coprime positive integers and let $c_{a,b}$ be supported on $ab\le B$.
For every $\epsilon>0$ we have
\[
 \sum_{f\le A}\sum_{\chi\bmod f}^{*}
 |\sum_{a,b}c_{a,b}\chi(a)\overline{\chi(b)}|^2
 \ll_\epsilon (A^2+B)^{1+\epsilon}\sum_{a,b}|c_{a,b}|^2 ,
\]
where the star denotes primitive characters.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[proofs of Lemmas~4.12, 4.104 and~4.107]{sy26}}]\label{lem:quad_tools}
Use the scale convention of Definition~\ref{def:cubic_data}.
For $|a_n|\ll_\circ1$ supported on $n\asymp M$ and $F\ge1$ we have
\[
 \sum_{F\le f<2F}\frac1{\varphi(f)}
 \sum_{\chi\bmod f}^{*}|\sum_n a_n\chi(n)|^2
 \ll_\circ (F^2+M)M/F ,
\]
where the star denotes primitive characters.
For a primitive character $\chi$ of conductor $f>1$ put
$\tau_f(\chi):=\sum_{a\bmod f}\chi(a)\exp(2\pi i a/f)$, so $|\tau_f(\chi)|=\sqrt f$.
For $Y>0$ and $W$ smooth of compact support in $(0,\infty)$, put
$\widehat W(s):=\int_{\mathbb R}W(y)\exp(-2\pi i s y)\,\d y$.
Then
\[
 \sum_{n\ge1} W(n/Y)\chi(n)
 =\frac{Y\tau_f(\chi)}{f}\sum_{h\ne0}\overline{\chi(h)}\,\widehat W(hY/f).
\]
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemmas~4.78, 4.81, 4.83 and~4.85]{sy26}}]\label{lem:determinant}
For $T_{r,q}$ in Definition~\ref{def:cubic_data} restricted to $(h,m)=1$, the sum of squares over $q$ at fixed $r$ is bounded by $D_r$.
The terms with $D=0$ are $\ll_\circ Q^2Z$.
For nonvanishing terms with $D\ne0$ the substitution of Definition~\ref{def:determinant} is bijective with
\[
 q=D'/j>0,\quad j\mid D',\quad 0<|j|\ll Z'/Q,\quad (qgl,r)=(g,l)=1,
\]
and $(u,v)=(u,ljr)=(v,gjr)=1$ with the same conditions on $u',v'$.
For fixed $(h,m)=d$, division gives $\ll_\circ 1$ sums of the coprime type with $M$ replaced by $M/d$ and $H$ by $H/d$, up to constant factors.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemmas~4.87--4.88, 4.90 and~4.93--4.94]{sy26}}]\label{lem:det_tools}
With Definitions~\ref{def:cubic_data}--\ref{def:det_characters} the following hold.
\begin{itemize}
\item For $p\mid r$, $p\nmid j$, the coefficient of $x(z)h_0(y)$ is $B_{C_p}(x,h_0)$ with
$C_p:=a_r g j^3/(l(r/p)^3)\bmod p$.
The absolute coefficient sum for $x=0$ is $O(\sqrt p)$.
\item For $p\mid r$, $p^e\Vert j$ with $e\ge1$, the absolute coefficient sum is $O(p)$ and the sum restricted to $x=0$ is $O(p^{-e})$.
At fixed $h_0$ and fixed restriction of $x$ to the kernel of reduction modulo $p^e$, the coefficients are constant on the extensions.
\item With $u,u',v,v',g,l,r$ fixed, the part of this character expansion principal on both $u,u'$, including the characters on $v,v'$ and multiplied by $|j|$, has partial sums $\ll_\circ1$ in $j$ of either sign.
\item Put $W_2(s):=sW(s)$. On the indicated scales $W_2(D'/(jQ))$ is a superposition of products of imaginary powers on $u,v'$ with frequency $\xi$ and on $u',v$ with frequency $\zeta-\xi$.
The absolute integral of the coefficients is $\ll_\circ1$ and one can truncate at polynomial frequencies with $|\zeta|\le X^\epsilon$ for every fixed $\epsilon>0$, up to arbitrary power saving.
\item For polynomially bounded positive integers $c,d$, a polynomially bounded frequency $\xi$ and a character $\chi$ of polynomially bounded modulus, the sum of $w(cu)\chi(u)u^{i\xi}$ over $(u,d)=1$ is $\ll_\circ\sqrt{H/c}$ for nonprincipal $\chi$ and also for principal $\chi$ if $|\xi|>X^\epsilon$.
For conductor $f>1$ it is also $\ll_\circ f^3(1+|\xi|)^3$.
\end{itemize}
\end{lemma}

\subsection{Kloosterman sheaves and Mellin transforms}

We use the characters and Kloosterman sums of Definitions~\ref{def:cubic_local} and~\ref{def:kl} and the Mellin transform of Definition~\ref{def:mellin}.

\begin{lemma}[Katz~{\cite[Sections~1.3, 7.4 and~11.0.2 and Theorems~4.1.1 and~11.1]{k88}}]\label{lem:kloosterman_tool}
On the units $(-1)^{n-1}\mathrm{Kl}_n$ is the trace of a geometrically irreducible sheaf $\mathcal K_n$ lisse of rank $n$ and pure of weight zero on $\mathbb G_m$, over all finite extensions.
It has a single unipotent block at zero and all breaks at infinity equal to $1/n$.
For $p$ odd and $n=2,3$ its geometric monodromy group is $\mathrm{SL}_n$.
A tame pullback of ramification index $e$ multiplies breaks by $e$.
The tensor product of representations of single distinct breaks has the larger break.
\end{lemma}

\begin{lemma}[Deligne~{\cite[Arcata and Rapport sur la formule des traces, Sections~1--3]{d77}, \cite[Theorem~3.3.1]{d80}}, Milne~{\cite[Theorem~24.1]{mi13}} and Beilinson, Bernstein and Deligne~{\cite[Sections~2.2, 4.1 and~5.1--5.3]{bbd82}}]\label{lem:perverse}
For a separated morphism $\pi$ of finite type over a finite field, the stalks of $R\pi_!$ are given by compactly supported cohomology of the geometric fibers.
The alternating Frobenius trace on compactly supported cohomology is the sum of stalk traces over rational points, over every finite extension.
On a smooth connected nonproper geometric curve a lisse sheaf has $H_c^0=0$.
On a smooth connected geometric variety of dimension $n$, a lisse sheaf $F$ has $H_c^{2n}(F)(n)$ dual to the invariants of $F^\vee$.

The functor $R\pi_!$ preserves the upper bound on weights of mixed complexes.
For $\pi$ affine it takes perverse sheaves to complexes in nonnegative perverse degrees.
On a smooth variety of pure dimension $n$, a lisse sheaf shifted by $n$ is perverse.
On a curve a constructible sheaf shifted by one is in nonpositive perverse degrees.
A mixed perverse sheaf of weights at most zero has a finite filtration with simple pure perverse quotients of weights at most zero.
Pure perverse sheaves are geometrically semisimple. On a smooth curve their geometric simple summands are punctual or shifted middle extensions.
\end{lemma}

\begin{lemma}[Katz~{\cite[Section~2]{k07}}]\label{lem:hyp}
For $0\ne h\in G_p$ the two lists $(0,0,0)$ and $(-h,-h,-h)$ give a geometrically irreducible hypergeometric middle extension sheaf $\mathcal H_h$ on $\mathbb G_m$ over $\mathbb F_p$, lisse of rank three and pure of weight five off $1$, with trace at $z\ne1$ equal to
\[
 -\sum_{a_1a_2a_3=z b_1b_2b_3}
 e_p(\sum_i a_i-\sum_i b_i)h(b_1b_2b_3),
\]
where all six variables are nonzero.
It is tame at $0,1,\infty$. At zero and infinity it has a single Jordan block of size three with characters $0,-h$, respectively.
At $1$ it has a pseudoreflection of determinant $-3h$ in the local coordinate $z-1$.
\end{lemma}

\begin{lemma}[Katz~{\cite[Chapters~2--5, Theorem~6.1 and Corollary~8.3]{k12}}]\label{lem:mellin_group}
For a direct sum $N$ of geometrically irreducible objects of Definition~\ref{def:mellin} pure of weight zero, use the arithmetic and geometric Tannakian groups of $N$.
They are reductive, and the geometric group is normal in the arithmetic group.
The representation of an object $M$ in the category generated by $N$ has dimension $d(M)$.
The object $M$ is geometrically irreducible exactly when this representation restricts irreducibly to the geometric group.
The objects in this category are pure of weight zero.
The dual is the pullback of the Verdier dual by inversion.
The groups project onto the corresponding groups of each summand.
For a geometrically irreducible summand the geometric identity component acts irreducibly if no multiplicative translate by $a\ne1$ over $\overline{\mathbb F}_p$ is isomorphic to it.
\end{lemma}

\begin{lemma}[Katz~{\cite[Lemmas~2.1 and~3.3, Corollaries~3.2 and~4.2, Chapter~5, proof of Theorem~7.2 and Theorem~16.1]{k12}}]\label{lem:mellin_trace}
For $N$ as in Lemma~\ref{lem:mellin_group}, the compactly supported cohomology of its ordinary twist by $\mathcal L_{-x}$ is concentrated in degree zero and has dimension $d(N)$.
Its Frobenius trace is $T_N(x)$ and it is pure of weight zero for good $x$.
Write $j_0:\mathbb G_m\hookrightarrow\mathbb A^1$ for the inclusion.
For $x\in G_p$ let $g_x$ be the Frobenius class in the arithmetic group for the Tannakian fiber functor
\[
 \omega_x(M):=H^0(\mathbb A^1_{\overline{\mathbb F}_p},j_{0!}(M\otimes\mathcal L_{-x})).
\]
For good $x$ the eigenvalues of $g_x$ on $\omega_x(M)$ have absolute value one and $T_M(x)=\tr[g_x\mid\omega_x(M)]$ for each $M$ in the generated category.
For every $x$ and each summand $F$ of $N$, a unipotent Jordan block of $F\otimes\mathcal L_{-x}$ of size $e$ at zero or infinity contributes one eigenvalue of $g_x$ on $\omega_x(F)$ of absolute value $p^{-e/2}$ or $p^{e/2}$, respectively.
All remaining eigenvalues on $\omega_x(F)$ have absolute value one.
For all $x$ we have $|T_M(x)|\le d(M)$.
If $M$ is geometrically irreducible and nonpunctual, $|t_M(z)|\le r(M)/\sqrt p$.
\end{lemma}

\begin{lemma}[Katz~{\cite[Chapter~2 and proof of Theorem~20.3]{k12}}]\label{lem:gen_rank}
For a middle extension $F$ on $\mathbb G_m$, $d(F[1])$ is the sum of the Swan conductors including those at zero and infinity, plus the drops in rank at points of $\mathbb G_m$.
For two objects $F[1],H[1]$ of Definition~\ref{def:mellin}, their middle convolution is the image of the convolution with compact supports in the ordinary convolution.
Both convolutions are perverse.
At generic $a$, the stalk in degree $-1$ of the convolution with compact supports is
\[
 H^1_c(\mathbb G_m,F\otimes [z\mapsto a/z]^*H)
\]
over the algebraic closure, with the other compact cohomology groups zero.
\end{lemma}

\begin{lemma}[Deligne~{\cite[Sections~1.2 and~3.3]{d80}}, Sawin, Forey, Fres\'an and Kowalski~{\cite[v4, Theorem~6.8, Propositions~6.19 and~7.5 and Section~7.3]{sffk23}}]\label{lem:finite_tools}
In Definition~\ref{def:finite_sums}, $F_k$ is the alternating trace of a mixed complex with integral weights over $k_0$.
On a dense open subset it is a virtual sum of traces of irreducible lisse sheaves pure of integral weights.
For $d=0$ it is a signed sum of powers $\lambda^{[k:k_0]}$ with the number of terms bounded in terms of the bounds on the data.
\end{lemma}

\subsection{Fourier transforms and ramification}

Let $k$ be a finite extension of $k_0$ of odd characteristic as in Definition~\ref{def:finite_sums}, and put $q:=|k|$.
Use a nontrivial additive character lifted by the trace and the normalizations of Definitions~\ref{def:kl} and~\ref{def:ft_tool} over $k$.

\begin{lemma}[Katz~{\cite[Sections~8.2.3--8.2.5, 8.4.1 and~8.5.5--8.5.6]{k88}}, Fouvry, Kowalski and Michel~{\cite[Sections~3.3--3.4 and Theorem~4.1]{fkm15}}, Sawin, Forey, Fres\'an and Kowalski~{\cite[v4, Corollary~7.4 and Theorem~7.13(1)]{sffk23}}]\label{lem:fourier_tools}
In Definition~\ref{def:ft_tool} the following hold.
\begin{itemize}
\item The sheaves are geometrically semisimple and the traces at every point are bounded in absolute value by the generic rank.
Over any finite field of cardinality $q$, the traces $f,g$ of two geometrically irreducible sheaves of bounded conductor which are not geometrically isomorphic satisfy
$|\E_x[f(x)\overline{g(x)}]|\ll q^{-1/2}$.
For each such $f$ we have $\E_x[|f(x)|^2]=1+O(q^{-1/2})$.
\item Let $F$ be geometrically irreducible and not geometrically isomorphic to any $\mathcal L_{\psi(tx)}$ over the algebraic closure.
Its Fourier transform is a geometrically irreducible middle extension of the same kind, with trace the Fourier transform of the trace, conductor bounded in terms of the original conductor and inverse given by the opposite sign.
\item At a geometric point $z$, this Fourier transform is lisse if and only if every break at infinity of $F\otimes\mathcal L_{\psi(zx)}$ is at least one.
\end{itemize}
\end{lemma}

\begin{lemma}[Katz~{\cite[Theorem~11.1]{k88}}, Fu and Wan~{\cite[v2, Theorem~1.1]{fw04}}]\label{lem:wild_kl}
The geometric monodromy group of $\mathcal K_4$ is $\mathrm{Sp}_4$.
The pullback of $\mathcal K_2$ by $w\mapsto w^2$ has wild inertia characters $\mathcal L_{\psi(2w)},\mathcal L_{\psi(-2w)}$ at infinity.
\end{lemma}

\begin{lemma}[Deligne and Katz~{\cite[Theorem~7.0.7, Sections~8.2.3--8.2.5, 8.4.1 and~8.5.2--8.5.6]{k88}, \cite[proof of Theorem~16.1]{k12}}]\label{lem:ft_weights}
Let $F$ be as in the second part of Lemma~\ref{lem:fourier_tools}.
Write $\operatorname{drop}_a F$ for the generic rank minus the dimension of the stalk at $a$, using the middle extension also at infinity.
Let $b_i$ denote the breaks at infinity with multiplicity.
Then
\[
 \operatorname{drop}_0\widehat F=\sum_i\max(0,1-b_i).
\]
The stalk of $\widehat F$ at zero is $H^1_c(\mathbb A^1_{\bar k},F)$ with weights shifted down by one.
For $j:\mathbb A^1\hookrightarrow\mathbb P^1$, $H^1(\mathbb P^1_{\bar k},j_* F)$ is pure of weight one.
The weights of the eigenvalues on a middle extension stalk are $1-e$ with one entry per unipotent inertia block of size $e$.
Here the blocks are taken on the generalized eigenspace of eigenvalue one for tame inertia on the wild inertia invariants.
\end{lemma}

\begin{lemma}[Deligne, in Laumon~{\cite[Corollary~2.1.2 and Remark~2.1.3]{l81}}]\label{lem:swan_family}
Let $\pi$ be the projection of a projective line over a smooth curve with finitely many disjoint sections deleted.
For a lisse sheaf on this open set, constancy of the sum of the Swan conductors on the geometric fibers at the deleted points implies lissity of all compactly supported higher direct images.
\end{lemma}
\begin{proof}
We specify the passage from the cited result with $\mathbb F_\ell$ coefficients.
Use a stable lattice over the integers of a finite extension of $\mathbb Q_\ell$.
Reduction modulo its maximal ideal preserves Swan conductors since wild inertia acts through a finite group of order prime to $\ell$, and taking invariants of every higher ramification group commutes with reduction by averaging.
Restricting scalars to $\mathbb F_\ell$ multiplies conductors by the residue degree.
The result therefore applies to this reduction.
The long exact cohomology sequences then give lissity modulo every power of the maximal ideal, since kernels, cokernels and extensions of finite locally constant sheaves are locally constant.
In particular all specialization maps on their geometric stalks are isomorphisms.
This passes to inverse limits since the stalks at each finite level are finite, so there is no derived limit term.
Forming the adic direct image and inverting $\ell$ gives the stated conclusion.
\end{proof}

\subsection{Gauss--Legendre quadrature}

\begin{lemma}[Temme~{\cite[Section~3.5(v)]{t26}}]\label{lem:quadrature}
On any interval of length $L>0$, the $48$-point Gauss--Legendre rule is exact through degree $95$ and has positive weights summing to $L$.
\end{lemma}

\section{Ordered lower bounds for the prime indicator}\label{sec:ordered}

\subsection{The marked subsets}

\begin{definition}\label{def:late}
For $1705\le j\le m_*$ put
\[
\begin{aligned}
 \theta_j&:=d_j+0.0000002, & \alpha_j&:=0.30+4(\theta_j-0.5)-0.000721,\\
 s_j&:=1-2\alpha_j, & \beta_j&:=0.261719-6(\theta_j-0.5315),\\
 \omega_j&:=(4-7\theta_j+(2\theta_j-1)/8-0.000010)/2, & \delta&:=10^{-6}.
\end{aligned}
\]
For $0\le j\le m_*$ define
\[
 d_j^+:=d_j+0.000096\ind_{\{j\ge1706\}}.
\]
For $1705\le j\le m_*$ put $\theta'_j:=d_j^++0.0000002$, $\alpha'_j:=a(\theta'_j)$ as in Definition~\ref{def:smallmod} and $s'_j:=1-2\alpha'_j$.
Thus for $j\ge1706$ we have
\[
 \theta'_j=\theta_j+0.000096,\qquad
 \alpha'_j=\alpha_j-0.0001908,\qquad s'_j=s_j+0.0003816.
\]
We retain the original cutoffs $\alpha_j,s_j$ for the lists.
Write $[x]_7:=10^{-7}\lfloor10^7x\rfloor$. For $1705\le j\le2970$ put
\[
\begin{aligned}
 b_j&:=\min([(1-\alpha_j)/2-\delta]_7,\max(\beta_j,[s_j+\omega_j-\delta]_7)),\\
 b'_j&:=\max(\beta_j,\min(b_j,2s_j-\delta)).
\end{aligned}
\]
For $2971\le j\le4060$ put $b_j:=\beta_j$ and $b'_j:=\beta_j$.
The two sequences $b_j,b'_j$ decrease strictly, with $b_{1705}=b'_{1705}=0.2861361$, $b_{4060}=0.1996442$ and $s_{4060}=0.0666756$.
For $1705\le j\le2970$ we have $\beta_j\le b'_j\le b_j$, $\beta_j<b_j<3s_j$, $\alpha_j<2\beta_j$ and $\theta_j<0.53735$.
For every $1705\le j\le4060$ we have $b_j<1-\alpha_j-b_j<\alpha_j$.
These comparisons follow by integer substitution.

On squarefree $m\in I_h^*$ use the lengths $u_i:=\log_m p_i$ in increasing order.
For a set $S$ of positions put $u(S):=\sum_{i\in S}u_i$ and $v_S:=1-u(S)$.
\end{definition}

\begin{definition}\label{def:low_high}
At index $j$ a set $S$ is low if $u(S)<\alpha_j$ and high if $u(S)>1-\alpha_j$.
Call a list retained at $j$ if every length is at least $s_j$ and every set is low or high.
A set $S$ is minimal high if it is high and each proper subset is low.
\end{definition}

\begin{definition}\label{def:cuts}
For three lengths $x,v,y$ of sum one put
\[
 A_j^*(x,v):=\ind_{\{x<b'_j\text{ or }(x<b_j\text{ and }v>\alpha_j-s_j)\}} .
\]
For a set $S$ of size three put $C_j(S):=1$ if there is a real number $d$ with $s_j<d<v_S/2$ such that, for every nonempty proper subset $T\subset S$,
\[
 d+u(T)<\alpha_j\qquad\text{or}\qquad d+u(T)>1-\alpha_j .
\]
Otherwise put $C_j(S):=0$.
For $|S|\ge4$ set $C_j(S):=1$.
For fixed lengths $A_j^*$ is nonincreasing and $C_j$ is nondecreasing in $j$.
The condition on $d$ is a finite union of systems of strict rational linear inequalities in the marked lengths and the total.
Indeed for each choice of alternatives compare each lower bound for $d$ with each upper bound.
\end{definition}

\begin{definition}\label{def:exchange}
Put $\mathcal C_*:=\{0,1,2,3,5,7,10,13,17,21,26,31,37,43,49,55,61,68,75\}$.
In increasing order of $c\in\mathcal C_*$ put
\[
\begin{aligned}
 (\sigma_c)_{c\in\mathcal C_*}&:=10^{-5}(39928,39968,40008,40018,40097,40160,\\
 &40220,40279,40359,40438,40537,40637,40756,\\
 &40875,40994,41113,41232,41371,41500),\\
 j_*(c)&:=\begin{cases}4060-8c&c<3,\\4066-8c&c\ge3.\end{cases}
\end{aligned}
\]
For $1705\le j\le j_*(c)$ we have
\[
 0.39928\le\sigma_c\le0.415,\qquad \sigma_c<2\beta_j,\qquad
 \sigma_c<2-\beta_j-3\alpha_j .
\]
Indeed $2\beta_j$ and $2-\beta_j-3\alpha_j$ decrease with $j$.
At $j=j_*(c)$ the smaller of the last two upper bounds exceeds $\sigma_c$ by at least $8\cdot10^{-7}$ by substitution.
\end{definition}

Fix $c\in\mathcal C_*$ through Lemma~\ref{lem:ordered}.
We suppress $c$ in the notation for the tests and their masses when it is fixed.

\begin{definition}\label{def:record}
For a minimal high set $S$ of size at least three and $i\in S$, put $x:=u_i$, $v:=u(S)-x$ and $y:=v_S$.
Put $m_0:=\min(v,y)$ and define
\[
 \chi(x,v,y):=\ind_{\{x<v<y,\ y>\sigma_c\}}+\ind_{\{x<y<v,\ v<\sigma_c\}}.
\]
Put $R_j(S,i):=1$ if $A_j^*(x,m_0)=1$ or if the following conditions hold for some $1705\le l\le j$.
Every length of $S$ is at least $s_l$, the set $S$ is minimal high at $l$ and $A_l^*(x,m_0)=C_l(S)=1$.
Otherwise put $R_j(S,i):=0$.
These conditions involve only the lengths in $S$ and the total.
\end{definition}

\begin{definition}\label{def:correction}
For a minimal high pair $S$ with lengths $u<v$ put
$c_j(S):=2A_j^*(u,v_S)\ind_{\{u<v_S<v\}}$.
For a minimal high set $S$ of size at least three put
\[
 c_j(S):=1+(-1)^{|S|}
-2\sum_{i\in S}A_j^*(u_i,u(S)-u_i)\ind_{\{u_i<u(S)-u_i<v_S\}}.
\]
For these sets define
\[
 E_j(S):=\sum_{i\in S}(R_j(S,i)-A_j^*(x,m_0))\chi(x,v,y),
\]
where $x,v,y,m_0$ in each summand are as in Definition~\ref{def:record}.
\end{definition}

\begin{definition}\label{def:late_test}
On retained lists of Definition~\ref{def:low_high}, put
\[
\begin{aligned}
 \Omega^0_{h,j}(m)&:=\sum_{S\ {\rm low}}(-1)^{|S|}
 +\sum_{S\ {\rm minimal\ high},\ |S|\ge2} c_j(S),\\
 \Omega_{h,j}(m)&:=\Omega^0_{h,j}(m)-2\sum_{S\ {\rm minimal\ high},\ |S|\ge3} E_j(S).
\end{aligned}
\]
Elsewhere put both functions equal to zero.
On a retained list let $P_j$ count the low pairs with both lengths at least $\beta_j$ and sum less than $(1-\beta_j)/2$.
Let $\mathcal T_j$ be the set of minimal high triples all of whose lengths are at least $\beta_j$. Put
\[
 \widetilde\Omega_{h,j}(m):=\Omega_{h,j}(m)+2\sum_{S\in\mathcal T_j}E_j(S)-18P_j .
\]
Off retained lists put $\widetilde\Omega_{h,j}(m):=0$.
We call $\Omega^0_{h,j}$ the ordinary test.
\end{definition}

\begin{lemma}\label{lem:eligibility}
For $1705\le j\le j_*(c)$ we have
\[
 \widetilde\Omega_{h,j}\le\Omega_{h,j}\le\Omega^0_{h,j}.
\]
In $\widetilde\Omega_{h,j}$ every nonzero correction at a minimal high set of size at least three has a mark below $\beta_j$.
\end{lemma}
\begin{proof}
All $E_j(S)$ are nonnegative since $R_j(S,i)\ge A_j^*(x,m_0)$ by Definition~\ref{def:record}.
This gives the second inequality.
For $|S|\ge4$ any three positions in $S$ form a low set and $3\beta_j>\alpha_j$.
For $S\in\mathcal T_j$ the constant in $c_j(S)$ is zero.
For every $i\in S$ use $x,v,y$ from Definition~\ref{def:record}.
If $5\beta_j\ge1$, we have $v\ge2\beta_j\ge1-3\beta_j\ge y$, so $x<v<y$ is impossible.
Also $v>\sigma_c$ by Definition~\ref{def:exchange}, so $E_j(S)=0$.
If $5\beta_j<1$, then $b_j=b'_j=\beta_j$ and the current indicator vanishes.
In both ranges $c_j(S)=0$ and the term $-2E_j(S)$ is cancelled in $\widetilde\Omega_{h,j}$.

For the first inequality it remains to consider $5\beta_j<1$.
A nonzero summand of $E_j(S)$ for $S\in\mathcal T_j$ requires $x<v<y$ since $v\ge2\beta_j>\sigma_c$.
The two smallest lengths in the triple have sum at most $v<(1-x)/2\le(1-\beta_j)/2$.
They form a low pair by minimality.
Assign the summand to this pair.
There are at most five positions with length at least $\beta_j$ since $6\beta_j>1$.
For each pair there are at most three choices of the third position and at most three distinguished positions per triple.
Thus $2\sum_{S\in\mathcal T_j}E_j(S)\le18P_j$, as required.
\end{proof}

\begin{definition}\label{def:threecount}
For $1705\le j\le2970$ use the retained lists of Definition~\ref{def:low_high}.
Consider unordered partitions into three nonempty low blocks.
Order the blocks by their lengths $u<v<z$, and require $\beta_j\le u$ and $A_j^*(u,v)=1$.
Let $J$ count these partitions.
For $K$ count a partition once if the first block is a nonsingleton.
If it is a singleton, count the partition once for each nonsingleton among the other two blocks.
Set both counts to zero outside the retained lists.
\end{definition}

\begin{lemma}\label{lem:threecount}
Replacing the cutoff $\ind_{\{x<\beta_j\}}$ by $A_j^*(x,v)$ in the ordinary test changes its value by $2J-2K$ for $1705\le j\le2970$.
There is no change for $2971\le j\le4060$.
\end{lemma}
\begin{proof}
Consider the three blocks in Definition~\ref{def:threecount}.
Their lengths are distinct by unique factorization.
The union of the first two is minimal high.
Indeed it is high by complementation, and removing any position leaves a set of length at most
\[
 u+v-s_j<(1+u)/2-s_j<(1+3s_j)/2-s_j=1-\alpha_j,
\]
where the first step follows from $v<z$, the second step follows from $u<b_j<3s_j$, and the third step follows from $s_j=1-2\alpha_j$.
Such a set is low since the list is retained.

The union of the first and third blocks is also minimal high.
If $u<b'_j$, then $b'_j>\beta_j$ implies $b'_j<2s_j$ by Definition~\ref{def:late}, and $u+z-s_j<2s_j+\alpha_j-s_j=1-\alpha_j$.
Otherwise $v>\alpha_j-s_j$, so $u+z-s_j=1-v-s_j<1-\alpha_j$.
In either case removing one position leaves a low set.

If the first block is a nonsingleton, the contribution to $2J-2K$ vanishes and there is no new term with this block as the distinguished position.
Otherwise the pair of the first and third blocks gives two exactly when the third is a singleton.
The union of the first two gives a new subtraction of two exactly when the second is a nonsingleton.
Conversely a new pair term gives these blocks by taking the smaller prime, the complement and the larger prime.
A new subtraction gives them by taking the distinguished prime, the rest of its marked set and the complement.
In each case the three lengths satisfy the required order by Definition~\ref{def:correction}.
The net contribution in the singleton case is
$2\ind_{\{z\text{ singleton}\}}-2\ind_{\{v\text{ nonsingleton}\}}$, as required.
For $j\ge2971$ use $b_j=b'_j=\beta_j$.
\end{proof}

\subsection{Distribution on the required residue classes}

\begin{definition}\label{def:minorant}
For the tuple of Definition~\ref{def:admissible} and each $i$ let $f_{i,j}:=\Psi_{a_i,j}$ for $0\le j\le1705$ and $f_{i,j}:=\widetilde\Omega_{a_i,j}$ for $1706\le j\le j_*(c)$.
We use $\Omega_{a_i,1705}$ as an intermediate function in proving the ordering.
Write $\nu_j$ for the mass of $f_{i,j}$.
\end{definition}

\begin{definition}\label{def:vertex_loss}
For $0.4<A\le0.4296602$ put
\[
\begin{aligned}
 V_0(A)&:=1/3125,\\
 V_i(A)&:=((1-(5-i)A/2)/i)^i(A/2)^{5-i} &&(1\le i\le3),\\
 V_4(A)&:=((1-A)/3)^4(4A-1)/3,\\
 L_5(A)&:=\frac{(5A-2)^4}{3600}\sum_{i=0}^4\frac1{V_i(A)} .
\end{aligned}
\]
\end{definition}

\begin{lemma}\label{lem:early}
For $0\le j\le1705$ we have $f_{i,j}\in\mathcal E_{i,0}^*(d_j^+)$ with the masses of Definition~\ref{def:minorant} and
\[
 1-\nu_j\le L_5(A_j)\le\frac{(5A_j-2)^4}{720(1-2A_j)(A_j/2)^4}.
\]
The sequence $\Psi'_{a_i,j}$ belongs to the same class with mass at least $1-L_5(A'_j)$, is nonincreasing in $j$ through $1705$ and coincides with $\Psi_{a_i,j}$ at $1705$.
\end{lemma}
\begin{proof}
Take a $36$-subtuple of $\mathcal H$ containing $a_i$.
Each missed class is still missed.
The product $W_X$ and the shifted interval are unchanged, and the lists of Definition~\ref{def:shifted_lists} are permitted with $C=k$.
Lemma~\ref{lem:dirichlet} supplies the nonvanishing for the distribution estimates.

For $0\le j\le1705$ take $t:=d_j$, $r_*:=1-2A_j-0.00002$ and put
\[
 t^*:=\begin{cases}
 \max(t,0.525)+0.000002&0\le j\le1574,\\
 \max(t,0.531578)+0.000002&1575\le j\le1586,\\
 \max(0.5319009,d_j+0.0000002)&1587\le j\le1705.
 \end{cases}
\]
We check the extension of Lemma~\ref{lem:five_tool} to $A_j\le0.4277258$.
We have $3r_*>A_j$, $7r_*>1$ and $r_*>(3A_j-1)/2$.
At roughness cutoff $X^{r_*}$ the normalized lengths exceed $r_*-o(1)$.
Thus no triple is low, and on a list with all singletons low and no balanced subset there are at most five primes.
With four primes a triangle of high pairs would leave the remaining length below $(3A_j-1)/2$.
The classification and counts of Lemma~\ref{lem:five_tool} therefore apply without change.
Conversely, on the five-prime row of Definition~\ref{def:five}, pairing the other four primes gives $u_i>1-2A_j$ for each $i$.
Thus the roughness condition holds for large $X$.
All pairs and singletons are low and their complements high at cutoff $A_j$.
The three counts in that weight are $1-5+10=6$, $5\cdot3=15$ and $\binom53=10$.
Hence its value is $6+2\cdot15-6\cdot10=-24$.

For the mass write $v_i:=u_{i+1}-u_i$ for $1\le i\le4$.
In increasing order it suffices to impose $u_4+u_5\le A_j$.
The resulting simplex is given by $v_i\ge0$ and $2v_1+4v_2+6v_3+3v_4\le5A_j-2$.
The smallest length is positive by pairing the others.
The absolute Jacobian of the differences in the first four lengths is five, so the ordered volume is $(5A_j-2)^4/(24\cdot720)$.

The product at the $v_1$ vertex is $(1-2A_j)(A_j/2)^4$.
At the $v_2$ and $v_3$ vertices the lengths are obtained from the $v_1$ vertex by averaging its first two or first three entries, respectively.
At the origin they are all equal.
These averages only increase the product.
At the $v_4$ vertex the four smaller lengths equal $(1-A_j)/3$.
The ratio of the product there to the $v_1$ product is one at $A_j=0.4$ and has logarithmic derivative
$2(5A_j-2)(3A_j-1)/(A_j(4A_j-1)(1-A_j)(1-2A_j))\ge0$.
For any cutoff $0.4<A\le0.4296602$ the same calculation gives the five vertex products $V_i(A)$ of Definition~\ref{def:vertex_loss}, with minimum $V_1(A)$.
The reciprocal product is convex by logarithmic convexity.
It is therefore bounded above by its affine interpolant at the vertices, whose mean over the simplex is the mean of the five vertex values.
Multiplying by the volume and by $24$ in Lemma~\ref{lem:mass_law} gives the bound $L_5(A)$ on the five-prime loss.
Replacing all five products by their minimum gives the second bound at $A=A_j$.

For the distribution estimate apply the separation in Lemma~\ref{lem:five_tool}.
The boundary count is valid since $A_j+0.538<1$ and $r_*>0.10$.
For $j\le1574$ the endpoint of Lemma~\ref{lem:convolutions} at $t^*$ is $A_j-0.000002$ and $d_j\le t^*-0.000002$.
For $1575\le j\le1586$ use Lemma~\ref{lem:late_bilinear} at $t^*=\max(d_j,0.531578)+0.000002$.
Here $0.53158\le t^*\le0.5316216$ and the endpoint is $A_j-10^{-6}$, with $d_j\le t^*-0.000002$.
For $1587\le j\le1705$ use Lemma~\ref{lem:gain} at $t^*$, since $a(t^*)\le A_j$.
Its conclusion applies on $\mathcal Q_0^*(d_j)$ since $d_j\le t^*-0.0000002$.
The same grouping and Siegel--Walfisz conditions hold at a crossing since the closed parts in the expansion have exponent at least $0.02-o(1)$ and there is at most one shorter final part per rough factor.
At a crossing $A_j+r_*<1-A_j$.
In the marked triple $2\cdot0.215>A_j$, so one prime can be put aside with exponent at most $0.215+o(1)$.
Without a crossing the smooth exponent is at least $1-A_j-0.215-o(1)>2d_j-0.74997$ as required in Lemma~\ref{lem:one_group}.
In the remaining three-factor case each smooth pair has exponent at least $1-A_j-o(1)$.
Adding these inequalities gives residual exponent at most $(3A_j-1)/2+o(1)$.
For $j\le1574$ use Lemma~\ref{lem:middle_three} since $A_j\le0.426320$, $(3A_j-1)/2<0.139481$ and $d_j\le0.531570$.
For $1575\le j\le1705$ apply Lemma~\ref{lem:three} at $t^*$.
Indeed $A_j\le0.30+4(t^*-0.5)+0.000004$, so the required pair inequalities hold.
Also
\[
 (3A_j-1)/2\le0.1415887<0.1416180125\le(4-7t^*+(2t^*-1)/8-0.000010)/2,
\]
where the first step follows from $A_j\le0.4277258$ and the third follows by substitution at $t^*=0.5321117$ since the last expression decreases.
For $0.53158\le t\le0.53735$ we have $(4-7t+(2t-1)/8-0.000010)/2\le w_*(t)$ by comparing the three affine bounds in Lemma~\ref{lem:three} at both endpoints.

The modified cutoffs $A'_j$ are nondecreasing.
Indeed both entries of the minimum are nondecreasing, $A_{999}=0.4168132<0.4221042$ at the first transition, and $A'_{1704}\le A_{1704}<A_{1705}=A'_{1705}$.
Thus the five-prime sets for $\Psi'_{a_i,j}$ are nested.
If $A'_j<A_j$, repeat the proof at $A'_j$ with roughness exponent $1-2A'_j-0.00002$.
The classification, support and boundary estimates still hold since $0.4<A'_j\le A_j$.
The vertex calculation gives the asserted mass bound.
For a balanced subset or a first crossing, both groups have exponent at least $A'_j-o(1)$ and the same grouping and Siegel--Walfisz conditions hold.
Apply Lemma~\ref{lem:gain} at $t^\dagger_j$, since $A'_j=a(t^\dagger_j)$ and $\mathcal Q_0^*(d_j)\subseteq\mathcal Q_0^*(t^\dagger_j-0.0000002)$.
Without a crossing the lower bound on the smooth exponent only increases.
For the three-factor case keep the original $t^*$ and the original estimates, since the smooth pairs are at least as large in exponent and the residual upper bound only decreases.
\end{proof}

\begin{lemma}\label{lem:exceptional}
Fix $D>0$ and $\mathcal V\subset[X/2,3X]\cap\mathbb Z$.
If $|g(m)|\le\tau(m)^D\ind_{\mathcal V}(m)$, then the sum in Definition~\ref{def:shifted_lists} for $g$ at any $d_j^+$ with weight $\tau(q)^D$ is $O((X|\mathcal V|)^{1/2}(\log X)^{O_{D,k}(1)})$.
\end{lemma}
\begin{proof}
For any $m$ in a counted class modulo $q$, the choices in Definition~\ref{def:shifted_lists} and squarefreeness give
$q\mid W_X\prod_{j\ne i}(m-a_i+a_j)$.
Put $R(m):=\tau(W_X)^{D+1}\prod_{j\ne i}\tau(m-a_i+a_j)^{D+1}$.
The sum of $\tau(q)^D$ over the counted moduli at $m$ is at most $R(m)$ by submultiplicativity.
We have
\[
 \sum_{m\in\mathcal V}\tau(m)^D R(m)
 \le|\mathcal V|^{1/2}(\sum_{X/2\le m\le3X}\tau(m)^{2D}R(m)^2)^{1/2}
 \ll (X|\mathcal V|)^{1/2}(\log X)^{O_{D,k}(1)},
\]
where the first step follows from Cauchy--Schwarz and the second step follows by applying H\"older's inequality to the $k$ factors with the moments in Lemma~\ref{lem:divisor_moments} and the bound on $W_X$ in Lemma~\ref{lem:scale_growth}.
For the means, $q\le X$ for large $X$ and $q/\varphi(q)\le\tau(q)$.
Dyadic summation of Lemma~\ref{lem:divisor_moments} gives $\sum_{q\le X}\tau(q)^D/\varphi(q)\ll(\log X)^{O_D(1)}$.
Cauchy--Schwarz on $\mathcal V$ gives the same bound for their contribution.
\end{proof}

\begin{lemma}\label{lem:later}
For $1706\le j\le j_*(c)$ we have $f_{i,j}\in\mathcal E_{i,0}^*(d_j^+)$.
Its mass exists and is independent of $i$.
\end{lemma}
\begin{proof}
Fix $j$.
We verify the changes to the argument of Lemma~\ref{lem:expansion}.
We have $0.5322118\le t:=\theta'_j\le0.5419418$.
The one-group estimate of Lemma~\ref{lem:late_smooth} starts at $2t-0.7499994$.
Lemma~\ref{lem:gain} with $a(t)=\alpha'_j$ supplies the two-group estimate for smaller exponent at least $\alpha'_j-10^{-6}$.
For scales comparable to $X^{1/2}$ take the smaller scale to be $X^{1/2}$ with the support constants adjusted.

First consider the ordinary test with cutoff $\beta_j$.
To incorporate the corrections in $\widetilde\Omega_{h,j}$, omit the terms $-2E_j(S)$ for $S\in\mathcal T_j$.
The other terms $-2E_j(S)$ have a mark below $\beta_j$ by Lemma~\ref{lem:eligibility}.
The comparisons in Definition~\ref{def:record} and the test of membership in $\mathcal T_j$ use only the marks and the total.
For $-18P_j$ mark the two positions of a counted pair.
They form a low set and the extra cuts use just the two lengths and the total.

Next, the expansion in Lemma~\ref{lem:expansion} applies with each new comparison.
To remove the condition that all subsets are low or high, keep the tests on the marked set and its proper subsets.
In a box with a balanced subset, the witnessing subset and its complement each have exponent at least $\alpha_j-o(1)$, within the two-group range just verified.
The additional cuts use only marked primes and the total, so they are constant on each separated box outside the boundary strips.
After this removal the unmarked integer has just its roughness condition and cuts on its total size.
It cannot be one, since the low set could not be the whole list, and a minimal high set of size at least two cannot exhaust the list when $2\alpha_j<1$.
The expansion of Lemma~\ref{lem:expansion} remains valid since $0.066<s_j\le0.147992$.
There are at most $14$ lengths before the removal since $15s_j>1$.
In the expansion the closed blocks have exponents at most $0.04<s_j$, and there is at most one final part of exponent below $0.02$ per expansion.
The separated prime powers discarded there are at least $X^{0.066}$.
These are the only size bounds needed for this change of roughness.

For the fixed lists, the exceptional sets in Lemma~\ref{lem:expansion} can be estimated before summing over separated boxes.

Put $\xi:=(\log X)^{-L}$.
The exceptional sets in those lemmas consist of repeated large primes, discarded prime powers and boundary strips.
The multiples of $p^2$ for primes $p\ge X^{0.066}$ number $O(X^{1-0.066})$ by summing $3X/p^2$.
For discarded powers $p^j$ with $j\ge2$ and $p^j\ge X^{0.066}$, each range $Y\le p^j<2Y$ contributes $O(XY^{-1/2}\log X)$ multiples since there are $O(Y^{1/2}\log X)$ such powers.
Summing over dyadic $Y$ gives $O(X^{1-0.066/2}\log X)$.
For a nonconstant strip fix all but one large factor in each dyadic box.
The remaining factor has scale at least a constant times $X^{0.066}$ and is confined to relative width $O(\xi)$.
Summing over the boxes costs a fixed power of $\log X$.
The internal endpoint strips in Lemma~\ref{lem:expansion} contain $O(\xi X+1/\xi)$ integers.
These counts precede the finer subdivisions and are independent of the residue choices.
The absolute coefficient bounds there are fixed divisor and logarithmic powers.
Lemma~\ref{lem:exceptional} therefore gives arbitrary logarithmic saving by taking $L$ sufficiently large after fixing $k,D,A$.
For the new strips a comparison with a fixed rational multiple of $\log m$ has a nonzero coefficient on a varying factor unless it is constant.
Thus the same count applies, with constants depending on the finite cuts.

For the low sum and for $-18P_j$ start with the marked primes.
For a correction at $S$ set aside its smallest marked prime, of exponent below $\beta_j+o(1)$ by the pair cutoff or Lemma~\ref{lem:eligibility}, and start with the remaining marks.
In both cases the starting product is low.
If its exponent already reaches $\alpha'_j$, use the two-group estimate since its exponent is at most $\alpha_j+o(1)<1-\alpha'_j$.
Otherwise append successively the small parts of Lemma~\ref{lem:expansion}.
At a first crossing of $\alpha'_j$ the exponent is at least $\alpha'_j-o(1)$ and at most $\alpha'_j+s_j+o(1)<1-\alpha'_j$.
Either group has a factor of exponent at least $0.019$ with the required Siegel--Walfisz property since at most one final part can have exponent below $0.02$.
Thus Lemma~\ref{lem:gain} applies.
Without a crossing, the remaining smooth factor has exponent at least
\[
 1-\alpha'_j-\beta_j-o(1)=2\theta'_j-0.7499992-o(1)>2\theta'_j-0.7499994.
\]
The one-group estimate applies.
Both estimates allow $C=k$ with arbitrary logarithmic saving.
The logarithmic powers of the number of boxes are fixed, so summation gives the result on $\mathcal Q_0^*(d_j^+)$.

It remains to estimate the difference in Lemma~\ref{lem:threecount}.
Take $1706\le j\le2970$.
Remove the exclusion of balanced products while keeping the tests on the three blocks.
On each original box with a balanced product use the two-group estimate of Lemma~\ref{lem:gain}.
For $K$ with a nonsingleton first block mark all primes in the first two blocks and set aside the smallest prime of the first.
Otherwise mark the first singleton and all primes of the specified nonsingleton block of length $v$ or $z$, setting aside the smallest prime of that block.
In either case the prime put aside has length at most $\alpha_j/2<\beta_j$.
Retain the test that its deletion leaves a low product, valid by Lemma~\ref{lem:threecount}.
All these cuts use just the marks and the total.
The remaining block is one rough integer, so the preceding crossing argument applies.

For $J$ use three ordered rough factors with the ordering and all cuts imposed on the block totals.
Expand each separately with the same threshold on each short interval of the total product, as in Lemma~\ref{lem:expansion}.
The boundary strips still involve only these totals or the original primes.
The product of the three absolute divisor bounds is bounded by a fixed divisor power with a fixed logarithmic factor.
There are at most three final parts of exponent below $0.02$, so each group of exponent at least $\alpha'_j-o(1)$ still has a factor of exponent at least $0.019$.

Write $n_1,n_2,n_3$ for the three smooth exponents in block order and $w$ for the combined exponent of all small parts.
If a pair of smooth factors has exponent between $\alpha'_j$ and $1-\alpha'_j$, use the two-group bound.
If a pair is below $\alpha'_j$, restore the small parts of its two blocks until the first crossing of $\alpha'_j$.
This is possible since the third block is low, and the same two-group bound applies.
All exponent comparisons here may lose $o(1)$ on a box by the slack verified above.
In the remaining case every pair has exponent at least $1-\alpha'_j-o(1)$.
We have
\[
 s'_j+w\le n_1+o(1)\le b_j+o(1)<s_j+\omega_j,
\]
where the first step follows by adding the pair inequalities involving $n_1$ and subtracting $n_1+n_2+n_3=1-w+o(1)$, the second step follows from the first block length, and the third step follows from the fixed slack in Definition~\ref{def:late}.
The pair bounds hold with $1-\alpha'_j$ in the exponent, and $\alpha'_j<0.30+4(\theta'_j-0.5)+0.000004$.
For $1706\le j\le2970$ we have $\theta'_j<0.53745$ by substitution.
Moreover
\[
 w\le \omega_j-0.0003816+o(1)\le w_*(\theta_j)-0.0003816+o(1)< w_*(\theta'_j),
\]
where the first step follows from $s'_j-s_j=0.0003816$, the second follows from the comparison in Lemma~\ref{lem:early}, and the third follows because the three affine functions defining $w_*$ have slopes of absolute value at most $19/6$.
With the small parts combined in the coefficient, Lemma~\ref{lem:three} at $t:=\theta'_j$ applies.
This proves the distribution assertion after summation over the separated boxes.

There are at most $13$ lengths in any retained list since $7s_j>\alpha_j$ and two disjoint high sets are impossible.
The cuts have null boundaries and the weight is bounded.
Lemma~\ref{lem:mass_law} applies to every composite row.
On primes the test is one, so the prime number theorem completes the mass assertion.
\end{proof}

\subsection{The signs and the masses}

\begin{definition}\label{def:loss_integrals}
For $1705\le j\le j_*(c)$ and $3\le r\le13$, let $\ell_{j,r}$ be the integral of $-\Omega_{h,j}$ from Definition~\ref{def:late_test} over the ordered simplex of Lemma~\ref{lem:mass_law} with density $f(u):=1/\prod_i u_i$.
Index a subset $S$ by $\sum_{i\in S}2^{i-1}$.
\end{definition}

\begin{definition}\label{def:center}
For a retained list with all singletons low at $j$, call a position a center if its pair with every other position is high.
\end{definition}

\begin{lemma}\label{lem:center}
Consider a retained list of at least four positions with all singletons low. A nonzero pair contribution requires a center.
If $S$ consists of the positions other than a center, then $\Omega^0_{h,j}=0$ and $\Omega_{h,j}=-2E_j(S)$.
\end{lemma}
\begin{proof}
For a nonzero pair contribution with lengths $u<v$ we have $1-u-v<v$ and $u<b_j$.
Hence $v>(1-b_j)/2>\alpha_j-s_j$.
The second inequality follows from $1-b_j>2(3\alpha_j-1)$ by substitution at the $2356$ indices of Definition~\ref{def:late}.
Adding any other length to $v$ gives a sum above $\alpha_j$ and therefore a high pair.

At a center every pair away from the center is low by complementation of a high pair or containment in its complement.
The center is the largest position since its sum with any second position exceeds the sum of that position with a third one.
Every proper subset of $S$ is low, whereas $S$ is high.
Thus the minimal high sets are the pairs containing the center and $S$.
The low sum is $-1-(-1)^{|S|}$ by the binomial theorem.
It cancels the constant term at $S$.
For each $i\in S$ the pair containing $i$ and the center has complementary length $u(S)-u_i$.
Its contribution cancels the subtraction at $i$ in $c_j(S)$.
Definition~\ref{def:late_test} gives the two values.
\end{proof}

\begin{lemma}\label{lem:reversal}
On a retained list of at least four positions, with all singletons low and no center, we have
\[
 \Omega_{h,j}
 =\sum_{S\ {\rm low}}(-1)^{|S|}
 +\sum_{S\ {\rm minimal\ high},\ |S|\ge3}
 (1+(-1)^{|S|}-2\sum_{i\in S}R_j(S,i)\chi(x,v,y)),
\]
using Definition~\ref{def:record} in the inner sum.
\end{lemma}
\begin{proof}
There is no pair contribution by Lemma~\ref{lem:center}.
In a subtraction of the ordinary test write the three blocks as $\{i\},V,Y$ with $V:=S\setminus\{i\}$ and $Y:=S^c$.
Both $V$ and $Y$ are low and have at least two positions.
Indeed a singleton complement to a minimal high set would be a center.
Write $x,v,y$ for the three lengths.
We may exchange $V$ and $Y$ in the count of the subtractions whenever $\max(v,y)<\sigma_c$.

To see this, put $m_0:=\min(v,y)$ and suppose $x<m_0$, $\max(v,y)<\sigma_c$ and $A_j^*(x,m_0)=1$.
If $x<\beta_j$, then
\[
 m_0=1-x-\max(v,y)>1-\sigma_c-\beta_j>\alpha_j-s_j,
\]
where the first step follows from $x+v+y=1$, the second step follows from $x<\beta_j$ and $\max(v,y)<\sigma_c$, and the third step follows from $\sigma_c<2-\beta_j-3\alpha_j$ in Definition~\ref{def:exchange} and $s_j=1-2\alpha_j$.
If $x\ge\beta_j$ and $x<b'_j$, then $b'_j>\beta_j$ and $x<2s_j$, giving $m_0>1-\alpha_j-2s_j=\alpha_j-s_j$.
In the remaining case $m_0>\alpha_j-s_j$ by the definition of $A_j^*$.
Thus both unions of $\{i\}$ with one of the other blocks are minimal high.
Their complements are low, and removing any position leaves length at most $1-m_0-s_j<1-\alpha_j$, which is low by retention.

The exchange is therefore a bijection between the terms with $x<v<y<\sigma_c$ and those with $x<y<v<\sigma_c$, with the same value of $A_j^*(x,m_0)$.
Equality at $\sigma_c$ is impossible by unique factorization.
The terms with $x<v<y$ and $y>\sigma_c$ are unchanged.
Hence the number of terms of value $-2$ in the inner sums of the ordinary test is the sum of $A_j^*(x,m_0)\chi(x,v,y)$ over the marked sets and positions.
Adding the subtractions from $E_j(S)$ gives the assertion.
\end{proof}

\begin{lemma}\label{lem:mass_cubature}
On any simplex in the positive orthant, the mean of $f$ in Definition~\ref{def:loss_integrals} lies between its value at the centroid and its mean at the vertices.
\end{lemma}
\begin{proof}
The function $f$ is convex since $\log f=-\sum_i\log u_i$ is convex.
Jensen's inequality gives the lower bound.
The affine interpolant of the vertex values dominates $f$, and its mean is the mean of the vertex values since each barycentric coordinate has mean $1/r$ on a simplex with $r$ vertices.

For the applications below we specify the subdivisions and the order of the vertices.
Start with the simplex $s_j\le u_1\le\cdots\le u_r$, $\sum_i u_i=1$, for $rs_j<1$.
At a vertex all but one of the $r$ inequalities are tight.
Thus for $0\le i<r$ one vertex has its first $i$ coordinates equal to $s_j$ and the rest equal to $(1-is_j)/(r-i)$.
Use homogeneous integer coordinates in $10^7u$ and record the tight inequalities at each vertex.
For a half-space cut, keep the vertices on the selected side and intersect the cutting plane with every edge crossing it.
Two vertices form an edge precisely when the common tight inequalities contain no third vertex in their common face.
Indeed these inequalities define the smallest face containing both vertices.
An edge in dimension $r-1$ requires at least $r-2$ common tight inequalities.
Cells with empty relative interior in the simplex contribute nothing.

Order the initial vertices by increasing number of coordinates equal to $s_j$.
Keep surviving vertices in order and append new intersections in lexicographic order of the retained and discarded endpoints.
Cone from the first vertex to each facet not containing it and repeat with the inherited order in each facet.
The facets in a face are the maximal proper intersections with the defining hyperplanes.
Count each distinct facet once and stop on simplices.
List the cone vertices first in order of selection, followed by the remaining vertices in their inherited order.
In the first $r-1$ coordinates the volume of each simplex is the absolute determinant of its edge vectors divided by $(r-1)!$.
Multiply this volume by the mean of $1/\prod_i u_i$ at its $r$ vertices.
This is an upper bound by convexity and the integral of each barycentric coordinate.
There is no further factorial since the coordinates are ordered.
For a lower bound use the value at the centroid in place of the mean at the vertices, by Jensen's inequality.

For bisection use $f$ from Definition~\ref{def:loss_integrals}.
In each simplex choose the pair of vertices $v,w$ maximizing
$f(v)+f(w)-2f((v+w)/2)$, taking the first pair in lexicographic order of their indices in case of equality.
In one copy of the simplex replace $v$ by the midpoint and in the other replace $w$, preserving all indices.
The two simplices have disjoint interiors and half the original volume.
Repeat on each for the indicated number of bisections and apply the upper bound to the resulting simplices.
Summing these bounds and dividing by the total volume gives the asserted bounds on the mean.
\end{proof}

\begin{lemma}\label{lem:recursive_cubature}
For the mean of $f$ on a simplex in Lemma~\ref{lem:mass_cubature} we have the following two recursive bounds.
On a single vertex use the value at the vertex.
For $m\ge2$ vertices $v_1,\ldots,v_m$, put $u:=t v_1+(1-t)w$ where $w$ ranges over the simplex of the remaining vertices.
For each chosen $t$ apply the same bound to $w\mapsto f(t v_1+(1-t)w)$ in the inherited order.
For the upper bound take the weighted sum at $0,p,1$ with the corresponding weights
\[
 p:=\frac{2}{m+2},\quad
 w_p:=\frac{(m-1)(m+2)^2}{2m^2(m+1)},\quad
 w_1:=\frac{2}{m^2(m+1)},\quad w_0:=1-w_p-w_1.
\]
For the lower bound put $h:=1/m$ and $b:=(1-h)^{m-1}$.
Take the weighted sum at $(h-bz)/(1-b)$ and $z:=h+(1-h)/m$ with weights $1-b$ and $b$, respectively.
\end{lemma}
\begin{proof}
For a uniform point in the simplex, $w$ is uniform on the opposite face and is independent of $t$, whose density on $[0,1]$ is $(m-1)(1-t)^{m-2}$.
Indeed the cross section at $t$ scales in each of its $m-2$ directions by $1-t$.

Fix $w$ and put $F(t):=f(t v_1+(1-t)w)$.
Both $F''$ and $F^{(4)}$ are nonnegative since
\[
 f(u)=\int_{[0,\infty)^r}\exp(-\sum_{i=1}^r u_i x_i)\,\d x.
\]
We may differentiate under the integral since all coordinates are bounded away from zero.
The moments of $t$ in degrees zero through three are $1,1/m,2/(m(m+1)),6/(m(m+1)(m+2))$.
Substitution shows that the upper rule has positive weights and gives these moments exactly.
Let $P$ be the cubic interpolating $F$ at $0,p,1$ and its derivative at $p$.
For $t$ outside the three nodes,
\[
 F(t)-P(t)=\frac{F^{(4)}(\xi)}{24}t(t-p)^2(t-1)\le0
\]
for some $\xi\in(0,1)$, where the equality follows by applying Rolle's theorem four times to $F-P$ minus the multiple of $x(x-p)^2(x-1)$ making the difference zero at $x=t$.
Integrating proves the upper bound for this variable.
For the lower bound, the probability of $t\ge h$ is $b$ and the conditional mean on this event is $z$ by rescaling.
The other conditional mean is $(h-bz)/(1-b)$.
Jensen's inequality on each interval gives the lower bound.
After fixing $t$ the remaining parametrization is affine, so the same derivative inequalities hold at each step.
All the weights are positive, proving both bounds by induction.
\end{proof}

\begin{lemma}\label{lem:short_loss}
For $1705\le j\le j_*(c)$ the ordinary test is nonpositive on composites with at most four prime factors. For $r=3,4$ we construct rational bounds $q_{j,r}\ge\ell_{j,r}$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loss_integrals} on the retained lists of Definition~\ref{def:low_high}.
All comparisons involved are rational linear inequalities in the lengths.
After multiplication by $\log m$ and clearing denominators, a nontrivial equality would give an integer relation among the logarithms of the distinct prime factors.
Unique factorization excludes such a relation.
Thus it suffices to check signs on the open cells of full dimension.
The lower-dimensional boundaries have zero volume. Evaluate identities on the whole simplex as constants.

A high singleton leaves all subsets of the other positions low.
The alternating sum is zero on such composites, and there is no minimal high set of size at least two.
Two low singletons cannot sum to one.

\paragraph{Three lengths.}
With all singletons low, every pair is high.
For $u<v<y$ the only possible correction is at the pair $u,y$.
The value is $-2(1-A_j^*(u,v))$ for both functions.
There are two disjoint regions of loss, $u\ge b_j$ and $b'_j\le u<b_j$ with $v\le\alpha_j-s_j$.
For the first region use labelled coordinates, multiplying by $2/3!$.
The hexagon $b_j\le u_i\le\alpha_j$ with $\sum_i u_i=1$ has vertices the permutations of $(b_j,1-\alpha_j-b_j,\alpha_j)$.
Join the vertices to the centroid and divide each of the six triangles into $40^2$ congruent triangles using the parallel grid.
The reciprocal product is convex by logarithmic convexity.
On each small triangle bound its integral by the area times the mean at the three vertices.
Each corner lies in one small triangle, each other boundary point in three and each interior point in six.
For the second region start with the ordered simplex $s_j\le u\le v\le y$, $u+v+y=1$.
Impose $y<\alpha_j$, $u>b'_j$, $u<b_j$ and $v<\alpha_j-s_j$ in that order.
Apply Lemma~\ref{lem:mass_cubature} without bisection and multiply by two.
The sum of the two bounds is $q_{j,3}\ge\ell_{j,3}$.

\paragraph{Four lengths.}
With all singletons low exactly three pairs are high, one from each complementary pair.
They intersect pairwise and hence form a star or a triangle.
In the triangle case the alternating sum is $1-4+3=0$ and there is no minimal high triple.
Lemma~\ref{lem:center} rules out pair contributions.
In the star case the same lemma gives zero for $\Omega^0_{h,j}$.

For $\Omega_{h,j}$ use the formula in Lemma~\ref{lem:center}.
For the three leaves $S$ and $i\in S$ put $x:=u_i$, $v:=u(S)-x$ and write $y$ for the center.
Take the two disjoint cases $x<v<y$ with $y>\sigma_c$ and $x<y<v$ with $v<\sigma_c$, and put $m_0:=\min(v,y)$.
An additional subtraction has a unique index $1705\le l<j$ with $A_l^*(x,m_0)=1$ and $A_{l+1}^*(x,m_0)=0$.
Each of the length tests in Definition~\ref{def:record}, minimality of the high set and $C_l(S)=1$ persists as $l$ increases.
Thus the additional subtraction occurs exactly when all these conditions hold at the indicated $l$.
The center is larger than the leaves, and is low at $l$ since $S$ is high.
Its pairs are high there since their complements are proper subsets of $S$.
Conversely such a star persists at every later index.

Consider the four lengths in increasing order at $l$.
The largest is below $\alpha_l$ and the two largest leaves have sum below $\alpha_l$.
These are precisely the star conditions when every length is at least $s_l$.
Starting with the ordered simplex at $l$, impose the two star conditions in the given order.
For each distinguished leaf impose the comparisons of its case from left to right, then $x>b'_{l+1}$ and $x<b_l$.
Split the range of $m_0$ at $\alpha_l-s_l$ and $\alpha_{l+1}-s_{l+1}$.
In the three ranges the intervals for $x$ are
$[b'_{l+1},b'_l)$, $[b'_{l+1},b_l)$ and $[b_{l+1},b_l)$.
In each range impose the lower and upper bounds on $m_0$ followed by those on $x$.
To impose $C_l(S)=1$, write the leaves as $p<q<r$.
Split at $r=p+q$ and denote the increasing list of the six proper nonempty sums by
\[
 (t_1,\ldots,t_6):=(p,q,\min(r,p+q),\max(r,p+q),p+r,q+r).
\]
Suppose that $d+t_i$ is low for exactly the first $h$ sums.
In the first case $y>\sigma_c>2s_l$.
In the second case $x<y$ and $v<\sigma_c$ imply $2y>1-\sigma_c\ge0.585>4s_{1705}\ge4s_l$.
The bounds $s_l<d<y/2$ and the bounds from the two adjacent sums are compatible precisely when
\[
\begin{aligned}
 t_h&<\alpha_l-s_l &&(h>0),\\
 2t_{h+1}+y&>2(1-\alpha_l) &&(h<6),\\
 t_{h+1}-t_h&>s_l &&(0<h<6).
\end{aligned}
\]
Indeed the extra upper bound is $\alpha_l-t_h$ when $h>0$ and the extra lower bound is $1-\alpha_l-t_{h+1}$ when $h<6$.
Compare the two lower bounds with the two upper bounds, omitting those that are absent.
Take $h$ from six down to zero.
At each $h$ intersect the remaining cells with these inequalities in the given order.
Keep each part satisfying all the comparisons and pass the parts failing a comparison to the next $h$, separating them by the first comparison they fail.
In this way a point admitting several splits is counted once.
Triangulate by Lemma~\ref{lem:mass_cubature} and use twice the upper bound of Lemma~\ref{lem:recursive_cubature} times the volume on each simplex.
Summing over the cases, distinguished leaves and $1705\le l<j$ gives $q_{j,4}\ge\ell_{j,4}$.
In particular $q_{1705,4}=0$.
\end{proof}

\begin{lemma}\label{lem:poly}
For $1705\le j\le j_*(c)$ the test $\widetilde\Omega_{h,j}$ is nonpositive on composites.
For $5\le r\le13$ we construct rational bounds $q_{j,r}\ge\ell_{j,r}$.
\end{lemma}
\begin{proof}
A high singleton gives $\Omega_{h,j}=\Omega^0_{h,j}=0$ and hence $\widetilde\Omega_{h,j}\le0$ by Lemma~\ref{lem:eligibility}. By Lemma~\ref{lem:short_loss} it suffices to test full-dimensional cells.
For $5\le r\le7$ carry out the calculation below at every index.
For $8\le r\le13$ use $j_*(c)$ and the indices $4042-100t\le j_*(c)$ with $0\le t\le23$ integral.
For fixed $5\le r\le13$ start with the ordered simplex $s_j\le u_1\le\cdots\le u_r$, $\sum_i u_i=1$.
If $rs_j\ge1$, no full-dimensional cell remains and we take $q_{j,r}:=0$.
Otherwise use the vertex order of Lemma~\ref{lem:mass_cubature}.
Impose $u_r<\alpha_j$.
Put $h_0:=\lceil\alpha_j/s_j\rceil-1$.
A set of more than $h_0$ positions must be high.
If $r>2h_0+1$, two such sets can be disjoint, which is impossible. Take $q_{j,r}:=0$ in this case.
For sizes $2$ through $r-h_0-1$ in increasing order impose that the largest sum of that size is low.
For each remaining complementary pair with both sizes between $2$ and $h_0$, take the set of smaller index in Definition~\ref{def:loss_integrals}.
Order these sets by the smaller cardinality of the pair and then by the chosen index.
Branch on the sum being below $\alpha_j$ or above $1-\alpha_j$ and record the opposite classification for its complement.
The nonempty cells give exactly the possible collections of low subsets.

In the sign calculation for $r=5$ and $5\beta_j<1$ impose $u_1<\beta_j$ first.
For the excluded lists, every pair has sum at most $1-3\beta_j<\alpha_j$ by Definition~\ref{def:late}.
Every triple is then minimal high and $b_j=b'_j=\beta_j$.
Thus $\Omega^0_{h,j}=1-5+10=6$ and the triple terms involving $E_j(S)$ are cancelled in $\widetilde\Omega_{h,j}$.
The two smallest lengths have sum at most $2/5<(1-\beta_j)/2$, so $P_j\ge1$ and $\widetilde\Omega_{h,j}\le6-18<0$.
In all other cases the sign follows from the ordinary test by Lemma~\ref{lem:eligibility}.
For the mass calculations for every $r$ use the entire cell, without the restriction on $u_1$.

Let $\mathcal L$ be such a collection.
Away from a center start with
\[
 C_0:=\sum_{S\in\mathcal L}(-1)^{|S|}
       +2\#\{S:S\text{ minimal high},\ |S|\ge4,\ |S|\text{ even}\}.
\]
For each minimal high set $S$ of size at least three and each $i\in S$ take $x,v,y$ as in Definition~\ref{def:record}.
For the sign of $\Omega^0_{h,j}$ subtract twice the indicator of
\[
 x<b'_j,\qquad x<v<y .
\]
This gives an upper bound since $x<b'_j$ implies $A_j^*(x,v)=1$.
For the mass of $\Omega_{h,j}$ subtract twice the indicator of each of
\[
 x<b_{1705},\quad x<v<y,\quad y>\sigma_c
 \qquad\text{and}\qquad
 x<b_{1705},\quad x<y<v,\quad v<\sigma_c .
\]
This gives a lower bound by Lemma~\ref{lem:reversal}, since a record requires $x<b_{1705}$.
At a center start with zero for both calculations.
Make no subtractions for the sign, and for the mass impose also $x>b'_j$ in each of the two cases.
Indeed an extra record requires $A_j^*(x,m_0)=0$ by Lemma~\ref{lem:center} and Definition~\ref{def:correction}.

The extrema of each linear form occur at vertices.
Test the inequalities on the relative interior.
A strict inequality holds there if it holds weakly at all vertices and strictly at some vertex.
An indicator is zero if any test fails throughout, one if all hold throughout, and enclosed in $[0,1]$ otherwise.
This gives lower and upper bounds $L,U$ on the sum.
To subdivide, take the first undecided indicator in order of the subset index, then $i$, then the displayed case.
Split at its last undecided comparison, testing the lower bound on $x$ at a center immediately after the upper bound.
For the sign subdivide whenever $U>0$ and bound the sum on each side.
Rational comparison gives $U\le0$ on every resulting cell.
Lemma~\ref{lem:short_loss} covers shorter lists and Lemma~\ref{lem:eligibility} transfers the sign to the modified test.
For the mass bound with $r\ge7$, restart on each original cell.
Stop when $U\le0$ and either every indicator is constant or at least one subdivision has been made.
Bound the loss on each resulting cell by $-L$ times the upper integral bound of Lemma~\ref{lem:mass_cubature} without bisection.

For $8\le r\le13$ and any $j$ let $J:=\min(j_*(c),4042-100\lfloor(4042-j)/100\rfloor)$ and take $q_{j,r}:=q_{J,r}$ when $j<J$.
Indeed a list retained at $j$ stays retained at $J$, with the same low and high subsets and the same centers, since $\alpha_J\ge\alpha_j$ and $s_J\le s_j$.
For the sign, the upper bound at $J$ is valid at $j$ since $b'_J\le b'_j$ and hence every subtraction used in that upper bound is still available.
For the mass, the two indicators away from a center do not depend on the index.
At a center the condition $x>b'_J$ includes $x>b'_j$, so the lower bound at $J$ also applies at $j$.
On a list retained at $J$ but not at $j$ the value at $j$ is zero, and the lower bound used at $J$ is nonpositive by the subdivision test $U\le0$.
This proves the sign and the asserted integral bound at the omitted indices.

For $r=5,6$ integrate the individual terms on each cell $P$ of the low and high classification.
For a minimal high set $S$ of size at least three and a position $i\in S$ use $x,v,y,m_0$ of Definition~\ref{def:record} and put $w:=u(S)-\min_{p\in S}u_p$.
If $R_j(S,i)=1$, there is an $l$ with $1705\le l\le j$ at which $S$ is minimal high and $A_l^*(x,m_0)=1$.
Here one can take $l=j$ for a current subtraction.
Put $d:=\theta_l-0.5315$.
By Definition~\ref{def:late} we have
\[
 x<b_l\le\max\{0.261719-6d,0.2931245-91d/8\}.
\]
Indeed $s_l=0.149442-8d$ and $\omega_l=0.1436825-27d/8$.
It follows that
\[
 \max(y,w)<\alpha_l
 <\bar\alpha(x):=0.425279+\max\{2(0.261719-x)/3,32(0.2931245-x)/91\},
\]
where the first step follows by minimality of $S$ at $l$, and the second follows by solving the preceding bound for $d$ and substituting $\alpha_l=0.425279+4d$.
Intersect $P$ separately with the two systems of comparisons for the mass in the displayed order, imposing $x>b'_j$ last at a center.
Split at $43x=91\cdot0.261719-48\cdot0.2931245$, where the two affine bounds coincide.
On each part impose the larger bound first on $y$ and then on $w$.

When $r=5$ and $|S|=3$ we impose one more condition.
We can take $l$ as above with $C_l(S)=1$.
Indeed this holds for an earlier record by Definition~\ref{def:record}.
For a current subtraction take $l=j$ and use the smaller of the two complementary lengths for the split in Definition~\ref{def:cuts}.
It exceeds $s_j$ by unique factorization and the two lengths are distinct.
Each translated sum is low or high by retention.

Write $A:=\bar\alpha(x)$.
The condition on the split remains true upon replacing $\alpha_l$ by $A$, since this increases the upper bound for low sums and decreases both $s_l$ and the lower bound for high sums.
If $A\ge\alpha_j$ on the whole cell, the split is automatic by the same argument at $j$.
Otherwise impose $2-y<4A$, split at the comparison of the largest length of $S$ with the sum of the other two and take $t_1,\ldots,t_6$ as in Lemma~\ref{lem:short_loss}.
For $h$ from six down to zero test
\[
\begin{aligned}
 1+t_h&<3A &&(h>0),\\
 2-2t_{h+1}-y&<2A &&(h<6),\\
 1+t_h-t_{h+1}&<2A &&(0<h<6).
\end{aligned}
\]
These are the comparisons for the split in that lemma with $s_l$ replaced by $1-2A$.
At each $h$, pass a cell whose intersection with the system has zero volume to the next $h$ without subdivision.
Otherwise take the intersection and pass the remaining parts in order of the first failed comparison.
For each resulting cell triangulate by Lemma~\ref{lem:mass_cubature}.
For both $r=5$ and $r=6$ use twice the upper bound of Lemma~\ref{lem:recursive_cubature} times the volume on each simplex.

Sum over $S,i$.
At a center this bounds the loss by Lemma~\ref{lem:center}.
Elsewhere one must also integrate the constant $-C_0$ over $P$ against the same density.
Use the lower bound of Lemma~\ref{lem:recursive_cubature} for $C_0>0$ and its upper bound for $C_0<0$.
For each $r$ let $q_{j,r}$ be the sum of these rational upper bounds over its cells.
Thus $q_{j,r}\ge\ell_{j,r}$ by Definition~\ref{def:loss_integrals}.
\end{proof}

\begin{lemma}\label{lem:remaining}
Fix $0<s<1$ and $0<t\le1$.
For $r\ge1$ integrate $1/(z_1\cdots z_r)$ on $s\le z_1\le\cdots\le z_r$ of sum $t$ in the first $r-1$ coordinates, with the value $\ind_{\{t\ge s\}}/t$ for $r=1$.
The sum of these integrals is at most $1/s$.
\end{lemma}
\begin{proof}
For $t<s$ all terms vanish. Otherwise write $I_r$ for the integral with $r$ coordinates.
We have
\[
 tI_r=\frac1{(r-1)!}\int_{\substack{z_i\ge s\\z_1+\cdots+z_{r-1}\le t-s}}
 \prod_{i=1}^{r-1}\frac{\d z_i}{z_i}
 \le\frac{(\log(t/s))^{r-1}}{(r-1)!},
\]
where the first step follows by averaging over all permutations and cancelling one factor in each term of $t=\sum_i z_i$, and the second step follows by extending to $[s,t]^{r-1}$.
The sum of the upper bounds is $t/s$ by the exponential series.
\end{proof}

\begin{lemma}\label{lem:pair_loss}
For $1705\le j\le j_*(c)$, the contribution of $18P_j$ to the mass is at most
\[
 D_j^{\rm pair}:=\frac{18(1-5\beta_j)_+^2}{16s_j\beta_j^2},\qquad z_+:=\max(z,0).
\]
\end{lemma}
\begin{proof}
For $5\beta_j\ge1$ no pair qualifies.
Otherwise put $x\le y$ for the two marked lengths.
At least one length remains since the pair is low.
Sum over the ranks of $x,y$ in the ordered list of Lemma~\ref{lem:mass_law}.
For a fixed ordered list of remaining lengths and distinct marks the merging order is unique off the equalities, which have measure zero.
Drop all the remaining tests except the lower bound $s_j$ on those lengths.
By Lemma~\ref{lem:remaining} at $t=1-x-y$ the mass in question is at most
\[
 \frac{18}{s_j}\int_{\substack{\beta_j\le x\le y\\x+y<(1-\beta_j)/2}}\frac{\d x\,\d y}{xy}
 \le\frac{18}{s_j\beta_j^2}\frac{(1-5\beta_j)^2}{16},
\]
where the inequality follows from $xy\ge\beta_j^2$ and the area of the triangle.
\end{proof}

\begin{definition}\label{def:rho}
Put $\mathcal D_j:=(5A_j-2)^4/(720(1-2A_j)(A_j/2)^4)$ for $0\le j\le1705$ as in Lemma~\ref{lem:early}.
For $1706\le j\le j_*(c)$ take $\mathcal D_j:=D_j^{\rm pair}+\sum_{r=3}^{13}q_{j,r}$ from Lemmas~\ref{lem:short_loss}, \ref{lem:poly} and~\ref{lem:pair_loss}.
For $0\le j\le j_*(c)$ set $w_j:=\lfloor10^6(1-\mathcal D_j)\rfloor$ and put $\rho_j:=10^{-6}w_j$ for $j\ge1$.
Put $\rho_0:=1-10^{-10}$.
When specifying the choice of $c$ we write $f_{i,j}(c)$, $\nu_j(c)$, $w_j(c)$ and $\rho_j(c)$.
\end{definition}

\begin{lemma}\label{lem:ordered}
For each $i$ and each $c\in\mathcal C_*$ we have $\pi_{a_i}\ge f_{i,0}\ge\cdots\ge f_{i,j_*(c)}$ and $\nu_j\ge\rho_j\ge0.221862$ for all $0\le j\le j_*(c)$.
For large $X$ each prime factor of each integer in the support of any of the sequences exceeds $X^{0.06667}$.
\end{lemma}
\begin{proof}
For $0\le j\le1705$ the five-prime sets are nested by Definition~\ref{def:five}.
In particular $A_{1574}=0.426320<A_{1575}=0.426324$ and $A_{1586}=0.4264904<A_{1587}=0.4268826$.
By Lemma~\ref{lem:early}, $\nu_j\ge1-\mathcal D_j$ for $0\le j\le1705$ in Definition~\ref{def:rho}.
For $j\ge1706$ the test is one on primes and zero on products of two primes.
We have
\[
 \nu_j\ge1-\sum_{r=3}^{13}\ell_{j,r}-D_j^{\rm pair}
 \ge 1-\sum_{r=3}^{13}q_{j,r}-D_j^{\rm pair}
 =1-\mathcal D_j,
\]
where the first step follows by integrating $\widetilde\Omega_{a_i,j}\ge\Omega_{a_i,j}-18P_j$ with Lemmas~\ref{lem:mass_law} and~\ref{lem:pair_loss}, the second step follows from Lemmas~\ref{lem:short_loss} and~\ref{lem:poly}, and the third step follows from Definition~\ref{def:rho}.
For each $j$ sum the terms of $\mathcal D_j$ in exact rational arithmetic before rounding.
For each $c$ integer division gives $w_0=999999$, $w_{1705}=998303$ and $\sum_{j=0}^{1705}w_j=1705369401$.
For $c=0$ we have $w_{1706}=906753$, $w_{4060}=221862$ and $\sum_{j=1706}^{4060}w_j=1478494944$.
The smallest of the integers for $1706\le j\le j_*(c)$ and $c\in\mathcal C_*$ is $221862$.
At $j=0$ we have $\mathcal D_0<10^{-10}$ by substitution of $A_0=0.4002964$.
This proves $\nu_j\ge\rho_j\ge0.221862>0$ for every $j$.

We check $\Psi_{a_i,1705}\ge\Omega_{a_i,1705}$.
At $1705$ there are no earlier records, so $\Omega_{a_i,1705}=\Omega^0_{a_i,1705}$.
On the five-prime row for $A:=A_{1705}=0.4277258$ we have
\[
 1-2A<u_i<(4A-1)/3<b_{1705},
\]
where the first step follows by pairing the other four primes, the second step follows by adding the four pair inequalities containing $i$, and the last step follows by substitution.
Every pair sum exceeds $1-3A/2>b_{1705}$ by adding the three pair inequalities on the complementary triple.
All lengths exceed $s_{1705}=1-2A$.
All pairs are low at $1705$, and the minimal high sets are exactly the ten triples.
Fix a distinguished position and partition the other four positions into two pairs.
Both pair sums exceed its length, and the two sums differ by unique factorization.
Exactly the smaller pair together with the distinguished position gives a subtraction.
There are three partitions per position, so the value is $1-5+10-2\cdot5\cdot3=-24$.
On every other composite the new value is nonpositive by Lemmas~\ref{lem:eligibility} and~\ref{lem:poly}.

We next show that $\Omega_{a_i,j}$ is nonincreasing on lists already retained for $1705\le j\le j_*(c)$.
Once retained, a list stays retained and the low and high classifications do not change.
If the list has a center and at least four low singletons, use Lemma~\ref{lem:center}.
For each distinguished position, the difference $R_j(S,i)-A_j^*(x,m_0)$ is nondecreasing and $\chi(x,v,y)$ is fixed.
Indeed an extra record persists and the current indicator stays zero after it first vanishes.
For three low singletons use $-2(1-A_j^*)$.
A list with a high singleton has the same value at every later test.

It remains to consider at least four low singletons without a center.
Use the expression in Lemma~\ref{lem:reversal}.
For a subtraction take $x,v,y$ as in Definition~\ref{def:record} with $\chi(x,v,y)=1$.
The complement of $S$ has at least two positions, since a single position would be a center by minimality of $S$.
Divide the complement into two nonempty blocks and let $d$ be the smaller of their lengths.
The lengths differ by unique factorization and each exceeds $s_j$.
For every nonempty proper subset $T$ of $S$, adjoining the smaller block gives a set of length $d+u(T)$ which is low or high.
Thus $C_j(S)=1$ by Definition~\ref{def:cuts}, and even a subtraction using the current indicator is recorded for all later indices.
The other contributions are unchanged.
We pass from $\Omega_{a_i,j}$ to $\widetilde\Omega_{a_i,j}$ on a list already retained at $j-1$.
The count $P_j$ is nondecreasing since $\beta_j$ decreases and each low pair stays low.
For a triple already in $\mathcal T_{j-1}$, every $A_{j-1}^*(x,m_0)$ with $\chi(x,v,y)=1$ is zero.
Indeed $v\ge2\beta_{j-1}>\sigma_c$, and $v<y$ forces $5\beta_{j-1}<1$ as in Lemma~\ref{lem:eligibility}.
Thus no record with $\chi=1$ can start at $j$, and $E_j(S)=E_{j-1}(S)$.
For $S\in\mathcal T_j\setminus\mathcal T_{j-1}$ its smallest position has length below $\beta_{j-1}$.
Whenever $E_j(S)>0$ the pair assigned in Lemma~\ref{lem:eligibility} is therefore new in $P_j$.
The same count of at most nine summands per pair gives
\[
 2\sum_{S\in\mathcal T_j}E_j(S)-2\sum_{S\in\mathcal T_{j-1}}E_{j-1}(S)
 \le18(P_j-P_{j-1}).
\]
This proves the ordering on retained lists.
Newly retained composites have nonpositive value by Lemmas~\ref{lem:eligibility} and~\ref{lem:poly}.
The value on primes is always one.
At $1705$ we have $5\beta_{1705}>1$, so $\widetilde\Omega_{a_i,1705}=\Omega_{a_i,1705}$.
In particular $f_{i,1705}\ge\widetilde\Omega_{a_i,1705}\ge f_{i,1706}$.

Finally the five-prime row has lengths above $1-2A$, and every later test has lengths at least $s_{4060}=0.0666756$.
Since the shifts are fixed, the asserted prime factor bound follows.
\end{proof}

\subsection{A correction on products of three primes}

We recover part of the loss in Lemma~\ref{lem:short_loss} by fixing the smallest prime and using two smooth factors.
We keep subtractions on longer lists by marking selected positions.

\begin{definition}\label{def:three_extra}
For $1706\le j\le4060$ put $a:=\alpha_j$, $s:=s_j$ and
\[
 \xi^*_j:=(s+2-3\theta_j+(2\theta_j-1)/16-0.000010)/2 .
\]
For $x<v<z$ of sum one impose the common conditions
\[
 x<\xi^*_j,\qquad z<a,\qquad A_j^*(x,v)=0 .
\]
Let $L_j$ be the region given by these conditions, $a-2s<v<x+s$ and at least one of
\[
 v>2a-2x-s,\qquad x>a-\beta_j .
\]
Let $U_j$ be the region given by the common conditions and
\[
 v>x+s,\quad 0.207<x<0.27,\quad z<0.426,\quad x>z-0.206,\quad a<F(x,v),
\]
where we put $\mathcal W:=\{x>0.210,\ v>1/3\}$,
\[
\begin{aligned}
 F_1&:=(1+v)/3, & F_2&:=(1+v+2x)/4,\\
 F_3&:=(0.799275+x+v)/3, & F_4&:=\min(0.4655,(1+z)/3),\\
 F_5&:=x+2v/3
\end{aligned}
\]
and use the function
\[
 F(x,v):=
 \begin{cases}
  \min(F_3,F_4,F_5)&(x,v)\in \mathcal W,\\
  \max(F_1,F_2)&(x,v)\notin \mathcal W.
 \end{cases}
\]
Call a triple active at $j$ if it belongs to $L_j\cup U_j$.

For $m\in I_{a_i}^*$ use the retained lists of Definition~\ref{def:low_high}.
Set the following counts to zero off these lists.
Let $D_j^+$ count a list of three primes once if its lengths in increasing order are active.
Let $D_j^-$ count partitions into a singleton of length $x$ and two nonsingleton blocks $V,Z$ of lengths $v,z$, respectively, with $(x,v,z)\in U_j$.

For $D_j^*$ choose a position of length $x$ and two other positions of lengths $q<r$ with $q<\beta_j$.
Put $z:=q+r$ and $v:=1-x-z$.
Require that for some $1706\le l<j$ we have
\[
 (x,v,z)\in U_l,\qquad q>s_l,\qquad x+r<\alpha_l .
\]
Require also that $x\ge\xi^*_j$ or $a\ge F(x,v)$.
Count the choice only once, independently of the number of such $l$.

For $D_j^{\rm w}$ choose a position of length $x$ and two other positions of lengths $d_1<d_2$.
Put $v:=d_1+d_2$ and $z:=1-x-v$.
Require that for some $1706\le l<j$ we have $(x,v,z)\in U_l$ and
\[
 v<\alpha_l-s_l,\qquad x+d_1+s_l<\alpha_l,\qquad x+d_2<\alpha_l .
\]
Require $\min(d_2,x)-d_1>s_l$ for the same witness and require $x\ge\xi^*_j$ or $a\ge F(x,v)$.
Again count each choice only once.

Let $D_j^{(2)}$ count pairs of lengths $q<r$ with $q>\beta_j$ and $q+r<0.426$.
For such a pair put
\[
 z:=q+r,\quad d:=1-a-z,\quad t:=1-z-2\max(0.207,z-0.206).
\]
Let $D_j^{(3)}$ count choices of the pair and another position of length $p$, with weight $1/2$ if $p<a-z$, weight one if $d<p<t$ and weight zero otherwise.
Put $D_{i,j}:=2(D_j^+-D_j^--D_j^*-D_j^{\rm w}-D_j^{(2)}-D_j^{(3)})$ for $1706\le j\le4060$ and $D_{i,j}:=0$ for $j\le1705$.

For $1705\le l<4060$ let $\mathcal B_l$ contain the polygon in $x,z$ with $v:=1-x-z$ given by
\[
\begin{aligned}
 \max(0.207,b_{l+1})&<x<\min(0.27,b_l,\xi^*_{l+1}),\\
 v&<z<\min(0.426,x+0.206,2(\alpha_l-x)),\\
 v&>\alpha_{l+1}-s_{l+1}.
\end{aligned}
\]
For $l\ge2971$ include the second polygon obtained by replacing the last inequality by
\[
 1/3<v<\alpha_{l+1}-s_{l+1},\qquad x>0.210,\qquad
 \alpha_{l+1}<\min(F_3,F_4,F_5).
\]
These are the only polygons in $\mathcal B_l$.
Write $u:=\alpha_l-x$ throughout $\mathcal B_l$ and set
\[
 (t,y):=\begin{cases}(z,v)&z<\sigma_c,\\(v,z)&z>\sigma_c.\end{cases}
\]
Let $Y_j(c)$ count the following choices on retained lists.
Choose a position of length $x$ and two other positions of lengths $q<r$.
Require that $q+r=t$ and the remaining total is $y$ for a point of $\mathcal B_l$ with $1705\le l<j$ and $r<u$.
The two totals determine $v,z$ by sorting them, and $x$ determines at most one $l$.
Set $Y_j(c):=0$ off retained lists and for $j\le1705$.
Put $f^\sharp_{i,j}:=f_{i,j}+D_{i,j}+2Y_j(c)$.
Denote its mass by $\nu^\sharp_j$, retaining the argument $c$ when needed.
With $\rho_j$ from Definition~\ref{def:rho} and $\Delta_j,\Lambda_j(c)$ from Definition~\ref{def:three_mass} put $\rho^\sharp_j:=\rho_j+\Delta_j+\Lambda_j(c)$.
\end{definition}

\begin{lemma}\label{lem:three_partitions}
On a retained list let $J$ count partitions into a singleton of length $x$ and blocks $V,Z$ of lengths $v,z$ with $(x,v,z)$ active.
In each partition let $m_Z$ count positions of length $p$ in $Z$ satisfying $v+p<a$.
Let $K_V$ count the partitions with $V$ split, meaning that it has at least two positions.
Let $K_P$ sum $m_Z$ over all partitions, $K_{VP}$ sum $m_Z$ over those in $L_j$ with $V$ split, and $K_Z$ sum $1-m_Z$ over those in $U_j$ with $Z$ split.
Then
\[
 D_j^+-D_j^-=J-K_V-K_Z-K_P+K_{VP}.
\]
In $U_j$ we have $z<2\beta_j$.
In this region a split $V$ has two positions, and a split $Z$ with $m_Z=0$ has two positions.
If in this region $V$ splits and $v+p<a$ with $p$ in $Z$, the smaller length $d_1$ in $V$ satisfies $x+p+d_1<a$ and $\min(d_2,x)-d_1>s$ with $d_2:=v-d_1$.
If two positions of lengths $p,p'$ contribute to $m_Z$, then $e:=z-p-p'>0$, both $x+p+p'$ and $x+e$ are low, and $\min(p+p',e)<\beta_j$.
In each choice counted by $K_{VP}$, if $d_1$ is the smallest length in $V$ and $d_2:=v-d_1$, then $d_2<\beta_j$ and $x+p+d_1<a$.
\end{lemma}
\begin{proof}
Nonconstant rational equalities on the lengths are excluded by unique factorization as in Lemma~\ref{lem:short_loss}.
Write $\beta:=\beta_j=0.8996375-3a/2$.
Every active triple has $x>b'_j\ge\beta$.
We first check the ranges used below.
In $L_j$ we have $1-a-x<v<x+s$, hence $x>a/2$.
Substitution in Definition~\ref{def:late} gives
\[
 \xi^*_j>a/2\ \Longrightarrow\
 a<0.462,\quad \xi^*_j<3s,\quad 3\xi^*_j<1-a+2s .
\]
Consider $U_j$. We check the alternatives $a<F_1$, $F_1<a<F_2$ and $\max(F_1,F_2)<a$ separately.
In the first case $a<F(x,v)$ holds throughout since $F_1<\min(F_3,F_4,F_5)$ on $\mathcal W$, by $x>0.210$, $v<\min(z,(1-x)/2)$ and $3(F_5-F_1)=2x-z>0$.
In the second case membership in $\mathcal W$ introduces no further restriction, as shown below.

In the first case $m_Z=0$ since every length exceeds $s$.
Here $x<1-2(a-s)=3s$, so $x>0.207$ gives $a<0.4655$.
Thus $a+\beta>2/3$ and
\[
 2v>2(a-s)>3(a-x),\qquad z<2-3a-x<2\beta,
\]
where the first and third inequalities follow from $v>a-s$, the second follows from $a+x>a+\beta$, and the fourth follows from $x>0.207$.

In the second case $2a-2x-s<v<a-s$, which implies $x>a/2$.
Thus the same bounds on $\xi^*_j$ apply.
In particular $v>1-a-x>a-2s$ since $z<a$ and $x<3s$.
Also $x+s<v<a-s$ gives $a-x>2s$, so $2v>4(a-x)-2s>3(a-x)$.
For $a\le0.4577$ we have $2\beta\ge0.426175>z$.
For $a>0.4577$ substitution gives $\xi^*_j<0.236$, hence $a-x>0.200725$.
In this case
\[
 z=1-x-v<2-4a+x<1.799275-3a=2\beta,
\]
where the first step uses the total length, the second follows from $v>2a-2x-s$, the third follows from $a-x>0.200725$, and the fourth follows from the formula for $\beta$.

The bound $x<3s$ gives $z>(1-x)/2>a-s$.
Consequently $a<F_4$ and $a<F_3$, the latter being equivalent to $z<2\beta$. We also have $a<F_5$ by $2v>3(a-x)$.

In the third case $(x,v)\in \mathcal W$ and $a<\min(F_3,F_4,F_5)$.
Thus $a<0.4655$ and $a-s<z<2\beta$.
Substitution in $\xi^*_j$ gives $2x-2s<1/3$ and $3a+x-1<2/3$.
We have $v>1/3>a-2s$ and $2v>3(a-x)$ since $a<F_5$.

Thus every active triple has $a<0.4655$, $\beta>0.201$ and $z>a-s$.
Indeed in all cases other than the third part of $U_j$ we have $x<3s$ and hence $z>(1-x)/2>a-s$.
The union of the singleton and $V$ is high since $z<a$.
Removing one position leaves a set of length at most $1-z-s<1-a$, which is low by retention.
Thus this union is minimal high.
When $m_Z=0$ the singleton with $Z$ is also minimal high since $v+p>1-a$ for each position of length $p$ in $Z$, by retention.
In such a minimal high union with a block of length $w$, each position in the block has length greater than $x+w-a$.
In $U_j$ this permits at most two positions in the block since $2w\ge2v>3(a-x)$.

A singleton $Z$ gives $m_Z=0$ since $v+z=1-x>1-a$.
In $L_j$ a split $Z$ has a smallest length $p$ satisfying
\[
 v+p\le v+z/2=(1-x+v)/2<1-a ,
\]
where the first step follows from the split, the second follows from $x+v+z=1$, and the third follows from $v<x+s$.
Thus $v+p<a$.
Whenever $m_Z>0$ we have
\[
 2v>3a+x-1,\qquad v>2x-2s .
\]
In the third part of $U_j$ these follow from $v>1/3$ and the two strict bounds just proved.
In every other possible case $3x<1-a+2s$ and $v>1-a-x$ give both inequalities.
If two positions of lengths $p,p'$ contribute to $m_Z$ then
\[
 x+p+p'<x+2(a-v)<1-a,
\]
where the first step follows from the two low sums and the second from $2v>3a+x-1$.
Hence $x+p+p'<a$ by retention.
But $v+p+p'>a$ since $v>a-2s$, so $v+p+p'$ is high.
This rules out $L_j$ since there $v<x+s$ and $x+p+p'+s<1-a$.
In $U_j$ the remaining length $e:=z-p-p'$ is positive since $x+z>1-a$, and $x+e<a$ by complementation.
Since $e+p+p'=z<2\beta$, the smaller of $e$ and $p+p'$ is below $\beta$.

Suppose $V$ splits and $v+p<a$ with $p$ in $Z$.
Take $d_1,d_2$ as in the statement and put $e:=z-p$.
By minimality $x+d_i<a$, and $x+e>1-a$ by complementation.
If both $x+p+d_i$ exceeded $a$, both would be high.
Their complements would give $e+v/2<a$.
Combining this with $x+e>1-a$ gives $v<2x-2s$, a contradiction.
Thus $x+p+d_1<a$.
Adding $x+d_2<a$ gives $2x+s+v<2a$.
In $U_j$ this requires the third case.
In this case we have
\[
 x+d_2>2x+v+1-3a>0.410725>a-s,
\]
where the first step follows from $d_2=v-d_1$, $x+p+d_1<a$ and $p>s$, the second from $a<F_3$ and $x>0.210$, and the third from $s=1-2a$.
Thus $x+d_2+p$ is high by retention.
Subtracting $x+d_1+p$ and $v+p$, respectively, gives $d_2-d_1>s$ and $x-d_1>s$ since both subtracted sums are low.
In $L_j$ the inequality $2x+s+v<2a$ forces the second alternative of that region, hence $d_2<a-x<\beta$.

In $L_j$, $m_Z$ is exactly the indicator that $Z$ splits.
Thus inclusion and exclusion count just the partitions with two singleton blocks.
In $U_j$, $K_P+K_Z$ on that region counts each partition with $Z$ split once.
Subtracting also $K_V$ leaves one for two singletons and minus one for two split blocks.
With three singletons increasing order gives a unique partition.
This proves the identity and the assertions on simultaneous splits.
\end{proof}

\begin{lemma}\label{lem:strip_record}
For $(x,z)\in\mathcal B_l$ the triple $(x,v,z)$ belongs to $U_{l+1}$, and $A_l^*(x,v)=1$.
For each choice in $Y_j(c)$ the three marked positions form a minimal high triple $S$ at $l$ with $C_l(S)=1$, and the position of length $x$ contributes one to $E_j(S)$.
Also $q<\beta_j$ for $j\le j_*(c)$.
\end{lemma}
\begin{proof}
We have $z<\alpha_l$, $v>x+s_l$ and $x>z/2$ by the bounds on $z$ and $x>0.207$.
On the first polygon $v>\alpha_{l+1}-s_{l+1}>\alpha_l-s_l$, so the inequalities on $x$ give $A_l^*(x,v)=1$ and $A_{l+1}^*(x,v)=0$.
Also $\alpha_{l+1}<(1+v)/3$, so the first case in the proof of Lemma~\ref{lem:three_partitions} gives membership in $U_{l+1}$.
On the second polygon $b'_l=b_l$ and $b'_{l+1}=b_{l+1}$ since $l\ge2971$.
Thus $b_{l+1}<x<b_l$ gives the same two indicators, and the cuts defining this polygon give $\alpha_{l+1}<F(x,v)$.
This proves membership in $U_{l+1}$ in both cases.

The three marks have lengths above $s_l$ since $q>t-u=1-y-\alpha_l>s_l$.
Their total is high at $l$ and each pair is low since $t<\alpha_l$ and $r<u$.
Split $y$ into two equal pieces.
Both exceed $s_l$ since $y\ge v>0.304$ and $s_l<0.145$.
Each forms a low pair with every mark, since $y/2\le z/2<\min(x,u)$ and $r<u$.
These strict inequalities persist under a sufficiently small perturbation into unequal pieces.
For the smaller piece $d$ all sums with one mark are low and all sums with two marks high by complementation.
Thus $C_l(S)=1$.
The record persists and $\chi(x,t,y)=1$ by the choice of $t,y$ and $x<v<z$.
This gives the asserted summand of $E_j(S)$.
Finally $v<(1-x)/2<0.3965<\sigma_c$.
Thus $t<\sigma_c<2\beta_j$ by Definition~\ref{def:exchange}, and $q<t/2$.
\end{proof}

\begin{lemma}\label{lem:three_order}
For each $i$ and $c\in\mathcal C_*$ we have
\[
 \pi_{a_i}\ge f^\sharp_{i,0}\ge\cdots\ge f^\sharp_{i,j_*(c)},\qquad
 f^\sharp_{i,j}\in\mathcal E_{i,0}^*(d_j^+).
\]
The masses exist and are independent of $i$.
Every prime factor on the support exceeds $X^{0.06667}$ for large $X$.
\end{lemma}
\begin{proof}
We first prove the distribution assertion for the counts of Lemma~\ref{lem:three_partitions} and $D_j^*,D_j^{\rm w},D_j^{(2)},D_j^{(3)}$.

For $K_V$ mark the singleton and all of $V$.
Set aside the smallest prime of $V$.
Its length is at most $v/2<(1-x)/4<\beta_j$ since $x>b'_j\ge\beta_j>0.201$.
For $K_Z$ mark the singleton and all of $Z$.
When $m_Z=0$ set aside its smallest prime, of length below $\beta_j$ since $z<2\beta_j$.
In both cases deletion leaves a low product by minimality.
The weight for $m_Z=1$ is zero.
For $m_Z\ge2$ keep weight $1-m_Z$ and take the two smallest positions contributing to $m_Z$, of lengths $p,p'$.
Partition $Z$ into this pair and the remainder.
Set aside the product of the shorter block.
Its length is below $\beta_j$, and the sum of the remaining marks is low by Lemma~\ref{lem:three_partitions}.
For $K_{VP}$ mark the singleton, the indicated position of length $p$ and all of $V$.
Set aside the product of all positions in $V$ except its smallest.
Its length $d_2$ is below $\beta_j$, and the remaining marks have low sum $x+p+d_1$ by the same lemma.
For $D_j^*$ mark the indicated three primes and set aside the one of length $q$.
Here $q<\beta_j$ by definition and $x+r<\alpha_l\le a$.
For $D_j^{\rm w}$ mark $x,d_1,d_2$ and set aside $d_1$.
Indeed the witness has $2x+s_l+v<2\alpha_l$, so it belongs to the third case and $x>0.210$.
Thus $d_1<(v-s_l)/2<(0.395-0.069)/2<0.194<\beta_j$, and $x+d_2<\alpha_l\le a$.
For $D_j^{(2)}$ the two marked primes already form a low product since $0.426<a$.
For $D_j^{(3)}$ also mark the indicated prime of length $p$ and set it aside.
Indeed $p<\beta_j$ since $a-z<0.079$ and $t<1-2\beta_j-0.414<\beta_j$, using $\beta_j>0.19534$.
The same bounds hold through index $4069$ of Definition~\ref{def:end_signed}.
For $Y_j(c)$ mark $x,q,r$ and set aside the prime of length $q$.
Lemma~\ref{lem:strip_record} gives $q<\beta_j$ and $x+r<\alpha_l\le a$.
In each case the complement is nonempty and all comparisons other than retention concern only the marks and the total.
Keep the low product test when removing the exclusion of balanced subsets.
The argument for $K$ in Lemma~\ref{lem:later} now applies with one rough integer.
For the products set aside in $K_Z$ and $K_{VP}$, keep the individual marked prime factors in the separated boxes.
At a crossing this preserves the required Siegel--Walfisz property, and without a crossing the smooth factor has exponent at least $1-\alpha'_j-\beta_j-o(1)$ as required.

For $J$ mark the prime of length $x$ and take the two rough factors corresponding to $V,Z$.
For $K_P$ mark also the prime of length $p$ and delete it from the second rough factor.
The remaining product in $Z$ is nonempty.
In both counts the marked positions and the two ordered rough products determine the partition and any distinguished position.
All tests on the block lengths use $z$ before deletion.
The sum of $x$ and either rough length is high, since $z<a$ and, for the second length, $v<a$ or $v+p<a$.

Remove the exclusion of balanced subsets and expand the two rough factors separately as in Lemma~\ref{lem:later}.
The boundary estimates there apply since the new cuts are rational linear inequalities on a bounded number of lengths and each original prime has length at least $s$.
Let $n_1,n_2$ be the smooth exponents.
If $x+n_i<\alpha'_j$, restore small parts of its own block up to the first crossing of $\alpha'_j$.
This crossing exists by the high sum before expansion.
At a crossing or if $x+n_i$ is already between $\alpha'_j$ and $1-\alpha'_j$ use Lemma~\ref{lem:gain} at $\theta'_j$.
There are at most two final parts below $0.02$ in exponent, so each group of exponent at least $\alpha'_j-o(1)$ contains a factor of exponent at least $0.019$ as in Lemma~\ref{lem:later}.

Otherwise $1-\alpha'_j-x-o(1)\le n_i\le a+o(1)$ for both $i$.
For the exponent $w$ of the remaining product we have
\[
\begin{aligned}
 w&=1-n_1-n_2+o(1)\\
 &\le2x-s'_j+o(1)\\
 &\le 2-3\theta_j+(2\theta_j-1)/16-0.0003916+o(1)\\
 &<2-3\theta'_j+(2\theta'_j-1)/16-0.000005,
\end{aligned}
\]
where the first step follows from the total scale, the second follows from the two lower bounds, the third follows from $x<\xi^*_j$ and $s'_j=s+0.0003816$, and the fourth follows by substituting $\theta'_j=\theta_j+0.000096$.
The remaining coefficient includes the marked primes and all small parts and is divisor bounded with the logarithmic factors of Lemma~\ref{lem:expansion}.
As $a<0.4655$ and $\theta'_j\le0.5419418$, Lemma~\ref{lem:two} applies at $t:=\theta'_j$ with $C:=k$.
Summation over the separated boxes proves the distribution assertion.

On a retained three-prime list with all singletons low the old value is $-2(1-A_j^*(x,v))$ by Lemma~\ref{lem:short_loss}.
The correction enlarges the set where $A_j^*=1$ by adjoining $L_j\cup U_j$.
In describing this union with the old set we may omit the common test $A_j^*=0$.
We may also omit $v>x+s$ in $U_j$.
Indeed $v<x+s$ and $z<a$ imply $x>a/2$, so $x<\xi^*_j<3s$ and $v>1-a-x>a-2s$.
If $a-s<v<x+s$, then $x>a-2s$ and $2a-2x-s<1-a-x<v$.
If $v<a-s$ and $a<F(x,v)$ outside $\mathcal W$, we again have $v>2a-2x-s$.
Inside $\mathcal W$ we have $2a-2x-s=1-2(x+s)<1-2v<v$, where the first inequality follows from $v<x+s$ and the second from $v>1/3$.
Thus in both cases the first alternative of $L_j$ holds.
The resulting indicator is nonincreasing since $a$ increases and $s,\beta_j,\xi^*_j,b_j,b'_j$ decrease.
Here $z<a$ holds throughout by retention and the low classification of the singletons.

On retained lists of three low singletons $D_j^{(2)}=D_j^{(3)}=0$ since all pairs are high.
The counts $D_j^-,D_j^*,D_j^{\rm w}$ vanish on lists of at most three primes since both kinds of marks leave positive complementary totals.
On a list already retained at the preceding index the counts $D_j^{(2)},D_j^{(3)}$ are nondecreasing, since $d$ decreases while $t$ is fixed.
A choice in $D^*$ persists as long as $q<\beta_j$.
A partition in $D^-$ persists until one of $x<\xi^*_j$, $a<F(x,v)$ fails, since $s$ decreases and $A_j^*=0$ persists.
At the first failure, consider $m_Z$ at the preceding index.
If $m_Z>0$, let $d_1<d_2$ be the two lengths in $V$.
Lemma~\ref{lem:three_partitions} gives $x+d_1+p<\alpha_{j-1}$ for a contributing position of length $p>s_{j-1}$, and $\min(d_2,x)-d_1>s_{j-1}$.
Also $x+d_2<\alpha_{j-1}$ by minimality, and $v<\alpha_{j-1}-s_{j-1}$.
Thus the three marks $x,d_1,d_2$ enter $D_j^{\rm w}$, were absent before the failure, and determine the preceding partition uniquely.
They persist thereafter because the condition on $x,a$ persists.
For $m_Z=0$ write $q<r$ for the two lengths in $Z$.
Then $x+r$ is low by minimality.
At the first failure, if $q<\beta_j$, the distinguished position of length $x$ and the pair of lengths $q,r$ enter $D^*$ with the preceding index as witness.
They determine the old partition uniquely and were absent from $D^*$ before the failure.

Every loss from $D^-$ with $m_Z=0$ or from $D^*$ with $q>\beta_j$ has $q<\beta_{j-1}$, using $q<z/2<\beta_{j-1}$ on a preceding active partition.
The pair $q,r$ is therefore new in $D_j^{(2)}$.
For this pair there are at most two possible distinguished positions, since each has length greater than $0.207$ and $1-q-r<1-2\beta_j<0.611<3\cdot0.207$.
For each such position the two preceding counts are disjoint by their conditions on $a,x,v$ at the preceding index.

If there are two such positions of lengths $x,x'$, each satisfies $x+r<\alpha_l$ and $x<\xi_l^*$ at its own witness $l$.
In particular $x<0.264$, since $r>0.194$ when $\alpha_l\le0.458$, and $\xi_l^*<0.24$ when $\alpha_l>0.458$.
The same holds for $x'$.
Thus $x+x'<0.528<1-a$ since $a<0.4701$, so this sum is low.
For $z,d,t$ from Definition~\ref{def:three_extra} the remaining total $w:=1-z-x-x'$ satisfies
\[
 d<w<t,
\]
by the low sum and the two lower bounds on $x,x'$ in $U_l$.
If there is one remaining position take $p:=w$.
If there are more, each remaining length $p$ is less than $t-s<d$, since $a-s<0.414$.
Then $z+p$ is low by retention.
In the first case the position has weight one, and in the second case at least two positions have weight $1/2$ each. Thus $D_j^{(3)}$ gains at least one from the new pair.
Thus $D_j^-+D_j^*+D_j^{\rm w}+D_j^{(2)}+D_j^{(3)}$ is nondecreasing on longer retained lists.
At $1706$ the correction vanishes since $2\beta_{1706}>0.426$ and $\xi^*_{1706}<b'_{1706}$.

Now add $2Y_j(c)$.
On a previously retained list only the choices with $l=j-1$ are new.
If the complementary block of length $y$ splits, such a choice gives a new partition in $D_j^-$ by Lemma~\ref{lem:strip_record}.
It was absent at $l$ since $A_l^*(x,v)=1$.
The assignment is injective since $z$ and $\sigma_c$ fix which of the two blocks is marked.
No new partition in $D_j^-$ was used to cover any earlier loss.
If the complement is a singleton, the list has four positions and this singleton is a center, since each pair of the other three marks is low at $l$.
By Lemma~\ref{lem:center} the ordinary value is zero at both indices.
The summand in $E_j(S)$ from Lemma~\ref{lem:strip_record} is new since $A_l^*(x,v)=1$.
It contributes a decrease of two in the old test since $q<\beta_j$ excludes $S$ from $\mathcal T_j$.
Distinct choices give distinct summands, and all other record subtractions at this center persist by the proof of Lemma~\ref{lem:ordered}.
This proves the ordering on previously retained lists.

For a newly retained list with a choice in $Y_j(c)$ we have at least four positions.
Each choice cancels a distinct subtraction in $\widetilde\Omega_{a_i,j}$ outside $\mathcal T_j$ by Lemma~\ref{lem:strip_record}.
Thus the resulting value is at most $\Omega^0_{a_i,j}$, which is nonpositive on these composites by Lemmas~\ref{lem:short_loss} and~\ref{lem:poly}.
On every other newly retained list a positive correction only replaces $-2$ by zero on three low singletons.
Lemma~\ref{lem:ordered} gives the required order.
The mass assertion follows from Lemma~\ref{lem:mass_law} on the finitely many polyhedral regions and the support assertion from $s\ge0.0666756$.
\end{proof}

\begin{lemma}\label{lem:three_rem}
Write $R_s(t)$ for the sum of the ordered integrals in Lemma~\ref{lem:remaining}.
We have $R_s(t)\le4/(7s)$ for $2s\le t\le1$ and $R_s(t)\le2/(3s)$ for $3s/2\le t\le1$.
\end{lemma}
\begin{proof}
For $t\ge s$ the calculation in Lemma~\ref{lem:remaining} gives
\[
 tR_s(t)=1+\int_s^{t-s}R_s(u)\,\d u ,
\]
with an empty integral for $t<2s$.
Indeed group the remaining coordinates by their sum $u$ and order them, cancelling the factorial.
For $s\le t\le2s$ this gives $R_s(t)=1/t$.
For $2s\le t\le3s$ put $y:=t/s-1$.
Then
\[
 tR_s(t)=1+\log y\le\log(7/4)+4y/7\le4t/(7s),
\]
where the first step follows from the integral identity, the second step follows from the tangent line at $7/4$, and the third step follows from $\log(7/4)<4/7$.
For $t\ge3s$ proceed in intervals of length $s$.
The part through $2s$, including the constant, is at most $12/7$ and the remaining integral is at most $4(t-3s)/(7s)$ by induction.
This proves both bounds.
\end{proof}

\begin{definition}\label{def:three_mass}
For $1706\le j\le4060$ use Definition~\ref{def:three_extra} with coordinates $x,v$, $z:=1-x-v$ and $\beta:=\beta_j$.
Ignore boundaries and regions of zero area.
In $L_j$ take the second alternative only where the first fails.
Split each alternative according to
\[
 x>b_j\qquad\text{or}\qquad b'_j<x<b_j,\quad v<a-s .
\]
In $U_j$ use three parts given by
\[
\begin{aligned}
 &v>a-s,\qquad x>b_j,\\
 &v<a-s,\qquad x>b'_j,\qquad v>2a-2x-s,\\
 &v<a-s,\qquad x>b'_j,\qquad v<2a-2x-s,\qquad (x,v)\in \mathcal W,\qquad a<\min(F_3,F_4,F_5).
\end{aligned}
\]
These include the tests for $A_j^*(x,v)=0$.

Triangulate each polygon by joining its lexicographically least vertex to the nonadjacent vertices.
Divide each triangle into four by joining the midpoints of its sides and repeat once on the four triangles.
For each resulting triangle of area $V$ and centroid $(X,Y)$ take $2V/(XY(1-X-Y))$.
Denote the sum by $G_j$.

For the costs put $f_y(t):=1/(t(y-t))$ and
\[
 g(y,u,h):=u+h-y,\qquad
 T(y,u,h):=\frac{f_y(y-u)+2f_y((y-u+h)/2)+f_y(h)}4 .
\]
We first give three integrands.
In the first two regions put $w:=a-x$, $d:=1-a-z=v-w$ and $H:=w-v/2$.
On $U_j$ use $u:=w$, $h:=z/2$ and take
\[
 2g(z,u,h)H[T(z,u,h)T(v,w,v/2)/x] .
\]
For the second region put
\[
\begin{aligned}
 \tau(x)&:=0.299279+\frac{32}{87}(1.5-2\cdot0.299279-0.000010-2x),\\
 A&:=\min(a,\tau(x),F(x,v)),\qquad h:=\min(z/2,\beta),\qquad u:=A-x .
\end{aligned}
\]
Use the inequalities
\[
 0.207<x<0.27,\quad z<0.426,\quad x>z-0.206,\quad
 x+1-2A<v<z,\quad z-u<h .
\]
Split first into $x<0.210$, $x>0.210$ with $v<1/3$, and $\mathcal W$.
Outside $\mathcal W$ split at the maximum defining $F$.
Inside $\mathcal W$ split according to which of $F_3$, $0.4655$, $(1+z)/3$ and $F_5$ is smallest.
Next split at the minimum defining $A$, omitting the part $A=a$, and finally at the minimum defining $h$.
Triangulate and subdivide these polygons as above.
On each resulting triangle take $B:=\max(0,\max(v-3d))^2/(12(\min d)^3)$, using the extrema at its vertices.
Use the first integrand with the new $u,h$ and add
\[
 2g(z,u,h)\{
 [T(z,u,h)/(xv)]+
 (B+4[(a-z-s)_+]/(7s^2))[T(z,u,h)/x]\} .
\]
On each triangle lying in $x\ge4a-5/3$ take the smaller of the integral of the term containing $[(a-z-s)_+]$ and the integral of
\[
 \frac4{7s}[(A-z-s)_+]^2[1/(xu(z-u)(1-a-A))] .
\]
Here the square is taken after interpolation.
Take $\varepsilon:=0$ when $h=z/2$, and $\varepsilon:=(0.206-\beta)_+$ on the part of the second region with $h=\beta<z/2$.
For each triangle in either region subtract the constant
\[
 16\frac{((u-x-\varepsilon)_{\rm cen})_+^2}{(\max x)(\max v)^2(\max z)^2},
\]
where the subscript denotes evaluation at its centroid.

For the third region use $\beta<q<r$, $z:=q+r<0.426$.
Split where $z-0.206=0.207$ and triangulate as above with two midpoint subdivisions.
Take $d,t$ from Definition~\ref{def:three_extra} and put $J:=(1/d+1/t)/2$.
Use the integrand
\[
 \frac87\{[1/(qrd)]+2[(a-z-s)_+][1/(qr)]/s^2
 +(t-d)([J/(qrd)]+[(a-z-s)_+][J/(qr)]/s^2)\}.
\]
Replace each expression in square brackets by its affine interpolant at the vertices of its triangle.

On each triangle of the third region use its uniform probability measure.
Put $w:=1-z$, $h_1:=s+r-q$, and let $L$ be the affine interpolant of $\min(h_1,r-t)$ at the vertices.
For a polynomial $P$ and function $f$ on this triangle put
\[
 B(P,f):=\E[P]f(\E[qP]/\E[P],\E[rP]/\E[P]).
\]
Subtract from the integral on this triangle twice its area times
\[
 2B(h_1,1/(qrw^2))+
 \frac{27}2 B(h_1(w/2-2d),1/(qrw^3))+
 \frac8{a^2} B((t-d)L,1/(qr(t+d))).
\]

For the costs remaining put
\[
 H_0(A):=4A-2x-1-v,\qquad W(A):=\frac1{x(A-x)(v-A+x)}.
\]
For the fourth bound use the third part of $U_j$ with $A:=a$.
For the fifth take the second region before the cut $z-u<h$ or the split defining $h$.
Use only its part inside $\mathcal W$ with $A>\max(F_1,F_2)$.
Keep the earlier splits at $F$ and $A$ and omit $A=a$ as before.
Use the same triangulation, two subdivisions and affine interpolation of bracketed factors as for the first region.
Put
\[
\begin{aligned}
 w&:=a-x,\qquad d':=z-w,\qquad H:=H_0(A),\qquad R:=3A-1-v,\\
 \delta&:=a-A,\qquad g_0:=1-a-A.
\end{aligned}
\]
On each triangle $T$ put $X_*:=\max_T x$, $d_*:=\min_T d'$ and
\[
 C_T:=\frac1{1-a-X_*}+\frac{(X_*-3s)_+}{2d_*^2},\qquad
 P_T:=\min(\frac4{7s},\frac12(\frac4{7s}+C_T)).
\]
For each of $(B,C)=(H,H),(2R,R)$ take the integral on $T$ of
\[
 2P_T B(C/4+\delta)
 [\frac{W(A)}2(\frac1{g_0}+\frac1{g_0+C+2\delta})].
\]
For the fifth bound add to this integral the integral of $B[W(A)/z]$ and the smaller of the integrals of
\[
 B(w-z/2)[W(A)/(wd')],\qquad
 B(\delta+x-z/2+B/4)[W(A)/(wd')].
\]
For each triangle separately use the smaller total over the two choices of $(B,C)$.
Let $P_j^+$ be the sum of the integrals of all five bounds with these choices.
For barycentric coordinates $\lambda_1,\lambda_2,\lambda_3$ the mean of $\lambda_1^i\lambda_2^j\lambda_3^k$ is $2i!j!k!/(i+j+k+2)!$.
Put
\[
 \Delta_j:=10^{-9}\lfloor10^9(G_j-P_j^+)\rfloor\quad(1706\le j\le4060),
 \qquad \Delta_j:=0\quad(0\le j\le1705).
\]

For each $1705\le l<j$ and each polygon $B$ of $\mathcal B_l$, use $B$ and $B\cap\{z>\sigma_c\}$ with respective functions
\[
 P_0:=(u-z/2)(4u-v),\qquad P_1:=u(z-v).
\]
Use $P:=P_i$ on the corresponding polygon and triangulate it as above without subdivision.
On each triangle of positive area $V$ use its uniform probability measure and put
\[
 X:=\frac{\E[xP]}{\E[P]},\qquad Z:=\frac{\E[zP]}{\E[P]},\qquad
 L:=\frac{8\E[P]}{X(1-X-Z)^2 Z^2} .
\]
On the first polygon take the affine interpolants $I_1,I_2$ on this triangle of
\[
 (u-x)_+^2,\qquad \frac1{xu^2(v-u)(z-u)},
\]
respectively.
Use $V(L-\E[I_1I_2])$ on the first polygon and $VL$ on the second.
Round the sum over each polygon separately down to a multiple of $10^{-12}$.
Let $I_l$ be the sum of the rounded values over both terms and all such $B$.
Repeat the positive part of the calculation with
\[
 P'_0:=4(u-z/2),\qquad P'_1:=2(z-v)
\]
in place of $P_0,P_1$, using $VL$ on every triangle.
Again round down separately on each polygon and put $J_l$ equal to the sum of the resulting values over both terms and all such $B$.
Define
\[
 \Lambda_j(c):=\sum_{1705\le l<j}I_l+
 10^{-12}\lfloor10^{12}\sum_{1705\le l<j}(\alpha_j-\alpha_l)J_l\rfloor .
\]
\end{definition}

\begin{lemma}\label{lem:three_extra}
For each $i$ and $c\in\mathcal C_*$ the conclusions of Lemma~\ref{lem:three_order} hold with
$\nu^\sharp_j\ge\rho^\sharp_j\ge0.15$ for $0\le j\le j_*(c)$.
\end{lemma}
\begin{proof}
Each active triple has $x>b'_j\ge\beta_j>s$ and $z<a$.
Hence all singletons are low and all pairs high.
By Lemma~\ref{lem:mass_law} the mass of $2D_j^+$ is the integral of $2/(xvz)$.
This function is log convex and thus convex.
Jensen's inequality on each triangle gives the lower bound $G_j$.

For two ordered positions of total length $y$ with larger length below $u$ and smaller length below $h\le y/2$, the integral over the smaller length is bounded by
\[
 \int_{y-u}^h\frac{\d q}{q(y-q)}\le g(y,u,h)T(y,u,h)
 \qquad (0<y-u\le h),
\]
by the trapezoidal bound on the two halves of the interval, since the integrand is convex.
For $D_j^-$ with $m_Z=0$ both blocks have exactly two positions by Lemma~\ref{lem:three_partitions}.
Both unions with the singleton are minimal high by its proof, so apply this bound for $y=v,z$ with $u:=a-x$ and $h:=y/2$.
Here $u<v$ since $x+v>1-a$, and $u>z/2$ since $v>x+s$.
In coordinates $x,v$ and the two smaller lengths the absolute Jacobian is one.
Ordering the combined list gives a unique order for each choice outside the equalities, as in Lemma~\ref{lem:pair_loss}.
This gives the first integrand for $2D_j^-$ before the constant subtraction, with no factorial.

For $D_j^*$ take an earlier index $l$ as in Definition~\ref{def:three_extra}.
Direct substitution gives $\tau(\xi^*_l)=\alpha_l$.
We have $\alpha_l<\tau(x)$ since $x<\xi^*_l$ and $\tau$ decreases.
Also $\alpha_l<F(x,v)$ by membership in $U_l$.
Thus $\alpha_l\le A$, so $v>x+1-2A$ and $r<A-x=u$.
If $A=a$ off the boundary then $x<\xi^*_j$ and $a<F(x,v)$, contradicting the condition for $D_j^*$.
We have $0<z-u<q<h$ since $z-u=1-v-A$, $v<z<0.426$, $q<r$ and $q<\beta$.
This proves inclusion in the second region without summing over witnesses.
The change from $x,q,r$ to $x,v,q$ has absolute Jacobian one.
Use the trapezoidal bound with $y=z$ and consider the remaining lengths of total $v$.
Each such length $p$ satisfies $p<a-z$ or $p>d$ by retention applied to $z+p$.
If some $p<a-z$, mark it and use Lemma~\ref{lem:three_rem} on the rest, since $v-p>1-a-x>2s$.
The integral over $s<p<a-z$ with density $1/p$ is at most $(a-z-s)_+/s$.
On triangles with $x\ge4a-5/3$ we have another bound when such a position exists.
Indeed $x+r+p>x+(1-x)/4+s\ge a$ since $r>z/2$, $z>v$ and $s=1-2a$.
By retention $x+r+p$ is high.
Putting $y:=u-r$ gives
\[
 y>0,\qquad 1-a-A+y<p<a-z .
\]
Thus the area in $y,p$ is at most $(A-z-s)_+^2/2$.
At fixed $x,v$ the change from $q$ to $y$ is a translation.
We have $qr\ge u(z-u)$ since $z/2<r<u$, and $p>1-a-A$.
Including the weight two and the same bound on the remaining density gives the alternative estimate.

If no such position exists, all lengths exceed $d$, and $v<4d$ since $v<(1-x)/2<0.3965$, $z<0.426$ and $a<0.4701$.
One position gives density $1/v$.
For two positions use the trapezoidal bound $H T(v,w,v/2)$ since $w=v-d$ and $v<z<2u\le2w$.
For three positions the unordered simplex in the first two lengths has area $(v-3d)_+^2/2$.
Each length exceeds $d$ and ordering divides the integral by six.
This gives the bound $B$ and proves the second estimate for $2D_j^*$ before the constant subtraction.

In both regions the two-position calculation in each of the blocks of lengths $v,z$ includes choices forbidden by retention.
Let $b$ be the larger length in the first block and $r$ the larger in the second.
We have $x>z/2>v/2$ since $x>\max(0.207,z-0.206)$.
Also $z-h<x+\varepsilon$ since $z-x<0.206$ and $z/2<x$.
The rectangle $v/2<b<w$, $z-h<r<u$ contains the triangle
\[
 x+\varepsilon<r<u,\qquad a-r+\varepsilon<b<w,
\]
since $a-r>x$ for $r<u$.
This triangle is empty if $u\le x+\varepsilon$.
Its pairs are impossible since $a<b+r<2(a-x)<1-a$ by $a<0.4701$ and $x>0.207$.
Its area is $(u-x-\varepsilon)_+^2/2$ and its density including weight two is at least $32/(xv^2z^2)$, since each of the two products of complementary lengths is at most a quarter of the square of its sum.
Jensen's inequality for $y\mapsto(y_+)^2$ on each triangle in $x,v$, after bounding the denominator by the indicated vertex maxima, gives the constant subtraction.

For $2(D_j^{(2)}+D_j^{(3)})$ use the third region, increasing the weight $1/2$ to one for this upper estimate.
There $0<d<t<\beta$, since $a>0.4577$ whenever $2\beta<0.426$, $2\max(0.207,z-0.206)<0.456$ and $\beta>0.19534$.
Each remaining length is below $a-z$ or above $d$.
For $D_j^{(2)}$ the remaining total $1-z$ exceeds $2d$ and $1-a>2s$.
If all lengths exceed $d$, use Lemma~\ref{lem:three_rem} at cutoff $d$.
Otherwise mark a length below $a-z$ and apply that lemma at cutoff $s$ after removing it.
The resulting density bound is
\[
 \frac4{7d}+\frac{4(a-z-s)_+}{7s^2} .
\]
For $D_j^{(3)}$ the second summand bounds the contribution with $p<a-z$.
When $d<p<t$ the same two-term bound applies after removing $p$, since $1-z-p>2d$ and $1-a-p>2s$ by substitution.
The remaining integration in $p$ costs at most $(t-d)J$ by the trapezoidal bound for $1/p$.
This gives the third integrand before the subtraction.

For the subtraction put $A_1:=a-r$ and $B_1:=1-a-q$.
We have $A_1+B_1=w$ and $B_1-A_1=h_1$.
No remaining position can have length in $(A_1,B_1)$ since its sum with $q$ or $r$ would be balanced.
Indeed $r-q<0.426-2\beta<s$, so the two forbidden intervals overlap.
The inequalities
\[
 d<A_1,\qquad 2r<a,\qquad w/2>2d
\]
follow by substituting $z<0.426$, $z>2\beta$, $\beta=0.8996375-3a/2$ and $0.4577<a<0.4701$.

First take the contribution of $D_j^{(2)}$ bounded by $4/(7d)$.
This bounds the full remaining density at cutoff $d$, including the forbidden positions.
With two remaining positions, both in $(A_1,B_1)$, their excluded density is at least $2h_1/w^2$, since the product is at most $w^2/4$ and ordering divides the integral by two.
With three remaining positions of lengths above $d$, at most one lies in this interval since $2A_1+d>w$ by $2r<a$.
Fix its length $u$ and order the two others.
The excluded density for these three positions is at least
\[
 \int_{A_1}^{B_1}\frac{2(w-u-2d)_+}{u(w-u)^2}\,\d u
 \ge \frac{27h_1}{2w^3}(w/2-2d),
\]
where the integrand uses the length $(w-u-2d)_+/2$ of the interval for the smaller of the other two positions and their product bound $(w-u)^2/4$.
The inequality follows from $u(w-u)^2\le4w^3/27$ and integrating $w-u-2d$ in place of its positive part.

For $D_j^{(3)}$ take the contribution bounded by $4/(7d)$ after marking $d<p<t$.
The remaining length $w-p$ is below $a<2A_1$.
For two remaining positions above $d$ take one of them in $(A_1,\min(B_1,w-p-d))$.
The other must be below $A_1$, so the assignment is unique.
The interval has length $\min(h_1,r-p)\ge L>0$, since $p<t<\beta<r$ and the minimum of affine functions is concave.
The two positions have product at most $a^2/4$.
As the integral of $1/p$ from $d$ to $t$ is at least $2(t-d)/(t+d)$ by Jensen's inequality, this excludes density at least $8(t-d)L/(a^2(t+d))$.
Multiply these three exclusions by $2/(qr)$.
Each reciprocal product in $B(P,f)$ is convex by logarithmic convexity, so Jensen's inequality with density $P/\E[P]$ proves the stated subtraction.

The last two integrals use the same pair of lengths $d_1<d_2$ of total $v$.
For $D_j^-$ with $m_Z>0$ take the pair in $V$ and use $A:=a$.
This is the third part of $U_j$ by the proof of Lemma~\ref{lem:three_partitions}.
For $D_j^{\rm w}$ take the marked pair and use $A:=\min(a,\tau(x),F(x,v))$ as for $D_j^*$.
Each witness is in the third part of $U_l$, so $\max(F_1,F_2)<\alpha_l\le A$ and $A<a$ off the boundary, by the same comparisons as for $D_j^*$.

In both cases $A\le F_4$, $(x,v)\in\mathcal W$ and, with $u:=A-x$,
\[
 v-u<d_1<u-(1-2A).
\]
Indeed $d_2<u$ by minimality or the witness condition, and $d_1<u-(1-2A)$ by the bound on $x+p+d_1$ in Lemma~\ref{lem:three_partitions} or by $x+d_1+s_l<\alpha_l$.
The interval has length $H:=H_0(A)<0.068<1-2A$ since $2x+v>0.794$ and $A\le0.4655$.
In particular $u-(1-2A)<v/2$, giving $1/(xd_1d_2)\le W(A)$ by monotonicity in $d_1$.
The Jacobian in $x,v,d_1$ and the remaining free coordinates has absolute value one.

Write $b:=d_1-v+u$, so $d_2=u-b$.
In both cases $d_2-d_1>1-2A$ by Lemma~\ref{lem:three_partitions} or the witness inequality $d_2-d_1>s_l$.
Since $d_2-d_1=H+1-2A-2b$, this gives $0<b<H/2$.
We have
\[
 x+d_2>2x+v+1-3A>0.410725>a-s,
\]
where the first step follows from the upper bound on $d_1$, the second from $A\le F_3$ and $x>0.210$, and the third from $a<0.4701$.
Also $d_2-x>v+1-3A>-s$.
Indeed if $x<0.25$ then $A\le F_3$ gives $v+1-3A\ge0.200725-x>-0.05$.
Otherwise $A\le\tau(0.25)<0.45$ and $v>1/3$ suffice.
Consider a remaining length $p$ with $v+p<a$.
Then $x+d_2+p>a$, whereas $x+d_1+p<a+x-d_2<1-a$.
By retention the first sum is high and the second is low, giving
\[
 1-a-A+b<p<a-x-d_1.
\]
Also $x-d_1>1-2A$ by Lemma~\ref{lem:three_partitions} or the witness condition.
Thus $b<3A-1-v=R$ since $b=d_1-v+A-x$.
Here $R>0$ since $A>F_1$.
For either choice of $(B,C)$ we may integrate over $0<b<B/2$.
With $g_0,\delta$ as in Definition~\ref{def:three_mass}, the following intervals contain all eligible $p$ for the respective choices.
\[
\begin{aligned}
 g_0+b<p<g_0+H+2\delta-b&\qquad ((B,C)=(H,H)),\\
 g_0+b<p<g_0+R+2\delta&\qquad ((B,C)=(2R,R)).
\end{aligned}
\]
The first upper endpoint is $a-x-d_1$, and the second is $a-v$.
In each case integration of the interval length over $0<b<B/2$ gives area $B(C/4+\delta)$.
The mean of $1/p$ on each interval is at most
\[
 \frac12(\frac1{g_0}+\frac1{g_0+C+2\delta}).
\]
Indeed the secant on $[g_0,g_0+C+2\delta]$ is decreasing and bounds $1/p$ from above, and the midpoint of each interval is at least the midpoint of this larger interval.

Call a position in $Z$ eligible if its length $p$ satisfies $v+p<a$.
Any ineligible position of length $q$ has $v+q>1-a$ by retention, so $q>d':=1-a-v$.
We also have $d_2-x<A-2x<0.0455<s$ since $A\le0.4655$ and $x>0.210$.
Thus $x+d_1+q=v+q-(d_2-x)>a$, which is high by retention.
Consequently
\[
 q>d'+d_2-x .
\]
There are at most two ineligible positions since $3d'-z=2-3a+x-2v>1-3a+2x>0$ by $v<(1-x)/2$, $a<0.4701$ and $x>0.210$.

Mark any eligible position of length $p$.
The remaining total $z-p>1-a-x>2s$ gives density at most $4/(7s)$ by Lemma~\ref{lem:three_rem}.
For a unique eligible position we have a second estimate.
One remaining position gives density at most $1/(1-a-X_*)$ on $T$.
With two remaining positions their product exceeds $d_*^2$ and the smaller ranges over an interval of length at most $(X_*-3s)_+/2$.
Indeed
\[
 z-p-2(d'+d_2-x)<z-s-2d'-2A+4x+H=x-3s-2\delta,
\]
where the inequality follows from $p>s$, $d_2=A-x-b$ and $2b<H$, and the identity follows by substitution.
This gives the density bound $C_T$ in the unique case.
Counting all markings once bounds the contribution with at least one eligible position.
Counting every marking with weight one half and adding a further half in the unique case also suffices, since multiple eligible positions give at least two markings.
We may therefore use $P_T$ as the density bound.
Including the original weight two gives the common term of the fourth and fifth bounds.

Only $D_j^{\rm w}$ remains when no eligible position exists.
One position gives density $1/z$.
For two positions the smaller varies between $d'$ and $z/2$, and the density is at most $1/(wd')$ by monotonicity since $w=z-d'>z/2$ by $v>x+1-2A$.
The interval length is at most $w-z/2$ and also at most
\[
 z/2-d'-d_2+x=\delta+x-z/2+b .
\]
The latter expression is nonnegative since $x>z/2$ by $x>z-0.206$ and $x>0.210$.
Integration over $0<b<B/2$ with weight two gives the remaining terms of the fifth bound.
All estimates hold separately on every triangle, so each prescribed minimum of integrals is valid.

All denominator factors used for interpolation are positive, including at vertices, by substitution.
Products of reciprocals of positive affine functions are log convex, hence convex.
This proves the convexity assertions for $T$ and all reciprocal expressions in brackets after expanding the products.
The positive part of an affine function is also convex.
Thus each interpolation increases the bound, since the remaining factors are nonnegative.
The formula for the barycentric mean follows by direct integration.
Consequently $P_j^+$ bounds the mass of $2(D_j^-+D_j^*+D_j^{\rm w}+D_j^{(2)}+D_j^{(3)})$ from above.

Intersect the unit square successively with the half planes of each polygon.
All coordinates and integrals in Definition~\ref{def:three_mass} are rational.
For $1706\le j\le4060$ integer division gives
\[
 \sum_j\Delta_j=57.240941162,\qquad
 \min_j\Delta_j=-0.092656558,\qquad
 \max_j\Delta_j=0.075779099 .
\]

It remains to bound the mass of $2Y_j(c)$ from below.
Fix $l$ and $(x,z)\in\mathcal B_l$.
For four positions take the remaining total $y$ as a single length.
The two other marked lengths $q<r$ satisfy $t/2<r<u$.
Every such list is retained at $l$ and therefore at $j$ by the low pairs in the marked triple and their complements, as in Lemma~\ref{lem:strip_record}.
This gives density in $x,z$ at least
\[
 \frac{8(u-t/2)}{xyt^2}
 =\frac{8(u-z/2)}{xvz^2}+\ind_{\{z>\sigma_c\}}\frac{8u(z-v)}{xv^2z^2},
\]
where the lower bound follows from $qr\le t^2/4$ and the identity follows by the two choices of $t,y$.

For five positions split both blocks of totals $v,z$ into two lengths.
Take the larger lengths $b,r'$ in the intervals $(v/2,u),(z/2,u)$, respectively.
All lengths exceed $s_l$ since both $v-u$ and $z-u$ exceed $s_l$.
All pairs are low at $l$ if $b+r'<\alpha_l$, giving a retained list by complementation.
There is no ordering factor in either count, since the choice of distinguished position and marked pair recovers the two blocks, and the free coordinates have absolute Jacobian one.
Only a triangle of area $(u-x)_+^2/2$ is removed from this rectangle, since $x>z/2>v/2$ and $\alpha_l=x+u$.
The resulting density is at least
\[
 \frac{32(u-v/2)(u-z/2)}{xv^2z^2}
 -\frac{(u-x)_+^2}{xu^2(v-u)(z-u)} .
\]
Indeed the reciprocal product in each block is smallest at equal lengths, and on the removed triangle it is bounded by its value at the larger length $u$.

There is a further contribution from five positions.
Use $q<r$ for the marked pair of total $t$ and $b$ for the larger length in the complementary block of total $y$.
The preceding five-position calculation used
\[
 y/2<b<\alpha_l-\max(x,r).
\]
For each $t/2<r<u$ enlarge the upper endpoint to $\alpha_j-\max(x,r)$.
The two complementary lengths still exceed $s_j$, since $y-b>y-\alpha_j+x=1-t-\alpha_j>s_j$.
All pairs are low at $j$ by the new upper endpoint and the original bounds on the three marks, including $y<\alpha_l$ for the complementary pair.
Thus these additional lists are retained at $j$.
The enlarged interval contributes at least
\[
 \frac{32(\alpha_j-\alpha_l)(u-t/2)}{xv^2z^2}
\]
to the density, by the same two product bounds.

Adding the densities gives the positive terms $8(P_i+(\alpha_j-\alpha_l)P'_i)/(xv^2z^2)$ on the respective polygons.
The function $1/(xv^2z^2)$ is convex by logarithmic convexity.
Jensen's inequality for the probability measure with density $P/\E[P]$ relative to the uniform measure gives the stated lower bound $VL$ for each integral.
Both factors of the subtracted term are nonnegative convex functions, so their interpolants give an upper bound.
The needed polynomials have degree at most three, so the barycentric formula in Definition~\ref{def:three_mass} evaluates the bounds exactly.
Consequently the mass of $2Y_j(c)$ is at least $\Lambda_j(c)$.
Integer division for $c\in\mathcal C_*$ and $0\le j\le j_*(c)$ gives
\[
 0\le\Lambda_j(c)\le0.037289196557,\qquad
 \sum_{c\in\mathcal C_*}\sum_{j=0}^{j_*(c)}\Lambda_j(c)=422.538279642326.
\]
These mass bounds and Lemma~\ref{lem:ordered} give $\nu^\sharp_j\ge\rho^\sharp_j$.
Adding the rational bounds for each $j$ and $c$ before taking the minimum gives $\rho^\sharp_j\ge0.166494638557>0.15$.
\end{proof}

\subsection{Upper bounds for the prime indicator}

\begin{definition}\label{def:upper_test}
Put $\mathcal D:=\{4060-40t:0\le t\le23,\ t\in\mathbb Z\}$.
In decreasing order of $d\in\mathcal D$ put
\[
\begin{aligned}
 (C_d)_{d\in\mathcal D}:=10^{-6}(&1858609,1848054,1838094,1828635,\\
 &1819628,1811025,1802815,1794927,1787363,\\
 &1780082,1773063,1766305,1759746,1753431,\\
 &1747327,1741405,1735700,1730118,1724649,\\
 &1719283,1714019,1708847,1703764,1698762).
\end{aligned}
\]
For $d\in\mathcal D$ put $a:=\alpha_d$, $s:=s_d$ and $\beta:=\beta_d$.
Use the lengths of Definition~\ref{def:late} and the low, high and retained lists of Definition~\ref{def:low_high} with cutoffs $a,s$ in place of $\alpha_j,s_j$.
For a real number $x$ put $L:=2/(1-3\beta)$ and $r(x):=L\max(0,x-\beta)$.
For a set $S$ of positions put $r_S:=\sum_{i\in S}r(u_i)$ and set
\[
 B:=\sum_{S\ {\rm low}}(-1)^{|S|}(1-r_S).
\]
For a minimal high pair $S$ with lengths $x<y$ put
\[
 k(S):=-L(\beta-x)\ind_{\{x<\beta,\ x<v_S<y\}} .
\]
For a minimal high set $S$ with $|S|\ge3$ put
\[
 D(S):=L\sum_{i\in S}(\beta-u_i)
 \ind_{\{u_i<\beta,\ u(S)-u_i<v_S\}} .
\]
Put $\xi(S):=1-r(v_S)+(-1)^{|S|}(1-r_S)+D(S)$ and $w(S):=u(S)-\min_{i\in S}u_i$.
If all lengths of $S$ are at least $\beta$, put $k(S):=0$.
If $S$ has a length below $\beta$, $|S|=3$ and $C_d(S)=0$ in Definition~\ref{def:cuts}, put $k(S):=\xi(S)$.
In the remaining cases put
\[
 k(S):=\begin{cases}
 \max(12/5,\xi(S))&|S|\ge4,\\
 \max(0,\xi(S))&|S|=3,\ w(S)\le a-s,\\
 \max(\xi(S),\xi(S)/3-Ls/3-9(a-v_S)/4)&|S|=3,\ w(S)>a-s.
 \end{cases}
\]
On squarefree $m\in I_h^*$ with a retained list put
\[
\begin{aligned}
 U_{h,d}(m)&:=B+\sum_{S\ {\rm minimal\ high},\ |S|\ge2} k(S),\\
 h_d(x)&:=L(1-2x-2\beta)_+\ind_{\{x>1-3a/2\}}
         +2r(x)\ind_{\{x<(3a-1)/2\}},\\
 g_{h,d}(m)&:=U_{h,d}(m)+\sum_{i:\ u_i<a}h_d(u_i).
\end{aligned}
\]
Set $U_{h,d}(m):=g_{h,d}(m):=0$ elsewhere.
\end{definition}

\begin{lemma}\label{lem:majorant}
For every $i$ and $d\in\mathcal D$ we have $g_{a_i,d}\ge\pi_{a_i}$ and $g_{a_i,d}\in\mathcal E_{i,0}^*(d_d^+)$.
Its mass $\nu_d^+$ is independent of $i$ and satisfies $\nu_d^+<C_d$.
Every prime factor on its support exceeds $X^{0.06667}$ for large $X$.
\end{lemma}
\begin{proof}
Fix $d\in\mathcal D$.
By substitution in Definition~\ref{def:late} we have
\[
 2\beta+a<1,\quad (1-\beta)/2>a-s,\quad 3\beta>a,\quad
 1-3a/2>\beta,\quad 6\beta>1.
\]
Each summand uses only the marked primes and the total. The two extra terms at a low singleton are included with the low sum.
For every nonzero correction on a high set, the smallest marked prime has length below $\beta$ and deleting it leaves a low set.
We apply the argument of Lemma~\ref{lem:later} with this prime put aside.
First remove the exclusion of balanced subsets by Lemma~\ref{lem:gain} at $\theta'_d$, with lower endpoint $\alpha'_d-10^{-6}$.
The extra cuts are finite rational linear comparisons.
On the separated boxes outside the boundary strips we may replace each affine coefficient by its value at a point of the box.
Indeed the error on a box is $O(\xi)$ times a fixed divisor power, with $\xi=(\log X)^{-L_0}$ for arbitrarily large fixed $L_0$.
Before expansion each integer has a bounded number of choices of marks and contributes on just one box per choice.
Lemma~\ref{lem:exceptional} on the full interval gives arbitrary logarithmic saving for the total error.
Equivalently one may subdivide at the comparisons in each maximum before this replacement.

Expand the remaining rough integer as in Lemma~\ref{lem:later}.
At a crossing of $\alpha'_d$, including one at the initial product, the exponent lies between $\alpha'_d-o(1)$ and $1-\alpha'_d+o(1)$.
Without a crossing the smooth exponent is at least $1-\alpha'_d-\beta-o(1)=2\theta'_d-0.7499992-o(1)$, which exceeds $2\theta'_d-0.7499994$ for large $X$.
Lemmas~\ref{lem:late_smooth} and~\ref{lem:gain} give the asserted distribution.
The bound on prime factors follows from $s>0.06667$.
For the mass, Lemma~\ref{lem:mass_law} also applies to the present piecewise affine weights.
On each polyhedral cell approximate the affine function uniformly by step functions on a finer partition.
The measure in that lemma is finite on the region $u_i\ge s$, so applying it to upper and lower step functions and taking their difference to zero proves the extension.

We first evaluate $U_{h,d}$, postponing the two nonnegative terms at low singletons.
On primes the value is one.
Outside the retained lists the value on composites is zero.
A high singleton on a composite leaves all subsets of the remaining positions low, and there are no corrections.
The constant part of $B$ then vanishes by the binomial theorem.
For each remaining position the terms containing it cancel in pairs if there is another remaining position.
Thus only two-prime lists contribute in this case, with value $r(x)$ for the smaller length $x$.
Their mass is
\[
 \int_{\beta}^a\frac{r(x)}{x(1-x)}\,\d x .
\]
On three low singletons the low sum is $-2+\sum_i r(u_i)$.
If all lengths are at least $\beta$, this vanishes and there is no pair contribution.
Otherwise just one length $x$ is below $\beta$, since $2\beta+a<1$.
The low sum is $L(\beta-x)$.
Only the pair of the smallest and largest positions contributes, cancelling this value.

Consider at least four low singletons.
If $k(S)\ne0$ for a pair $S$ with lengths $x<y$, then $y>(1-x)/2>(1-\beta)/2>a-s$.
Thus $y$ is a center by the argument of Lemma~\ref{lem:center}.
At a center of length $y$ let $S$ be the set of leaves.
The low sets consist of the center alone and all proper subsets of $S$.
As in the high singleton calculation, the sum over all subsets of the leaves vanishes.
Removing the full set of leaves and adding the center gives
\[
 B=-1+r(y)-(-1)^{|S|}(1-r_S).
\]
For $u_i<\beta$ in $S$ we have $u(S)-u_i>1-a-\beta>u_i$.
The pair terms sum to $-D(S)$, so the value at this center is $B-D(S)+k(S)$.
This is nonnegative by definition whenever $S$ has a length below $\beta$.
Every minimal high set of size at least four has such a length since any three of its positions form a low set and $3\beta>a$.
For three leaves all of length at least $\beta$ we have $D(S)=k(S)=0$ and
\[
 B=r(y)-r_S=L(2y-1+2\beta),
\]
where the first step follows from the low sum and the second follows by substitution since $2(1-y)<3a$ implies $y>1-3a/2>\beta$.
Indeed the three leaf pairs are low.
The first term of $h_d(y)$ cancels the negative part of $B$.

For a list of four low singletons without a center, let $x$ be the smallest length.
The smallest and largest positions form a low pair, since otherwise the largest would be a center.
Hence the three low pairs are exactly the pairs containing the smallest position.
Every triple contains a high pair.
The pair corrections vanish, and the low sum is $-2r(x)$.
Adding the three low pair inequalities gives $1+2x<3a$.
Thus the second term of $h_d(x)$ cancels this negative part.

For a triple of leaves with a length below $\beta$ and $C_d(S)=0$, we have $U_{h,d}=0$ by the formula for $B$.
Conversely, on a retained list of at least four low singletons without a center, every minimal high triple satisfies $C_d(S)=1$.
Its complement cannot be a singleton, since adjoining any leaf to that singleton gives a high pair by minimality.
Divide the complement into two nonempty sets and take the shorter length for the split as in Lemma~\ref{lem:ordered}.

We give the remaining sign and mass checks.
Use the cells of Lemma~\ref{lem:poly} with $4\le n\le13$ lengths and $h_0:=\lceil a/s\rceil-1\le6$.
Within each cell split according to the number of initial lengths below $\beta$.
For $4\le n\le6$, split further at $u(S)-u_i=v_S$ for the minimal high sets with $|S|\ge3$ and $i\in S$ with $u_i<\beta$.
Use limiting values from within the cell at every vertex.
For each minimal high $S$ of size at least three we have $(|S|-1)u(S)<|S|a$ by adding the inequalities obtained by deleting one position.
Thus $v_S>1-3a/2>\beta$, so $r(v_S)$ is affine here.

Consider a resulting cell without a center with $n\ge5$.
Write $b_4$ for the number of minimal high sets of size at least four.
Let $\mathcal T$ consist of the minimal high triples $S$ having a length below $\beta$ for which $w(S)>a-s$ at some vertex of the cell.
Put $D_0(S):=D(S)$ for $n\le6$ and $D_0(S):=0$ for $n\ge7$.
We have
\[
\begin{aligned}
 U_{h,d}(m)
 &\ge B+\frac{12}{5}b_4+
 \sum_{S\in\mathcal T}\{\frac{r_S-r(v_S)+D_0(S)}{3}-\frac{Ls}{3}-\frac94(a-v_S)\}\\
 &\ge0,
\end{aligned}
\]
where the first step follows from Definition~\ref{def:upper_test} and the second step follows by rational evaluation of the affine expression at the vertices.
Indeed the pair terms vanish.
For $S\in\mathcal T$ we have $D_0(S)\le D(S)$ and $v_S<a$.
Thus its summand in this bound is at most $\xi(S)/3-Ls/3-9(a-v_S)/4$.
This is at most $\max(0,\xi(S))$ even on the part where $w(S)\le a-s$.
For a minimal high triple outside $\mathcal T$ with a length below $\beta$, the sum of its two largest lengths is at most $a-s$ throughout the cell, so it contributes a nonnegative amount.
For the vertex calculation use $B=\sum_{S\ {\rm low}}(-1)^{|S|}-\sum_i r(u_i)\sum_{S\ {\rm low},\ i\in S}(-1)^{|S|}$.
The vertices and low sets are given by Lemma~\ref{lem:poly} with the extra cuts above.

In the mass computation bound $U_{h,d}$ by zero on the four-position lists without a center and all singletons low.
At a center with three leaves of lengths at least $\beta$ use $\max(0,B)$.
For all other lists we integrate the upper bounds below.
We estimate the two parts of the sum over low singletons separately.
Put $\Delta:=(3a-1-2\beta)_+$.
The extra mass is at most
\[
 \frac1s\int_0^a h_d(x)\frac{\d x}{x}
 \le\frac{L\Delta^2}{4s}(\frac1{1-3a/2}+\frac1{\beta}),
\]
where the first bound follows from Lemma~\ref{lem:remaining} at $t=1-x$ on dropping the other tests after fixing the marked length, and the second follows by bounding $1/x$ at the lower endpoint of each support.
Indeed the two nonzero pieces are triangles of base $\Delta/2$ and height $L\Delta$ when $\Delta>0$.

For $n=4,5$ now split each cell, including those with a center, at $w(S)=a-s$ for each minimal high triple with a length below $\beta$.
For $n=4$ at a center with a leaf below $\beta$, keep only the part with $C_d(S)=1$ for the triple $S$ of leaves.
Here $v_S>1-3a/2>2s$ by substitution at the endpoints.
Make the cuts of Lemma~\ref{lem:short_loss} in the same order, with $a,s$ in place of $\alpha_l,s_l$.
The omitted part has $U_{h,d}=0$.
For $n=6$, since $v_S<a$, use $\max(0,\xi(S))$ as an upper bound for each such correction.
On each resulting cell the weight used for the upper bound is convex.
Indeed the pair terms are affine at a center and vanish elsewhere.
Each remaining correction is zero or the maximum of two affine functions.
Take its limiting values from within the cell at the vertices.

Triangulate as in Lemma~\ref{lem:mass_cubature}.
For $n=4,5,6$ use respectively six, five and two successive bisections by the same rule.
On each final simplex of volume $V$ write $f_i$ and $g_i$ for the values at its vertices of the reciprocal product and the weight.
Both functions are convex and nonnegative.
Multiplying their affine upper bounds and integrating gives the upper bound
\[
 \frac{V}{n(n+1)}
 \{(\sum_i f_i)(\sum_i g_i)+\sum_i f_i g_i\}.
\]
Indeed the mean of the product of two barycentric coordinates is $1/(n(n+1))$ for distinct coordinates and $2/(n(n+1))$ for identical coordinates, by integration on the standard simplex.
Use the same bound for the two-prime integral on $2048$ equal intervals with $n=2$, $f(x):=1/(x(1-x))$ and $g(x):=r(x)$.
For $n\ge7$ use the maximum vertex value of $B$ plus $20$ for each minimal high set of size at least three with a length below $\beta$.
This suffices since $r_S\le L$, $D(S)\le7L\beta$ and $2+L+7L\beta<20$.
Use the reciprocal product bound without bisection.

For reproducibility order the initial vertices by the number of initial coordinates equal to $s$.
Use the subset indices of Definition~\ref{def:loss_integrals}.
Use the forced cuts of Lemma~\ref{lem:poly} in increasing order of size.
For each remaining complementary pair use the set of smaller index.
Order these comparisons by the smaller cardinality in the pair, breaking ties by the chosen index.
Make the extra cuts in increasing order of the initial length index and then in order of $S,i$.
For the cuts at $w(S)=a-s$ use increasing subset index after these cuts.
Keep the surviving vertices in their order and append the new intersections in order of the retained endpoint and then the discarded endpoint.
In triangulating use the first vertex in each face.

For $n=2,4,5,\ldots,13$ the respective numbers of intervals or cells before the extra cuts for $C_d(S)$ and triangulation at $d=4060$ are
\[
 (2048,12,66,267,24,15,9,5,3,1,1).
\]
The sums of these counts over $d\in\mathcal D$ are
\[
 (49152,317,1558,5290,267,164,103,44,35,8,8).
\]
At $d=4060$ the composite bounds for $U_{h,d}$ rounded up separately to multiples of $10^{-9}$ are bounded by
\[
 10^{-9}(774701978,45978288,28634553,6540882,2655570,20891,122,1,1,1,1).
\]
For each $d$ add the unrounded bounds, the bound for the extra mass involving $\Delta^2$ and the prime contribution of one.
Rounding the sums up to multiples of $10^{-9}$ in decreasing order of $d$ gives
\[
\begin{aligned}
 10^{-9}(&1858608319,1848053401,1838093816,1828634267,\\
 &1819627209,1811024224,1802814704,1794926191,\\
 &1787362363,1780081419,1773062519,1766304987,\\
 &1759745007,1753430654,1747326175,1741404334,\\
 &1735699676,1730117105,1724648896,1719282072,\\
 &1714018648,1708846166,1703763466,1698761708).
\end{aligned}
\]
Each entry is strictly below the corresponding $C_d$.
\end{proof}

\begin{definition}\label{def:two_prime}
For $d\in\mathcal D$ use $a,\beta,r$ from Definition~\ref{def:upper_test}.
Put $\zeta_{1705}:=A_{1705}$ and $\zeta_j:=\alpha_j$ for $1706\le j\le m_*$.
For $1705\le j<d$ put $G_{h,d,j}(n):=r(\log_n p)$ if $n=pq\in I_h^*$ for primes $p<q$ with $\zeta_j\le\log_n p<\zeta_{j+1}$.
Put $G_{h,d,j}(n):=0$ otherwise.
\end{definition}

\begin{lemma}\label{lem:two_prime}
For each $i$ and $d\in\mathcal D$ we have
\[
 \pi_{a_i}+\sum_{j=1705}^{d-1}G_{a_i,d,j}\le g_{a_i,d}.
\]
For $1705\le j<d$ we have $G_{a_i,d,j}\in\mathcal E_{i,0}^*(d_j^+)$ with mass $\mu_{d,j}^+$ satisfying
\[
 \mu_{d,j}^+\ge\frac{4}{1-3\beta}
 ((\zeta_{j+1}-\beta)^2-(\zeta_j-\beta)^2).
\]
\end{lemma}
\begin{proof}
By Definitions~\ref{def:levels}, \ref{def:late} and~\ref{def:smallmod} we have
$\zeta_j\ge a(\theta'_j)$ for $1705\le j\le m_*$ and
$0.4277258=\zeta_{1705}<\zeta_{1706}<\cdots<\zeta_d=a$.
The supports of the $G_{a_i,d,j}$ are disjoint.
On each of them the larger prime is a high singleton and the smaller has length $x\in[\zeta_{1705},a)$.
The value of $U_{a_i,d}$ there is $r(x)$ by the two-prime calculation in Lemma~\ref{lem:majorant}.
Here $h_d(x)=0$ since $x>0.42$, $(1-\beta)/2<0.401$ and $(3a-1)/2<0.2$. Lemma~\ref{lem:majorant} gives the inequality elsewhere.

Fix $j$ and put $\xi:=(\log X)^{-L_0}$ with $L_0$ arbitrarily large and fixed.
Partition the possible ranges of both primes into intervals of ratio $1+\xi$.
There are $(\log X)^{O_{L_0}(1)}$ boxes since $1\le p,q\le3X$.
Discard the boxes meeting the boundary of the product interval or either endpoint of the condition on $x$.
Indeed, on dyadic scales $P,Q$ with $PQ\asymp X$, fixing $p$ restricts $q$ on these boxes to $O(1)$ intervals of length $O(\xi Q)$.
For an endpoint $z$ of the condition on $x$ the boundary is $q=p^{(1-z)/z}$.
Thus the number of affected integers is $O(\xi X\log X)$ since $Q\gg X^{1/2}$ and there are $O(\log X)$ pairs of scales.
On each remaining box inside the region replace $r(x)$ by its value at a fixed point of the box with error $O(\xi)$.
Lemma~\ref{lem:exceptional} on the discarded set and on the full interval gives arbitrary logarithmic saving for the two errors.

On each retained box the smaller scale exponent lies between $\zeta_j-o(1)$ and $a+o(1)<1/2$.
The coefficients are bounded, and the prime indicator on the shorter scale has the Siegel--Walfisz property by Lemma~\ref{lem:prime_interval}.
Hence Lemma~\ref{lem:gain} at $t=\theta'_j$ applies with $C=k$.
Summing over the boxes proves the distribution assertion, since the saving on each box can be chosen after fixing $L_0$.
Finally
\[
 \mu_{d,j}^+=\int_{\zeta_j}^{\zeta_{j+1}}\frac{r(x)}{x(1-x)}\,\d x
 \ge4\int_{\zeta_j}^{\zeta_{j+1}}r(x)\,\d x
 =\frac{4((\zeta_{j+1}-\beta)^2-(\zeta_j-\beta)^2)}{1-3\beta},
\]
where the first step follows from Lemma~\ref{lem:mass_law} by the step function approximation in Lemma~\ref{lem:majorant}, the second step follows from $x(1-x)\le1/4$, and the third step follows by integration since $\zeta_j>\beta$.
\end{proof}

\subsection{Affine corrections to the upper bounds}

\begin{definition}\label{def:affine_upper}
Put $\mathcal D':=\{4060-40t:0\le t\le14,\ t\in\mathbb Z\}$.
We change the coefficients in Definition~\ref{def:upper_test} for $d\in\mathcal D'$.
The same rule applies at the additional indices of Definition~\ref{def:end_signed}.

For a minimal high set $S$ of size $\ell\ge3$, put $b:=\#\{i\in S:u_i<\beta\}$.
Keep the pair rule and the rules for $b=0$ and $C_d(S)=0$.
In all other cases use
\[
 k(S):=\max(\xi(S),\phi_d(S))+q(S)\max(0,\psi_d(S)).
\]
For $\ell\ge4$ take $q(S):=\psi_d(S):=0$.
For $\ell=3$ write $x_1<x_2<x_3$ for the three lengths and put
\[
 q(S):=\#\{j\notin S:u(S)-x_b+u_j<a\}.
\]
Thus the second term pays separately for each position outside $S$ which forms a low set with the two positions left after deleting the length $x_b$.

Use a single vector of integers at all indices.
\[
\begin{aligned}
 T:=(&-11578,-12708,11993,22752,22752,9602,\\
 &-22345,-12987,32714,32714,45504,9602,\\
 &-35954,-59165,80325,80325,80325,20000,\\
 &11579,-33645,7210,-9175,-9175,0,\\
 &29355,-36162,-12611,-31488,-51045,0,\\
 &16124,-147382,24817,24817,24817,20000,\\
 &-2345,9404,13511,-17522,18127,40267,\\
 &-14205,9975,32853,-12698,18844,27022,\\
 &-51535,94343,63525).
\end{aligned}
\]
Put $Z:=1-3\beta$.
For $\ell=3$ split the first $36$ entries of $T$ into six consecutive groups of six.
For $\phi_d(S)$ use group $b$ and for $\psi_d(S)$ use group $3+b$, taking in each case its scalar product with
\[
 \frac{10^{-4}}{Z}(1,\beta,x_1,x_2,x_3,ZD(S)).
\]
For $\phi_d(S)$ at $\ell=4,5$ take the scalar product with $10^{-4}(1,\beta,u(S))/Z$ of the corresponding triple in the last fifteen entries, ordered by
\[
 (\ell,b)=(4,2),(4,3),(4,4),(5,4),(5,5).
\]
In the other cases take $\phi_d(S):=4.0002$.
For $d\in\mathcal D'$ replace the corresponding constants in decreasing index order by
\[
\begin{aligned}
 (C_d)_{d\in\mathcal D'}:=10^{-6}(&1817190,1810598,1804310,1798226,1792341,\\
 &1786632,1781096,1775728,1770512,1765434,\\
 &1760496,1755689,1751002,1746440,1741988).
\end{aligned}
\]
\end{definition}

\begin{lemma}\label{lem:affine_upper}
Lemmas~\ref{lem:majorant} and~\ref{lem:two_prime} hold with the replacements in Definition~\ref{def:affine_upper}.
\end{lemma}
\begin{proof}
In the contribution of each $j$ to $q(S)$, mark the positions of $S$ and also $j$.
Set aside the prime of length $x_b<\beta$.
The remaining three marked lengths have low sum, by the defining inequality.
An unmarked position must remain since $1-x_b>1-\beta>a$.
All comparisons except retention involve only the marks and the total.
Thus the distribution argument in Lemma~\ref{lem:majorant} applies to each term separately, with bounded piecewise affine coefficients.
The other coefficients use the original sets of marks and obey the same bounds required for distribution.
The support assertion is unchanged.

The term $q(S)\max(0,\psi_d(S))$ is zero on a list with a high singleton or with at most four positions.
Indeed a triple $S$ in this term is minimal high and its complement contains at least two positions.
At a center, any such triple must be the full set of leaves, again impossible with at least two complementary positions.
The earlier calculations therefore apply to these lists since $k(S)\ge\xi(S)$ whenever $\ell\ge3$ and $b>0$.
Lemma~\ref{lem:two_prime} uses only the two-prime values and the majorant property.

Use the cells of Lemma~\ref{lem:majorant}, imposing the cuts at $w(S)=a-s$ for all minimal high triples with $b>0$ at every $n\ge4$.
Keep the cuts at $u(S)-u_i=v_S$ only for $n\le6$.
The number $q(S)$ is constant on a cell since the low sets and $b$ are fixed.
In the sums below take all minimal high sets of size at least three with $b>0$.
Off centers they satisfy $C_d(S)=1$ by the splitting argument of Lemma~\ref{lem:majorant}.
Take $D_0(S):=D(S)$ for $n\le6$ and $D_0(S):=0$ otherwise.
Denote by $\phi_0,\psi_0$ the coefficients with $D_0$ in place of $D$.
Every multiplier of $D$ in these coefficients is nonnegative.
On the cells without a center with $n\ge5$ we have
\[
 U_{h,d}(m)\ge B+\sum_S(\phi_0(S)+q(S)\psi_0(S))\ge0,
\]
where the first step follows by dropping the maxima and decreasing $D$ to $D_0$, since all pair corrections vanish, and the second step follows by rational evaluation of the affine expression at the vertices.
The listed cases for $\ell=4,5$ exhaust the possibilities on these cells by the same enumeration.

Apply the mass calculation of Lemma~\ref{lem:majorant} for $n\le6$ with the same bisections, using the new $k(S)$ throughout, also for $n=6$.
On each cell the additional maxima with zero are convex and their multipliers $q(S)$ are constant and nonnegative.
The part with $C_d(S)=0$ at a four-position center still contributes zero.
For $n\ge7$ drop all pair corrections and replace $D(S)$ in $\xi,\phi_d,\psi_d$ by
\[
 D_1(S):=L\sum_{i\in S}(\beta-u_i)_+ .
\]
This gives an upper bound since the pair corrections are nonpositive and $D_1(S)\ge D(S)$.
The resulting expression is convex on each cell.
Multiply its maximum vertex value by the integral bound for the reciprocal product without bisection on that cell.

At $d=4060$ the counts before the cuts for $C_d(S)$, including the cuts at $w(S)=a-s$, for $n=2,4,5,\ldots,13$ are
\[
 (2048,12,66,294,24,15,9,5,3,1,1).
\]
Adding the rational upper bounds, including the two extra terms at low singletons and the prime contribution, and rounding up to multiples of $10^{-6}$ gives the stated $C_d$, strictly above each unrounded value.
\end{proof}

\subsection{Additional distribution levels}

\begin{definition}\label{def:end_signed}
Put $\mathcal J:=\{4061,\ldots,4071\}$.
In increasing order of $e\in\mathcal J$ put
\[
\begin{aligned}
 (d_e)&:=10^{-7}(5419365,5420027,5421019,5421680,5422672,\\
 &\qquad 5423333,5424299,5424961,5425621,5426283,5426945),\\
 (\rho^\sharp_e(0)-\Lambda_e(0))&:=10^{-6}(114223,98912,74156,56385,27703,\\
 &\qquad 7035,-25335,-49520,-74476,-100894,-128927),\\
 (C_e)&:=10^{-6}(1820772,1823491,1827651,1830486,1834851,\\
 &1837837,1842320,1845482,1848718,1852051,\\
 &1855475).
\end{aligned}
\]
Here
\[
\begin{aligned}
 (\Lambda_e(0)):=10^{-12}(&37388365615,37439898064,37496902394,\\
 &37521570937,37539652589,37539756941,\\
 &37523601349,37501655746,37471208807,\\
 &37432279181,37385148507).
\end{aligned}
\]
Extend $\theta,\alpha,s,\beta,d^+,\theta',\alpha',s'$ in Definition~\ref{def:late} to these indices by the same formulas and put $b_e:=b'_e:=\beta_e$.
At index $e$ write $a:=\alpha_e$, $s:=s_e$ and $\beta:=\beta_e$.
Use $c:=0$, $\sigma_0=0.39928$ and Definitions~\ref{def:low_high}--\ref{def:correction} at $e$, with the following adjustments.
In the pair contribution in Definition~\ref{def:correction} set $c_e(S):=0$ if the larger of the two marked lengths is at most $a-s$.
For $|S|\ge3$, omit the inner sum in $c_e(S)$ when $v_S\le a-s$ and $C_e(S)=0$.
This does not change the definitions of $R_e$ and $E_e$.
Use $\Omega^0_{h,e},\Omega_{h,e},P_e,\mathcal T_e$ from Definition~\ref{def:late_test} with this adjustment.
On lists retained at $e$ let $P'$ count low pairs with both lengths at least $\beta_{m_*}$ and sum below $(1-\beta_{m_*})/2$.
Elsewhere put $P':=0$.
Set
\[
 f_{i,e}(0):=\Omega_{a_i,e}+2\sum_{S\in\mathcal T_e} E_e(S)-9P_e-9P'
\]
on retained lists, with value zero elsewhere.
Extend the counts for $D_{i,e}$ in Definition~\ref{def:three_extra} by the same formulas, using $t':=\min(t,3z-1)$ in place of $t$ in $D_e^{(3)}$.
Use $Y_e(0)$ on lists retained at $e$ with the original range $1705\le l<4060$ and the additional requirement $q<\beta$.
Set $Y_e(0):=0$ off these lists and put
\[
 f^\sharp_{i,e}(0):=f_{i,e}(0)+D_{i,e}+2Y_e(0).
\]
Write $\nu^\sharp_e(0)$ for its mass.
There are no active triples at $e$ since $a>0.4655$, $\xi^*_e<a/2$ and $3s<0.207$, ruling out the cases in the proof of Lemma~\ref{lem:three_partitions}.

Extend the upper test in Definitions~\ref{def:upper_test} and~\ref{def:affine_upper} to $d:=e$.
For a pair $S$ with larger length at most $a-s$ put $k(S):=0$.
In $g_{h,e}$ on retained lists replace the sum of $h_e$ over the low singletons by the following sum over low pairs.
Put $\delta_e:=(3a-1-2\beta)/2$ and $t_e^\circ:=1/2-a+\beta$.
For every low pair of lengths $x<y$ add
\[
 \frac{2L}{3}(
 (x-\beta)\ind_{\{\beta<x<\beta+\delta_e,\ s+x<y\}}
 +(x-t_e^\circ)\ind_{\{t_e^\circ<x<a/2\}}).
\]
Set $\zeta_e:=a$ and use Definition~\ref{def:two_prime} at $e$.
\end{definition}

\begin{lemma}\label{lem:end_signed}
At every $e\in\mathcal J$ in Definition~\ref{def:end_signed} we have
\[
 f^\sharp_{i,e}(0)\le f^\sharp_{i,e-1}(0),\qquad
 f^\sharp_{i,e}(0)\in\mathcal E_{i,0}^*(d_e^+),\qquad
 \nu^\sharp_e(0)\ge\rho^\sharp_e(0) .
\]
The conclusions of Lemmas~\ref{lem:majorant} and~\ref{lem:two_prime} hold at $d=e$ with the support threshold $X^{0.0598}$.
The same support threshold holds for $f^\sharp_{i,e}(0)$.
\end{lemma}
\begin{proof}
Fix $e\in\mathcal J$. Substitution gives
\[
 a\le0.4700578,\qquad \beta\ge0.1945508,\qquad
 s\ge0.0598844,\qquad \theta'_e\le0.5427907.
\]
All lists retained at $e$ have at most $15$ positions.
Indeed $8s>a$ would make two disjoint sets of eight positions both high, which is impossible.
On a list of at least four low singletons a nonzero $k(S)$ or $c_e(S)$ for a pair requires a center, since the larger mark has length greater than $a-s$.
For a pair omitted by the adjustment, write $x<y$ for its two lengths.
If it contributed before the adjustment, then
\[
 3s<x<\beta,\qquad (1-x)/2<y\le a-s .
\]
Indeed the second pair of inequalities follows from $1-x-y<y$ and the adjustment, and the lower bound on $x$ follows from $(1-x)/2<a-s$ and $s=1-2a$.
Write $D$ for the upper bound computed below on the mass of these pairs counted with weight two.

For $S\in\mathcal T_e$ and $i\in S$ put $x:=u_i$, $v:=u(S)-x$ and $y:=v_S$.
A nonzero contribution to $E_e(S)$ requires $v<y$ or $v<\sigma_0$ by Definition~\ref{def:record}.
In both cases $v<(1-\beta)/2$ since $y+v=1-x$ and $\sigma_0<(1-\beta)/2$.
Charge the term to the pair $S\setminus\{i\}$ in $P_e$.
Given the pair, there are at most three choices for the distinguished position since $6\beta>1$.
Thus
\[
 2\sum_{S\in\mathcal T_e} E_e(S)\le6P_e .
\]
All other nonzero corrections on sets of size at least three have a mark below $\beta$ since $3\beta>a$.
Both pair counts use low marked sets and hence require no prime to be set aside.
Apart from the exclusion of balanced subsets all conditions use the marks and the total.
Thus Lemma~\ref{lem:later} applies with roughness $s$.
The same estimates for powers and boundary strips hold with $0.0598$ in place of $0.066$ in that proof, since there are at most $16$ original prime factors by $17s>1$ and every complementary factor is nonempty.
The closed blocks still have exponent at most $0.04<s$ and $1-\alpha'_e-\beta=2\theta'_e-0.7499992$.
For the upper test use the distribution argument of Lemma~\ref{lem:majorant}.
In the new sum mark both positions of the low pair, with no prime put aside.
The additional comparisons and affine coefficients involve only the marks and the total.
For the terms of $D_{i,e}$ from Definition~\ref{def:three_extra}, only $D_e^*,D_e^{\rm w},D_e^{(2)},D_e^{(3)}$ remain.
The estimates of Lemmas~\ref{lem:three_order} and~\ref{lem:three_extra} for the first two counts still apply since $a<0.4701$, $a-s<0.410725$, $s>0.0455$ and all active witnesses occur before $e$.
For the last two counts mark the low pair, and for $D_e^{(3)}$ also mark and set aside the third position.
Indeed $a-z<0.082$ and $t'\le\min(0.586-z,3z-1)\le0.1895<\beta$.
For $Y_e(0)$ mark $x,q,r$ and set aside $q<\beta$ as in the proof of Lemma~\ref{lem:three_order}.
The other two marks still have low sum $x+r<\alpha_l\le a$.
This gives the distribution, existence of the masses and the support assertions.

For the ordering of $\Omega$ use the proof of Lemma~\ref{lem:ordered} with $c=0$.
In Lemma~\ref{lem:reversal} no exchange is needed at $e$.
Indeed $x<\beta$ implies $\max(v,y)>(1-\beta)/2>\sigma_0$, so the ordinary indicator for a subtraction is exactly $A_e^*(x,\min(v,y))\chi(x,v,y)$.
On lists without a center having at least four low singletons we have $C_e(S)=1$ for each minimal high set of size at least three by the splitting argument of Lemma~\ref{lem:ordered}.
Thus all earlier subtractions persist by the record calculation there.

At a center the unadjusted ordinary value is zero by Lemma~\ref{lem:center}.
Write $S$ for the leaves, $y:=v_S$ and $v:=u(S)-x$ for one leaf of length $x$.
If $y\le a-s$ then the two adjustments remove cancelling terms when $C_e(S)=0$.
When $C_e(S)=1$ only the positive term is removed.
Hence the extra nonpositive contributions beyond $-2E_e(S)$ are exactly $-2$ for each leaf with
\[
 x<\beta,\qquad x<v<y,\qquad y\le a-s,\qquad C_e(S)=1 .
\]
Such a contribution persists as long as $x<\beta$ holds.
When this fails at the next index it is replaced by a term of $-2E$ there, since $\chi(x,v,y)=1$ and $C_e(S)=1$ records it.
All earlier terms of $-2E$ persist.
On three low singletons the value is either zero or minus two.
A value of minus two persists because $\beta$ decreases and $a-s$ increases.
Thus $\Omega_{a_i,e}\le\Omega_{a_i,e-1}$ on lists already retained at $e-1$.

To pass to $f_{i,e}(0)$ consider the triples of $\mathcal T_e$.
A triple already present at $e-1$ cannot gain a record since every length is at least $\beta_{e-1}$.
For a new triple at least one mark is below $\beta_{e-1}$.
For a nonzero summand in $E_e(S)$ charge one unit to the pair $S\setminus\{i\}$ if it is new to $P_e$.
If the pair was present at $e-1$, the distinguished position must be the unique mark below $\beta_{e-1}$.
Split the unit equally between the two other pairs.
Both have smaller sum and contain this mark, so both are new.
For each new pair there are at most three choices of a third position.
For each choice at most one full unit and one half unit can be charged to the pair, since a split is possible only for the unique smaller mark.
This proves
\[
 2\sum_{S\in\mathcal T_e}E_e(S)-2\sum_{S\in\mathcal T_{e-1}}E_{e-1}(S)
 \le9(P_e-P_{e-1}).
\]
The count $P'$ is fixed on previously retained lists and agrees with $P_{m_*}$ on lists retained at $m_*$.
This gives $f_{i,e}(0)\le f_{i,e-1}(0)$ also in the first transition with the old penalty $18P_{m_*}$.
For the remaining terms use the ordering of $D_{i,j}$ on longer lists in Lemma~\ref{lem:three_order}.
For every pair present at $m_*$ we have $z>2\beta_{m_*}>0.3965$, so $t'=t$ in the first transition.
Thereafter $t'$ is fixed for each pair.
For a new pair with two possible distinguished positions, each witness in $U_l$ has $v<z$ and hence $x>1-2z$.
Consequently $1-z-x-x'<3z-1$ as well as $1-z-x-x'<t$.
Thus the argument with the remaining positions in that lemma gives at least one unit in $D_e^{(3)}$ also with $t'$.
On a previously retained list $Y_e(0)$ is nonincreasing, including at the first transition, since the range of $l$ is fixed and the cutoff on $q$ only decreases.

We check the sign on newly retained composites.
Each choice in $Y_e(0)$ cancels a distinct subtraction of two arising from $E_e(S)$ with $S\notin\mathcal T_e$.
Indeed the witness at $l$ and $\chi=1$ in Lemma~\ref{lem:strip_record} are unchanged, $A_e^*(x,v)=0$ by monotonicity and the additional cutoff gives $q<\beta$.
It suffices to prove $\Omega^0_{a_i,e}\le0$ except on the lists of five positions with all lengths at least $\beta$.
On these exceptional lists every pair is low since $1-3\beta<a$, and all triples are minimal high.
Thus the ordinary value is six and the $E_e$ terms cancel.
The smallest two lengths have sum at most $2/5<(1-\beta)/2$, so $6P_e$ covers this value.
For the other lists of at most six positions use the sign checks in Lemmas~\ref{lem:short_loss} and~\ref{lem:poly}, with $h_0=7$.
With a high singleton the ordinary test is zero on composites.
At a center it is nonpositive by the pair cancellation in Lemma~\ref{lem:center} followed by the two adjustments.
On three low singletons the ordinary value can only decrease from $-2(1-A_e^*)$.
For four positions the noncentral case has low sum zero and no corrections.

For $7\le r\le15$ use the cells and the initial value $C_0$ in Lemma~\ref{lem:poly}.
On a cell without a center, let $\mathcal M$ consist of the minimal high sets of size at least three.
For $S\in\mathcal M$ and $i\in S$ use only choices with $u_i\le\beta$ at every vertex.
Put $T:=S^c\cup\{i\}$.
If $T\in\mathcal M$ count the choice once when $S$ has smaller subset index than $T$.
Indeed the choices $(S,i)$ and $(T,i)$ together give one subtraction.
Both complementary block lengths exceed $u_i$ since $u_i<\beta$ and $1-a>2\beta$.
If $T\notin\mathcal M$, count the choice when $2u(S)-1\le u_i$ at every vertex.
This means $u(S)-u_i<v_S$ in the interior and again supplies a subtraction.
Rational comparison on each cell gives at least $C_0/2$ counted choices.
This proves the sign, since each subtraction is two.

For the mass of $-\Omega_{a_i,e}$ first ignore the omissions at centers and on three low singletons.
Use Lemma~\ref{lem:short_loss} for three and four positions and the individual integrals of Lemma~\ref{lem:poly} for five and six.
For the four-position bound start with
$1-0.221862-D_{m_*}^{\rm pair}-\sum_{r\ne4}q_{m_*,r}$, with $3\le r\le13$, by Definition~\ref{def:rho}.
Add the successive transition costs in Lemma~\ref{lem:short_loss} from $m_*$ to $e$.
For each cell with $r\ge7$ use the upper integral of Lemma~\ref{lem:mass_cubature} without bisection multiplied by $2\sum_{S\in\mathcal M}|S|-C_0$ away from a center, and by $2r$ at a center.
This allows every possible record.
The adjustment at centers and on three low singletons costs at most $D$.
We compute $D$ and the costs of $9P_e+9P'$ and $2(D_e^{(2)}+D_e^{(3)})$ directly on the retained lists.
Every counted pair with lengths $x<y$ satisfies either $x>\beta$ and $x+y<0.426$, or the omitted pair bounds above.
In the first case $2\beta+11s>1$ and in the second case $x+y>(1+x)/2>1/2$.
Thus there are at most twelve positions in either case and there are at least three.
Use the cells of Lemma~\ref{lem:poly} with all singletons low before any extra cuts, for each size $3\le n\le12$.
For $n=3,4$ include also the part of the ordered simplex with largest length above $1-a$.
All its subsets are then low or high.
This accounts for all high singletons, since an omitted pair requires $1-x-y<y<a$ and for the other pairs $2\beta+2s>a$.

For each cell and each choice of positions $x<y$ apply the following cuts separately.
For $D$ require $x<\beta$, $y<a-s$ and $x+2y>1$ in this order, with weight two.
The equality $y=a-s$ has measure zero.
These cuts include every omitted pair.
For the other costs first impose $x>\beta$ and $z:=x+y<0.426$.
For $9P_e$ impose $2z<1-\beta$ with weight nine.
For $9P'$ impose $x>\beta_{m_*}$ and $2z<1-\beta_{m_*}$ with weight nine.
These cuts all have $z<a$.
For $2D_e^{(2)}$ use weight two with no further cuts.
For $2D_e^{(3)}$ take each other position $p$ and impose $z+p<a$ with weight one, or impose in order
\[
 z+p>1-a,\quad z+p<0.586,\quad 3z+p<1.412,\quad 3z-p>1
\]
with weight two, as obtained by expanding $d<p<t'$.
Sum the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections on each resulting region, multiplied by the respective weights.
The separate sums account for all multiplicities by Lemma~\ref{lem:mass_law}.
For $2(D_e^*+D_e^{\rm w})$ use the second and fifth bounds in Definition~\ref{def:three_mass}.
From one subtract these two bounds, the preceding costs for $-\Omega_{a_i,e}$ and the marked pair costs including $D$.
Rounding these rational lower bounds down to multiples of $10^{-6}$ gives the eleven entries $\rho^\sharp_e(0)-\Lambda_e(0)$ in Definition~\ref{def:end_signed}.

For the mass of $2Y_e(0)$ use each polygon of $\mathcal B_l$ in Definition~\ref{def:three_extra} with $1705\le l<4060$.
Split at $z=\sigma_0$ and then at $t=2\beta$, put $h:=\max(t/2,t-\beta)$ and restrict to $h<u$.
The marked pair now has $h<r<u$ since $q=t-r<\beta$.
We still have $h<x$, since $t/2\le z/2<x$ and $t-\beta<0.39928-0.194<0.207<x$.
Thus the excluded triangle in the five-position bound in Lemma~\ref{lem:three_extra} has unchanged area.
The sum of the four-position and five-position lower densities becomes
\[
 \frac{8(u-h)(4u-y+4(a-\alpha_l))}{xv^2z^2}
 -\frac{(u-x)_+^2}{xu^2(v-u)(z-u)} .
\]
Indeed the marked interval now has width $u-h$, and the original complementary interval again increases by $a-\alpha_l$.
On each resulting polygon use the first integration rule for $\Lambda_j(c)$ in Definition~\ref{def:three_mass} with $P:=(u-h)(4u-y)$, including the subtraction and rounding down separately to multiples of $10^{-12}$.
For the additional part use $VL$ with $P':=4(u-h)$ on each triangle, again rounding down per polygon.
Multiply the rounded values by $a-\alpha_l$ and round their sum over all indices and polygons down to a multiple of $10^{-12}$ before adding it.
The same weighted Jensen inequality and affine bounds apply since $P,P'$ are nonnegative and of degree at most two on the polygon.
Integer division and summation give $\Lambda_e(0)$, proving the lower mass bound.

For the upper test follow the proofs of Lemmas~\ref{lem:majorant} and~\ref{lem:affine_upper} through $15$ positions with $h_0=7$.
The inequalities $2\beta+a<1$, $3\beta>a$, $1-3a/2>\beta$ and $6\beta>1$ still hold.
The lower bound on the larger mark in a nonzero pair term follows directly from the adjustment.
Away from a center and with at least four low singletons all pair terms $k(S)$ vanish.
At a center or on three low singletons the omission increases the test.
The extra mass is at most $L(\beta-3s)D/2$ by the omitted pair bound.
For the sign it remains to check the two four-position cases where Lemma~\ref{lem:majorant} used $h_e$.
Here $\delta_e>0$ and $t_e^\circ+\delta_e=a/2$ by substitution.
Without a center on four low singletons let $x$ be the smallest length.
Its pairs with all other positions are low.
If $r(x)>0$ then $\beta<x<(3a-1)/2=\beta+\delta_e$.
Each other length $y$ exceeds $1-x-2(a-x)=s+x$ by the two remaining low pair inequalities.
The first terms on these three pairs therefore give $2r(x)$.

At a center of length $v$ with three leaves all of length at least $\beta$, the only possible deficit is $L(1-2v-2\beta)$.
If this is positive then $v<1/2-\beta$.
For each pair of leaves with lengths $x<y$ we have $x>1-v-a>t_e^\circ$ since the other two leaves form a low pair.
Also $x<a/2$ since $x+y<a$.
Thus $2L(x-t_e^\circ)>L(1-2v-2\beta)$, so the three second terms cover the deficit.
All new terms are nonnegative.

For the mass use the integration in Lemma~\ref{lem:affine_upper}.
On lists of at least four low singletons without a center, discard all nonpositive pair corrections before integration.
This bounds the adjusted test there even if an omitted pair contributed before the adjustment.
At centers and on three low singletons first use the bound before the pair omission, allowing separately for the increase $L(\beta-3s)D/2$.
The additional sum on low pairs contributes at most
\[
 \frac4{7s}\frac{2L}{3}
 (\frac1{\beta(s+\beta)}+\frac1{(t_e^\circ)^2})
 \int_0^{\delta_e}2w(\delta_e-w)\,\d w
 =\frac4{7s}\frac{2L\delta_e^3}{9}
 (\frac1{\beta(s+\beta)}+\frac1{(t_e^\circ)^2}).
\]
Indeed for the two terms put $w:=x-\beta$ and $w:=x-t_e^\circ$, respectively.
In each case $0<w<\delta_e$ and the allowed interval for $y$ has length $2(\delta_e-w)$ by $x+y<a$ and the corresponding lower bound.
The product $xy$ is at least $\beta(s+\beta)$ or $(t_e^\circ)^2$, respectively.
Ordering the other lengths accounts for each marked pair once in Lemma~\ref{lem:mass_law}, with absolute Jacobian one on each ordering.
Their total $1-x-y>1-a>2s$ permits Lemma~\ref{lem:three_rem} after dropping the remaining tests.
For $n\ge7$ drop the pair corrections and use the same upper replacement $D_1(S)$ in all remaining coefficients as in Lemma~\ref{lem:affine_upper}.

The vertex inequalities for the sign hold at every index.
At the last index the counts before the extra cuts for $C_e(S)$ for $n=2,4,5,\ldots,15$ are
\[
 (2048,15,110,421,42,32,25,15,10,5,4,1,1).
\]
Add the omitted pair bound $L(\beta-3s)D/2$ to the total including the new sum over low pairs and the prime.
Rounding each rational result up to a multiple of $10^{-6}$ gives the eleven entries $C_e$ in Definition~\ref{def:end_signed}, strictly greater than the respective unrounded bounds.
Finally the proof of Lemma~\ref{lem:two_prime} applies with $\zeta_e=a$ since a two-prime list has no low pair.
\end{proof}

\subsection{A weight on lists of at most seven primes}

\begin{definition}\label{def:seven}
Put $h:=1822$. For $1706\le j\le h$ take $a:=\alpha_j$, $s:=s_j$ and use the retained lists in Definition~\ref{def:low_high}.
Let $U$ be the sum of $(-1)^{|S|}$ over low sets and let $J$ count unordered partitions into three nonempty low blocks.
For $r=3,4$ let $K_r$ count the minimal high sets of size $r$.
Let $T$ count choices of a distinguished position and an unordered partition of the other positions into three nonempty blocks such that the union of any two blocks is high.
For $m\in I_{a_i}^*$ put
\[
 B_{i,j}(m):=U+2J-6K_3-6T-12K_4
\]
on retained lists and zero otherwise.
Put $r:=s_h$ and $D:=\alpha_h-3r$.
On lists retained at $j$ let $P_{j,3}^*$ and $P_{j,4}^*$ count choices of three and four positions respectively, in increasing order, with lengths
\[
 (r+e_1,r+e_2,2r+e_3)
 \qquad\text{or}\qquad
 (r+e_1,r+e_2,r+e_3,r+e_4).
\]
For a choice of $m$ positions require
\[
 0\le e_1<\cdots<e_m,\qquad
 \sum_i e_i>D,\qquad
 \sum_{i\ne k} e_i<D\quad(1\le k\le m).
\]
Set both counts to zero off the retained lists.
Put $N_j:=4P_{j,3}^*+24P_{j,4}^*$.
\end{definition}

\begin{lemma}\label{lem:seven_values}
The function $B_{i,j}$ is one on primes.
Its nonzero composite values are $-24$ on the five-prime lists with every pair low, and $-24,-120,-720$, respectively, on retained lists of five, six and seven low singletons with a low triple and every length below $3s$.
\end{lemma}
\begin{proof}
A high singleton leaves all the other positions together low.
Only the alternating sum can contribute and gives one on primes and zero on composites.
Suppose all singletons are low.
There are at most seven since $s\ge0.1406796$.
With three positions the value is $-2+2=0$.
With four positions each complementary pair of edges has one high edge and one low edge.
The high edges form a star or a triangle.
In either case $U=0$ and $J=3$.
For a star the three leaves give the only contribution to $K_3$ and $T=0$.
For a triangle we have $K_3=0$ and $T=1$, taking the position outside the triangle.
Both values are zero.
With five positions and no low triple, all pairs are low, so $U=6$, $J=15$ and $K_3=10$, while $T=K_4=0$.
With at least six positions two disjoint triples cannot both be high.

Suppose now that at least five positions occur and three lengths $x,y,z$ have sum below $a$.
Put $\delta:=a-3s$, so $0<\delta\le0.0076214$.
Every length $u_i$ belongs to $[m_i s,m_i s+\delta]$ for some $m_i\in\{1,2,3\}$.
Indeed the three chosen lengths lie in the first interval.
For another length $u$, if $u+x+y$ is low then $u\le s+\delta$.
Otherwise $u>1-a-x-y>s+z\ge2s$.
If $u+x$ is low then $u\le2s+\delta$, and otherwise $u>1-a-x>s+y+z\ge3s$.
The claim follows since $a=3s+\delta$.

We have $\sum_i m_i=7$ since $6s+7\delta<1<8s$.
A set is low precisely when its integer sum is at most three, since $3s+3\delta<1-a$ and $4s>a$.
In increasing order the possibilities are
\[
 (1,1,1,1,3),\quad(1,1,1,2,2),\quad
 (1,1,1,1,1,2),\quad(1,1,1,1,1,1,1).
\]
The first has a center of length at least $3s$ and the others have no such position.
In this order the counts are
\[
\begin{aligned}
 U&=(-2,4,0,-20), & J&=(7,13,45,175),\\
 K_3&=(0,6,10,0), & T&=(0,3,15,105),\\
 K_4&=(1,0,5,35).
\end{aligned}
\]
Indeed $K_3$ counts choices of $1,1,2$ and $K_4$ counts four ones.
For $6J$ sum the coefficients of $\prod_i(X^{m_i}+Y^{m_i}+Z^{m_i})$ with each exponent at most three.
For $6T$ take the coefficient of $WX^2Y^2Z^2$ in $\prod_i(W^{m_i}+X^{m_i}+Y^{m_i}+Z^{m_i})$.
In fact each pair of the last three blocks has sum at least four, forcing all three block sums to equal two.
Substitution gives $0,-24,-120,-720$.
\end{proof}

\subsection{A further interval for three prime factors}

\begin{definition}\label{def:further_three}
For $1823\le j\le2412$ put $a:=\alpha_j$, $s:=s_j$ and
\[
 B_j^*:=\min((1-a)/2,s'_j+w_*(\theta'_j)-10^{-7}).
\]
Let $\mathcal P_j$ be the polygon in $x,v$, with $z:=1-x-v$, given by
\[
 \max(b_j,\xi_j^*)<x<B_j^*,\qquad x<v<z<a,\qquad v>a-s .
\]
Adjoin the second polygon
\[
 \xi_j^*<x<B_j^*,\qquad x<v<z<a,\qquad \max(a-x/2,2x-2s)<v<a-s .
\]
On retained lists of exactly three primes with ordered lengths in either polygon put $I^+_{i,j}:=2$.
Put $I^+_{i,j}:=0$ otherwise.
Define $\Gamma_j$ by the centroid rule of Definition~\ref{def:three_mass} for the two gains, rounding down to a multiple of $10^{-9}$ separately on each polygon before addition.
Use $I^+_{i,j}:=0$ and $\Gamma_j:=0$ at all other indices.
\end{definition}

\begin{lemma}\label{lem:further_three}
We have $I^+_{i,j}\in\mathcal E_{i,0}^*(d_j^+)$ with mass at least $\Gamma_j$.
The tests $f^\sharp_{i,j}+I^+_{i,j}$ are nonpositive on composites and nonincreasing for $j\ge1823$.
\end{lemma}
\begin{proof}
For $1823\le j\le2412$ direct substitution gives
\[
\begin{aligned}
 0.4296602\le a&\le0.439415,&
 \xi_j^*&>0.260>\max((4a-1)/3,a-2s,a-\beta_j),\\
 B_j^*&<3s,& a/2&<\beta_j<2s.
\end{aligned}
\]
On a retained list count partitions into nonempty blocks $X_0,V,Z$ of lengths $x,v,z$ in the two polygons.
The first two blocks form a minimal high set.
Indeed the complement is low, and deleting any position leaves length at most $1-z-s<1-a$ since $z>(1-x)/2>a-s$.
Also $z>2(a-x)$ by $x>(4a-1)/3$.

In the first polygon the first and third blocks likewise form a minimal high set since $v>a-s$.
Thus every position in $Z$ has length greater than $x+z-a$.
Two such positions would give $z<2(a-x)$, so $Z$ is a singleton.

In the second polygon $X_0$ is a singleton.
Otherwise removing a position of length at most $x/2$ from the first two blocks would leave a low set of length at least $v+x/2>a$.
If $Z$ splits, some position of length $p$ in it satisfies $v+p<a$.
Otherwise $v+p$ would be high for every position in $Z$, so $x+z-p<a$ for each such $p$. Two such positions would give $z>2(x+z-a)$, contrary to $z>2(a-x)$.
There are at most three positions in $Z$ since $4s>a$.
With three positions, each length $q$ satisfies $q<a-2s$, so $v+q<2a-3s<1-a$ and hence $v+q<a$.
Summing gives $2v<3a-1+x$, contradicting $v>a-x/2$ and $2x<1-a$.
With two positions at most one contributes, since $2v+z=1-x+v>2a$.
Thus $p$ is unique.
In this case $V$ is a singleton.
Otherwise $v<3s$ gives two positions of lengths $d_1,d_2$.
Both sums $x+p+d_i$ exceed $x+2s>a$ and therefore are high.
Adding gives $2x+2p+v>2-2a$, impossible since $p<a-v$ and $v>2x-2s$.

From the full count subtract partitions with $X_0$ split and those with $X_0$ a singleton and $V$ split.
In the second polygon subtract also the count with a position of length $p$ distinguished in $Z$ subject to $v+p<a$.
This last subtraction is zero for a singleton $Z$ since $v+z=1-x$.
The singleton and uniqueness assertions therefore give exactly $I^+_{i,j}/2$ after the subtractions.

For the first two subtractions mark the first two blocks and set aside the smallest position of the specified split block.
It has length at most $a/2<\beta_j$ and its deletion leaves a low product.
For the full partition count use three rough factors.
For the term with $p$ distinguished, mark only this position and use three rough factors $X_0,V,Y$, where $Y$ is $Z$ with that position removed.
Each pair of factors is high since $x+p<v+p<a$ and $z<a$.
These counts use only retention and comparisons of marks and block totals.
Apply the expansions in Lemma~\ref{lem:later}.
For the three rough factors, when every smooth pair has exponent at least $1-\alpha'_j-o(1)$, the residual exponent $w$, including the marked prime if present, satisfies
\[
 s'_j+w\le x+o(1)\le B_j^*+o(1)<s'_j+w_*(\theta'_j),
\]
where the first step follows by adding the pair inequalities involving the first block and subtracting the sum of the smooth exponents, the second follows from the upper cutoff on $x$, and the third follows from its definition.
Thus Lemma~\ref{lem:three} applies at $\theta'_j$.
This proves distribution.
The mass bound follows from Lemma~\ref{lem:mass_law} and convexity of $1/(xvz)$.

On three low singletons the old indicator vanishes in both polygons.
Indeed $x>b_j$ in the first, and $x>1-a-v>2s\ge b'_j$ in the second.
Since $x>\xi_j^*$ the new region is disjoint from the previous gains, raising the value from $-2$ to zero.
If such a list was already retained at an earlier index $l\ge1823$, then $z<\alpha_l$ since a high singleton stays high.
Also $x<B_l^*$ since both arguments of the minimum defining $B_j^*$ decrease with the index.
Equality with a rational cutoff is impossible by unique factorization.
Suppose $x>\xi_l^*$.
For $v>\alpha_l-s_l$ either $x<b_l$ and the old indicator is one, or $x>b_l$ and the first polygon applies.
For $v<\alpha_l-s_l$ the list must have been in the second polygon at $j$, and it belongs to the second one at $l$ since $\alpha_l-s_l$, $\alpha_l-x/2$ and $2x-2s_l$ all increase with $l$.
In the remaining case $x<\xi_l^*$ we have $x>(4\alpha_l-1)/3$ and hence $v<x+s_l$.
Moreover $x>0.260>\max(\alpha_l-2s_l,\alpha_l-\beta_l)$.
Thus the list belongs to $L_l$ when the old indicator vanishes.
This proves the order and the sign by Lemmas~\ref{lem:three_order} and~\ref{lem:end_signed}.
\end{proof}

\begin{definition}\label{def:seven_family}
For $j\le1705$ put
\[
 \check f_{i,j}:=\Psi'_{a_i,j},\qquad \widehat\rho_j:=1-L_5(A'_j).
\]
For $j\ge1706$ put
\[
\begin{aligned}
 E_j^*&:=\frac4{7s_j}((D/r)^3/36+(D/r)^4/72),\\
 w'_j&:=\lfloor10^6(1-\frac{(5\alpha_j-2)^4}{720s_j(\alpha_j/2)^4})\rfloor
 &&(j\le h).
\end{aligned}
\]
For $1706\le j\le h$ put $\rho_j^{(5)}:=1-L_5(\alpha_j)$, so $\rho_j^{(5)}\ge10^{-6}w'_j$ by Lemma~\ref{lem:early}.
For these dimensions at every available index $j\ge1706$, including Definition~\ref{def:end_signed} at $c=0$, put
\[
 (\check f_{i,j},\widehat\rho_j):=
 \begin{cases}
 (B_{i,j},\rho_j^{(5)}-E_j^*)&j\le h,\\
 (f^\sharp_{i,j}+I^+_{i,j}-N_j,\rho^\sharp_j+\Gamma_j-E_j^*)&j>h.
 \end{cases}
\]
Write $\check\nu_j$ for the mass of $\check f_{i,j}$, suppressing the dependence on $c$.
\end{definition}

\begin{lemma}\label{lem:before_strip}
For the family of Definition~\ref{def:seven_family} at every available index we have
\[
 \check f_{i,j}\in\mathcal E_{i,0}^*(d_j^+),\qquad
 \check\nu_j\ge\widehat\rho_j>-0.185 .
\]
For $j\le4067$ we have $\widehat\rho_j>-0.049$.
The functions are bounded, are at most $\pi_{a_i}$ and are nonincreasing in $j$.
Every prime factor on their support exceeds $X^{0.0598}$ for large $X$.
\end{lemma}
\begin{proof}
Through $j=1705$ the distribution, order and mass bound follow from Lemma~\ref{lem:early}, and the value at $1705$ is unchanged.
First take $1706\le j\le h$.
We have $\theta_j\le0.5325953$, $a\le0.4296602$ and $s\ge0.1406796$.
Use the separation of Lemmas~\ref{lem:early} and~\ref{lem:later}.
There are at most seven original positions.
A balanced subset gives Lemma~\ref{lem:gain}, and the proper boundaries have $a+0.538<1$ after taking complements when necessary.
All cuts for $T$ concern the marked prime, the three blocks and their products.
In particular each pair test may be made on the complementary block times the marked prime.
For $K_4$ the marked set is high and all its proper subsets are low.
Thus the same boundary estimates apply before expanding the rough factors.
Their small parts have exponents at most $s+o(1)$.
At a first crossing of $\alpha'_j$, including one at the initial product, the exponent lies between $\alpha'_j-o(1)$ and $1-\alpha'_j+o(1)$, as required for Lemma~\ref{lem:gain} at $\theta'_j$.
In each group there is a factor of exponent at least $0.019$ with the required Siegel--Walfisz property since there are at most three expansions, each with at most one final part shorter than $0.02$.

For $U$ start with the low set of marked primes.
For $K_3,K_4$ set aside the smallest marked prime, of length less than $a/2<0.215$, and start with the other marks.
The remaining rough factor is nonempty since a minimal high set of this size cannot exhaust the list.
Append its small parts up to a crossing.
Without a crossing the free factor has exponent at least $1-\alpha'_j-0.215-o(1)>2d_j^+-0.74997$, so Lemma~\ref{lem:one_group} applies.

For $J,T$ expand the three blocks separately.
Each pair of blocks is high by complementation for $J$ and by definition for $T$.
For a pair of free factors of exponent below $\alpha'_j$ append the small parts from these two blocks up to a crossing, which must occur.
A pair of exponent between $\alpha'_j$ and $1-\alpha'_j$ already gives the two-group estimate.
If every free pair has exponent at least $1-\alpha'_j-o(1)$, the residual exponent, including the distinguished prime for $T$, is at most $(3\alpha'_j-1)/2+o(1)$.
We have
\[
 (3\alpha'_j-1)/2\le0.1442041<0.1442299\le w_*(\theta'_j),
\]
where the first step follows from $\alpha'_j\le0.4294694$ and the third follows by substitution of $\theta'_h=0.5326913$ in Lemma~\ref{lem:three}.
The pair sizes there suffice since $\alpha'_j<0.30+4(\theta'_j-0.5)+0.000004$.
This proves the distribution assertion for $B_{i,j}$.
For $j>h$ each choice in $N_j$ is minimal high at $j$.
Indeed its total exceeds $4r+D=1-\alpha_h$ and each proper subset has length below $3r+D=\alpha_h$.
Set aside the smallest mark, which has length below $r+D<0.149<\beta_j$.
The remaining marks form a low product and the complement of the full set of marks is nonempty since its total is below $4r+4D<0.6$.
Use the one rough factor argument of Lemma~\ref{lem:later}, including the extension to $e\in\mathcal J$ in Lemma~\ref{lem:end_signed}.
All comparisons beyond retention involve only the marked lengths and the total.
Lemma~\ref{lem:further_three} supplies the distribution and mass gain for $I^+_{i,j}$.
Integer division gives $\sum_{j=1823}^{2412}\Gamma_j=9.394951495$.

We check the order.
The five-prime sets for $B_{i,j}$ increase from the one at $1705$.
A retained list stays retained as $j$ increases and its low and high sets do not change.
Thus the value of $B_{i,j}$ on it is constant up to $h$.
Newly retained composites have nonpositive value by Lemma~\ref{lem:seven_values}.
For $j>h$ the counts $N_j$ are nondecreasing by retention, so Lemmas~\ref{lem:further_three} and~\ref{lem:end_signed} give the order on these indices.

To compare at the change of weights, take a five-prime list with every pair low at $h$.
Every length is below $(4\alpha_h-1)/3<\beta_h$ and every pair sum exceeds $1-3\alpha_h/2>b_h$ as in Lemma~\ref{lem:ordered}.
The ordinary value at $h$ is therefore $-24$.
We have $Y_h(c)=0$ since $b_h>0.27$ and $b_l$ decreases.
The term $D_h^+$ vanishes and the other changes to the ordinary value are nonpositive by Lemma~\ref{lem:eligibility} and Definition~\ref{def:three_extra}.
Thus the original test at $h$ is at most $-24$ there.
For the three further cases of negative values in Lemma~\ref{lem:seven_values}, use the integer weights there at any $1706\le j\le h$.
All positions of weight $m$ have length at least $mr$ and all sets of weight at most three have length below $\alpha_h$.
Sets of weight four have length above $1-\alpha_h$.

In the case $(1,1,1,2,2)$ choose two positions of weight one and one position of weight two.
Write $x_1<x_2$ for the two lengths of weight one and $u$ for the chosen length of weight two.
The set has weight four.
The two sums $x_i+u$ are below $\alpha_h$, and $x_1+x_2+r<\alpha_h$ by the third position of weight one.
Also $u-x_2>r$ by subtracting the low sum of $x_2$ and the other position of weight two from the high sum of the two positions of weight two.
These are precisely the required comparisons, giving six choices in $P_{j,3}^*$.
In the six- and seven-position cases every four ones give a choice in $P_{j,4}^*$, hence at least five and thirty-five choices respectively.
Thus $N_j$ covers the losses $24,120,720$.
Every such choice at $h$ persists at $h+1$, and $f^\sharp_{i,h+1}+I^+_{i,h+1}$ is nonpositive on every composite by Lemma~\ref{lem:further_three}.
This gives the order across $h$.
Boundedness and the prime factor bound follow from retention and the original support bounds.

For the mass use Lemma~\ref{lem:mass_law}.
The five-prime contribution costs at most $1-\rho_j^{(5)}$ by the simplex estimate in Lemma~\ref{lem:early}.
For the other losses it suffices to bound the mass of $N_j$ at every $j\ge1706$.
For either $m$ put $u_i:=e_i-(\sum_k e_k-D)$.
The image of the region is the ordered positive simplex $u_1<\cdots<u_m$, $\sum_i u_i<D$, since the inverse adds $(D-\sum_k u_k)/(m-1)$ to every coordinate.
The absolute determinant of the forward map is $m-1$.
The region in the $e_i$ therefore has volume $D^m/((m-1)(m!)^2)$.
The complementary length exceeds $0.4>2s_j$.
The total cost is at most
\[
 (4\frac{D^3}{72}\frac1{2r^3}
   +24\frac{D^4}{1728}\frac1{r^4})\frac4{7s_j}=E_j^*,
\]
where the two terms use the respective volumes and the lower bounds on the marked lengths, and the last factor follows from Lemma~\ref{lem:three_rem}.
This proves the mass bound.
Integer division gives $w'_h=997758$ and $\sum_{j=1706}^h w'_j=116770421$.
Substitution gives $E_j^*<0.000044$ throughout.
By Definition~\ref{def:end_signed} and Lemma~\ref{lem:three_extra}, the lower bounds exceed $-0.030280$ through $j=4067$ and $-0.182661$ at the four remaining indices.
\end{proof}

\subsection{An additional region with a marked middle block}

\begin{definition}\label{def:middle_block}
For $2413\le j\le4060$ let $\mathcal M_j$ consist of triples $x,v,z$ of sum one with
\[
 \begin{aligned}
 &z>0.426,\qquad v>1/3,\qquad x>z/2+0.0015,\\
 &x<\xi_j^*,\qquad z<2\beta_j,\qquad v>x+s_j,\qquad A_j^*(x,v)=0.
 \end{aligned}
\]
At other indices put $\mathcal M_j:=\varnothing$.
Use the formula of Definition~\ref{def:three_extra} for $\xi_j^*$ through the additional indices.
On lists retained at $j$ define the following three counts, all set to zero on other lists and for $j<2413$.
Let $M_j^+$ count a three-prime list once if its increasing lengths are in $\mathcal M_j$.

For $M_j^-$ choose a singleton of length $x$ and a disjoint block $V$ of at least two positions and length $v$.
Let $Z$ consist of the remaining positions and put $z:=1-x-v$.
Require that for some $2413\le l\le j$ we have $(x,v,z)\in\mathcal M_l$ and the marked positions, namely the singleton and $V$, have lengths above $s_l$ and form a minimal high set at $l$.
Require in addition at least one of
\[
 |Z|\ge2,\qquad x>\xi_j^*,\qquad z>2\beta_j .
\]
Count the choice once regardless of the number of witnesses.

For $Y_j^{\rm m}$ mark a position of length $x$ and a pair of lengths $d<e$.
Put $v:=d+e$, $z:=1-x-v$ and require that for some $2412\le l<j$,
\[
 (x,v,z)\in\mathcal M_{l+1},\qquad A_l^*(x,v)=1,\qquad
 z<2(\alpha_l-x),\qquad e<\alpha_l-x .
\]
The index $l$ is unique by monotonicity of $A_l^*$.
Put
\[
 \check f^{\rm m}_{i,j}:=\check f_{i,j}+2(M_j^+-M_j^-+Y_j^{\rm m})
\]
on squarefree integers in $I^*_{a_i}$ and set it to zero elsewhere.
\end{definition}

\begin{lemma}\label{lem:middle_block}
The tests $\check f^{\rm m}_{i,j}$ are bounded, nonincreasing in $j$, at most $\pi_{a_i}$ and belong to $\mathcal E_{i,0}^*(d_j^+)$ at every available index.
Their prime factors satisfy the support bound of Lemma~\ref{lem:before_strip}.
\end{lemma}
\begin{proof}
As in the earlier tests, equality on a nonconstant rational boundary is impossible for a squarefree list of distinct primes by unique factorization.
For a triple in $\mathcal M_j$ write $a:=\alpha_j$ and $s:=s_j$.
We have
\[
 0.2145<x<0.2407,\qquad 1/3<v<0.36,\qquad 0.426<z<4/9,
 \qquad a<0.458,\qquad z<a-0.006 .
\]
Indeed the bounds on $x,v,z$ follow from the first three cuts and the sum.
The bound on $a$ uses $2\beta_j>0.426$ and $\beta_j=0.8996375-3a/2$.
Since $A_j^*(x,v)=0$ we have $x>b'_j\ge\beta_j$.
Hence $3a/2>0.8996375-x>0.8996375-2/3+z$ by $v>1/3$.
This implies $a-z>0.006$ since $z<4/9$.
Thus $x<v<z<a$. No triple occurs when $j\ge4060$ since $2\beta_{4060}<0.426$.

Consider partitions on retained lists into the singleton of length $x$ and two blocks $V,Z$ with lengths $v,z$ in this region.
Since $z>a-s$, the singleton and $V$ form a minimal high set by the proof of Lemma~\ref{lem:three_partitions}.
Every position in $V$ has length greater than $1-z-a$, so there are at most three positions since $4(1-4/9-0.458)>0.36$.
Use $J,K_V,K_P,K_Z$ as in that lemma, with the region $\mathcal M_j$ throughout.
In particular $K_P$ sums the number $m_Z$ of positions of length $p$ in $Z$ with $v+p<a$, and $K_Z$ sums $1-m_Z$ when $Z$ splits.
The identity
\[
 J-K_V-K_P-K_Z=M_j^+-\#\{\text{partitions in this region with both blocks split}\}
\]
holds since the two terms for $Z$ together count its splits once.
These partitions with both blocks split are exactly the choices in $M_j^-$ with neither $x>\xi_j^*$ nor $z>2\beta_j$.
In fact the other inequalities in $\mathcal M_l$ persist, and conversely a current partition supplies its own witness.

For $K_V$ set aside the smallest position of $V$, of length below $0.18$.
For $K_Z$ with $m_Z=0$, the singleton and $Z$ are minimal high since each $p$ in $Z$ has $v+p$ high by retention.
Set aside the smallest position in the split block $Z$, of length below $\beta_j$.
When $m_Z=1$ the weight is zero.
If $p,p'$ are the two smallest positions contributing to $m_Z\ge2$, then
\[
 x+p+p'<x+2(a-v)<1-a,\qquad v+p+p'>v+2s>a,
\]
where the bounds use the defining low sums, the displayed ranges and the lower bound on each length.
Thus by retention $x+p+p'$ is low and $v+p+p'$ high.
The remaining length $e:=z-p-p'$ is positive since $x+z$ is high, and $x+e$ is low.
The shorter of the blocks of lengths $p+p'$ and $e$ has length below $\beta_j$ since $z<2\beta_j$.
Set it aside as in Lemma~\ref{lem:three_order}.
The distribution proof there now applies to all four terms since $a<0.458$ and every new cut other than retention involves only the marked lengths and the block totals.
In particular the two rough factors for $J,K_P$ use only the high sums with $x$ and the bound $x<\xi_j^*$.

For the remaining choices in $M_j^-$, require $x>\xi_j^*$ or $z>2\beta_j$.
All cuts apart from retention now involve only the marks and the total.
The marked set remains minimal high, and the smallest position in $V$ has length below $0.18<\beta_j$ even at the additional indices.
Set this position aside, leaving a low product of marks.
Thus the one rough factor argument of Lemmas~\ref{lem:later} and~\ref{lem:end_signed} applies.

For $Y_j^{\rm m}$ the three marks form a minimal high set $S$ at $l$ and $C_l(S)=1$.
Indeed $z/2<\min(x,\alpha_l-x)$, so $z<\alpha_l$ and $d>1-z-\alpha_l>s_l$.
All pairs are low and each mark forms a low pair with $z/2$.
Splitting $z$ into two nearly equal pieces gives the property in Definition~\ref{def:cuts} by complementation, since $z/2>s_l$.
Set aside $d<v/2<0.18$ for distribution.
These marks give an extra record at every $j>l$ as in Lemma~\ref{lem:strip_record}, since $z>\sigma_c$.
The term in $E_j(S)$ survives since $d<\beta_j$.
Its distinguished mark and two block totals distinguish it from all terms used for $Y_j(c)$, which require the larger total below $0.426$.
Together with Lemma~\ref{lem:before_strip} this proves distribution.
Boundedness and support follow from retention.

For order on three-prime lists, a new positive correction raises the old value from $-2$ to zero since neither $L_j$ nor $U_j$ applies and $I^+_{i,j}=0$ for $j\ge2413$.
If this list was already retained at an earlier index $l\ge1706$, then $z<\alpha_l$, since a high singleton stays high.
When $l\le2412$ we have $v>\alpha_l-s_l$ and $x<b_l$ by substitution.
At $l\le1822$ the value is zero by Lemma~\ref{lem:seven_values}, and for $l\ge1823$ the old value is zero whenever $A_l^*(x,v)=1$.
Otherwise $l\ge2413$ and $x<\xi_l^*$, $z<2\beta_l$.
If $v>x+s_l$ the triple is in $\mathcal M_l$.
If $v<x+s_l$, then $v>\alpha_l-2s_l$ since $\alpha_l<0.458$.
Also $\alpha_l<x+z/2$ and
\[
 \frac32 x+\frac54 z<\frac56+\frac x4<0.8996375,
\]
where the first inequality follows from $x+z<2/3$ and the second from $x<0.2407$.
Thus $x>\alpha_l-\beta_l$ and the triple belongs to $L_l$.
This proves the order on these lists.

On longer lists $M_j^-$ is nondecreasing by persistence of the witness and of the additional alternatives.
On a previously retained list a new choice in $Y_j^{\rm m}$ has $l=j-1$.
If $Z$ splits, the same marks give a new choice in $M_j^-$, since no earlier witness has $A_l^*=0$ for these totals.
Otherwise the complementary singleton is a center and the new record gives a decrease of two in the old test by the center argument of Lemma~\ref{lem:three_order}.
These assignments are injective, and the distinct record terms above ensure that no decrease was used twice.
On newly retained lists each choice cancels a separate subtraction outside $\mathcal T_j$, so the ordinary sign argument in Lemmas~\ref{lem:poly}, \ref{lem:three_order} and~\ref{lem:end_signed} still applies.
This proves the remaining assertions.
\end{proof}

\begin{lemma}\label{lem:middle_price}
The mass of $\check f^{\rm m}_{i,j}$ is independent of $i$ and at least $\widehat\rho_j+\epsilon_j^{\rm m}$ with the rational values constructed below.
The minimum of $\epsilon_j^{\rm m}$ is $-0.007576719675$ and its sum through $4071$ is $2.847701966837$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:mass_law} on the finitely many polyhedral regions.
We need only consider $j\ge2413$.
Take $\epsilon_j^{\rm m}:=0$ at earlier indices.
For $2M_j^+$ integrate $2/(xvz)$ on $\mathcal M_j$ in $x,z$ by the lower centroid rule, obtaining $G_j^{\rm m}$.
For this and the following two gains start with the unit square and use the fan from the lexicographically first vertex of each resulting polygon, ignoring sets of zero area.
For $A_j^*=0$ take separately $x>b_j$ and $b'_j<x<b_j$, $v<\alpha_j-s_j$.

For $Y_j^{\rm m}$ compute the new contribution at index $i=l+1$ for each $2413\le i\le j$.
Use $\mathcal M_i$ with $A_l^*=1$ and $z<2(\alpha_l-x)$.
Split the range of $v$ at $\alpha_l-s_l,\alpha_i-s_i$, taking respectively the open intervals
\[
 (b'_i,b'_l),\qquad (b'_i,b_l),\qquad (b_i,b_l)
\]
for $x$, in place of both indicator conditions.
Also split at $2x=\alpha_l$.
Write
\[
 H:=\alpha_l-x-v/2,\qquad D:=\min(x,\alpha_l-x)-z/2.
\]
Take $v/2<e<\alpha_l-x$ and $d:=v-e$, noting that $H>0$ by $v<0.36$, $x<0.2407$ and $\alpha_l>0.426$.
These marks give a retained list with the singleton $z$ at $l$.
They also give retained lists with two positions of sum $z$ whose larger length lies in $(z/2,z/2+D)$.
Indeed each such length exceeds $s_l$, and all pairs are low by the comparisons in Lemma~\ref{lem:middle_block}.
Both kinds of lists persist at $j$.
Each counted assignment uses one ordering inside each pair and the sum constraints have unit absolute Jacobian.
For the two contributions to the mass of $2Y_j^{\rm m}$ use the respective lower integrands
\[
 \frac{8H}{xv^2z},\qquad
 \frac{32HD}{xv^2z^2}
\]
in $x,z$ since the product of a pair of sum $u$ is at most $u^2/4$.
On each triangle integrate the numerator exactly and evaluate the reciprocal monomial at the centroid weighted by that numerator.
This gives a lower bound by convexity and Jensen's inequality.
Equivalently for a product of powers of the three barycentric coordinates with exponents $i_1,i_2,i_3$ the mean is
$2\prod_h i_h!/(2+\sum_h i_h)!$.
Let $B_i^{\rm m}$ be the sum of these two lower integrals.

For the cost of $2M_j^-$ put $J:=10\lceil j/10\rceil$ up to $4060$, and $J:=j$ thereafter.
Every choice persists at $J$ by Lemma~\ref{lem:middle_block}, using the same count on all retained lists even beyond the available indices for $c$.
The count is independent of $c$.
Use the cells of Lemma~\ref{lem:poly} with all singletons low at $J$, for $4\le n\le11$.
Indeed there are at most three positions in $V$ and at most seven in $Z$ since $z<4/9$ and $s_J>0.0598$.
For each singleton of length $x$ and disjoint set $V$ of size two or three with a nonempty complement $Z$ to the marks, require the marked set minimal high.
Write $d$ for the smallest length of $V$ and put
\[
 T_x:=0.299279+\frac{32}{87}(1.5-2\cdot0.299279-0.000010-2x),\qquad
 T_z:=(1.799275-z)/3 .
\]
Apply in order the first three cuts in Definition~\ref{def:middle_block}, then for $T=T_x,T_z,\alpha_J$ in this order impose
\[
 x+v-d<T,\qquad 2x+z<2T,\qquad 1.799275<3T+2x .
\]
For a witness $l$ we have $\alpha_l<\min(T_x,T_z)$ by solving $x<\xi_l^*$ and $z<2\beta_l$, and $\alpha_l\le\alpha_J$.
The comparisons follow respectively from minimality, $v>x+s_l$ and $x>\beta_l$.
When $Z$ is a singleton take only the parts $T_x<\alpha_J$ and $\alpha_J<T_x$, $T_z<\alpha_J$, by the two remaining alternatives for $M_J^-$.
Sum twice the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections over the resulting cells to obtain $C_J^{\rm m}$.
Thus with $[y]_{12}:=10^{-12}\lfloor10^{12}y\rfloor$ we may use
\[
 \epsilon_j^{\rm m}:=[G_j^{\rm m}]_{12}+\sum_{i=2413}^j[B_i^{\rm m}]_{12}+[-C_J^{\rm m}]_{12}.
\]
Here the polygon integrals are zero at the additional indices since $\mathcal M_i$ is empty there.
This proves the bound by Lemma~\ref{lem:before_strip}.
Integer division gives the stated minimum and sum.
\end{proof}

\begin{definition}\label{def:switched}
At $j\ge2601$ modify $\check f^{\rm m}_{i,j}$ as follows.
In each of $D_j^*,D_j^{\rm w},D_j^{(2)},D_j^{(3)}$ keep only the choices with $z<0.414$, with $z$ as in the respective definition.
Subtract $2D_j^{\rm v}$, where this new count is zero off the retained lists.
On retained lists mark a position of length $x$ and a separate pair of lengths $q<r$.
Put $v:=q+r$, $z:=1-x-v$ and require $z>0.414$.
Count the choice once if for some $1706\le l<j$ we have
\[
 (x,v,z)\in U_l,\qquad q>s_l,\qquad x+r<\alpha_l
\]
and if $x\ge\xi_j^*$ or $\alpha_j\ge F(x,v)$.
Denote the resulting test by $\check f^{\rm v}_{i,j}$, using the unchanged test elsewhere.
\end{definition}

\begin{lemma}\label{lem:switched}
The conclusions of Lemma~\ref{lem:middle_block} hold for $\check f^{\rm v}_{i,j}$.
\end{lemma}
\begin{proof}
The new restrictions on existing counts involve only the marks and the total.
In $D_j^{\rm v}$ set aside $q<v/2<(1-0.207-0.414)/2<\beta_j$.
The remaining marks have low sum $x+r<\alpha_l\le\alpha_j$ and the complement is nonempty.
The one rough factor argument of Lemmas~\ref{lem:later} and~\ref{lem:end_signed} therefore proves distribution.
Boundedness and the support assertion follow as before.

At $2600$ none of the four old counts has a choice with $z>0.414$.
Indeed $2\beta_{2600}>0.426$ excludes the last two.
In $D^*$ we would have $\alpha_l>x+r>\beta_l+0.207$, impossible since $\alpha_{2600}=0.4425234$ and $\beta_{2600}=0.2358524$.
In $D^{\rm w}$ the inequalities on $x+d_1+s_l$ and $x+d_2$ give $x<4\alpha_l-2+z<0.207$.

On a previously retained list apply the ordering argument of Lemmas~\ref{lem:three_order} and~\ref{lem:end_signed}.
For $z<0.414$ all the assignments of losses from $D^-$ and $D^*$ use this same $z$, including both possible distinguished positions for a new pair.
For $z>0.414$ a lost partition from $D^-$ has a split block $V$ of exactly two positions $q<r$ by Lemma~\ref{lem:three_partitions}.
The preceding index supplies the witness for $D_j^{\rm v}$ by minimality of the singleton with $V$.
The choice was absent before the loss since both exit inequalities failed, and its three marks determine the lost partition.
Each such choice persists thereafter.
This leaves new partitions in $D^-$ and all record subtractions available for the original assignments to $Y_j(c)$ and $Y_j^{\rm m}$.

On newly retained lists the sign argument uses only the nonpositivity of the four changed contributions.
The new subtraction is also nonpositive.
On three low singletons all these terms vanish since each pair is high and the three marks in each witness count leave positive complementary length.
Thus the sign and order arguments of Lemma~\ref{lem:middle_block} still apply.
\end{proof}

\subsection{A further correction with two positions in the first block}

\begin{definition}\label{def:first_split}
Write $z:=1-x-v$ and $u(t):=0.500096+(t-0.299279)/4$.
For the three affine functions $w_i$ in the minimum defining $w_*$ in Lemma~\ref{lem:three}, in the order there, let $T_i$ be the inverse of
\[
 t\mapsto 1-2t+0.0003815+w_i(u(t)).
\]
Use the ordered list of five affine forms
\[
 \mathcal A(x,v):=(1-2x,T_1(x),T_2(x),T_3(x),(v+2-2x)/4),
 \qquad T:=\min(\alpha_{2412},\min\mathcal A(x,v)).
\]
For $1823\le j\le2412$ put $a:=\alpha_j$, $s:=s_j$ and let $\mathcal X_j$ be the polygon given by
\[
\begin{aligned}
 &\xi_j^*<x<B_j^*,\qquad x<v<z<a,\qquad 2x-2s<v<a-x/2,\\
 &4\max(z,\tau(x))<3T+v+x/2 ,
\end{aligned}
\]
where $\tau$ is from Definition~\ref{def:three_mass}.
Take $\mathcal X_j:=\varnothing$ at all other indices.

For $m\in I_{a_i}^*$ on a retained list let $X_j^+$ count a three-prime list once if its first two lengths in increasing order lie in $\mathcal X_j$.
For $X_j^-$ mark a position of length $v$ and two other positions of lengths $q<r$.
Put $x:=q+r$ and require for some $1823\le l\le j$ that
\[
 (x,v)\in\mathcal X_l,\qquad q>s_l,\qquad r+v<\alpha_l .
\]
Require also that the complement has at least two positions or that $(x,v)\notin\mathcal X_j$.
Count each choice once regardless of the number of witnesses.
Set both counts to zero in all other cases and put $\check f^{\rm x}_{i,j}:=\check f^{\rm v}_{i,j}+2(X_j^+-X_j^-)$.
\end{definition}

\begin{lemma}\label{lem:first_split}
The conclusions of Lemma~\ref{lem:switched} hold for $\check f^{\rm x}_{i,j}$.
The mass of the added term is at least $\epsilon_j^{\rm x}$ as constructed below.
The minimum and sum of $\epsilon_j^{\rm x}$ through $4071$ are $-0.000342246692$ and $-0.017909888474$, respectively.
\end{lemma}
\begin{proof}
On $\mathcal X_j$ the bounds in Lemma~\ref{lem:further_three} give $0.260<x<0.286$, $x<3s$, $z>2(a-x)$ and $z>a-s$.
Also $x+v>1-a$ and $v<a-x/2$ give $x>2s$ and $v<a-s$.
In particular $A_j^*(x,v)=0$.
We have $2v>3a-1+x$ by doubling $v>1-a-x$ when $x\le1-5a/3$, and by doubling $v>2x-2s$ otherwise.

On retained lists count partitions into three blocks of lengths $x,v,z$ in this polygon.
The first two blocks form a minimal high set as in Lemma~\ref{lem:further_three}.
When the third block splits, some position $p$ there has $v+p<a$, since otherwise two positions would each exceed $x+z-a$ by complementation, contrary to $z>2(a-x)$.
Three positions in this block are impossible.
Indeed $4s>a$, and with three positions each length $d$ gives $v+d<2a-3s<1-a$, hence $v+d<a$.
Summing would give $2v<3a-1+x$.
With two positions at most one contributes since $2v+z>1$.
In this case the second block is a singleton.
Otherwise $v<a-s<3s$ gives two positions $d_1,d_2$.
Then $x+p+d_i>x+2s>a$ is high for each $i$.
Adding gives $2x+2p+v>2-2a$, contradicting $p<a-v$ and $v>2x-2s$.

From the full count subtract partitions with the first block split and those with the first a singleton and the second split.
Subtract also partitions with a position $p$ of the third block distinguished by $v+p<a$.
The four counts belong to $\mathcal E_{i,0}^*(d_j^+)$ by the argument of Lemma~\ref{lem:further_three}, since the new cuts involve only block totals, $x<B_j^*$ and $x+p<v+p<a$.
For the last term the three rough factors are the first two blocks and the remainder of the third block after deleting $p$.
The resulting signed count is $X_j^+$ minus the partitions with both first and third blocks split.
The latter are precisely the choices in $X_j^-$ with $(x,v)\in\mathcal X_j$.
Indeed the first block then has exactly two positions by $x<3s$, and minimality gives $r+v<a$.
Conversely the three marks fix the partition.
For the remaining choices in $X_j^-$ all comparisons other than retention involve only the marks and the total.
Set aside $q<x/2<0.143<\beta_j$, leaving a low sum $r+v<\alpha_l\le\alpha_j$.
Lemmas~\ref{lem:later} and~\ref{lem:end_signed} apply since the complement has positive length.

After a witness $l$ the only possible exits from $\mathcal X_j$ are the end of the index range or failure of $x<B_j^*$ or $v>2x-2s_j$.
Each exit is permanent.
Thus $X_j^-$ is nondecreasing and acts only on lists of at least four positions.
On three low singletons the new polygon is disjoint from the old gains since $x>\xi_j^*$, $v<a-x/2$ and $\mathcal M_j$ is empty here.
It raises the value from $-2$ to zero.
At any earlier index $l\ge1823$ retaining this list we have $z<\alpha_l$, $x<B_l^*$ and $v>2x-2s_l$.
When $x<\xi_l^*$ the ordinary indicator or $L_l$ already gives zero.
Indeed $v<(1-x)/2<x+s_l$ by $x>(4\alpha_l-1)/3$, and $x>\max(\alpha_l-2s_l,\alpha_l-\beta_l)$.
Otherwise $v<\alpha_l-x/2$ gives membership in $\mathcal X_l$.
For $v>\alpha_l-x/2$ the same lemma gives zero by the ordinary indicator or one of its two polygons.
The tests through $1822$ are zero on such triples by Lemmas~\ref{lem:early} and~\ref{lem:seven_values}.
This proves sign and order, with the same bounds and support as before.

For the mass put $G_j^{\rm x}$ equal to the centroid bound in Definition~\ref{def:three_mass} on $\mathcal X_j$, zero on an empty polygon.
Starting at $1823$, take consecutive groups ending at
\[
 1832,1842,\ldots,2412,\qquad
 2462,2512,\ldots,4012,\qquad4060,\quad4071 .
\]
Use the same counts on retained lists through the last index $J$ of a group even if the available range for $c$ ends earlier.
Every choice in $X_j^-$ persists to $J$.
For the witness $l$ we have $\alpha_l\le T$, since the first four entries of $\mathcal A$ exceed $\alpha_l$ by $x<B_l^*$ and the fifth by $v>2x-2s_l$.
Also $\tau(x)<\alpha_l$ since $x>\xi_l^*$.

Use the cells of Lemma~\ref{lem:poly} at $J$ with all singletons low before the additional cuts.
Every relevant list has low singletons since $v<z<\alpha_l$, and has size $4\le n\le10$ since $8s_J>0.44$.
For each choice $q<r<v$ with $x:=q+r$ put $a:=\alpha_J$.
Impose in order
\[
 x>0.260,\quad v>x,\quad z>v,\quad z>0.4,\quad
 r+v<a,\quad z<a,\quad \tau(x)<a .
\]
Here $z>0.4$ since $x+v<\alpha_l+x/2<0.44+0.143$.
For each $t$ in $\mathcal A$ in order and then $t:=\alpha_{2412}$ impose
\[
 r+v<t,\qquad 4\tau(x)<3t+v+x/2,\qquad 4z<3t+v+x/2.
\]
For $n=4$ and $J\le2412$ keep only the parts with an entry of $\mathcal A$ below $a$, cutting at the first such entry in order.
Indeed the complement is a singleton, so an exit must already have occurred.
The omitted equalities have zero measure.
Sum twice the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections to obtain $C_J^{\rm x}$.
Thus Lemma~\ref{lem:mass_law} gives the bound with
\[
 \epsilon_j^{\rm x}:=[G_j^{\rm x}]_{12}+[-C_J^{\rm x}]_{12}
\]
and with zero before $1823$.
Integer division gives the stated values.
\end{proof}

\subsection{Removal of composites with a balanced product}

\begin{definition}\label{def:strip_family}
For $j\le1705$ put $\widehat f_{i,j}:=\check f^{\rm x}_{i,j}$ and $\Pi_j:=0$.
Otherwise put
\[
 \delta_{\rm s}:=0.0001917,\qquad
 \tau_j:=\max(A_{1705},\alpha_j-\delta_{\rm s}).
\]
Set $\widehat f_{i,j}:=0$ on retained composites for which a low subset has length above $\tau_j$.
Keep $\widehat f_{i,j}:=\check f^{\rm x}_{i,j}$ elsewhere.
Write $\widehat\nu_j$ for its mass, suppressing $c$.
For these indices define $\Pi_j$ by the rational calculation below, using the same value for all available $c$.
\end{definition}

\begin{lemma}\label{lem:seven}
For the family of Definition~\ref{def:strip_family} at every available index,
\[
 \widehat f_{i,j}\in\mathcal E_{i,0}^*(d_j^+),\qquad
 \widehat\nu_j\ge\widehat\rho_j+\Pi_j>-0.185 .
\]
The functions are bounded, are at most $\pi_{a_i}$ and are nonincreasing in $j$.
All prime factors on their support exceed $X^{0.0598}$ for large $X$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:first_split}. We need only consider $j\ge1706$.
At $1705$ every composite of negative value has all pairs low at $A_{1705}$, so every proper subset has length below $A_{1705}$ or above $1-A_{1705}$.
For $j\ge1706$ a negative value of the modified test requires every subset length to be below $\tau_j$ or above $1-\tau_j$, by complementation.
The thresholds $\tau_j$ are nondecreasing, including at the changes of formula for the tests.
An earlier negative value therefore forces all subsequent values to agree with those of the unmodified tests.
This proves the order since the tests are nonpositive on composites and unchanged on primes.

For the difference of the tests, separate all prime factors on each possible list.
There are at most sixteen positions, and the support and the values are determined by finitely many rational linear comparisons in their lengths.
For this assertion eliminate the auxiliary variable of Definition~\ref{def:cuts} as there.
Use prime intervals of ratio $1+(\log X)^{-L}$.
The discarded boundary boxes contribute arbitrary logarithmic saving by Lemma~\ref{lem:exceptional} and the boundary count in Lemma~\ref{lem:later} with $0.0598$ in place of $0.066$.
On each remaining box choose one subset witnessing the removal and group it against its complement.
Its product has exponent between $\tau_j-o(1)$ and $\alpha_j+o(1)$, where
\[
 \tau_j\ge\alpha'_j-0.0000009,\qquad \alpha_j<0.4701 .
\]
Both groups have divisor-bounded coefficients.
For the smaller group fix all but one prime and use Lemma~\ref{lem:prime_interval} on that prime.
For a unit class only fixed factors coprime to the modulus contribute on either side of the discrepancy.
Summing over fixed factors costs at most a fixed power of $\log X$ in the relative error by the harmonic sum.
Thus Lemma~\ref{lem:gain} at $\theta'_j$ applies with $C=k$, and we can choose the logarithmic saving after fixing $L$.
This proves the distribution assertion, and Lemma~\ref{lem:mass_law} gives existence of the masses.

We give the calculation of the additional lower bound for the mass.
It suffices to integrate any nonnegative lower bound for $-\check f^{\rm x}_{i,j}$ on the removed lists, with density $1/\prod_i u_i$ on the ordered simplex.
For $1706\le j\le1822$ use
\[
 R_j:=\frac{3125}{720}((5\alpha_j-2)^4-(5\tau_j-2)^4).
\]
Indeed the five-prime lists with largest pair length between the two cutoffs have value $-24$ by Lemma~\ref{lem:seven_values}.
Use the volume in Lemma~\ref{lem:early} and the density lower bound $5^5$ from the arithmetic-geometric mean inequality.

For $j\ge1823$ write $a:=\alpha_j$, $s:=s_j$, $\beta:=\beta_j$, $\tau:=\tau_j=a-\delta_{\rm s}$ and $\xi:=\xi_j^*$.
For the three-prime contribution put $H:=B_j^*$ if $j\le2412$ and $H:=\xi$ otherwise.
Write $y_+:=\max(y,0)$ and use
\[
\begin{aligned}
 x_0&:=\max(b'_j,\min(b_j,2s+\delta_{\rm s})),\\
 x_1&:=\max(a/2,\min(5a-2-\delta_{\rm s},a-\beta)),\\
 x_2&:=\min(\xi,3s+\delta_{\rm s}),\\
 B&:=(1-a)/2-x_0-(x_2-\max(x_0,x_1))_+-(H-\max(x_0,\xi))_+,\\
 R_{j,3}&:=\frac{8\delta_{\rm s} B_+}{\tau(1-\tau)^2} .
\end{aligned}
\]
Take $\tau<z<a$ and $x_0<x<(1-a)/2$, setting $v:=1-x-z$.
These are retained lengths $x<v<z$ since $s<b'_j$ and $1-b'_j<2\tau$ by substitution.
Since $x>x_0$, we have $x>b'_j$ and either $x\ge b_j$ or $x\ge2s+\delta_{\rm s}$.
In the latter case $v=1-x-z<1-2s-a=a-s$.
Thus $A_j^*(x,v)=0$ in both cases.
Membership in $U_j$ is impossible since $\tau>0.426$.
Membership in $\mathcal M_j$ is impossible since $z>a-\delta_{\rm s}$ here and $z<a-0.006$ in that region by Lemma~\ref{lem:middle_block}.
Membership in $L_j$ requires $x_1<x<x_2$.
Indeed $v<x+s$ implies $x>a/2$, while $v>a-2s$ implies $x<3s+\delta_{\rm s}$, and $v>2a-2x-s$ implies $x>5a-2-\delta_{\rm s}$.
The gains of Definitions~\ref{def:further_three} and~\ref{def:first_split} require $\xi<x<H$.
After removing these two intervals the test is at most $-2$ by Lemmas~\ref{lem:short_loss} and~\ref{lem:end_signed}.
Now $xv\le(1-z)^2/4$ and $z(1-z)^2$ decreases for $z>1/3$.
This proves the bound $R_{j,3}$ using $x,z$ as coordinates.

For $n=5,6$ and $0<d\le\delta_{\rm s}$ define $R_{j,n}(d)$ as follows.
Use the cells of Lemma~\ref{lem:poly} with all singletons low and without a center.
For $n=5$ impose $u_1<\beta$.
In each cell process the inclusion-maximal low sets in increasing subset index.
For each set $S$ take the part of the remaining cell with $u(S)>a-d$ and remove it before proceeding.
Thus all parts are disjoint and lie in the removed region.
Take on each part the weight $W:=-\Omega^0_{a_i,j}$.
For $n=5$ and $j\ge2413$ take separately the weight $W:=2D_j^-$.
Both are nonnegative and their sum is at most $-\check f^{\rm x}_{i,j}$.
Indeed the ordinary sign follows from Lemmas~\ref{lem:poly} and~\ref{lem:end_signed}.
Each choice in $Y_j(c)$ cancels a distinct subtraction outside $\mathcal T_j$ by Lemma~\ref{lem:strip_record} and the corresponding argument at the extra indices.
The choices in $Y_j^{\rm m}$ cancel further distinct subtractions outside $\mathcal T_j$ by Lemma~\ref{lem:middle_block}.
All other modifications on these lists are nonpositive.
At the extra indices the ordinary calculation away from centers is unchanged since $C_j(S)=1$ for the minimal high sets of size at least three by the proof of Lemma~\ref{lem:end_signed}.

For each weight on each part compute
\[
 T_i:=\int u_i W(u)\,\d u,\qquad M:=\sum_{i=1}^n T_i .
\]
These integrals use ordinary volume in the first $n-1$ coordinates.
For the first weight integrate the negative of the constant $C_0$ in Lemma~\ref{lem:poly} and add twice each indicator in Definition~\ref{def:correction} for the minimal high sets of size at least three.
There are no pair contributions.
Use the disjoint cases $x<b'_j$ and $b'_j<x<b_j$, $v>a-s$ for $A_j^*$.
For the second weight enumerate a singleton and an ordered pair of disjoint pairs exhausting the five positions, imposing $U_j$ on their totals as in Lemma~\ref{lem:three_partitions}.
Each indicator is integrated by the cuts in its definition and the triangulation of Lemma~\ref{lem:mass_cubature}, multiplying the volume by the coordinate of the centroid.
If $M=0$ use zero. Otherwise add
\[
 \frac{M^{n+1}}{\prod_i T_i}
\]
to $R_{j,n}(d)$.
This bounds the weighted integral with density $1/\prod_i u_i$ from below by Jensen's inequality for the probability measure $W(u)\,\d u/M$.

For $1823\le j\le4060$ put $R_j:=R_{j,3}+R_{j,5}(\delta_{\rm s})$ and at the extra indices add $R_{j,6}(\delta_{\rm s})$ to this expression.
Write $[y]_{12}:=10^{-12}\lfloor10^{12}y\rfloor$.
Start with $\Pi_j:=[R_j]_{12}$.
For $l=3001,3005,\ldots,4057$ put $d:=\delta_{\rm s}+\alpha_l-\alpha_{l+3}>0$ and add $[R_{l,6}(d)]_{12}$ to each of $\Pi_l,\ldots,\Pi_{l+3}$ at the available indices.
Indeed the six-position lists used at $l$ stay retained, and the witnessing subset has length above $\tau_{l+3}$.
Its length is still low at each subsequent index in the group.
The tests before removal are nonincreasing by Lemma~\ref{lem:first_split}, so the same lower bound applies throughout the group.
The groups are disjoint and no other contribution there uses six positions.
Integer division gives $\sum_{j=1706}^{4071}\Pi_j=2.507691343758$ for $c=0$.

For $2601\le j\le4071$ write $W_j$ for the sum of the second and fifth bounds in Definition~\ref{def:three_mass} at $j$.
Let $V_j$ be the third bound with its prescribed subtraction through $4060$, and at the extra indices use the direct upper bound for $2(D_j^{(2)}+D_j^{(3)})$ in Lemma~\ref{lem:end_signed}.
These are the original costs before the changes of Definition~\ref{def:switched}.
Divide $2601,\ldots,4060$ into consecutive groups of ten and take each extra index as a group of one.
In a group with first and last indices $i_0,i_1$ put $a:=\alpha_{i_1}$ and $\beta:=\beta_{i_0}$.

Calculate a common bound $V'$ for the modified pair costs as in Lemma~\ref{lem:end_signed} at $i_1$, with $z<0.414$ in place of $z<0.426$ and omitting the last cut $3z-p>1$ for $i_1\le4060$.
Both counts are nondecreasing on retained lists in the group.
Also $2\beta_{i_1}+11s_{i_1}>1$ and $2\beta_{i_1}+2s_{i_1}>a$ by substitution, so the same list sizes suffice, including the cases with a high singleton.

We give a common upper bound $W'$ for twice the sum of the restricted counts $D_j^*,D_j^{\rm w}$ and the new $D_j^{\rm v}$.
Take three positions of lengths $x,q,r$ with $q<r$.
For the first count put $z:=q+r$, $v:=1-x-z$.
For the second and third counts put $v:=q+r$, $z:=1-x-v$.
For a real $A$ let $\mathcal L_{\rm w}(A)$ be the following ordered list of inequalities,
\[
 x+r<A,\qquad v>x+1-2A,\qquad x>0.8996375-3A/2,
\]
followed for the first and third counts by $q>1-2A$, and for the second by
\[
 x+q<3A-1,\qquad v<3A-1,\qquad
 x>q+1-2A,\qquad r>q+1-2A .
\]
Every choice counted at $j$ satisfies $\mathcal L_{\rm w}(\alpha_l)$ for its witness $l$.
Indeed $x>b'_l\ge\beta_l$ by membership in $U_l$ and the other comparisons are the witness conditions.
For the second count $v<3\alpha_l-1$ and $2x+v<4\alpha_l-1$ give $\max(F_1,F_2)<\alpha_l$, so $(x,v)\in\mathcal W$.
Also $\alpha_l<\min(a,\tau(x),F(x,v))$ with $\tau$ from Definition~\ref{def:three_mass}.
Hence $\mathcal L_{\rm w}$ holds at all three arguments.
The remaining condition $x\ge\xi^*_j$ or $\alpha_j\ge F(x,v)$ gives $\tau(x)<a$ or $F(x,v)<a$ away from the boundaries.

Every such list remains retained at $i_1$.
All singletons are low since $x<0.27$ and $v<z<0.426$.
There are at least four positions and at most ten since $8s_{i_1}>0.426$.
For every size $n$ in this range take all cells with low singletons in Lemma~\ref{lem:poly} at $i_1$ before additional cuts.
Use all choices of the three marked positions, separately for the three counts.
For the first impose $q<\beta$ initially.
Put $Z:=0.414$ for the first two counts and $Z:=0.426$ for the third.
In each case impose in order
\[
 x>0.207,\qquad x<0.27,\qquad z<Z,\qquad v<z,\qquad x>z-0.206,
\]
then $\mathcal L_{\rm w}(\tau(x))$ and $\mathcal L_{\rm w}(a)$.
For the third count now impose $z>0.414$.

On the part $x>0.210$, $v>1/3$ impose $\mathcal L_{\rm w}$ in turn at $F_3,0.4655,(1+z)/3,F_5$.
Keep the part with $\tau(x)<a$.
On $\tau(x)>a$ keep everything if $a>0.4655$.
Otherwise keep the parts where one of $F_3,(1+z)/3,F_5$ is below $a$, separating them at the first such comparison in this order.
For the first and third counts also take the parts $x<0.210$ and $x>0.210$, $v<1/3$.
On each split by which of $F_1,F_2$ is larger, impose $\mathcal L_{\rm w}$ at this larger value $F$ and keep the parts $\tau(x)<a$ and $\tau(x)>a$, $F<a$.
Use the indicated cut order throughout.
The omitted boundaries have zero measure since $x,q,r$ vary in three dimensions and $a\ne0.4655$ by substitution.
Sum twice the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections to obtain $W'$.
Every charged choice is covered and the separate enumeration keeps its multiplicity.

In the proof of Lemma~\ref{lem:middle_price} replace the two costs $W_j,V_j$ by $W',V'$ before rounding down the original $\Delta_j$ or the corresponding signed bound at an extra index.
All other terms in the proof of that mass estimate are unchanged.
Consequently we may add to $\Pi_j$ the quantity
\[
 \epsilon_j^{\rm v}:=[W_j+V_j-W'-V']_{12},
\]
with zero for $j<2601$.
The minimum is $-0.003686498168$. The sum is $3.480603549658$ through index $4071$.
Finally add $\epsilon_j^{\rm m}$ from Lemma~\ref{lem:middle_price} and $\epsilon_j^{\rm x}$ from Lemma~\ref{lem:first_split} to $\Pi_j$.
The sum through $4071$ at $c=0$ is $8.818086971779$.
All terms of $\Pi_j$ other than $\epsilon_j^{\rm v},\epsilon_j^{\rm m},\epsilon_j^{\rm x}$ are nonnegative.
Here $\widehat\rho_j>-0.092$ by Lemma~\ref{lem:before_strip} through $4067$ and by substitution in Definitions~\ref{def:end_signed} and~\ref{def:seven_family} thereafter.
This gives $\widehat\rho_j+\Pi_j>-0.185$.
\end{proof}

\subsection{A finer subtraction on two primes}

\begin{definition}\label{def:finer_upper}
Use $d\in\mathcal D\cup\mathcal J$.
Put $a:=\alpha_d$, $\beta:=\beta_d$, $z_{d,d+1}:=a$ and $z_{d,1705}:=A_{1705}$.
For $1706\le j\le d$ put $z_{d,j}:=\tau_j$.
For $1705\le j\le d$ let $G^\circ_{h,d,j}$ be the function in Definition~\ref{def:two_prime} on the interval $[z_{d,j},z_{d,j+1})$ in place of $[\zeta_j,\zeta_{j+1})$, with the same formula at $j=d$.
Write $\mu^\circ_{d,j}$ for its mass.
Put
\[
 P_d(x):=4(x-\beta)^2+8(x-1/2)^4+\frac{32}3(1/2-\beta)(x-1/2)^3.
\]
\end{definition}

\begin{lemma}\label{lem:finer_upper}
For every index of Definition~\ref{def:finer_upper},
\[
 \pi_{a_i}+\sum_{j=1705}^{d}G^\circ_{a_i,d,j}\le g_{a_i,d},\qquad
 G^\circ_{a_i,d,j}\in\mathcal E_{i,0}^*(d_j^+),\qquad
 \mu^\circ_{d,j}\ge\frac{P_d(z_{d,j+1})-P_d(z_{d,j})}{1-3\beta}.
\]
\end{lemma}
\begin{proof}
The cuts are nondecreasing and the total function is unchanged by repartitioning the same interval.
The proofs of Lemmas~\ref{lem:two_prime} and~\ref{lem:end_signed} apply since $z_{d,j}\ge\alpha'_j-0.0000009$ and the upper endpoint is at most $a$.
All $x$ in the intervals exceed $\beta$.
Thus in the mass integral of Lemma~\ref{lem:two_prime} the integrand is at least $P'_d(x)/(1-3\beta)$ by $1/(x(1-x))\ge4+16(x-1/2)^2$.
\end{proof}

\subsection{Removing further composite contributions}

\begin{definition}\label{def:upper_chain}
For $d\in\mathcal D'\cup\mathcal J$ put
\[
\begin{aligned}
 \mathcal L_0&:=\{1850,1960,2080,2280,2560,2880,3240,3500,3680,3800,3880,\\
 &3940,3980,4010,4030,4045,4060,4063,4065,4067,4069,4070\},\\
 \mathcal L_d&:=\{r\in\mathcal L_0:r<d\}\cup\{d\}.
\end{aligned}
\]
For the other $d\in\mathcal D$ take $\mathcal L_d:=\emptyset$.
Write $r^+$ for the successor of $r\in\mathcal L_d$ in $\mathcal L_d\cup\{\infty\}$.
Put $a_r':=\alpha'_r$ and $a_\infty':=\alpha_d$ for fixed $d$.
Set $H_{h,d,\infty}:=g_{h,d}$.

For $r\in\mathcal L_d$ use $g_{h,d}$ restricted to lists retained at cutoffs $\alpha'_r,s'_r$.
On those lists make just one further change.
In the test $C_d(S)$ for triples use $\alpha'_r,s'_r$ in place of $\alpha_d,s_d$.
Denote the resulting function by $H^0_{h,d,r}$.
In particular the weights of Definition~\ref{def:affine_upper}, $\beta_d$ and the adjustment at $d\in\mathcal J$ stay fixed.

For $r\in\mathcal L_d$ with $r\le2280$ put
\[
\begin{aligned}
 t&:=\theta'_r,\qquad
 c_r:=\min(2s'_r,(s'_r+2-3t+(2t-1)/16-0.000010)/2),\\
 l_{d,r}&:=a'_r-\beta_d,\qquad
 J_{d,r}:=(l_{d,r},c_r),\qquad f_{d,r}(x):=r_d(x)\ind_{J_{d,r}}(x).
\end{aligned}
\]
Here $r_d$ denotes $r$ in Definition~\ref{def:upper_test}.
Write
\[
\begin{aligned}
 p_{d,r}&:=(c_r-\beta_d)^2-(l_{d,r}-\beta_d)^2,\\
 y_{d,r}&:=\beta_d+\frac{2((c_r-\beta_d)^3-(l_{d,r}-\beta_d)^3)}{3p_{d,r}},\qquad
 e_{d,r}:=\frac{p_{d,r}}{(1-3\beta_d)y_{d,r}(1-y_{d,r})}.
\end{aligned}
\]
On the lists retained at $\alpha'_r,s'_r$ put $F_{h,d,r}:=f_{d,r}(x)$ on two positions with smaller length $x$.
On retained lists of five positions with all pairs low put $F_{h,d,r}:=6\sum_i f_{d,r}(u_i)$.
Set $F_{h,d,r}:=0$ elsewhere.
Use $F_{h,d,r}:=e_{d,r}:=0$ for $r>2280$.
Take $H_{h,d,r}:=H^0_{h,d,r}-F_{h,d,r}$ for finite $r$ and $H^0_{h,d,\infty}:=H_{h,d,\infty}$.

For each $r\in\mathcal L_d$ add to $G^\circ_{h,d,r}$ the function
\[
 H_{h,d,r^+}-H_{h,d,r}-G_{h,d}[a_r',a_{r^+}'),
\]
where $G_{h,d}[x,y)$ denotes the function of Definition~\ref{def:two_prime} with interval $[x,y)$.
Write $G^\dagger_{h,d,j}$ for the resulting functions for $1705\le j\le d$, with no change at $j\notin\mathcal L_d$.
Denote their masses by $\mu^\dagger_{d,j}$.

For $d\in\mathcal D'\cup\mathcal J$ and $n=4,5,6$ let $B_{d,\infty,n}$ denote the unrounded bound on the integral for $n$ low singletons in the calculation of $C_d$ in Lemmas~\ref{lem:affine_upper} and~\ref{lem:end_signed}, excluding the separate bounds for the omitted pair terms and the additions at low singletons or low pairs.
For $r\in\mathcal L_d$ perform the same calculation with $\alpha'_r,s'_r$ for retention, the cuts at $w(S)=\alpha'_r-s'_r$ and the cuts for $C_d(S)$, keeping the coefficients at $d$.
Keep the same bisections, but on each final simplex of volume $V$ use
\[
 \frac{V}{n}(\prod_i b_i)\sum_i b_i g_i,\qquad
 b_i:=2^{-25}(1+\lfloor2^{25} f_i^{1/(n+1)}\rfloor),
\]
where $f_i,g_i$ are the vertex values of the reciprocal product and of the upper bound on the weight, as in Lemma~\ref{lem:majorant}.
Call the resulting integral bound $B_{d,r,n}$.
For $r\in\mathcal L_d$ and $1705\le p\le d$ put
\[
\begin{aligned}
 b_{d,r}&:=\sum_{n=4}^6
 (\lceil10^9 B_{d,\infty,n}\rceil-1-\lceil10^9 B_{d,r,n}\rceil),\\
 \delta_{d,p}^+&:=\max(\{0\}\cup\{10^{-5}\lfloor b_{d,r}/10^4\rfloor+e_{d,r}:r\in\mathcal L_d,\ r\ge p\}).
\end{aligned}
\]
Use $\delta_{d,p}^+:=0$ when $\mathcal L_d$ is empty.
\end{definition}

\begin{lemma}\label{lem:upper_chain}
For $1705\le j\le d$ the functions $G^\dagger_{a_i,d,j}$ are nonnegative, uniformly bounded and belong to $\mathcal E_{i,0}^*(d_j^+)$.
Every prime factor on their support exceeds $X^{0.0598}$ for large $X$.
For $1705\le p\le d$ we have
\[
 \pi_{a_i}+\sum_{j=1705}^{d}G^\dagger_{a_i,d,j}\le g_{a_i,d},\qquad
 \nu_d^+-\sum_{j=p}^d\mu^\dagger_{d,j}
 \le C_d-\frac{P_d(\alpha_d)-P_d(z_{d,p})}{1-3\beta_d}-\delta_{d,p}^+ .
\]
\end{lemma}
\begin{proof}
If $\mathcal L_d$ is empty, apply Lemma~\ref{lem:finer_upper}.
Otherwise fix $h:=a_i$ and suppress $h,d$ in $H$.
Lists retained at cutoffs $\alpha'_r,s'_r$ are retained at every later cutoff, including $\alpha_d,s_d$, with all low and high statuses unchanged.
The triple test increases with these cutoffs by Definition~\ref{def:cuts}.

Consider a minimal high triple with at least one length below $\beta_d$.
If its complement has at least two positions, split the complement into two nonempty parts.
The shorter part has length strictly less than half the complementary length by unique factorization, and strictly above $s'_r$ on a list retained at $r$.
Equality with this rational cutoff is excluded by unique factorization.
It passes every comparison in the modified triple test by retention.
Otherwise the complement is a singleton, which forms a high pair with each member of the triple by minimality.
Thus only a four-position center can be affected by the change in the test.
Here $q(S)=0$, and at test value zero the coefficient is $\xi(S)$.
This gives value zero for $U_{h,d}$ before the pair omission by the center calculation of Lemma~\ref{lem:majorant}.
The omission and the additional terms at low singletons or low pairs can only increase this value.
At test value one the coefficient is at least $\xi(S)$.
All other terms are unchanged on previously retained lists.
Consequently $0\le H_r^0\le H_{r^+}^0$, including the newly retained lists by Lemmas~\ref{lem:affine_upper} and~\ref{lem:end_signed} and the same center calculation.

We give a representation of $F_r$ by marked terms.
For $r\in\mathcal L_d$ with $r\le2280$ abbreviate $A:=a'_r$, $s:=s'_r$, $b:=\beta_d$ and $f:=f_{d,r}$.
By substitution,
\[
 0.4299<A<0.4371,\quad 0.1945<b<0.214,\quad
 0.251<c_r<0.273,\quad b<A/2<A-b<c_r.
\]
For a set $S$ put $f_S:=\sum_{i\in S}f(u_i)$.
On a retained list take the sum of the following terms.
\begin{itemize}
\item For every low set $S$ take $(-1)^{|S|+1} f_S$.
\item For every minimal high triple $S$ take $2f_S$.
\item For every partition into one distinguished position of length $x$ and two nonempty sets of lengths $v<z<A$ take $-f(x)$.
\end{itemize}
We show that this sum equals $F_r$.
A list with a high singleton gives just the two-position contribution, or zero at all other sizes, by the binomial theorem.
On three low singletons each term at one position cancels with its partition term.

Fix a length $x\in J_{d,r}$ on a longer list of low singletons.
Since $A-2s<x<2s$, it cannot coexist with a low triple.
Indeed it cannot belong to such a triple, and otherwise adjoining it to any pair in the triple produces a sum above $A$ and below $2s+A-s=1-A$, contrary to retention.
Every retained list of at least six positions has a low triple by taking a triple and its complement.

On four low singletons each partition contributing at $x$ has a pair of sum below $A$ among its two other blocks.
The pair forms a minimal high triple with $x$.
Indeed either member has length below $A-s$ and therefore has low sum with $x$ by $x<2s$ and retention.
The triple is high since its complement is a low singleton.
Conversely each minimal high triple containing $x$ gives just this partition by deleting $x$ and using the remaining pair and the complement.
Without a center there is no minimal high triple, and the low sum is $-2f(u)$ for the smallest length $u<(3A-1)/2<A/2$, hence zero, as in Lemma~\ref{lem:majorant}.
At a center the leaves $S$ form the only minimal high triple.
The center has length above $1-3A/2>c_r$, and the low sum is $-f_S$ by the binomial theorem.
This cancels with $2f_S-f_S$ from the triple and partitions.

On five low singletons all pairs must be low since the complement of a high pair would be a low triple.
Every triple is then minimal high.
At $f(x)$ the low sets give coefficient $1-4=-3$, the six triples give $12$ and the partitions give $-3$, once for each partition of the remaining positions into two pairs.
The pair products are distinct by unique factorization.
This proves the representation.

We next verify $F_r\le H_r^0$.
The two-position claim follows from $f\le r_d$ and $x<A$ on the interval in question.
On five positions with all pairs low suppose there is a length $x\in J_{d,r}$.
Each other length is below $A-x<b$, so $x$ is unique and $1-x<4(A-x)$ gives $x<(4A-1)/3<0.255$.
Write $Z:=1-3b$.
The low sum of $H_r^0$ is $6-3r_d(x)$.
There are six triples containing $x$ and four omitting it, with two and three lengths below $b$ respectively.
Their tests $C_d$ with the modified cutoffs all pass by splitting the complement.
Over all triples $S$ we have
\[
 \sum_S ZD(S)=6(4b-1+x),\qquad
 \sum_{S:\,x\notin S} ZD(S)\ge4(4b-1+x),
\]
where $x$ also denotes its position.
Indeed for each small length among the other four positions there are three partitions into two pairs, and the smaller pair in each contributes to $D$ at this length.
In at least two of them the larger pair contains $x$, since the largest of four distinct lengths paired with either of the next two beats the remaining pair.
Applying $k(S)\ge\phi_d(S)$ to the ten triples gives
\[
\begin{aligned}
 10^4 Z(H_r^0-F_r)
 &\ge 60000 Z-180000(x-b)
  +4(-35954-59165b)+6(-22345-12987b)\\
 &\quad+3(80325+32714)(1-x)+6\cdot45504x
  +(6\cdot9602+4\cdot10398)(4b-1+x)\\
 &=22027+82234b-146889x>0 ,
\end{aligned}
\]
where the first step follows by summing the indicated affine lower bounds and using the two estimates on $D$, the second by collecting terms, and the third by $b>0.1945$ and $x<0.255$.
This proves nonnegativity of $H_r$ on newly retained lists.
On previously retained lists $F_r$ cannot increase because the intervals shrink and the pair statuses stay unchanged.
Thus $0\le H_r\le H_{r^+}$ throughout.

On two primes of smaller length $x\ge z_{d,1705}$ the value of $H_r$ is $r_d(x)\ind_{\{x<a'_r\}}$, writing $r_d$ for $r$ in Definition~\ref{def:upper_test}.
Indeed $s'_r<0.15$ at finite $r$, and the extra terms vanish as in Lemmas~\ref{lem:two_prime} and~\ref{lem:end_signed}.
The subtracted slice is precisely the increment on this range.
This gives nonnegativity of the added functions.
They vanish on primes, where $H_r=1$.
On two primes in the stated range Lemma~\ref{lem:finer_upper} still applies, and elsewhere the added differences telescope to at most $g_{h,d}$ on composites.
This proves the pointwise bound.

At finite $r$, $H_r^0$ belongs to $\mathcal E_{i,0}^*(d_r^+)$ by the proof of Lemma~\ref{lem:majorant} with the following checks.
Before removing the exclusion of balanced subsets, express the low and minimal high conditions and the condition counted by $q(S)$ at $\alpha'_r$, which gives identical tests on retained lists.
In each term needing a prime set aside its length is below $\beta_d\le\beta_r$.
The other marks form a low set at $\alpha'_r$, including in the extra terms of Definition~\ref{def:affine_upper}.
The unmarked integer is nonempty since $\alpha'_r+\beta_d<1$.
The roughness satisfies $0.0598<s'_r<0.148$, so the expansion and exceptional set estimates in Lemmas~\ref{lem:later} and~\ref{lem:end_signed} apply.
At a first crossing the exponent is between $\alpha'_r-o(1)$ and $1-\alpha'_r+o(1)$ since $s'_r=1-2\alpha'_r$.
Without a crossing the smooth exponent is at least $1-\alpha'_r-\beta_r-o(1)=2\theta'_r-0.7499992-o(1)$.
Thus Lemmas~\ref{lem:gain} and~\ref{lem:late_smooth} apply.
For $F_r$ the low terms are treated in the same way.
For a contributing minimal high triple mark all three primes.
Besides the length $x$ in $J_{d,r}$ each of the other two lengths is below $a'_r-x<\beta_d$ by minimality.
Set one of them aside, leaving a low marked product.
For a partition term mark just $x$ and use the two rough factors of lengths $v,z$.
Use the proof for $J$ in Lemma~\ref{lem:three_order} at $\theta'_r$ with roughness $s'_r$.
Both $x+v$ and $x+z$ are high since $v,z<a'_r$.
Consequently the same first crossing argument applies with each restored part at most $s'_r+o(1)$ in exponent.
Without a crossing the smooth exponents $n_i$ both lie between $1-a'_r-x-o(1)$ and $a'_r+o(1)$.
The residual exponent satisfies
\[
 1-n_1-n_2\le 2x-s'_r+o(1)
 \le 2-3\theta'_r+(2\theta'_r-1)/16-0.000010+o(1),
\]
where the first step follows by the two lower bounds on the smooth exponents and the second by $x<c_r$.
Thus Lemma~\ref{lem:two} applies.
It follows that $H_r$ has this distribution.
The two-prime slice has the same distribution by the proof of Lemma~\ref{lem:finer_upper} since its interval starts at $\alpha'_r$.
The modulus families are nested, so the distribution holds for the differences as well.
The roughness gives the stated support and a uniform bound on the number of terms.
The masses exist by Lemma~\ref{lem:mass_law} as in Lemma~\ref{lem:majorant}.

For the new simplex rule let $\lambda_i$ denote the barycentric coordinates.
The geometric mean of the $n$ lengths and $1$ is concave and equals the reciprocal product to power $-1/(n+1)$.
Thus the integrand on the simplex is bounded above by
\[
 (\sum_i\lambda_i g_i)(\sum_i\lambda_i/b_i)^{-n-1}.
\]
Here the weight has the same convex upper bound as in Lemma~\ref{lem:affine_upper}.
To integrate, write $x_i=t\lambda_i$ on the positive orthant with $t:=\sum_i x_i$.
For each $j$ we have
\[
 b_j\prod_i b_i
 =\int_{(0,\infty)^n}x_j e^{-\sum_i x_i/b_i}\,\d x
 =n!\int_{\sum_{i<n}\lambda_i<1,\ \lambda_i>0}
 \frac{\lambda_j\,\d\lambda_1\cdots\d\lambda_{n-1}}{(\sum_i\lambda_i/b_i)^{n+1}},
\]
where the first step follows by separate integration and the second by the substitution with Jacobian $t^{n-1}$ followed by integration in $t$.
Multiplication by $(n-1)!V$ for the given simplex and summation with weights $g_j$ give exactly the new rule.

Write $m_r$ for the mass of $H_r$, so $m_\infty=\nu_d^+$.
For finite $r$ use the original bounds for the additional nonnegative terms at low singletons or low pairs and for the omitted pair cost, since the new ranges are subsets of the old ones.
Retain the bounds on at least seven positions, where the change in the triple test has no effect.
For four to six low singletons the preceding calculation applies, since only the retention and triple cuts have changed.
In particular at four-position centers where the new test is zero for a triple with a length below $\beta_d$, the contribution before the pair omission is zero.
The two-prime integral for $H^0_r$ with weight $r_d$ ends at $a'_r$.
For $r\le2280$ the two-prime mass of $F_r$ is at least $e_{d,r}$ by convexity of $1/(x(1-x))$.
Indeed $r_d(x)\,\d x$ on $J_{d,r}$ has total mass $p_{d,r}/(1-3\beta_d)$ and barycenter $y_{d,r}$.
The other contributions of $F_r$ are nonnegative.
As checks, the $384$ integers $\lfloor b_{d,r}/10^4\rfloor$ have minimum $29$, maximum $5626$ and sum $823770$.
For the roots in the simplex rule one may take the integer $(n+1)$-st root of $\lfloor 2^{25(n+1)} f_i\rfloor$ rounded down.
Consequently
\[
 m_r+\int_{a'_r}^{\alpha_d}\frac{r_d(x)}{x(1-x)}\,\d x
 \le C_d-e_{d,r}+\sum_{n=4}^6(B_{d,r,n}-B_{d,\infty,n})
 \le C_d-e_{d,r}-10^{-9}b_{d,r},
\]
where the first step follows by restoring the full two-prime integral in the calculation of $C_d$ and the second by the rounding rule.

If $\delta_{d,p}^+=0$, use Lemma~\ref{lem:finer_upper} and nonnegativity of the additions.
Otherwise choose a maximizing $r\ge p$.
We have
\[
\begin{aligned}
 \nu_d^+-\sum_{j=p}^d\mu^\dagger_{d,j}
 &\le m_r+\int_{a'_r}^{\alpha_d}\frac{r_d(x)}{x(1-x)}\,\d x-\sum_{j=p}^d\mu^\circ_{d,j}\\
 &\le C_d-e_{d,r}-10^{-9}b_{d,r}-\frac{P_d(\alpha_d)-P_d(z_{d,p})}{1-3\beta_d},
\end{aligned}
\]
where the first step follows by keeping the additions starting at $r$ and telescoping, and the second by the preceding mass bound and Lemma~\ref{lem:finer_upper}.
This proves the assertion since $e_{d,r}+10^{-9}b_{d,r}\ge\delta_{d,p}^+$.
\end{proof}

\section{The weighted sieve}\label{sec:trial}
\subsection{Weighted densities}

\begin{definition}\label{def:fourier}
For $\alpha,n,\ell$ in Definition~\ref{def:weighted}, let $d_{\alpha,n}$ be the density of the signed measure $E\mapsto\E_\ell^\circ[\theta Y_\alpha(t)\ind_{S\in E}]$.
Set $\Delta:=\pi/8$, $J:=2048$ and $V_{\alpha,n}(s):=\sum_{|q|\le J}\Phi_{\alpha,n}(iq\Delta)e^{-iq\Delta s}/16$.
\end{definition}

\begin{definition}\label{def:rounding}
Use closed intervals with endpoints rounded outwards to $576$ significant binary digits.
Use $1520$ significant binary digits in the one-coordinate integrals of Lemma~\ref{lem:one_coordinate} and the tail calculation of Lemma~\ref{lem:density}.
Enclose a complex number by intervals for its real and imaginary parts.
For a dyadic rounding with unit $u$, round the lower endpoint down to a multiple of $u$.
\end{definition}

\begin{definition}\label{def:aux_integrals}
For $z=0,8$ or $iq\Delta$ with $1\le q\le200000$, use any type present in Definition~\ref{def:law} and put $a:=c/(bT)$, $v:=zT$ and $d:=\delta_0$.
Define
\[
 K_j(h):=\int_0^1\frac{e^{vx}}{(x+h)^j}\,\d x,\qquad
 R_j:=\int_0^1\frac{e^{vx}}{(x+a)(x+d)^j}\,\d x,\qquad
 U_j:=\int_0^1\frac{e^{vx}}{(x+a)^2(x+d)^j}\,\d x .
\]
\end{definition}

\begin{lemma}\label{lem:one_coordinate}
In Definition~\ref{def:aux_integrals}, for $0\le p\le26$ we have
\[
 \mu_p(z)=\frac{T(1+d)^p}{m_2(bT)^2}\sum_{j=0}^p\binom pj(-d)^j U_j .
\]
\end{lemma}
\begin{proof}
Set $t:=Tx$ in Definition~\ref{def:transforms} and expand $Z_*(t)^p=(1+d)^p(1-d/(x+d))^p$.
For the evaluation use $R_0=K_1(a)$, $U_0=K_2(a)$ and, for $j\ge1$,
\[
\begin{aligned}
 jK_{j+1}(h)&=vK_j(h)+h^{-j}-e^v(1+h)^{-j},\\
 (d-a)R_j&=R_{j-1}-K_j(d),\\
 (d-a)U_j&=U_{j-1}-R_j,
\end{aligned}
\]
where the first identity follows by integrating the derivative of $e^{vx}/(x+h)^j$ and each of the next two follows by writing $d-a=(x+d)-(x+a)$.

For $v=0$ use $K_1(h)=\log(1+1/h)$.
Otherwise put $\omega:=v/|v|$.
Substituting $u:=|v|(x+h)$ gives $K_1(h)=e^{-hv}(K(|v|(1+h))-K(|v|h))$, where $K(x):=\operatorname{Ei}(x)$ for $\omega=1$ and $K(x):=\operatorname{Ci}(x)+i\operatorname{Si}(x)$ for $\omega=i$.
For $x<B$ use Euler's constant plus $\log x+\sum_{l=1}^m(\omega x)^l/(l\cdot l!)$, with $\omega:=v/|v|$.
Take $B:=500$, with $m:=192$ for $x<5$ and $m:=1920$ otherwise.
Integrating the Taylor remainder for $e^{\omega t}$ divided by $t$ gives an error at most $e^{x\Re\omega}x^{m+1}/((m+1)(m+1)!)$.

For $x\ge B$ only $\omega=i$ occurs.
In $K(x)=i\pi/2-\int_x^\infty e^{it}\,\d t/t$, integrate by parts $120$ times.
The remaining integral has modulus at most $120!\int_x^\infty t^{-121}\,\d t=119!/x^{120}$.
Enlarge both components by the corresponding remainder.
Use Definition~\ref{def:rounding} throughout, evaluating sine and cosine at the lower endpoint and enlarging by the input width since both derivatives have modulus at most one.
\end{proof}

\begin{lemma}\label{lem:height_bounds}
Set $h_{-1,v}=h_{4096,v}:=0$ and $L_v:=\max_j|h_{j,v}|$.
For $0\le v<26$ we have
\[
 \max_v L_v<1290,\qquad \sum_v L_v<7680,\qquad
 \sum_v\sum_{j=0}^{4096}|h_{j,v}-h_{j-1,v}|<17100.
\]
On $[0,1]$ we have $|\psi_v|<3$ and $|\psi'_v|<80$.
\end{lemma}
\begin{proof}
For each $0\le j<4096$ put $a:=11j-40950$, $b':=40950-9j$, $u_0:=1$, $u_1:=a$ and $u_{r+1}:=2au_r-(b')^2u_{r-1}$.
By induction $u_r=(b')^r T_r(x_j)$.
For the integer $2^{57}h_{j,v}$ sum $C_{v,r}\lfloor(2^{33}u_r+(b')^r)/(2(b')^r)\rfloor$ over $0\le r\le21$.
Taking the maxima and summing the absolute values of consecutive differences gives the three bounds.

For $A(z)=\sum_l a_lz^l$ equal to $\psi_v$ or its derivative, put
\[
 c_i:=\sum_{0\le l\le i}a_l\binom il/\binom{96}l\quad(0\le i\le96).
\]
By the binomial theorem $A(z)=\sum_i c_i\binom{96}i z^i(1-z)^{96-i}$.
The maxima of $|c_i|$ over $v,i$ are below $2.995$ and $77.322$, respectively, by rational substitution from Definition~\ref{def:integers}.
The weights are nonnegative and sum to one.
\end{proof}

\begin{lemma}\label{lem:fixed_moment}
For every choice in Definition~\ref{def:weights_extra} and every $\alpha\in\mathcal C$, we can enclose $\Phi_{\alpha,n}(iq\Delta)$ with component errors at most $2\cdot2^{-208}$ for $0\le q\le2048$.
\end{lemma}
\begin{proof}
Use integer centers with unit $2^{-520}$ and let $2^e$ be an upper bound in these units on the sum of the absolute errors of the real and imaginary parts.
First round the moments of Lemma~\ref{lem:one_coordinate} down, checking for each component that the upper endpoint is at most two units above the result.
Thus $e=2$ suffices.
In Definition~\ref{def:transforms}, form
\[
 A_j:=\sum_{p=0}^{18} b_{\alpha,p}\mu_{\epsilon_i,p+j}(iq\Delta)\qquad(0\le j\le4).
\]
The integers $2^{52}b_{\alpha,p}$ have modulus below $2^{100}$ by multiplication.
Sum before rounding down.
We may take $e=56$ since $19\cdot2^{100}\cdot4\cdot2^{-52}+2<2^{56}$.
Use $G_{i,0}=A_0$, $G_{i,1}=A_1-A_2$ and $G_{i,2}=A_2-2A_3+A_4$.
The squared modulus of every center for $G_{i,0}$ is at least $1/2$ in the original scale by direct comparison.
In particular the true modulus exceeds $1/2$.
Divide the conjugate of the center by its squared modulus, rounding down.
For the reciprocal we may add four to $e$ since $|1/x-1/y|=|x-y|/|xy|$.

For addition and subtraction increase the larger error exponent by one.
For multiplication by a nonzero integer add the bit length of its absolute value.
For division by a positive integer round down and take $\max(e,1)+1$.
For multiplication of two complex centers let $l_i$ be one plus the larger bit length of the two integer components of the $i$th center.
After rounding down take
\[
 e:=1+\max(1,2+\max(e_1+l_2,e_2+l_1,e_1+e_2)-520).
\]
Indeed the sum of the absolute components is submultiplicative.
The inner maximum accounts for the two terms containing one error and the product of the errors.
The final rounding costs at most two units.

Use Proposition~\ref{prop:moment_transform}, taking powers by repeated squaring.
After each omission form the sums on the remaining graph, splitting the lists of summands into halves recursively.
One can also start with the sums over all positions and subtract the terms meeting the omitted positions, counting their common edge only once.
For $k=1922$ only the two powers with exponents $1921,1922$ occur.
For $k=1932$ there are $3+6\cdot6+15\cdot10=189$ choices of law and monomial.
The preceding rules give $e\le312$ on all $351$ components of each output before multiplication by $2^{-s_v-s_w}$.
This multiplier is at most one.
Rounding each component down in units of $2^{-208}$ gives the bound.
\end{proof}

\begin{lemma}\label{lem:density}
For $\alpha,n$ in Definition~\ref{def:fourier} and $0\le s\le\sigma$ we have $|d_{\alpha,n}(s)-V_{\alpha,n}(s)|<10^{-30}$.
\end{lemma}
\begin{proof}
Put $f:=f^{(0)}$, $c:=c_0$ and $m_2:=m_{2,0}$.
For $\nu=0,8$ put
\[
 A_{v,r}(\nu):=\int_0^T e^{\nu t}\psi_v(Z_*(t))^2f^{(r)}(t)\,\d t.
\]
Expanding $\psi_v^2$ by Definition~\ref{def:integers} and substituting the moments in Lemma~\ref{lem:one_coordinate} gives, for all types present,
\[
 0.998<A_{v,r}(0)<1.005,\qquad
 A_{v,r}(8)>1,\qquad
 2^{-2s_v}\prod_r A_{v,r}(8)^{k_r}<6.4\cdot10^{15}.
\]
Each monomial $\theta$ is bounded in absolute value by $128$, even if all the signs of its coefficients are replaced by plus signs.
Indeed $0\le X_i\le1/4$, the degree of each vertex is at most $21$ and
$154/16+590/4000<10$, where $\sum_i\eta_i=590/1000$ for $k=1932$.
Thus the bounds on the linear forms are $21/4+0.057<6$ and the bound on $U$ or $R$ is $10$.

Each term of Proposition~\ref{prop:moment_transform} gives a convolution of bounded, compactly supported densities, so the density is continuous.
On $[0,1]$ periodization with period $16$ adds the translates at $s+16l$ for $l\ge1$.
Multiply by $e^{8S}$ and bound the factor at one position of type zero by $16f(0)e^{8T}$ by Lemma~\ref{lem:height_bounds}.
Integrate the remaining factors using Cauchy--Schwarz on the products indexed by $v,w$, including $2^{-s_v}$ and $2^{-s_w}$, respectively.
Omitting factors $A_{v,r}(8)$ only decreases their products.
The sum of the translates therefore has modulus at most
\[
 \frac{128\cdot16 f(0)e^{8T}\cdot6.4\cdot10^{15}}{e^{128}-1}<3\cdot10^{-31}.
\]

Write $\psi_v(z)=1+z^2 B_v(z)$.
For $Z:=Z_*(t)$, where $t$ has density $f$, the moments at zero give
\[
 2\sqrt{\E[Z^2]\E[Z^2 B_v(Z)^2]}+\E[Z^4 B_v(Z)^2]<0.0051
\]
for every $v$.
Expanding $\psi_v\psi_w-1$, applying Cauchy--Schwarz to each of the three terms and bounding the geometric mean by the arithmetic mean in the mixed term gives
$\E[|\psi_v(Z)\psi_w(Z)-1|]<0.0051$.
For $\xi\ne0$ put
\[
 b_0(\xi):=\min\{ |\mu_0(i\xi)|+0.0051,2(16+4\cdot80)f(0)/|\xi|\},\qquad p:=1899.
\]
The derivative of $\mu_0(i\xi)$ in $\xi$ has modulus at most $\int_0^T tf(t)\,\d t=(J_0(T)-cm_2)/(b m_2)$.
Integration by parts gives $|\mu_0(i\xi)|\le2f(0)/|\xi|$ for $\xi\ne0$ since $f$ decreases.
For the transform with the factor $\psi_v(Z)\psi_w(Z)$, integration by parts gives the bound $2(16+4\cdot80)f(0)/|\xi|$.
Indeed the two boundary terms and the term differentiating $f$ cost at most $32f(0)/|\xi|$.
The other terms use $\int_0^T Z_*'(t)\,\d t=1$ and Lemma~\ref{lem:height_bounds}.

In the expansion of $\theta$ at most four positions occur in each term, leaving at least $1905-2-4=p$ unused positions of type zero.
Bound $p$ of their transforms by $b_0(\xi)$.
On the remaining positions bound $X_i$ by $1/4$ and apply Cauchy--Schwarz with $A_{v,r}(0)$, obtaining
\[
 |\Phi_{\alpha,n}(i\xi)|\le128\cdot1.005^{33} b_0(\xi)^p.
\]
Put $q_0:=200000$ and $q_1:=2\cdot10^8$.
Then $b_0(q\Delta)\le0.5051$ for $q_0<q\le q_1$ and $b_0(q\Delta)\le q_1/(2q)$ for $q>q_1$.
Thus the Fourier series is absolutely convergent.

Starting with $J+1$, let $a$ be the first unused integer.
Take consecutive blocks $[a,d]$ of lengths $24,48,128,256,512$ according as $a$ is in
$[2049,4000)$, $[4000,8000)$, $[8000,16000)$, $[16000,60000)$ or $[60000,q_0]$.
Truncate the last block at $q_0$.
Put $v_a:=|\mu_0(ia\Delta)|+0.0051+(d-a)\Delta(J_0(T)-cm_2)/(b m_2)$.
We obtain
\[
\begin{aligned}
 \frac18\sum_{q>J}|\Phi_{\alpha,n}(iq\Delta)|
 &\le16\cdot1.005^{33}
 (\sum_{[a,d]}(d-a+1)v_a^p+q_1\cdot0.5051^p+\frac{q_1 2^{-p}}{p-1})\\
 &<7\cdot10^{-45},
\end{aligned}
\]
where the first step follows from the derivative bound on each block and integral comparison beyond $q_1$, and the second step follows by summing the upper endpoints for the $674$ blocks by Lemma~\ref{lem:one_coordinate}.
The factor $1/8$ counts both signs with period $16$.
Adding the periodization error proves the assertion.
\end{proof}

\begin{definition}\label{def:mesh}
For $V_{\alpha,k}$ in Definition~\ref{def:fourier}, let $U_{\alpha,k}$ be its primitive with zero constant term, retaining the linear term.
Use the mesh $1/8192$ for $U_{\alpha,k}$ and degree-$24$ Taylor polynomials at the nearest multiple of $1/1024$ for $V_{\alpha,n}$ with $n<k$.
\end{definition}

\begin{lemma}\label{lem:interpolation}
In Definition~\ref{def:mesh}, $V_{\alpha,n}$ for $n<k$ and the oscillatory part of $U_{\alpha,k}$ have absolute coefficient sums below $3$.
The errors at the evaluation points, including the replacement of each density by its Fourier sum, are below $10^{-29}$, the latter bound applying to a primitive up to an additive constant on $[0,1]$.
\end{lemma}
\begin{proof}
For $U_{\alpha,k}$ divide each nonconstant coefficient by $-iq\Delta$ and integrate the constant separately.
For the centers of Lemma~\ref{lem:fixed_moment} round each real and imaginary component down in units of $2^{-16}$.
Add two units to the absolute value of each rounded component.
Summing the two bounds for $0\le q\le J$ with weight $1/8$ gives less than $2.87$ for the densities.
For the oscillatory part of the primitive take $1\le q\le J$ with weight $3/(8q)$, which gives less than $1.40$.
Both bounds include the negative frequencies by conjugacy since $1/\Delta<3$.
Each center component has modulus below one by the same comparisons.

Use the discrete Fourier transform of length $131072$ for the primitive and $16384$ for the densities.
Take the real part of twice the positive frequencies and add the constant mode separately.
For the degree-$l$ Taylor coefficient in mesh units use the multiplier $(-iq\Delta/1024)^l/l!$.
The Taylor remainder on the real interval is at most $3(J\Delta/2048)^{25}/25!<10^{-33}$ by Taylor's formula for the exponential on the imaginary axis.
Every intermediate sum of the exact radix-two transform has modulus at most $3\exp(J\Delta/1024)<7$.

Take the unit $u:=2^{-146}$.
Apart from powers of $i$, the multipliers of the centers at positive frequencies are $(q\Delta/1024)^l/(8l!)$ and $1/(8q\Delta)$, respectively.
The constant mode has multiplier $1/16$ for the density and $s/16$ for the primitive.
Round the nonnegative multipliers down in units of $2^{-208}$ with error at most two units.
For products with the centers of Lemma~\ref{lem:fixed_moment} use a radius of $2^{21}\cdot2^{-208}$ by the preceding bounds on the factors.
Round the lower endpoint down in units of $u$.
The initial component error is at most $2u$ since the preceding interval has width below $u$.
For each component of a root of unity also round down, checking a maximum error of $2u$.

At each stage an error of $eu$ per input component increases to at most $(3e+64)u$.
The unrotated input and the two components of the rotated input cost at most $3eu$.
The rounded root times an input of modulus below eight and the rounding of each complex product cost at most $(4\cdot8+1)u$.
Starting with $e=2$, iteration for $17$ stages gives error below $10^{-32}$ and preserves the input bound.
The displacement in mesh units has modulus at most $1/2$ and is rounded with error at most $2u$.
The intermediate values in Horner's rule are at most $14$ in modulus in exact arithmetic.
At each step the error is multiplied by at most $1/2+2u$ with an additional error of at most $10^{-32}+29u$.
This gives an error below $10^{-31}$.
The assertion follows by adding the Taylor remainder and the error from Lemma~\ref{lem:density}, integrating this last error from zero for the primitive.
\end{proof}

\subsection{The trial coefficients and the normalization}

\begin{definition}\label{def:price}
Put $m:=m_*$ and $u_*:=115$.
Take $j_{\max}:=4071$.
Put $\mathcal D_k:=\mathcal D\cup\{e\in\mathcal J:e\le j_{\max}\}$ and $j_k(0):=j_{\max}$, with $j_k(c):=j_*(c)$ for $c>0$.
For integers $-m\le w\le m$ put
\[
 \iota(w):=\min\{0\le j\le j_{\max}:d_j^+>\lambda(1+(61476+w)/65536)+0.0000020004\}.
\]
We have $2\lambda+0.0000020004=0.5427870004<d_{4071}^+=0.5427905$, so the minimum exists.
Thus $\iota$ is nondecreasing, $\iota(-m)=0$ and
\[
 d_{\iota(w)}^+>\lambda(1+(61476+w)/65536)+0.0000020004.
\]
For $d\in\mathcal D_k$ put $m_d^+:=\max\{0\le l\le m:\iota(2l-m)\le d\}$, with integer indices throughout.
In particular $m_{j_{\max}}^+=m$.

Put
\[
\begin{aligned}
 (x_u)_{u=0}^{115}:=10^{-5}(&3730,2148,3242,1924,2417,469,\\
 &3135,54,3206,803,1,3442,1,2886,618,1,\\
 &3224,1,2873,649,1,3212,1,2635,1078,1,\\
 &3111,1364,1307,680,1,3246,1325,1441,1038,1,\\
 &3740,1290,1652,872,1,3704,1194,1626,1104,1,\\
 &4051,1214,1603,1236,1,4196,1402,1448,1364,1,\\
 &4415,1880,1510,1515,27,4202,2618,1520,1627,29,\\
 &4062,2870,1788,1661,679,3729,3516,1751,2030,1158,\\
 &3502,3941,2223,1938,1747,3293,4392,2839,2330,1896,\\
 &3627,4527,3520,2922,2247,3623,4420,4371,3287,2527,\\
 &4010,4844,5123,3807,3780,4802,5718,6103,4891,5504,\\
 &6025,6652,6952,5759,6988,7051,8497,12304,18250,100000).
\end{aligned}
\]
For $0\le u\le u_*$ and $0\le l\le m-4u$ put
\[
\begin{aligned}
 h(l,u)&:=\iota(l-4u), & J_u&:=\iota(m-8u),\\
 d(u)&:=\min\{d\in\mathcal D_k:d\ge J_u\}, &
 c(u)&:=\max\{c\in\mathcal C_*:j_k(c)\ge J_u\}.
\end{aligned}
\]
Then $h(l,u)\le J_u\le d(u)$, $J_u\le j_k(c(u))$ and $m-4u\le m_{d(u)}^+$.
With $d:=d(u)$, $a:=\alpha_d$ and $\beta:=\beta_d$ put
\[
\begin{aligned}
 \kappa_{l,u}&:=C_d-\delta^+_{d,\max(1705,h(l,u))}-\frac{P_d(a)-P_d(z_{d,\max(1705,h(l,u))})}{1-3\beta},\\
 r_{l,u}&:=\widehat\rho_{h(l,u)}(c(u))+\Pi^\circ_{l-4u}
\end{aligned}
\]
using Definitions~\ref{def:upper_chain}, \ref{def:finer_upper}, \ref{def:seven_family} and~\ref{def:fine_strip}.
For each $l$ take $u$ in decreasing order from $\min(u_*,\lfloor(m-l)/4\rfloor)$ to zero.
With $d:=\kappa_{l,u}$ put
\[
\begin{aligned}
 H_{l,u}&:=\frac{x_u}{d-r_{l,u}}+
 \begin{cases}
 (1-x_u)/(d-p_{l,u+1})&u<u_*,\ l\le m-4(u+1),\\
 0&\text{otherwise},
 \end{cases}\\
 p_{l,u}&:=10^{-10}\lfloor10^{10}(d-1/H_{l,u})\rfloor,\qquad p_l:=p_{l,0}.
\end{aligned}
\]
Here $0<x_u\le1$ and $x_{u_*}=1$.
Substitution in the upper bounds at the $35$ indices gives $1.51<\kappa_{l,u}\le1.936$.
By downward induction $0<H_{l,u}\le1/(d-1)$ and $p_{l,u}\le1$, since $r_{l,u}\le1$.
Take $(D^+,R^-):=(1.936,-0.185)$.
The upper constants and Lemmas~\ref{lem:three_extra}, \ref{lem:seven} and~\ref{lem:fine_strip} give $d:=\kappa_{l,0}\le D^+$ and $r:=r_{l,0}\ge R^-$.
We have
\[
 p_l>d-\frac{d-r}{x_0}-10^{-10}
 \ge D^+-\frac{D^+-R^-}{x_0}-10^{-10}>-55,
\]
where the first step follows from rounding down and retaining the first summand of $H_{l,0}$, the second from $0<x_0\le1$, and the third by substitution.
\end{definition}

\begin{definition}\label{def:omit_record}
For $2971\le l<4060$ with $\beta_{l+1}\ge0.2$ put
\[
 Z_l:=\max(0.4487,2\beta_l,\alpha_l-0.004).
\]
Let $\mathcal H_l$ consist of triples $x,v,z$ of sum one satisfying
\[
 \beta_{l+1}<x<\beta_l,\qquad Z_l<z<\alpha_l.
\]
Write $\mathcal H'$ for their disjoint union.

On lists retained at $j\ge2971$ let $B^-_j$ sum $A_j^*(x,v)$ over minimal high pairs with lengths $x,z$ satisfying $(x,1-x-z,z)\in\mathcal H'$, with $v:=1-x-z$.
For every minimal high set $S$ of size at least three and distinguished position $i'\in S$, put $x:=u_{i'}$, $v:=u(S)-x$, $z:=1-u(S)$.
Let $B^+_j$ sum $R_j(S,i')$ over such choices with $(x,v,z)\in\mathcal H'$.
Use zero for both counts on other lists and at all other indices.
Put
\[
 g'_{i,j}:=\check f^{\rm x}_{i,j}+2(B^+_j-B^-_j).
\]
\end{definition}

\begin{lemma}\label{lem:omit_record}
The conclusions of Lemma~\ref{lem:middle_block} hold for $g'_{i,j}$.
Upon removing the same composites from both tests at cutoff $\alpha_j-d$, $\delta_{\rm s}\le d\le0.0006$, the mass of $g'_{i,j}$ after removal is at least that of $\check f^{\rm x}_{i,j}$ after removal plus $\epsilon'_j$ as constructed below.
Use $\epsilon'_j:=0$ before $2971$.
The minimum and sum through $4071$ are respectively $-0.000420671660$ and $2.061107532638$.
\end{lemma}
\begin{proof}
On $\mathcal H_l$ we have
\[
 0.2<x<0.225,\quad 0.31<v<0.3513,\quad z>0.4487,\quad x<z/2
\]
by substitution of the two endpoints for $x,z$ at each $l$.
Hence $z>\alpha_{2970}$ and $\chi(x,v,z)=1$.
For $j\ge2971$ the indicator $A_j^*(x,v)$ is one precisely up to $l$.
For $B_j^-$ set aside $x<\beta_j$ in each nonzero contribution.
For $B_j^+$ set aside the smallest position in $S$ other than $i'$, of length below $v/2<0.176<\beta_j$.
In both cases deletion leaves a low product, so the one rough factor argument of Lemmas~\ref{lem:later} and~\ref{lem:end_signed} gives distribution.
All additional comparisons concern only the marks and the total.
Boundedness and the support bound are unchanged.

For the sign and order first consider three low singletons with lengths in $\mathcal H_l$.
Once retained, they satisfy $z<\alpha_j$ and $v>x+s_j$ since $2x<z$.
Thus the triple is outside $L_j,U_j,\mathcal M_j$ and its new value is $-2$.
Here we use $z>0.4487>\alpha_j-s_j$ also at the additional indices, so the pair correction is unchanged there.
Such a list cannot be retained at an earlier index with a high singleton, since that singleton would stay high.

On longer lists with all singletons low, a contributing pair requires $z$ to be a center since $z>\alpha_j-s_j$.
At a center each pair contribution is matched with the complementary set of leaves and the same distinguished position, as in Lemma~\ref{lem:center}.
Thus the only change is cancellation of the corresponding record terms $-2E_j(S)$.
These subtractions survive outside $\mathcal T_j$ since one mark is below $0.176$, and are disjoint from the terms used for $Y_j(c)$ and $Y_j^{\rm m}$ by the restrictions on $z$ and $x$.
A new cancellation on a previously retained list occurs only at $j=l+1$ where the extra record is new.
The order is therefore preserved by the center argument of Lemma~\ref{lem:three_order}.

Away from a center the same marked sets have nonempty split complement.
On already retained lists each corresponding $R_j(S,i')$ is constant.
Indeed a current term with $A_j^*=1$ is recorded by splitting that complement in two as in Lemma~\ref{lem:ordered}, and after $A_j^*$ vanishes no new record can start.
Thus the order persists here too.

For newly retained lists with a contributing term, cancellation of the record terms still leaves the ordinary sign argument at centers.
Away from a center we must also omit the ordinary subtractions with these marks.
With this omission the ordinary value is at most the ordinary value on the same list at $4071$.
The classifications and minimal high sets agree by retention.
For the pair contribution in the ordinary test, $x<\beta_j$ and $x<v_S<y$ would imply $y>(1-x)/2$.
When $y\le\alpha_j-s_j$ the pair term is omitted at the extra indices, and at the earlier indices $(1-\beta_j)/2>\alpha_j-s_j$.
In all other cases $y$ would be a center.
Each remaining subtraction at $4071$ uses a distinguished length below $\beta_{4071}<0.2$, so occurs also in the current ordinary test.
On a list without a center every minimal high set of size at least three has a split complement, hence $C_j(S)=1$ by the same split argument.
The exceptional five-position lists in the sign proof of Lemma~\ref{lem:end_signed} are impossible here since one mark is below $0.176$.
This proves the sign, since the other record cancellations are disjoint and the other modifications on these longer lists are nonpositive.
A high singleton gives neither count.

For the mass apply Lemma~\ref{lem:mass_law}.
Only three-position lists can incur a loss.
For each nonempty $\mathcal H_l$ abbreviate $A:=\alpha_l$, $Z:=Z_l$, $B:=\beta_l$, $b:=\beta_{l+1}$, $V:=1-b-Z$ and $H:=A-(1-b)/2-0.0006>0$.
For $2971\le j\le l$ take
\[
 C_{l,j}:=\frac{2(B-b)(\alpha_j-\delta_{\rm s}-Z)_+}{b Z(1-B-A)} .
\]
This bounds the loss since any contributing triple remaining after removal has $z\le\alpha_j-d$.

For $j>l$ use four positions with lengths $x,d_1,d_2,z$, where $d_1:=v-d_2$ and
\[
 Z<z<\min(A,\alpha_j-0.0006),\qquad v/2<d_2<A-z/2-0.0006 .
\]
The three leaves $x,d_1,d_2$ form a minimal high triple $S$ at $l$ and the list is retained there.
Indeed the leaves have pair sums below $A-0.0006$, and $d_1>1-z-A>s_l$.
Each leaf also gives a low sum with $z/2$ at $l$ since $x<z/2$ and $z<A$.
Thus a nearly equal split of $z$ gives $C_l(S)=1$.
The cancellation of the record at $x$ gives a gain of two at $j$, and these lists survive removal since their maximal low sums are $z$ and pairs of leaves.
Each choice fixes the distinguished leaf and the order of the other two, with unit absolute Jacobian.

The interval in $d_2$ has length at least $H$.
By $1/(d_1d_2)\ge4(1+4(d_2-v/2)^2/v^2)/v^2$, the resulting gain is at least
\[
 G_{l,j}:=\frac{8H(B-b)(\min(A,\alpha_j-0.0006)-Z)_+}{B V^2 A}
 (1+\frac{4H^2}{3V^2}).
\]
For $j>l$ put $U:=\max(Z,\min(A,\alpha_j-0.0006))$ and use two more contributions from $Z<z<U$.
First take five positions with lengths
\[
 x,\qquad v/2-t,\quad v/2+t,\quad z/2-u,\quad z/2+u
\]
where $t,u>0$, $t+u<H$ and $u<J:=\min(H,(A/2-B-0.0006)_+)$.
Every pair sum is below $A-0.0006$ except possibly $z$.
Indeed the two larger members of the two pairs have sum $(1-x)/2+t+u<A-0.0006$.
For the pairs with $x$ use $x<z/2$ and $x+z/2+u<A-0.0006$.
Thus every pair is low at $l$, so each length exceeds $s_l$ by pairing the other four.
The first three positions form a minimal high set and the last pair gives the split for $C_l$.
The list survives removal at $j$ and yields the gain of two for the indicated mark.
The density is at least $16/(B V^2 A^2)$ and the triangle cut at $u=J$ has area $J(H-J/2)$.

Next take a center $z$ with leaves $x,d_1,\ldots,d_m$ where $m=3,4$ and
\[
 d_1<\cdots<d_m,\qquad \sum_i d_i=v,\qquad d_i>1-A-z+0.0006 .
\]
The same strict bound holds for $x$.
The leaves therefore form a minimal high set at $l$ with $C_l=1$ by size and all their proper subsets have lengths below $A-0.0006$.
All lengths exceed $s_l$.
Again the record contributes a gain of two after removal at $j$.
Put $D_m(z):=1-B-z-m(1-A-z+0.0006)$.
After subtracting the lower cutoff the ordered simplex has volume at least $(D_m(z)_+)^{m-1}/(m!(m-1)!)$ in the first $m-1$ leaf coordinates other than $x$.
The density is at least $(m/V)^m/(B A)$ by the arithmetic-geometric mean inequality.
All these choices are counted with their actual multiplicities, since the marked set and distinguished position fix the two ordered groups and the change of coordinates has absolute determinant one.
Integrating in $x,z$ gives the following addition to $G_{l,j}$,
\[
 \frac{32(B-b)(U-Z)J(H-J/2)}{B V^2 A^2}
 +\frac{2(B-b)}{B A}
 \sum_{m=3}^4\frac{(m/V)^m((D_m(U)_+)^m-(D_m(Z)_+)^m)}
 {m!(m-1)!m(m-1)} .
\]
Take $\epsilon'_j:=[\sum_{l<j}G_{l,j}-\sum_{l\ge j}C_{l,j}]_{12}$ over the indicated nonempty regions.
Integer division gives the stated minimum and sum.
\end{proof}

\begin{definition}\label{def:remainder}
For $2413\le j\le4071$ continue the formula for $\xi_j^*$ through the extra indices and put
\[
 a:=\alpha_j,\qquad s:=s_j,\qquad \beta:=\beta_j,\qquad
 \Xi_j:=\min(\xi_{2412}^*,\xi_j^*+0.000055).
\]
Let $\mathcal R_j$ consist of $x<v<z$ of sum one with $\beta<x$, $v<x+s$, $z<a$ and either
\[
 \xi_j^*<x<\Xi_j,\qquad\text{or}\qquad
 x<\xi_j^*,\quad x<a-\beta,\quad v<2a-2x-s .
\]
On lists retained at $j$ let $N_j^+$ count a list of three primes once if its lengths belong to $\mathcal R_j$.
For $N_j^-$ choose one position of length $x$ and a block $V$ of two or three other positions, leaving a nonempty block $Z$.
Write $v,z$ for the respective block lengths.
Let $u$ be the smallest length in $V$ and $r$ the smallest for two positions or the largest for three.
Count the choice once in either of the following cases.
\begin{itemize}
\item We have $(x,v,z)\in\mathcal R_j$, and some position of length $p$ in $Z$ satisfies
\[
 v+p<a,\qquad p+u>\beta,\qquad v-r>\beta .
\]
\item We have $x>\Xi_j$ or $v>x+s$, and for some $2413\le l<j$ we have
\[
\begin{gathered}
 (x,v,z)\in\mathcal R_l,\qquad u>s_l,\qquad x+v-u<\alpha_l,\\
 x+r+s_l<\alpha_l,\qquad v-r>\beta_l .
\end{gathered}
\]
\end{itemize}
Take both counts to be zero elsewhere, including $j<2413$, and put
\[
 g''_{i,j}:=g'_{i,j}+2(N_j^+-N_j^-).
\]
\end{definition}

\begin{lemma}\label{lem:remainder}
The conclusions of Lemma~\ref{lem:middle_block} hold for $g''_{i,j}$.
After the same removal as in Lemma~\ref{lem:omit_record}, its mass is at least that of $g'_{i,j}$ after removal plus $\epsilon_j^{\rm r}$ as constructed below.
The minimum and sum of $\epsilon_j^{\rm r}$ through $4071$ are $-0.002930537372$ and $0.285561630194$, respectively.
\end{lemma}
\begin{proof}
In $\mathcal R_j$ we have $x>a/2$ since $1-a-x<v<x+s$.
Substitution for $\Xi_j>a/2$ gives
\[
 j\le4060,\qquad a<0.462,\qquad \Xi_j<3s,\qquad
 3\Xi_j<1-a+2s,\qquad \xi^*_j>b_j.
\]
Thus $A_j^*(x,v)=0$ in the first alternative.
In the second we have $2\beta<a$, hence $j\ge2971$ and $b_j=b'_j=\beta$, giving the same conclusion.

On a retained list take partitions into a singleton of length $x$ and blocks $V,Z$ with $(x,v,z)\in\mathcal R_j$.
The argument for $L_j$ in Lemma~\ref{lem:three_partitions} applies until the use of its last two alternatives.
Indeed $x<3s$ gives $v>a-2s$ and $z>a-s$, while $3x<1-a+2s$ gives $2v>3a+x-1$ and $v>2x-2s$.
Thus the singleton together with $V$ is minimal high, and $Z$ splits precisely when there is a unique position of length $p$ in $Z$ with $v+p<a$.
This is its smallest position.
In fact then $Z$ has two positions.
For every other length $p'$ in $Z$ the sum $v+p+p'$ is high since $v>a-2s$.
Hence $x+p+p'$ is high too, since $v-x<s$.
Two such other positions would give $z-p>2(1-a-x-p)$, or $p>v-x+s$, contradicting $p<a-v$ and $2v>3a+x-1$.

We have $v<x+s<4s$.
If both blocks split, then
\[
 x+v-u<a,\qquad x+p+r<a.
\]
The first inequality follows from minimality.
For two positions in $V$ the second is the simultaneous split argument of Lemma~\ref{lem:three_partitions}.
For three, each length exceeds $x+v-a>s$ by minimality, so $r<v-2(x+v-a)$.
Hence $1-a-x-r>s+x+v-a>2s>p$, and retention gives the claim.

Use $J,K_V,K_P$ of Lemma~\ref{lem:three_partitions} with $\mathcal R_j$ as region.
To $J-K_V-K_P$ add the count of simultaneous splits with $p+u<\beta$ or $v-r<\beta$.
This gives $N_j^+$ minus the first part of $N_j^-$ by inclusion and exclusion.
For the added count mark the singleton, $V$ and the indicated position of length $p$.
Set aside the two positions of lengths $p,u$ in the first case and the block of length $v-r$ otherwise.
The remaining marked sum is low in both cases by the preceding inequalities.
The one rough factor argument of Lemma~\ref{lem:three_order} thus applies.
For the second part of $N_j^-$ mark the singleton and $V$.
At its witness we have $x<\alpha_l-\beta_l$ by $x+v-u<\alpha_l$ and $v-u\ge v-r>\beta_l$.
Thus $v<x+s_l<1-\alpha_l-\beta_l<0.35$.
Set aside $u\le v/2<0.175<\beta_j$, leaving a low sum.
Lemmas~\ref{lem:later} and~\ref{lem:end_signed} apply since all extra tests involve only the marks and the total.
For $J,K_V,K_P$ repeat Lemma~\ref{lem:three_order}.
In particular the two rough factors before expansion each give a high sum with $x$.
The bound needed for Lemma~\ref{lem:two} now follows from
\[
 2\Xi_j-s'_j\le 2-3\theta_j+(2\theta_j-1)/16-0.0002816
 <2-3\theta'_j+(2\theta'_j-1)/16-0.000005,
\]
where the first step follows from $\Xi_j\le\xi_j^*+0.000055$ and $s'_j=s+0.0003816$, and the second follows from $\theta'_j=\theta_j+0.000096$.
This proves distribution.

Each choice in $N_j^-$ persists on retained lists.
In the first case both last alternatives of $L_j$ fail, since $x+v-u<a$, $v-u\ge v-r>\beta$ and $x+r+s<a$.
Thus $x<a-\beta$ and $v<2a-2x-s$.
These comparisons persist, as do the tests involving $p,u,r$.
At the first failure of $x<\Xi_j$ or $v<x+s$ the preceding index supplies a witness for the second case, which persists forever.

On a triple in $\mathcal R_j$ we have $x>z/2$, excluding $\mathcal H'$ of Definition~\ref{def:omit_record}.
Also $v<x+s$ excludes $U_j$ and $\mathcal M_j$, while both alternatives in the definition of $\mathcal R_j$ exclude $L_j$.
The value therefore rises from $-2$ to zero.
At any earlier index $l\ge2412$ retaining this triple we have $z<\alpha_l$, $v<x+s_l$, $x<\xi_{2412}^*$ and $v>\alpha_l-2s_l$.
If $A_l^*(x,v)=0$, either $L_l$ applies or we are in $\mathcal R_l$ since $x<\Xi_l$ for $l>2412$.
At $2412$ the latter possibility is unnecessary since $\alpha_{2412}<2\beta_{2412}$.
The earlier value is consequently zero.
This gives order and sign, with unchanged bounds and support.

For $j\ge2413$ let $G_j^{\rm r}$ be the centroid bound of Definition~\ref{def:three_mass} in coordinates $x,z$ on the two polygons of $\mathcal R_j$ restricted to $z<a-0.0006$.
Such triples survive removal since every pair is high.
For the cost use $C_j^{\rm r}:=0$ through $2970$.
Indeed every counted choice in $N_j^-$ satisfies the witness conditions for some $l\le j$, taking $l=j$ in the first case, which requires $2\beta_l<\alpha_l$.
From $2971$ take consecutive groups ending at
\[
 2990,3010,\ldots,4050,\quad4071 .
\]
On each group sum at the last index $J$, continuing the count on all retained lists even beyond the available range for $c$.

Write $A:=\alpha_J$ and
\[
 T_x:=0.299279+(32/87)(1.5-2\cdot0.299279+0.000100-2x),
 \qquad T_v:=(1+x-v)/2.
\]
The witness has $\alpha_l\le\min(T_x,T_v,A)$ by $x<\Xi_l$ and $v<x+s_l$.
It also gives $0.224<x<0.24$, $z>0.41$ and $v<0.35$, by $\alpha_l/2<x<\min(\Xi_l,\alpha_l-\beta_l)$, $z>2(\alpha_l-x)>2\beta_l$ and substitution.
Every singleton is low.
There are at most seven positions in $Z$ since $z<0.462$ and $s_J>0.0598$.

Use the cells of Lemma~\ref{lem:poly} at $J$ before additional cuts with all singletons low, $4\le n\le11$.
For each choice of the singleton and $V$ as in the definition require their union minimal high, which persists from the witness, and impose in order
\[
 x>0.224,\quad x<0.24,\quad z>0.41,\quad v<0.35,\quad v>x .
\]
For each $t:=T_x,T_v,A$ in order put $b(t):=0.8996375-3t/2$ and impose
\[
\begin{gathered}
 z<t,\quad x+v-u<t,\quad x+r+1<3t,\quad v-r>b(t),\\
 x<t-b(t),\quad x>b(t),\quad v<4t-1-2x,\quad u>1-2t .
\end{gathered}
\]
These are necessary by the witness conditions and monotonicity in $t$.
Take the pieces $A>T_x$ and $A<T_x,\ A>T_v$.
For $A<T_x,\ A<T_v$ take only choices with two positions in $Z$ and, writing $p$ for their smaller length, impose in order
\[
 v+p<A,\qquad x+p+r<A,\qquad p+u>\beta_J .
\]
Indeed $\Xi_J=\xi_J^*+0.000055$ for $J\ge2971$, so only the first case of $N_J^-$ can occur on this piece.
Ignore null boundaries and let $C_J^{\rm r}$ be twice the sum of the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections.
Through $2970$ take $J:=j$.
Lemma~\ref{lem:mass_law} now gives the claimed comparison with
\[
 \epsilon_j^{\rm r}:=[G_j^{\rm r}]_{12}+[-C_J^{\rm r}]_{12},
\]
and zero before $2413$.
Integer division gives the stated values.
\end{proof}

\begin{definition}\label{def:fine_strip}
For each integer $-m\le w\le m$ use $j:=\iota(w)$ from Definition~\ref{def:price} and put
\[
 b_w^\circ:=\lambda(1+(61476+w)/65536)+0.0000020004 .
\]
Use only $c$ for which $j\le j_k(c)$.
If $j\le1822$, put $d^\circ_w:=d_j^+$, $f^\circ_{i,w}:=\widehat f_{i,j}$ and $\Pi^\circ_w:=\Pi_j$.
Otherwise put
\[
 d^\circ_w:=\min(d_j^+,b_w^\circ+10^{-8}),\qquad
 \delta_w:=[\delta_{\rm s}+4(d_j^+-b_w^\circ)]_7 .
\]
Use Definition~\ref{def:strip_family} to define $f^\circ_{i,w}$ in place of $\widehat f_{i,j}$ with $\tau_j$ replaced by $\alpha_j-\delta_w$ and $\check f^{\rm x}_{i,j}$ replaced by $g''_{i,j}$ of Definition~\ref{def:remainder}.
Let $R_j(d)$ denote the quantity $R_j$ in Lemma~\ref{lem:seven} using $d$ in place of $\delta_{\rm s}$ throughout its calculation, including $\tau=\alpha_j-d$.
Put
\[
 \Pi^\circ_w:=\Pi_j+[R_j(\delta_w)]_{12}-[R_j]_{12}+\epsilon'_j+\epsilon_j^{\rm r}.
\]
In particular the separate six-position additions for groups of four indices and the improvements in the costs of the marked positions are unchanged.
Write $\nu^\circ_w$ for the mass of $f^\circ_{i,w}$, suppressing $c$.
\end{definition}

\begin{lemma}\label{lem:fine_strip}
For each $c$ the functions of Definition~\ref{def:fine_strip} are bounded, nonincreasing in $w$, at most $\pi_{a_i}$ and supported on integers with every prime factor above $X^{0.0598}$ for large $X$.
We have
\[
 f^\circ_{i,w}\in\mathcal E_{i,0}^*(d^\circ_w),\qquad
 \nu^\circ_w\ge\widehat\rho_{\iota(w)}+\Pi^\circ_w>-0.185 .
\]
\end{lemma}
\begin{proof}
For the changed indices $d_j^+>b_w^\circ\ge d_{j-1}^+$.
In particular $\delta_{\rm s}\le\delta_w\le0.0006$ by substitution of the successive levels.
We have
\[
 \alpha_j-\delta_w
 =10^{-7}\lceil10^7(a(b_w^\circ+0.0000002)-0.0000009)\rceil
 \ge a(d^\circ_w+0.0000002)-0.00000094,
\]
where the equality follows from Definition~\ref{def:late} and the rounding in Definition~\ref{def:fine_strip}, and the inequality follows from $d^\circ_w\le b_w^\circ+10^{-8}$.
The cutoffs therefore increase weakly with $w$, even for repeated values of $\iota(w)$, and are at least $\alpha_{1822}-\delta_{\rm s}$ at the transition.
The order now follows from Lemma~\ref{lem:remainder} by the same argument as in Lemma~\ref{lem:seven}.
The original tests have distribution at $d^\circ_w$ by $d^\circ_w\le d_j^+$ and inclusion of the families in Definition~\ref{def:smallmod}.
For the removed part apply Lemma~\ref{lem:gain} at $t:=d^\circ_w+0.0000002$ by the displayed inequality and the separation in Lemma~\ref{lem:seven}.
Here $0.53085<t<0.542999$ and the smaller product has exponent at most $\alpha_j+o(1)$.

For the mass, first repeat the argument of Lemma~\ref{lem:seven} with the enlarged removed region, retaining $\check f^{\rm x}_{i,j}$ as the test before removal.
We still have $\alpha_j-\delta_w>0.426$ and $1-b'_j<2(\alpha_j-\delta_w)$ by substitution.
The six-position lists counted in the groups of four remain removed since $\delta_w\ge\delta_{\rm s}$.
The removed triples remain disjoint from $\mathcal M_j$ since $\delta_w\le0.0006<0.006$.
Apply Lemmas~\ref{lem:omit_record} and~\ref{lem:remainder} successively to the differences after removal.
All terms beyond $\widehat\rho_j+\epsilon_j^{\rm m}+\epsilon_j^{\rm v}+\epsilon_j^{\rm x}+\epsilon'_j+\epsilon_j^{\rm r}$ are nonnegative.
The numerical bound follows from $\widehat\rho_j>-0.092$ in the proof of Lemma~\ref{lem:seven} for the changed indices.
This proves the assertions.
\end{proof}

\begin{lemma}\label{lem:normalization}
For each type present we have $J_0(T)<0.0064$, and $J_{0,0}(T)<0.0046$.
For $k=1922$ we have $|m_{2,0}-0.004066239434|<5\cdot10^{-13}$ and $|D_0^*-0.9999961756|<3\cdot10^{-10}$.
For $k=1932$ we have $|D_0^*-1.0229622696|<5\cdot10^{-10}$ and
\[
\begin{aligned}
 |m_{2,0}-0.004029442576|&<5\cdot10^{-13},&
 |m_{2,1}-0.129465951452|&<5\cdot10^{-13},\\
 |m_{2,2}-0.039835230031|&<5\cdot10^{-13},&
 |m_{2,3}-0.013450428939|&<5\cdot10^{-13},\\
 |m_{2,4}-0.007344976447|&<5\cdot10^{-13},&
 |m_{2,5}-0.004794413089|&<5\cdot10^{-13}.
\end{aligned}
\]
\end{lemma}
\begin{proof}
For each type present use Definition~\ref{def:law} and put $u:=c+bT$.
Integrating the functions in Definition~\ref{def:law} gives $m_2=(1/c-1/u)/b$ and $J_0(T)=\log(u/c)/b$.
Substitution from Definition~\ref{def:factor} gives the bounds for $J_0(T)$ and $m_2$.

For $\alpha=(v,w)\in\mathcal C$ put $a_{j,\alpha}:=(2-\ind_{\{v=w\}})h_{j,v}h_{j,w}$.
Write $d_{\alpha,n}^\theta$ for the density in Definition~\ref{def:fourier}, with the convention that the terms with $\theta\ne1$ are zero for $k=1922$.
Then
\[
 D_0^*=\sum_{j=0}^{4095}\sum_{\alpha\in\mathcal C}a_{j,\alpha}
 \int_{e_j}^{e_{j+1}}(d_{\alpha,k}^1-76d_{\alpha,k}^R+1444d_{\alpha,k}^{R^2})(s)\,\d s.
\]
This follows by expanding the square on each cell of Definition~\ref{def:heights}.
Use the endpoint differences of the primitives in Definition~\ref{def:mesh}.
By Lemma~\ref{lem:interpolation} enlarge the result in each direction by
\[
 2c_*10^{-29}\sum_{j=0}^{4095}(\sum_v |h_{j,v}|)^2,
\]
where $c_*:=1$ for $k=1922$ and $c_*:=1+76+1444=1521$ for $k=1932$.
Summing these intervals gives the bounds for $D_0^*$.
\end{proof}

\subsection{The marginal integral}

\begin{definition}\label{def:partition}
For $-3399\le l\le4096$ put $s:=(4096+l-z)/8192$ with $0\le z\le1$.
Split the interval in $z$ at $1/64,1/16$ and $j/8$ for $1\le j\le7$.
Write $x,\rho$ for the midpoint and half-length of each part.
Write $P_{v,\tau}(u)=\sum_{p=0}^{11}p_{v,\tau,p}Z_*(u)^p$ as in Definition~\ref{def:moments}.
\end{definition}

\begin{lemma}\label{lem:marginal}
For $\tau=0,1$ and each type present, the functions $M_{v,\tau}^{(r)}(s)$ extend analytically on each part to $|z-x|\le2\rho$.
The sum over $v$ of their absolute values is below $4\cdot10^7$ there and below $150$ on the real part of the original interval.
\end{lemma}
\begin{proof}
For any type in Definition~\ref{def:law} put $d:=\delta_0$, $a:=c/(bT)$, $Z:=Z_*(w)$ and $c_*:=(1+d)a/(d-a)$.
The substitution $y:=Z_*(u)$ gives
\[
 bJ_p(w)=\int_0^Z y^p(\frac{1}{1+d-y}+\frac{1}{y+c_*})\,\d y .
\]
Put $L_0:=-\log(1-Z/(1+d))$, $R_0:=\log(1+Z/c_*)$ and
\[
 L_p:=(1+d)L_{p-1}-Z^p/p,\qquad R_p:=-c_*R_{p-1}+Z^p/p.
\]
Polynomial division in the two integrals gives $bJ_p(w)=L_p+R_p$.
Put $w_j:=\min(T,\max(0,(j-l+z)/8192))$ for $0\le j\le4096$ and
$\mathcal J_{v,\tau}(w):=\sum_p p_{v,\tau,p}J_p(w)$.
For real $z\in[0,1]$ we have
\[
 M_{v,\tau}^{(r)}(s)=\sum_{j=0}^{4096}(h_{j-1,v}-h_{j,v})\mathcal J_{v,\tau}(w_j)
\]
by collecting endpoints of the intervals in Definition~\ref{def:moments}.
Direct integration with Lemma~\ref{lem:height_bounds} gives the real bound since $7680\cdot3\cdot0.0064<150$.

Continue each nonconstant endpoint from $x$ by a straight segment.
At every point $u$ on this segment we have $\Re(c+bu)\ge c+b(x-2\rho)/8192>c/2$ and $|Z_*(u)|<1.01$ by substitution.
The modulus of each $J_p$ at the endpoint is at most
\[
 0.0064+\frac{1.01^{11}\cdot2\rho}{8192(c+b(x-2\rho)/8192)}<0.02
\]
by the same ten comparisons.
The coefficients $2^{26}p_{v,\tau,p}$ are integers of absolute sum below $2^{42}$ for each $v,\tau$ by expansion.
Hence the sum in the lemma is at most $17100\cdot2^{16}\cdot0.02<4\cdot10^7$ by the variation bound in Lemma~\ref{lem:height_bounds}.
\end{proof}

\begin{definition}\label{def:integrand}
For a single omission of type $r$, expand $\mathcal M_i^2$ in the formal products $Y_\alpha\theta$ of Definitions~\ref{def:weighted} and~\ref{def:weights_extra}.
Let $A(s)$ denote the resulting expression with each product replaced by the Fourier sum $V_{\alpha,b}^\theta(s)$ of Definition~\ref{def:fourier}.
\end{definition}

\begin{lemma}\label{lem:quadrature_error}
On any union of parts of Definition~\ref{def:partition} of total length $h$ in $s$, the sum of the $48$-point Gauss--Legendre rules for $A$ has error below $10^{-23}h$.
\end{lemma}
\begin{proof}
On $|z-x|\le2\rho$ each Fourier sum has modulus below $3\exp(2\rho J\Delta/8192)<4$ by Lemma~\ref{lem:interpolation}.
Before squaring, the absolute coefficient sum is at most $(1+38+38)4\cdot10^7$ by Lemma~\ref{lem:marginal}.
Hence $|A|<4\cdot10^{19}$.
Put $z:=x+\rho(w+w^{-1})/2$ for $1/3\le |w|\le3$.
The resulting Laurent coefficients of orders $\pm j$ coincide by symmetry.
Their moduli are at most $4\cdot10^{19}\cdot3^{-j}$ for $j\ge0$ by Cauchy's estimate.
The terms with $|j|\le95$ give a polynomial of degree at most $95$ in $z$, since $w^j+w^{-j}=2T_j((z-x)/\rho)$.
On $|w|=1$ the remaining terms have sum of moduli at most $4\cdot10^{19}\cdot3^{-95}$.
The integral and the positive rule each cost at most $h$ times this bound on the remainder, and Lemma~\ref{lem:quadrature} gives exactness for the polynomial.
\end{proof}

\begin{definition}\label{def:legendre_polynomials}
For $0\le j\le48$ let $P_j$ be the Legendre polynomial of degree $j$ with $P_j(1)=1$.
For the $48$-point rule of Lemma~\ref{lem:quadrature} on $[-1,1]$, let $w_y$ be the weight at a zero $y$ of $P_{48}$.
\end{definition}

\begin{lemma}\label{lem:gauss_enclosures}
The $48$ nodes in Definition~\ref{def:legendre_polynomials} lie in distinct dyadic intervals of length $2^{-210}$ giving enclosures of width below $10^{-28}$ for the weights $w_y=2(1-y^2)/(48P_{47}(y))^2$.
\end{lemma}
\begin{proof}
Use $P_0(y)=1$, $P_1(y)=y$ and $jP_j(y)=(2j-1)yP_{j-1}(y)-(j-1)P_{j-2}(y)$ for $j\ge2$.
At $y=i/256$ for $0\le i\le256$ the recurrence gives no zero of $P_{48}$.
The indices $i$ with opposite signs at $i/256$ and $(i+1)/256$ are
\[
\begin{aligned}
 &8,24,41,57,73,89,104,119,133,147,160,173,\\
 &185,196,206,215,224,231,238,243,248,251,254,255.
\end{aligned}
\]
For integers $p,q$ with $q>0$, set $A_j:=j!q^jP_j(p/q)$.
Since $j!q^j>0$, the signs agree. The recurrence gives $A_0=1$, $A_1=p$ and $A_j=(2j-1)pA_{j-1}-(j-1)^2q^2A_{j-2}$.
Bisect each interval $202$ times, retaining the half with opposite endpoint signs.
All midpoint values of $A_{48}$ are nonzero.
Reflection gives $48$ intervals of length $2^{-8-202}=2^{-210}$ since $P_{48}$ is even.
Each contains a root in its interior, so the degree accounts for all roots.

Comparing the two recurrence expansions of $\int_{-1}^1 tP_{j-1}(t)P_j(t)\,\d t$ gives $\int_{-1}^1P_j(t)^2\,\d t=2/(2j+1)$ by orthogonality and induction.
At a root $y$, the polynomial $P_{48}(t)/(t-y)$ equals $(95/48)P_{47}(t)$ plus terms of lower degree by the recurrence.
Multiplying by $P_{47}(t)$ and applying Lemma~\ref{lem:quadrature} gives $w_yP'_{48}(y)P_{47}(y)=(95/48)(2/95)$.
Differentiating the recurrence gives $(1-t^2)P'_j(t)=j(P_{j-1}(t)-tP_j(t))$ by induction.
Thus $w_y=2(1-y^2)/(48P_{47}(y))^2$.
For each positive root interval $[p/q,(p+1)/q]$ take $q=2^{210}$ and replace $p$ in the recurrence for $A_j$ by $[p,p+1]$.
Dividing the resulting interval for $A_{47}$ by $47!q^{47}$ and substituting into the weight formula gives positive intervals of width below $3\cdot10^{-47}<10^{-28}$ by rational comparison.
The negative roots have equal weights by symmetry.
\end{proof}

\begin{lemma}\label{lem:numerators}
For $0\le j\le m_*$ and $k_r>0$ we have $N_{j,r}>0$.
The sum $\sum_{j=0}^{m_*}p_jQ_j$ belongs to
\[
 (7.3696488934,7.3696488935),\qquad (7.3709281826,7.3709281827)
\]
for $k=1922,1932$, respectively.
\end{lemma}
\begin{proof}
For $s<e_0-T$ the whole marginal vanishes by Definition~\ref{def:heights}.
Write $d_{\alpha,b}^\theta$ for the density in Definition~\ref{def:fourier} with the indicated monomial.
Replacing the Fourier sums in $A$ by their densities and integrating over $I_j\cap[e_0-T,1]$ gives $N_{j,r}$ by Definitions~\ref{def:integrand} and~\ref{def:weights_extra}.
Put $\epsilon:=\lfloor8z\rfloor$.
By Definitions~\ref{def:bands} and~\ref{def:partition}, for $-3399\le l\le4096$ and $0<z<1$ the interval index is
\[
 j=\max(0,8(4096+l)-\epsilon-61476).
\]
Indeed $\lceil65536s\rceil=8(4096+l)-\epsilon$.
The endpoints have measure zero.
In band $j$, put $h_j^*:=1$ for $j=0$ and $h_j^*:=1/65536$ otherwise. Use the nodes and weights of Lemma~\ref{lem:gauss_enclosures}.
For midpoint $x$ and half-length $\rho$ take $z:=x+\rho y$ and multiply the weight by $\rho/8192$ since $|\d s/\d y|=\rho/8192$.
This gives $7496\cdot10\cdot48=3598080$ nodes for each type present.

At each node evaluate the $J_p$ of Lemma~\ref{lem:marginal}, intersecting each enclosure with $[0,\infty)$ since the integrands are nonnegative.
Round both endpoints down in units of $2^{-134}$ and check agreement.
Form $\mathcal J_{v,\tau}$ by exact integer summation and round down in units of $2^{-112}$.
The error is below $2\cdot2^{-112}$ since $\sum_p |p_{v,\tau,p}|<2^{16}$.
For each of these primitives take successive differences, reverse their order, and convolve with the corresponding heights in integer units of $2^{-57}$.
One may multiply in base $2^{192}$, adding half the base in each position before extraction and subtracting it afterwards.
There is no interference between digits since the absolute values of the rounded primitives are below one and $17100\cdot2^{57+112}<2^{191}$ by summation by parts.

By Lemmas~\ref{lem:height_bounds} and~\ref{lem:marginal}, the real coefficient sum in absolute value before squaring is below $77\cdot150<11600$ and changes by at most
$77\cdot17100\cdot2\cdot2^{-112}<6\cdot10^{-28}$ in the sum of absolute errors.
The same upper bound $11600$ holds for the rounded sum.
Thus the error in the square is at most $23200\cdot6\cdot10^{-28}$ by factoring the difference of squares.
Evaluate the density factors by Lemma~\ref{lem:interpolation}.
Linear combinations of Taylor coefficients may be taken before Horner evaluation, multiplying the bound for the rounding error by the sum of absolute multipliers since the rounding at each step still costs at most one unit.

With $h_j^*$ as above, enlarge each endpoint outwards by $2h_j^*\cdot10^{-18}$.
Indeed we have
\[
 h_j^*(3\cdot23200\cdot6\cdot10^{-28}+11600^2\cdot10^{-29}+10^{-23})<2h_j^*\cdot10^{-18},
\]
where the three terms bound the change in the square, the density error including evaluation, and the error of Lemma~\ref{lem:quadrature_error}.
Here the quadrature weights are positive and sum to at most $h_j^*$, and we use Definition~\ref{def:rounding} in the summation.
For each type present, all $4061$ resulting intervals for $N_{j,r}$ have positive lower endpoints.
Sum the contributions with factors $k_r/(m_{2,r} D_0^*)$ as in Lemma~\ref{lem:reduction}.
Multiply by the signed coefficients $p_j$ of Definition~\ref{def:price} before summing over $j$.
The intervals lie strictly between $7.3696488934$ and $7.3696488935$ for $k=1922$, and between $7.3709281826$ and $7.3709281827$ for $k=1932$.
\end{proof}

\subsection{Integrating two coordinates}

\begin{definition}\label{def:two_moments}
In this subsection take $k:=1932$, $n:=k-2$ and $\omega=(a,r)\in\mathcal R$ in Definition~\ref{def:weighted}.
Put $d_\circ(s):=1/2-\lambda s$.
For $\tau,\upsilon=0,1$ put
\[
 M^{(a,r)}_{v,\tau,\upsilon}(s):=\int_{[0,T]^2}
 H_v(s+u+y)P_{v,\tau}(u)P_{v,\upsilon}(y)
 g^{(a)}(u)g^{(r)}(y)\,\d u\,\d y.
\]
For $(i,l)\in\mathcal P_\omega$ abbreviate the sum $\sum_v Y_v(t)M^{(a,r)}_{v,\tau,\upsilon}(S(t))$ on the remaining variables by $M_{\tau,\upsilon}$.
With $\ell:=\ell^{(a,r)}$ put
\[
\begin{aligned}
 \mathcal M_{il}&:=(1-38U)M_{0,0}-38V M_{1,0}-38W M_{0,1}-38M_{1,1},\\
 B_\omega&:=\E_\ell^\circ[\ind_{S\le1}\mathcal M_{il}^2/d_\circ(S)^2],
\end{aligned}
\]
where the integrand is taken to be zero for $S>1$.
Here $U,V,W$ are as in Definition~\ref{def:weighted} and the average is over $\mathcal P_\omega$.
\end{definition}

\begin{definition}\label{def:two_kernel}
Put $N:=8192$, $L:=3400$, $A:=816$, $\nu:=31/25$, $d_i:=Nc_i/b$ for $0\le i\le5$ and $W(u):=Z_*(u/N)=\nu u/(A+u)$.
For $0\le p,q\le11$ put
\[
 K_{pq}(t):=\frac1{b^2}\int_{\substack{0\le u,v\le L\\u+v\le t}}
 \frac{W(u)^p W(v)^q}{(d_a+u)(d_r+v)}\,\d u\,\d v .
\]
With the coefficients in Definition~\ref{def:partition}, set
\[
 \mathcal K_{v,\tau,\upsilon}(t):=\sum_{p,q=0}^{11}p_{v,\tau,p}p_{v,\upsilon,q}K_{pq}(t).
\]
\end{definition}

\begin{lemma}\label{lem:two_kernel}
For $1\le l\le N$, $0<z<1$ and $s=(l-z)/N$ we have
\[
 M^{(a,r)}_{v,\tau,\upsilon}(s)=\sum_{j=0}^{4096}(h_{j-1,v}-h_{j,v})
 \mathcal K_{v,\tau,\upsilon}(4096+j-l+z).
\]
For each $\tau,\upsilon$ the sum of the absolute values over $v$ is below $2.84$.
\end{lemma}
\begin{proof}
Rescaling both variables by $N$ gives the difference of two kernels at the endpoints of each height interval.
Combining equal endpoints gives the identity.
For the bound use $|P_{v,\tau}|\le3$ on $[0,T]$ by Lemma~\ref{lem:height_bounds} and integrate directly.
The result is at most $7680\cdot9\cdot0.0064^2<2.84$.
\end{proof}

\begin{lemma}\label{lem:two_evaluation}
At the nodes specified below, $\mathcal K_{v,\tau,\upsilon}(m+z)$ can be evaluated with absolute error below $5\cdot10^{-31}$ for integral $m$ and $0<z<1$.
\end{lemma}
\begin{proof}
The kernel $K_{pq}(m+z)$ vanishes for $m<0$ and equals $J_{a,p}(T)J_{r,q}(T)$ for $m\ge2L$.
For $0<t<2L$ with $t\ne L$, put $(u_0,u_1):=(0,t)$ for $t<L$ and $(u_0,u_1):=(t-L,L)$ for $t>L$.
Define
\[
 F_{c,j}:=\int_{u_0}^{u_1}\frac{W(u)^j}{c+u}\,\d u,\qquad
 G_{c,j}:=\int_{u_0}^{u_1}\frac{W(u)^j}{c+t-u}\,\d u.
\]
We have $F_{c,0}=G_{c,0}=\log((c+u_1)/(c+u_0))$.
For $j\ge1$ and $c\in\{d_a,d_r\}$ we have
\[
\begin{aligned}
 F_{A,j}&=\nu F_{A,j-1}-(W(u_1)^j-W(u_0)^j)/j,\\
 (A-c)F_{c,j}&=\nu(AF_{A,j-1}-cF_{c,j-1}),\\
 (A+t+c)G_{c,j}&=\nu((t+c)G_{c,j-1}-AF_{A,j-1}),
\end{aligned}
\]
where the first identity follows by integrating the derivative of $W(u)^j$ and the other two follow by partial fractions.
Put $D_{pq}:=b^2K'_{pq}(t)$.
Integration along $v=t-u$ gives
\[
 (t+d_a+d_r)D_{p0}=F_{d_a,p}+G_{d_r,p},\qquad
 (t+d_a+d_r)D_{0q}=F_{d_r,q}+G_{d_a,q}.
\]
Indeed $u_0+u_1=t$ and the two denominators add to $t+d_a+d_r$.
For $p,q\ge1$ we have
\[
 (2A+t)D_{pq}=\nu(A+t)(D_{p-1,q}+D_{p,q-1})-\nu^2tD_{p-1,q-1}.
\]
This follows by multiplying out $(2A+t)W(u)W(v)=\nu(A+t)(W(u)+W(v))-\nu^2t$ for $u+v=t$.

For $t=m+z$ with $0\le m<2L$, use $0\le z\le1$, splitting at $1/16,1/4$ when $m=0,L$.
Write $x,\rho$ for the midpoint and half-length of each interval, $e$ for the remainder of $m$ modulo $L$ and $R:=e+x+1/128$.
We have $\rho/R\le4/5$.
Continue the formula for $K'_{pq}$ on the interval to $|z-x|\le R$ by integrating on the straight segment from $u_0$ to $u_1$.
Throughout the segment both $u$ and $v$ have real part at least $-1/128$.
Hence $|W(u)|,|W(v)|<1.25$, and the two denominators have modulus greater than $0.008$ since every $d_i>0.016$.
The segment has length at most $6800$, so this extension is analytic with modulus at most $6800\cdot1.25^{22}/(0.008^2 b^2)<5000$.

Take the least positive $h$ with $(\rho/R)^h<10^{-49}$, so $h\le560$ by the ratio bound.
Expand $K'_{pq}$ through degree $h-1$ in $y:=(z-x)/\rho$ by the recurrences above.
For the logarithms use the constant term and the expansion of $\log(1+w)$ at zero.
Cauchy's estimate bounds the omitted tail on $|y|\le1$ by $5000(\rho/R)^h/(1-\rho/R)<2.5\cdot10^{-45}$.
Integrate each polynomial in $y$ with factor $\rho$, choosing constants by continuity starting at $K_{pq}(0)=0$.
The accumulated error is below $6800\cdot2.5\cdot10^{-45}$ per kernel.

Use Definition~\ref{def:rounding} for constant logarithms and round coefficient intervals outwards to multiples of $2^{-224}$.
For division by $v_0+v_1 y$ with $v_0>0$, subtract $v_1$ times the preceding quotient coefficient from the numerator coefficient, then divide by $v_0$.
Carry the full endpoint intervals to the next piece.
Round the lower coefficient endpoints of the integrated polynomial down in units of $2^{-152}$, checking that the upper endpoints are at most two units above them.
Form the $104$ combinations of Definition~\ref{def:two_kernel} by integer sums and round down in units of $2^{-112}$.
In each combination the sum of absolute multipliers is below $2^{32}$ by Lemma~\ref{lem:marginal}.
Hence this rounding and the preceding one together cost less than two new units per coefficient.
The sum of the absolute rounded coefficients is below one on each piece by summation.
Coefficients of modulus at most one unit can be omitted.

Use the nodes of Lemma~\ref{lem:gauss_enclosures}, mapped to the three parts of $[0,1]$ cut at $1/16,1/4$.
Round $y$ down in units of $2^{-128}$ with error at most two units and form its powers successively, rounding down at each multiplication.
The $i$th power has error at most $3i\cdot2^{-128}$ by induction.
Sum the products exactly and round down in units of $2^{-112}$.
The total error is below
\[
 2^{32}\cdot6800\cdot2.5\cdot10^{-45}+(3\cdot561+1)2^{-112}
 +3\cdot560\cdot2^{-128}<5\cdot10^{-31},
\]
where the terms account for the integrated remainder, the coefficients and final rounding, and the powers, respectively.
\end{proof}

\begin{lemma}\label{lem:pair_quotients}
In the order of $\mathcal R$ in Definition~\ref{def:weighted}, put
\[
\begin{aligned}
 (c^*_\omega)_{\omega\in\mathcal R}:=10^{-6}(&1.429460,3.523170,0.106218,0.268558,\\
 &0.614480,0.948217,1.279874,0.676706,\\
 &1.557325,2.383104,3.221955,5.391991,\\
 &7.140789,8.220468,10.668909).
\end{aligned}
\]
For each $\omega=(a,r)\in\mathcal R$ we have
\[
 \frac{2\lambda^2(B_\omega+10^{-19})}{m_{2,a}m_{2,r}D_0^*}<c^*_\omega.
\]
\end{lemma}
\begin{proof}
At $S=s$ write $m_{\alpha,\theta}(s)$ for the coefficient of $Y_\alpha\theta$ in $\mathcal M_{il}^2$, treating $U,V,W$ as indeterminates, and put
\[
 A(s):=\frac1{d_\circ(s)^2}\sum_{\alpha,\theta}m_{\alpha,\theta}(s)V_{\alpha,n}^\theta(s).
\]
The coefficients are the same for each pair of this class.
With $d_{\alpha,n}^\theta$ in place of $V_{\alpha,n}^\theta$, the integral over $[0,1]$ equals $B_\omega$ by the average in Definition~\ref{def:weights_extra}.
By Lemma~\ref{lem:two_kernel}, the sum of the absolute coefficients in $\mathcal M_{il}$ is at most $(1+4\cdot38)2.84<435$.
For each $1\le l\le N$ use $s=(l-z)/N$, splitting $[0,1]$ at $1/16,1/4$ in the variable $z$.
Take the rule of Lemma~\ref{lem:quadrature} on each part, giving $8192\cdot3\cdot48=1179648$ nodes.

Write $x,\rho$ for the midpoint and half-length of one part and set $\xi:=2.3$.
For $z=x+\rho(w+w^{-1})/2$ with $1/\xi\le |w|\le\xi$ we have
\[
 \Re z>-0.012,\qquad |\Im z|<0.36,\qquad |z-x|<0.52.
\]
These bounds hold throughout the corresponding closed ellipse.
For $0\le m<2L$ continue $K_{pq}(m+z)$ from $x$ using the derivative on the branch in Lemma~\ref{lem:two_evaluation}.
On the segment of integration $\Re u,\Re v>-0.012$, so both denominators have modulus greater than $0.004$.
The segment length divided by $|t+d_a+d_r|$ is below $10$ for $t=m+z$.
Indeed for $m<L$ the length is $|t|$ and $2\Re t+d_a+d_r>0$, so $|t|<|t+d_a+d_r|$.
For $m\ge L$ the length is $|2L-t|\le L+1$ and $\Re t>L-0.012$.
We need the bounds on the combined kernels.
At each point of the segment the argument of $W$ differs by at most $0.52$ from the corresponding point for $z=x$ by linearity of the endpoints.
Thus each value of $W$ has distance below $0.001$ from $[0,1]$ since $|W'|\le\nu A/(A-0.012)^2$.
For such a value $u$ we have $|T_j(2u-1)|<2$ for $0\le j\le7$.
Indeed $T_j(\zeta)=(w^j+w^{-j})/2$ with $\zeta=(w+w^{-1})/2$ and $|w|\ge1$.
The sum $|\zeta-1|+|\zeta+1|=|w|+|w|^{-1}$ is at most $2.004$ at $\zeta=2u-1$ by comparison with the real interval.
Thus $|w|<1.07$ and the claim follows.
Since $\sum_p|B_{v,p}|<9\cdot2^{26}$ by direct summation, we have $|\psi_v(u)|<20$ and $|u(1-u)|<1$.
Splitting the two denominators by their sum gives
\[
 |\mathcal K'_{v,\tau,\upsilon}(t)|<
 \frac{20^2\cdot10\cdot2}{0.004 b^2}<0.54.
\]
Consequently the kernel has modulus below $9\cdot0.0064^2+0.52\cdot0.54<0.30$ on the ellipse.
The sum of absolute coefficients of $\mathcal M_{il}$ there is below $153\cdot0.30\cdot17100$ by Lemmas~\ref{lem:height_bounds} and~\ref{lem:two_kernel}.
The Fourier sums have modulus below $3\exp(0.36J\Delta/N)<4$ and $|d_\circ(s)|^{-2}<20$ by substitution.
This bounds $|A|$ by $5\cdot10^{13}$.
As in Lemma~\ref{lem:quadrature_error}, truncate the Laurent expansion to orders $-95$ through $95$.
The total quadrature error is at most $4\cdot5\cdot10^{13}\xi^{-95}/(\xi-1)<10^{-20}$.

Evaluate the kernels by Lemma~\ref{lem:two_evaluation} for $0\le m<N$.
For each $v,\tau,\upsilon$ convolve these values with $(h_{4095-i,v}-h_{4096-i,v})_{i=0}^{4096}$.
The coefficient of index $N-l$ gives the required sum, taking heights outside the range to be zero.
One may use base $2^{256}$ for the $104$ linear combinations, $2^{320}$ for evaluation and $2^{192}$ for the convolution, centering each digit as in Lemma~\ref{lem:numerators}.
The corresponding digit bounds in integer units are $2^{152+84}$, $2^{112+128}$ and $2\cdot17100\cdot2^{57+112}$, respectively, by the coefficient sums above.
Thus the digits do not interfere.
For $\mathcal M_{il}$ the sum of the absolute coefficient errors is below $153\cdot17100\cdot5\cdot10^{-31}<1.4\cdot10^{-24}$ by Lemma~\ref{lem:height_bounds}.
The rounded sum of absolute coefficients is below $436$.
Factoring the difference of squares bounds the corresponding error in the square by $872\cdot1.4\cdot10^{-24}$.
Evaluate the Fourier sums by Lemma~\ref{lem:interpolation}.
For $d_\circ(s)^{-2}$ round $z$ down in units of $2^{-128}$ with error at most two units, and round the rational value down to the same mesh.
The error is below $10^{-35}$ since the derivative in $z$ has modulus below $0.006$.
Use Lemma~\ref{lem:gauss_enclosures} with weights multiplied by $\rho/N$.
The total error before normalization is below
\[
 20(436^2\cdot10^{-29}+3\cdot872\cdot1.4\cdot10^{-24})
 +10^{-20}+4\cdot436^2\cdot10^{-35}<10^{-16},
\]
where the terms bound the density error including evaluation, the change in the square, quadrature and the rounding of $d_\circ(s)^{-2}$, respectively.
Enlarge the sum by $10^{-16}$ at each endpoint, add $10^{-19}$ and multiply by $2\lambda^2/(m_{2,a}m_{2,r}D_0^*)$ with the enclosures from the proof of Lemma~\ref{lem:normalization}.
Rounding the fifteen upper endpoints up to multiples of $10^{-12}$ gives the stated bounds.
\end{proof}

\subsection{The arithmetic support restriction}

\begin{definition}\label{def:thresholds}
Set $r_*:=0.0007$, $a_3^*:=0.0004$ and $a_j^*:=3r_{j+1}/2$ for $0\le j<7$ with $j\ne3$, where
\[
 (r_j)_{j=0}^7:=(238\cdot10^{-8},3\cdot10^{-6},8\cdot10^{-6},2^{-16},2^{-13},2^{-6},0.17,0.2105).
\]
\end{definition}

\begin{definition}\label{def:restriction}
For $n\in\{b,k\}$ and $t\in\{t_0,\ldots,t_{m_*}\}$, let $R_n(t)$ consist of $y\in[0,T]^n$ with $S(y)\le t$ and
\[
 \sum_{l:y_l\ge r_j}y_l+a_j^*\le t\quad(0\le j<7),\qquad
 \sum_{l:y_l\ge r_*}y_l+0.10\le t.
\]
Put $F:=F_0\ind_{R_k(1)}$.
\end{definition}

\begin{definition}\label{def:light_sums}
For $n<k$ as in Definition~\ref{def:weighted} use the sums of Definition~\ref{def:small_coordinates}.
Put
\[
 (z_j)_{j=0}^6:=(2580000,1540000,1170000,400000,20000,1257,395).
\]
For $0\le j<7$ set $Y_j:=Y(r_j)$.
Put $E:=\{Y(r_*)<0.10\}\cup\bigcup_{j=0}^6\{Y_j<a_j^*\}$.
\end{definition}

\begin{definition}\label{def:insert}
Use the law on the remaining variables in Definition~\ref{def:weights_extra} after one or two omissions.
Independently insert variables in the omitted positions with densities $g^{(r)}/J_{r,0}(T)$ for their respective types $r$.
Write $\E_*[\cdot]$ for expectation on the resulting full vector $t$ including the uniform average over the omissions.
Use only the remaining variables in the definition of $E$.
\end{definition}

\begin{lemma}\label{lem:edge_loss}
For every choice in Definition~\ref{def:insert} we have
\[
 \E_*[\ind_E(1-38R(t))^2D(t)^2]<1.4\cdot10^{-12}.
\]
\end{lemma}
\begin{proof}
For $0\le l\le21$ put $A_l(t):=\sum_v C_{v,l}Y_v(t)$.
By Definition~\ref{def:heights} and Cauchy--Schwarz,
\[
 D(t)^2\le22\cdot2^{-50}\sum_{l=0}^{21} A_l(t)^2 .
\]
Indeed the rounded Chebyshev values divided by $2^{32}$ belong to $[-1,1]$ since $T_l(\cos x)=\cos(lx)$, and $D$ vanishes off the cells.

For each $(w,z,h)=(r_j,z_j,a_j^*)$ with $0\le j<7$ and for $(w,z,h)=(r_*,4600,0.10)$ compute
\[
 B(w,z,h):=22\cdot2^{-50} e^{zh}
 \sum_{l=0}^{21}\E_*[e^{-zY(w)}(1-38R(t))^2 A_l(t)^2].
\]
The sum of these eight expressions bounds the expectation in the lemma, since on $\{Y(w)<h\}$ we have $e^{z(h-Y(w))}\ge1$.

Here are the integral evaluations for this sum.
For a type with factor $g$, use moments of $Z_*^p$ for $0\le p\le22$ with respect to the following two measures,
\[
 (1+\ind_{\{u<w\}}(e^{-zu}-1))f(u)\,\d u,\qquad
 g(u)\,\d u/J_0(T).
\]
Use the first on remaining positions, the second on inserted positions.
For the second measure take $J_p(T)/J_0(T)$ with the recursion of Lemma~\ref{lem:marginal}, continued to $p=22$ by the same identity.
For the first start with the ordinary moment at zero and add the difference of the moments on $[0,w]$ at exponents $-z$ and zero.
In Lemma~\ref{lem:one_coordinate} change the upper limit from $1$ to $w/T$, including in the boundary terms.
For exponent $-z$ use
\[
 K_1(a)=e^{zTa}(\operatorname{Ei}(-z(w+Ta))-\operatorname{Ei}(-zTa)).
\]
This follows by substitution, and the order of the endpoints for $\operatorname{Ei}$ is reversed on the negative axis because its derivative is negative there.

Expand $A_l^2$ over $v\le w'$ with coefficients $(2-\ind_{\{v=w'\}})C_{v,l}C_{w',l}$.
For each such pair use Proposition~\ref{prop:moment_transform} with the moments of the first measure on the remaining positions.
To include the inserted positions expand
\[
 (1-38(U+xV))^2\quad\text{or}\quad
 (1-38(U+xV+yW+xy))^2
\]
for one or two omissions, respectively.
Evaluate the coefficients by the formulas for $\mathcal L$ in that proposition.
Replace each power $x^i$ or $y^i$ by $G_{j,i}$ of Definition~\ref{def:transforms} with the moments of the second measure at the corresponding inserted position $j$.
This gives the required product integral since $x,y$ represent the inserted values of $X$.
The multiplier $2^{-s_v-s_{w'}}$ is included only once.
For $k=1922$ use $R=0$.

By Definition~\ref{def:rounding}, upper bounds for $B$ for $k=1922$ in order are
\[
 1.024\cdot10^{-12},\quad 6.71\cdot10^{-14},\quad 10^{-60},\quad 10^{-58},
 \quad10^{-88},\quad 6.1\cdot10^{-16},\quad 2.79\cdot10^{-13},\quad 10^{-69}.
\]
For $k=1932$, taking the maximum over the six types and fifteen classes gives the respective upper bounds
\[
 1.25\cdot10^{-13},\quad7.1\cdot10^{-15},\quad10^{-65},\quad10^{-61},
 \quad10^{-89},\quad1.7\cdot10^{-15},\quad4.4\cdot10^{-13},\quad10^{-70}.
\]
Summing gives the assertion.
\end{proof}

\begin{lemma}\label{lem:fibres}
For $y\in[0,T]^b\setminus E$ we have $M_iF(y)=M_iF_0(y)$ for every $i$.
If also $S(y)\le t_j$, then $y\in R_b(t_j)$.
\end{lemma}
\begin{proof}
For $0\le l<7$, the sum of the coordinates of $y$ at least $r_l$ is $S(y)-Y_l$.
By Definition~\ref{def:light_sums} we have $Y_l\ge a_l^*$ and $Y(r_*)\ge0.10$.
This proves the second assertion by Definition~\ref{def:restriction}.
For $0\le u\le T$ with $S(y)+u\le1$, appending $u$ cannot decrease any of the sums of coordinates below $r_l$ or below $r_*$.
Thus the vector obtained by inserting $u$ at position $i$ belongs to $R_k(1)$.
For every remaining $u\ge0$ the integrand of $M_iF_0$ vanishes.
The marginal identity follows from Definition~\ref{def:quotient}.
\end{proof}

\begin{definition}\label{def:restricted_quotient}
For $0\le j<m_*$ put $G_j:=\{y\in[0,T]^b\setminus E:S(y)\in I_j\}$.
Put $G_{m_*}:=[0,T]^b\setminus\bigcup_{j<m_*}G_j$ and $Q_j^*:=\sum_{i=1}^k\int_{G_j}(M_iF(y))^2\,\d y/I(F_0)$.
\end{definition}

\begin{lemma}\label{lem:restricted}
We have $I(F)>0$ and $\sum_{j=0}^{m_*}p_j Q_j^*>\sum_{j=0}^{m_*}p_j Q_j-10^{-9}$.
\end{lemma}
\begin{proof}
The two weighted integrands agree off $E$ by Lemma~\ref{lem:fibres}.
On $E$ the old multiplier is at most one and the new one exceeds $-55$ by Definition~\ref{def:price}.
For $i\in\mathcal J_r$ take the probability density $g^{(r)}/J_{r,0}(T)$ in the omitted position.
For either marginal, divide by $J_{r,0}(T)\prod_{l\ne i}g^{(\epsilon_l)}(t_l)$ on the remaining cube.
The square of the result is bounded by the expectation in the inserted variable of $(1-38R)^2D^2$ by Cauchy--Schwarz, since the extra indicator in $F$ is at most one.
Thus
\[
\begin{aligned}
 \sum_jp_j(Q_j-Q_j^*)
 &\le\frac{56}{D_0^*}\sum_{r:k_r>0}\frac{k_r J_{r,0}(T)^2}{m_{2,r}}
 \E_{*,r}[\ind_E(1-38R)^2D^2]\\
 &<\frac{56(1905\cdot0.0046^2+27\cdot0.0064^2)\cdot1.4\cdot10^{-12}}{0.0039\cdot0.99}\\
 &<10^{-9},
\end{aligned}
\]
where the first step follows by integrating the preceding bounds with the law of Definition~\ref{def:insert} for type $r$, the second step follows from Lemmas~\ref{lem:normalization} and~\ref{lem:edge_loss} since $1922\cdot0.0046^2$ is smaller than the displayed sum, and the third step follows by multiplication.
By Lemma~\ref{lem:numerators} the retained sum is positive.
Thus some $M_i F$ has positive squared integral, so $I(F)>0$ by Cauchy--Schwarz on each fibre.
\end{proof}

\subsection{The weighted prime count}

\begin{definition}\label{def:prime_count}
For the tuple of Definition~\ref{def:admissible} and $n\in\mathbb Z$, let $C(n):=\#\{i:n+a_i\text{ is prime}\}$.
\end{definition}

\begin{definition}\label{def:divisors}
Let $\psi$ range over finite sums of products of real smooth compactly supported functions of the individual coordinates on $[0,\infty)^k$.
For $d\in\mathbb N^k$ set $v_X(d):=(\log d_i/\log X)_{i=1}^k$ and $\mu_*(d):=\prod_{i=1}^k\mu(d_i)$.
\end{definition}

\begin{definition}\label{def:weights}
For each fixed $\psi$ of Definition~\ref{def:divisors}, set $w_X(n):=(\sum_{d_i\mid n+a_i}\mu_*(d)\psi(v_X(d)))^2$ for $n\in\mathcal N_X$ of Definition~\ref{def:progression}.
Sum over positive divisors in every coordinate.
Let $\mathcal W(\mathcal H)$ consist of these families with $\sum_{n\in\mathcal N_X}w_X(n)>0$ for all large $X$.
\end{definition}

\begin{definition}\label{def:score}
For $w\in\mathcal W(\mathcal H)$ from Definition~\ref{def:weights}, let $P_X(w)$ be the mean of $C(n)$ from Definition~\ref{def:prime_count} on $\mathcal N_X$ with probabilities proportional to $w_X(n)$.
Define the prime score by $P(w):=\liminf_{X\to\infty}P_X(w)$.
\end{definition}

\subsection{Products of two divisor sums}

\begin{definition}\label{def:boxes}
Put $\eta:=10^{-12}$.
For $n\in\{b,k\}$ call $s\in[0,\infty)^n$ allowed at $t$ if $s_l\le\lambda y_l+\eta$ for every $l$ and some common $y\in R_n(t)$ from Definition~\ref{def:restriction}.
A list fits $s$ if it splits into $n$ sublists of total lengths at most $s_1,\ldots,s_n$, respectively.
\end{definition}

\begin{definition}\label{def:pad}
For $t\in\{t_0,\ldots,t_{m_*}\}$ put $v(t):=\lambda t+0.0000010002$.
\end{definition}

\begin{lemma}\label{lem:padding}
If $s$ is allowed at $t$, then $\max_l s_l<0.1127$ and $\sum_l s_l\le\lambda t+k\eta$.
Every list fitting $s$ is contained in an extended list of length at most $v(t)$ with
\[
 \begin{aligned}
 A(0.0000042)+0.000105&<\lambda t,& A(0.000034)+0.00625&<\lambda t,\\
 A(0.057)&<0.1859,& A(y')+y'+0.0215&\le\lambda t\quad(0.0002\le y'<0.057).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Take $y$ as in Definition~\ref{def:boxes}.
The first two bounds follow from $\lambda T+\eta<0.1127$ and $S(y)\le t$.
Append distinct new primes of lengths between $10^{-10}$ and $2\cdot10^{-10}$ until the total $v$ reaches $\lambda t+0.000001$.
Lemma~\ref{lem:scale_growth} with $u=10^{-10}$ supplies enough primes since the number needed and the number already in this range are bounded independently of $X$.
Then $v\le v(t)<0.2852$, and $A(y')$ in Definition~\ref{def:lists} is unchanged for $y'\ge10^{-9}$.

For $10^{-9}\le y'\le0.00000065$ we have $A(y')+1.5y'\le\lambda t+k\eta+0.000000975<v$.
For $0.00000065<y'\le0.057$, the quantity $(y'-\eta)/\lambda$ lies between $r_0$ and $r_7$.
Choose $0\le j<7$ with $r_j\le(y'-\eta)/\lambda\le r_{j+1}$.
Any original sublist containing a length at least $y'$ has $s_l\ge y'$ and hence $y_l\ge r_j$.
We have
\[
\begin{aligned}
 A(y')+1.5y'
 &\le\sum_{l:y_l\ge r_j}s_l+1.5y'\\
 &\le\sum_{l:y_l\ge r_j}(\lambda y_l+\eta)+1.5y'\\
 &\le\lambda(\sum_{l:y_l\ge r_j}y_l+1.5r_{j+1})+(k+1.5)\eta\\
 &\le\lambda t+(k+1.5)\eta\\
 &<\lambda t+3\cdot10^{-9},
\end{aligned}
\]
where the first step follows by summing over the contributing sublists, the second step follows from Definition~\ref{def:boxes}, the third step follows from $y'\le\lambda r_{j+1}+\eta$ with at most $k$ summands, the fourth step follows from $y\in R_n(t)$ and $a_j^*\ge1.5r_{j+1}$, and the last step follows by substitution.
This is below $v$.
Also $A(0.057)<\lambda+3\cdot10^{-9}-1.5\cdot0.057<0.1859$.
All conditions of Definition~\ref{def:lists} hold.

For $(j,y',b')=(3,0.0000042,0.000105),(4,0.000034,0.00625)$ we have $\lambda r_j+\eta<y'$ and $\lambda a_j^*>b'+k\eta$ by substitution.
Therefore $A(y')\le\lambda(t-a_j^*)+k\eta<\lambda t-b'$ by the same sublist bound.
For the remaining bound take
\[
 (r,h):=\begin{cases}
 (r_*,0.10)&0.0002\le y'\le0.0043,\\
 (r_5,0.255)&0.0043<y'\le0.04614,\\
 (r_6,0.31575)&0.04614<y'<0.057.
 \end{cases}
\]
In each range $\lambda r+\eta<y'$ and $\lambda h>y'+0.0215+k\eta$ by substitution at the endpoints.
We have
\[
 A(y')\le\sum_{l:y_l\ge r}(\lambda y_l+\eta)
 \le\lambda(t-h)+k\eta<\lambda t-y'-0.0215,
\]
where the first step follows from the sublist bounds and $\lambda r+\eta<y'$, the second step follows from Definition~\ref{def:restriction}, and the third step follows from the bound on $\lambda h$.
\end{proof}

\begin{lemma}\label{lem:two_boxes}
For $0\le j\le j_{\max}$ and $0\le l,p\le m_*$ with $\iota(l+p-m_*)\le j$, two lists fitting boxes allowed at $t_l,t_p$ with products $d,e$ have every squarefree divisor of $W_Xde$ in $\mathcal Q_0^*(d_j^+)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:padding} the combined length of the extended lists is at most
\[
 v(t_l)+v(t_p)=\lambda(1+(61476+l+p-m_*)/65536)+0.0000020004<d_j^+,
\]
where the first step follows from Definition~\ref{def:bands} and the second step follows from Definition~\ref{def:price} and monotonicity of the levels.
The original products divide the extended products.
Hence any such squarefree divisor $q$ belongs to $\mathcal Q^*(d_j^+)$ by Definition~\ref{def:moduli}.
The prime factors of $W_X$ have lengths below $0.0000042$ for large $X$.
All prime factors of $q$ have lengths below $0.1127$ by Lemma~\ref{lem:padding}.
Adding the two list estimates at $0.0000042,0.000034$ gives $A_q(0.0000042)+0.00021<d_j^+$ and $A_q(0.000034)+0.0125<d_j^+$.
The other estimates give $A_q(0.057)<0.372$ and $A_q(y)+2y+0.043\le\lambda(t_l+t_p)<d_j^+$ for $0.0002\le y<0.057$.
This proves the assertion by Definition~\ref{def:smallmod}.
\end{proof}

\begin{definition}\label{def:tensors}
For $n\in\{b,k\}$ let $\mathcal T_n(t)$ consist of finite sums of products of smooth real functions supported in $[0,s_l]$, with $s$ allowed at $t$ for each product.
For such a sum $U$ put $\psi_U(x):=\int_{y_l\ge x_l\ \forall l}U(y)\,\d y$.
\end{definition}

\begin{definition}\label{def:normalizer}
For $U\in\mathcal T_k(1)$, let $A_U(n)$ denote the divisor sum inside the square of Definition~\ref{def:weights} with $\psi=\psi_U$ and put $w_{U,X}(n):=A_U(n)^2$.
For $H\in\mathcal T_b(1)$ write $A_{i,H}(n)$ for the corresponding sum with coordinate $i$ omitted.
\end{definition}

\begin{definition}\label{def:marginal_operator}
Use the marginal $M_iU$ of Definition~\ref{def:quotient}.
Write $\|\cdot\|_2$ for the Lebesgue norm on the appropriate orthant.
\end{definition}

\begin{lemma}\label{lem:weight_mass}
For $U\in\mathcal T_k(1)$, $\sum_{n\in\mathcal N_X}w_{U,X}(n)=D_X(\|U\|_2^2+o(1))$.
\end{lemma}
\begin{proof}
The primitive of each product has the same upper support bounds, and its mixed derivative is $(-1)^k$ times that product.
By Lemma~\ref{lem:padding} every pair of boxes has combined length at most $2(\lambda+k\eta)<1$.
Apply Lemma~\ref{lem:selberg_mass} to the two products of primitive factors for each pair.
The signs cancel, and summing the pairings gives the assertion by Definition~\ref{def:normalizer}.
\end{proof}

\begin{lemma}\label{lem:signed_moment}
Fix $c\in\mathcal C_*$ and take $0\le j\le j_k(c)$. Use the functions and masses in Definition~\ref{def:strip_family}.
For $H\in\mathcal T_b(t_l)$, $K\in\mathcal T_b(t_p)$ and $0\le l,p\le m_*$ with $\iota(l+p-m_*)\le j$, we have
$\sum_{n\in\mathcal N_X} \widehat f_{i,j}(n+a_i)A_{i,H}(n)A_{i,K}(n)=D_X(\widehat\nu_j\int HK+o(1))$.
\end{lemma}
\begin{proof}
Fix $i$ and expand a pair of products as in Definition~\ref{def:selberg_factors}.
For $u\ne i$ let $d_u,e_u$ be its two divisors and $l_u$ their least common multiple.
The M\"obius factors and Definition~\ref{def:progression} force the $l_u$ to be squarefree and coprime to $W_X$.
They are pairwise coprime since a common prime would divide a fixed nonzero difference of shifts, whose prime factors divide $W_X$ for large $X$.

The modulus is $q:=W_X\prod_{u\ne i}l_u$.
The prime lists of $\prod_{u\ne i}d_u$ and $\prod_{u\ne i}e_u$ fit their respective boxes.
Thus $q\in\mathcal Q_0^*(d_j^+)$ by Lemma~\ref{lem:two_boxes}, as required in Lemma~\ref{lem:seven}.

The class of $n+a_i$ is $\nu_X+a_i$ modulo $W_X$ and $a_i-a_u$ modulo $l_u$.
These are precisely choices of Definition~\ref{def:shifted_lists}.
Each prime of $q/W_X$ has at most $3(k-1)$ assignments, choosing $u$ and membership on the first side, the second side or both.
Since the factors are bounded, the sum of absolute coefficients at $q$ is $O(\tau(q)^D)$ for some fixed $D$.
Lemma~\ref{lem:seven} gives total discrepancy $O_A(X(\log X)^{-A})$ for every fixed $A>0$.
Taking $A=k+2$ gives $o(D_X)$ by Definition~\ref{def:scale} and Lemma~\ref{lem:scale_growth}, since $\xi_X\le\log X$.

In the mean we may remove the condition $(m,q)=1$ at a total cost $o(D_X)$.
Indeed $\widehat f_{i,j}$ is bounded uniformly in $X$.
Every offending prime $p\mid q$ is above $X^{0.0598}$ by Lemma~\ref{lem:seven} and below $X^{0.1127}$ by Lemma~\ref{lem:padding}.
There are $O(X/p)$ multiples of $p$ in the shifted interval.
Writing $q=pr$ gives an error
\[
 \ll X\sum_{p>X^{0.0598}}\frac{1}{p(p-1)}
      \sum_{r\le X}\frac{\tau(r)^D}{\varphi(r)}
 \ll X^{1-0.0598}(\log X)^{O_D(1)}
 =o(D_X),
\]
where the first step follows from squarefreeness and the coefficient bound, the second step follows from the integral test and Lemma~\ref{lem:divisor_moments} by dyadic summation, and the third step follows from Definition~\ref{def:scale}.

Thus the main term has the common factor $\sum_m \widehat f_{i,j}(m)/\varphi(W_X)$, leaving the divisor sums with denominators $\prod_{u\ne i}\varphi(l_u)$.
The coprimality conditions are exactly those of Definition~\ref{def:coprime_sum}.
By Lemma~\ref{lem:selberg_totient} with $r=b$, the sum over product pairs gives $\xi_X^{-b}(\int HK+o(1))$.
Indeed the mixed derivatives of the two primitives are $(-1)^bH$ and $(-1)^bK$.
The mass formula for $\widehat f_{i,j}$ and the identity $X\xi_X^{-b}/(\varphi(W_X)\log X)=D_X$ prove the result.
\end{proof}

\begin{lemma}\label{lem:fine_moment}
For $-m\le w\le m$ and $\iota(w)\le j_k(c)$, the conclusion of Lemma~\ref{lem:signed_moment} holds with $f^\circ_{i,w}$ and $\nu^\circ_w$ under the condition $l+p-m\le w$ in place of $\iota(l+p-m)\le j$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:two_boxes} gives membership in $\mathcal Q_0^*(d^\circ_w)$ since the two padded lists have combined length at most $b_{l+p-m}^\circ\le b_w^\circ<d^\circ_w$.
The other bounds on the prime factors in that proof hold with this same level.
Repeat the proof of Lemma~\ref{lem:signed_moment} using Lemma~\ref{lem:fine_strip}.
\end{proof}

\begin{lemma}\label{lem:upper_marginal}
For $d\in\mathcal D_k$ put $g_{i,d}^*:=\pi_{a_i}+\sum_{j=1705}^{d}G^\dagger_{a_i,d,j}$.
For $H=\sum_{l=0}^{ m_d^+}v_l H_l$ with $H_l\in\mathcal T_b(t_l)$ and $v_l\in\mathbb R$, we have
\[
 \limsup_{X\to\infty}D_X^{-1}\sum_{n\in\mathcal N_X}
 g_{i,d}^*(n+a_i)A_{i,H}(n)^2\le\nu_d^+\|H\|_2^2 .
\]
\end{lemma}
\begin{proof}
For $l,p\le m_d^+$ we have $\iota(l+p-m_*)\le d$.
Thus Lemma~\ref{lem:two_boxes} applies to each pair $H_l,H_p$ with $j=d$.
The majorant is uniformly bounded since there are at most $15$ positions.
Lemmas~\ref{lem:majorant}, \ref{lem:affine_upper} and~\ref{lem:end_signed} supply the distribution estimate, the mass and the lower bound on the prime factors in the proof of Lemma~\ref{lem:signed_moment}.
We have
\[
\begin{aligned}
 D_X^{-1}\sum_{n\in\mathcal N_X}g_{i,d}^*(n+a_i)A_{i,H}(n)^2
 &\le D_X^{-1}\sum_{n\in\mathcal N_X}g_{a_i,d}(n+a_i)A_{i,H}(n)^2\\
 &=\nu_d^+\sum_{l,p}v_lv_p\int H_lH_p+o(1)\\
 &=\nu_d^+\|H\|_2^2+o(1),
\end{aligned}
\]
where the first step follows from the pointwise bound of Lemma~\ref{lem:upper_chain} and nonnegativity of the square, the second step follows by applying the proof of Lemma~\ref{lem:signed_moment} to each term of the expansion, and the third step follows by bilinearity.
Take the upper limit.
\end{proof}

\subsection{The prime score}

\begin{definition}\label{def:pieces}
Put $V(x):=F(x/\lambda)$ for $F$ in Definition~\ref{def:restriction}.
For $1\le i\le k$ and $0\le j<m_*$ put
\[
 H_{i,j}(x):=M_iV(x)\ind_{\{x/\lambda\notin E\}}\ind_{\{S(x/\lambda)\in I_j\}}.
\]
Put $H_{i,m_*}:=M_iV-\sum_{j<m_*}H_{i,j}$.
\end{definition}

\begin{lemma}\label{lem:approximation}
There are $U\in\mathcal T_k(1)$ and $B_{i,j}\in\mathcal T_b(t_j)$ with $\sum_j B_{i,j}=M_iU$ for every $i$ such that
$\|U-V\|_2+\sum_{i,j}\|B_{i,j}-H_{i,j}\|_2$ is arbitrarily small.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:fibres}, $V$ vanishes off $\lambda R_k(1)$ and $H_{i,j}$ vanishes off $\lambda R_b(t_j)$ for $j<m_*$.
Partition $[0,\lambda T]^n$ into finitely many boxes with sides shorter than $\eta$.
If a box meets $\lambda R_n(t)$ at $\lambda y$, then its upper endpoint vector is allowed at $t$ by Definition~\ref{def:boxes}.
Lemma~\ref{lem:box_density} on each such box gives the approximations $U,B_{i,j}$ for $j<m_*$.

Deleting a coordinate can only decrease the sums in Definition~\ref{def:restriction}.
Thus $M_iU\in\mathcal T_b(1)$.
Since $R_b(t_j)\subseteq R_b(1)$, we may put $B_{i,m_*}:=M_iU-\sum_{j<m_*}B_{i,j}$.
Cauchy--Schwarz on each fibre gives $\|M_iU-M_iV\|_2\le(\lambda T)^{1/2}\|U-V\|_2$.
The triangle inequality now proves the assertion.
\end{proof}

\begin{lemma}\label{lem:square}
Use Definition~\ref{def:price}.
For $0\le u\le u_*$ let $E_u$ be the subspace of $\mathbb R^{m+1}$ supported on $0\le l\le m-4u$.
Let $L$ be real symmetric and $y_0,\ldots,y_m\ge0$.
Suppose for every $u$ and $v\in E_u$ we have
\[
 \sum_{l=0}^{m-4u}r_{l,u}y_lv_l^2
 \le v^\top L v\le
 \sum_{l=0}^{m-4u}\kappa_{l,u}y_lv_l^2.
\]
For the vector $\mathbf e$ of all ones we have $\mathbf e^\top L\mathbf e\ge\sum_{l=0}^m p_l y_l$.
\end{lemma}
\begin{proof}
We show by decreasing induction on $u$ that $v^\top L v\ge\sum_{l=0}^{m-4u}p_{l,u}y_lv_l^2$ for every $v\in E_u$.
At $u=u_*$ this follows from the lower bound since $x_{u_*}=1$.
Fix $u<u_*$, put $d_l:=\kappa_{l,u}$ and define
\[
 R_u(v):=\sum_{l=0}^{m-4u}d_ly_lv_l^2-v^\top L v.
\]
The upper bound makes $R_u$ a nonnegative quadratic form on $E_u$ and hence convex.
For $v\in E_u$ take $w\in E_u$ and $w'\in E_{u+1}$ given by
\[
 w_l:=\frac{v_l}{H_{l,u}(d_l-r_{l,u})}\quad(l\le m-4u),\qquad
 w'_l:=\frac{v_l}{H_{l,u}(d_l-p_{l,u+1})}\quad(l\le m-4(u+1)).
\]
We have $v=x_uw+(1-x_u)w'$ by Definition~\ref{def:price}, also for $m-4(u+1)<l\le m-4u$ since $w'_l=0$ there.
Thus
\[
\begin{aligned}
 R_u(v)
 &\le x_uR_u(w)+(1-x_u)R_u(w')\\
 &\le x_u\sum_{l=0}^{m-4u}(d_l-r_{l,u})y_lw_l^2+(1-x_u)R_u(w')\\
 &\le x_u\sum_{l=0}^{m-4u}(d_l-r_{l,u})y_lw_l^2
 +(1-x_u)\sum_{l=0}^{m-4(u+1)}(d_l-p_{l,u+1})y_l(w'_l)^2\\
 &=\sum_{l=0}^{m-4u}y_lv_l^2/H_{l,u},
\end{aligned}
\]
where the first step follows from convexity, the second step follows from the assumed lower bound on $E_u$, the third step follows from the induction hypothesis on $E_{u+1}$, and the fourth step follows by substituting $w,w'$ and collecting terms in $H_{l,u}$.
Subtracting from $\sum_{l=0}^{m-4u}d_ly_lv_l^2$ and rounding down gives the induction step.
Taking $u=0$ and $v=\mathbf e$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:score_limit}
Take any sequence of approximations of Lemma~\ref{lem:approximation} with errors tending to zero.
For all sufficiently close approximations $w_U\in\mathcal W(\mathcal H)$, and along this sequence
\[
 \liminf_{U\to V}P(w_U)\ge \lambda\frac{I(F_0)}{I(F)}\sum_j p_j Q_j^*.
\]
\end{lemma}
\begin{proof}
We have $\|V\|_2^2=\lambda^k I(F)>0$ by Lemma~\ref{lem:restricted}.
Thus for all sufficiently close approximations Lemma~\ref{lem:weight_mass} gives the first assertion.
Fix one such approximation before sending $X$ to infinity.
Put $m:=m_*$ and write $E_u$ for the subspaces of Lemma~\ref{lem:square}.
For each $i$ and $0\le l,p\le m$ put
\[
 R_{i,X}(l,p):=D_X^{-1}\sum_{n\in\mathcal N_X}\pi_{a_i}(n+a_i)
 A_{i,B_{i,l}}(n)A_{i,B_{i,p}}(n).
\]
Put $\omega_u:=m-8u$.
For $-m\le w\le\omega_u$ define $L_{i,w,X}^{(u)}$ on $E_u$ by replacing $\pi_{a_i}$ by $f^\circ_{i,w}(c(u))$ in this expression.
These tests are available since $\iota(w)\le\iota(\omega_u)=J_u\le j_k(c(u))$.
Take $d\in\mathcal D_k$ and $m_d^+$ as in Definition~\ref{def:price}.
For $1705\le j\le d$ define $Z_{i,d,j,X}(l,p)$ for $l,p\le m_d^+$ by replacing $\pi_{a_i}$ by $G^\dagger_{a_i,d,j}$.
Set its other entries to zero.
Let $Y_i(U)$ denote the Gram matrix of the functions $B_{i,l}$ in $L^2$.
For $l+p-m\le w$ in the first identity and $\iota(l+p-m)\le j$ in the second, we have
\[
\begin{aligned}
 L_{i,w,X}^{(u)}(l,p)&=\nu^\circ_w(c(u))Y_i(U)(l,p)+o(1) &&(-m\le w\le\omega_u,\ l,p\le m-4u),\\
 Z_{i,d,j,X}(l,p)&=\mu^\dagger_{d,j}Y_i(U)(l,p)+o(1) &&(1705\le j\le d,\ l,p\le m_d^+).
\end{aligned}
\]
The first identity follows from Lemma~\ref{lem:fine_moment}.
The proof of Lemma~\ref{lem:signed_moment} gives the second identity since $G^\dagger_{a_i,d,j}$ is uniformly bounded, all prime factors on its support exceed $X^{0.0598}$, and Lemma~\ref{lem:upper_chain} gives the required distribution and mass.
For $l,p\le m-4u$ we have $l+p-m\le l-4u\le\omega_u$.
Thus every entry of $L_{i,\omega_u,X}^{(u)}$ on $E_u$ is determined.

The matrices $R_{i,X}$ and $Z_{i,d,j,X}$ are positive semidefinite.
Apply Lemma~\ref{lem:upper_marginal} with $d=j_{\max}$ to bound every diagonal entry of $R_{i,X}$.
For each $d$ apply the same lemma to $B_{i,l}$ with $l\le m_d^+$ to bound the diagonal entries of $Z_{i,d,j,X}$ on this range.
All other entries on its diagonal vanish.
Thus all entries of these matrices are bounded.
On $E_u$ the differences
\[
 R_{i,X}|_{E_u}-L_{i,-m,X}^{(u)},\qquad
 L_{i,w-1,X}^{(u)}-L_{i,w,X}^{(u)}\quad(-m<w\le\omega_u)
\]
are positive semidefinite by Lemma~\ref{lem:fine_strip}.
Their sum is $R_{i,X}|_{E_u}-L_{i,\omega_u,X}^{(u)}$, which has bounded entries.
Each difference therefore has bounded diagonal entries and hence bounded entries.
This bounds all $L_{i,w,X}^{(u)}$ on their respective subspaces.
On primes in coordinate $i$ the corresponding divisor must equal one since the support exponents are below $0.1127$.
At this divisor the primitive is the primitive of $M_iU$, so $A_U(n)=\sum_l A_{i,B_{i,l}}(n)$ on those primes.
Take a subsequence realizing the lower limit in $P(w_U)$ and a further subsequence on which all these matrices converge.
Denote the limits by $R_i$, $L_{i,w}^{(u)}$ and $Z_{i,d,j}$, respectively.
Lemma~\ref{lem:weight_mass} and the identity on primes give
\[
 P(w_U)\|U\|_2^2=\sum_i\mathbf e^\top R_i\mathbf e .
\]
For every $d\in\mathcal D_k$ we have, on the subspace supported on $0\le l\le m_d^+$,
\[
 R_i+\sum_{j=1705}^{d}Z_{i,d,j}\preceq \nu_d^+ Y_i(U)
\]
by Lemma~\ref{lem:upper_marginal}.

Let the approximation error tend to zero along a subsequence realizing the lower limit in the statement.
The Gram matrices converge by Cauchy--Schwarz to $Y_i:=\operatorname{diag}(y_{i,0},\ldots,y_{i,m})$ with $y_{i,l}:=\|H_{i,l}\|_2^2$, since the limiting pieces have disjoint supports.
Taking $d=j_{\max}$ bounds $R_i$ on the whole space.
Each $Z_{i,d,j}$ is bounded on its subspace by $C_dY_i(U)$ and is zero on the other rows and columns.
On $E_u$ we have
\[
 \nu^\circ_{\omega_u}(c(u))Y_i(U)|_{E_u}=L_{i,\omega_u}^{(u)}
 \preceq L_{i,w}^{(u)}\preceq R_i|_{E_u},
\]
where the first step follows from the formula for all entries at $\omega_u$, and the second and third steps follow from the positive semidefinite differences.
Thus these matrices are uniformly bounded.
Pass to a further subsequence on which all the matrices converge.
Write $R_i^*$ and $Z_{i,d,j}^*$ for the limits of $R_i$ and $Z_{i,d,j}$ and $D_{i,w}^{(u)}$ for the limit of $L_{i,w-1}^{(u)}-L_{i,w}^{(u)}$.

Fix $v\in E_u$, put $c:=c(u)$ and restrict to indices $0\le l,p\le m-4u$.
We have
\[
 R_i^*|_{E_u}\succeq\nu^\circ_{\omega_u}(c)Y_i|_{E_u}+\sum_{w=1-m}^{\omega_u}D_{i,w}^{(u)}
\]
by taking the limit of $R_i|_{E_u}\succeq L_{i,-m}^{(u)}$ and telescoping.
For $l-4u<w$ we have $l+p-m\le w-1$.
Hence row $l$ of $D_{i,w}^{(u)}$ equals that of $(\nu^\circ_{w-1}(c)-\nu^\circ_w(c))Y_i$ on $E_u$.
In particular all off-diagonal entries of these rows vanish.
The remaining principal submatrix is positive semidefinite.
We obtain
\[
\begin{aligned}
 v^\top R_i^*v
 &\ge\sum_{l=0}^{m-4u}(\nu^\circ_{\omega_u}(c)+\sum_{w=l-4u+1}^{\omega_u}(\nu^\circ_{w-1}(c)-\nu^\circ_w(c)))y_{i,l}v_l^2\\
 &=\sum_{l=0}^{m-4u}\nu^\circ_{l-4u}(c)y_{i,l}v_l^2
 \ge\sum_{l=0}^{m-4u}r_{l,u}y_{i,l}v_l^2,
\end{aligned}
\]
where the first step follows by keeping the prescribed rows of each difference, the second step follows by telescoping, and the third step follows from Lemma~\ref{lem:fine_strip} and Definition~\ref{def:price}.

Put $d:=d(u)$, so that $m-4u\le m_d^+$ by Definition~\ref{def:price}.
For $1705\le j\le d$ and $h(l,u)\le j$ we have $\iota(l+p-m)\le j$.
Thus row $l$ of the restriction of $Z_{i,d,j}^*$ equals that of $\mu^\dagger_{d,j}Y_i$.
Again the remaining principal submatrix is positive semidefinite.
We have
\[
\begin{aligned}
 v^\top R_i^* v
 &\le \nu_d^+ v^\top Y_i v-\sum_{j=1705}^{d}v^\top Z_{i,d,j}^*v\\
 &\le\sum_{l=0}^{m-4u}(\nu_d^+-\sum_{j=\max(1705,h(l,u))}^{d}\mu^\dagger_{d,j})y_{i,l}v_l^2\\
 &\le\sum_{l=0}^{m-4u}\kappa_{l,u}y_{i,l}v_l^2,
\end{aligned}
\]
where the first step follows by taking limits in the upper bound for $R_i$ on the indicated subspace, the second step follows by keeping the prescribed rows of $Z_{i,d,j}^*$, and the third step follows by Lemma~\ref{lem:upper_chain} and Definition~\ref{def:price}.
The matrix $R_i^*$ is the same for all $u$, since the prime indicator is independent of $c$ and we took common subsequences for the finitely many choices.
Applying Lemma~\ref{lem:square} to $R_i^*$ and summing over $i$ gives the lower bound $\sum_{i,l}p_l\|H_{i,l}\|_2^2$ before division by $\|V\|_2^2$.
By Definition~\ref{def:pieces} we have $M_iV(x)=\lambda M_iF(x/\lambda)$.
Scaling the remaining $b$ coordinates gives $\sum_i\|H_{i,l}\|_2^2=\lambda^{b+2}I(F_0)Q_l^*$ for every $l$, including the last by Definition~\ref{def:restricted_quotient}.
Division gives the assertion.
\end{proof}

\begin{lemma}\label{lem:prime_score_small}
For every admissible $1922$-tuple there exists $w\in\mathcal W(\mathcal H)$ with $P(w)>2.00006743$.
\end{lemma}
\begin{proof}
Take the approximations of Lemma~\ref{lem:approximation}.
We have
\[
\begin{aligned}
 \liminf_{U\to V}P(w_U)
 &\ge\lambda\frac{I(F_0)}{I(F)}\sum_{j=0}^{m_*}p_j Q_j^*\\
 &\ge\lambda\sum_{j=0}^{m_*}p_j Q_j^*\\
 &>\lambda(\sum_{j=0}^{m_*}p_jQ_j-10^{-9})\\
 &>0.2713925(7.3696488934-10^{-9})\\
 &=2.000067437030667,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:score_limit}, the second follows from $I(F_0)\ge I(F)>0$ and positivity of the sum in Lemma~\ref{lem:restricted}, the third follows from the error bound of that lemma, the fourth follows from Lemma~\ref{lem:numerators}, and the last follows by multiplication.
Choose one sufficiently close approximation.
\end{proof}

\subsection{An enlarged support for the pair estimate}

In the rest of this section take $k:=1932$ and $b:=1931$.

\begin{lemma}\label{lem:inverse_bilinear}
Let $D,E,R\ge1$ be at most $X^2$ and let $m,n$ be fixed positive integers.
For $R\le Q<2R$ and any nonzero integer $h$, let $B_Q(h)$ be the supremum of
\[
 |\sum_{d\sim D,\,e\sim E,\,(de,Q)=1}
   a_d b_e \exp(2\pi i hc\bar d\bar e/Q)|
\]
over $(c,Q)=1$ and complex coefficients bounded by one, where bars denote inverses modulo $Q$ and $d\sim D$ means $D\le d<2D$.
For $H\ge1$ we have
\[
 \sum_{Q\sim R}\sum_{1\le |h|\le H}B_Q(h)
 \le HRDE X^{o(1)}
 (\frac{R}{\min(D^m,R)\min(E^n,R)})^{1/(2mn)} .
\]
\end{lemma}
\begin{proof}
Let $J_m(Q,D)$ count $2m$ integers in $[D,2D)$ coprime to $Q$, with the sum of the first $m$ inverses equal to the sum of the last $m$ inverses modulo $Q$.
Then
\[
 \sum_{Q\sim R}J_m(Q,D)\le X^{o(1)}(RD^m+D^{2m}).
\]
Indeed if the corresponding sums of rational reciprocals differ, $Q$ divides a nonzero integer of size at most $X^{O_m(1)}$ after clearing denominators.
If the sums agree, each prime power occurring to maximal exponent among the denominators occurs at least twice, by clearing with the least common multiple and reducing modulo the prime.
Thus the square of the least common multiple divides the product of the $2m$ denominators.
It is enough to choose this least common multiple up to $(2D)^m$ and then choose divisors of it.
Both bounds follow from the divisor bound.

For fixed coefficients first apply H\"older in $d$ with exponent $n$, then in the resulting $n$ variables $e$ with exponent $m$.
Before each expansion multiply each inner sum by a unit complex number making it nonnegative.
Thus for the original absolute value $B$,
\[
 B^{mn}\ll_{m,n} D^{(n-1)m} E^{n(m-1)}
 |\sum_{u,v\bmod Q} A(u)C(v)\exp(2\pi i hcuv/Q)| ,
\]
where $A,C$ group the resulting coefficients of modulus at most one according to the sums of $m$ inverses of the $d$ variables and $n$ inverses of the $e$ variables, respectively.
Their squared norms are bounded by $J_m(Q,D)$ and $J_n(Q,E)$.
The matrix has operator norm at most $(Q(h,Q))^{1/2}$ by additive orthogonality.
Hence
\[
 B_Q(h)\ll_{m,n} DE
 (\frac{Q(h,Q)J_m(Q,D)J_n(Q,E)}{D^{2m}E^{2n}})^{1/(2mn)} .
\]
Sum first in $h$, using $\sum_{1\le|h|\le H}(h,Q)^{1/(2mn)}\le2H\tau(Q)$ by summing over divisors.
H\"older in $Q$ with the two moment bounds gives the claim.
\end{proof}

\begin{definition}\label{def:pair_radius}
For $1/3\le s\le1$, $1\le z\le2.2$, put
\[
 \begin{aligned}
 L(s)&:=(2s-1)^2(1+0.22\ind_{s<1/2}),\\
 B(s)&:=0.00424(1-L(s))(1-0.031L(s)),\\
 b(s,z)&:=(1.3z-0.3)B(s),\qquad D(s,z):=0.228z+b(s,z).
 \end{aligned}
\]
For $a,c,q\ge0$ and positive integers $m,n$ put
\[
 \sigma_{mn}(a,c,q):=\frac{\min(ma,q)+\min(nc,q)-q}{2mn}.
\]
\end{definition}

\begin{lemma}\label{lem:pair_polynomial}
Take $s,t\in[1/3,1]$, $z,w\in[1,2.2]$ and write
\[
 \begin{aligned}
 D&:=D(s,z),\quad E:=D(t,w),\quad a:=sD,\quad e:=tE,\quad H:=(D+E)/2,\\
 \tau&:=b(s,z)+b(t,w),\qquad J:=a+e+3.264\tau,\\
 U&:=H+(a-e)(a+e-H)/J,\qquad V:=1+\tau-U .
 \end{aligned}
\]
Then $a\le U<2V$ and
\[
 a(U-a)(4V^2-U^2)\ge8\tau V^3 .
\]
\end{lemma}
\begin{proof}
The following coefficient check uses rational arithmetic.
Set $C:=JU$, $R:=JV$ and expand
\[
 C-aJ,\qquad 2R-C,\qquad a(C-aJ)(4R^2-C^2)-8\tau R^3 .
\]
Their degree vectors in $s,t,z,w$ are bounded by $(9,10,2,2)$, $(10,10,2,2)$ and $(34,34,7,7)$ respectively.
Take the two intervals $[1/3,1/2]$, $[1/2,1]$ separately for each of $s,t$.
For each variable with interval $[l,r]$ and degree bound $m$, replace each monomial $x^j$ by
$(l+rX)^j(1+X)^{m-j}$ using a separate variable $X$.
The second polynomial has strictly positive coefficients and the first has nonnegative coefficients.
For the third the only negative coefficients occur for both $s,t$ in the second interval and powers zero in both new variables for $z,w$.
There are $131$ of these.
For this constant coefficient in the latter two variables set $z=w=1$ in the original polynomial and repeat the check on the sixteen products of intervals $[j/8,(j+1)/8]$, $4\le j<8$, for $s,t$.
All resulting coefficients are nonnegative.
These tests give the signs on the closed intervals by dividing by the positive powers of $1+X$ and taking limits at the right endpoints.
\end{proof}

\begin{lemma}\label{lem:pair_balance}
Use the notation of Lemma~\ref{lem:pair_polynomial}.
If $F\ge U$, $q:=1+\tau-F\ge2\tau$, some positive integers $m,n$ satisfy
\[
 \sigma_{mn}(a,F-a,q)\ge\tau.
\]
\end{lemma}
\begin{proof}
Write $c:=F-a$, $P:=ac$ and $P_0:=a(U-a)$.
If $\tau=0$ the result follows by taking sufficiently large $m,n$, with $q=0$ immediate.
Otherwise
\[
 P_0\ge\frac{2\tau V}{1-U^2/(4V^2)}\ge2\tau U ,
\]
where the first step follows from Lemma~\ref{lem:pair_polynomial} and the second follows from $r(1-r^2/4)\le1$ for $0\le r\le2$ with $r:=U/V$.
Thus both $a,c\ge2\tau$.
If $\max(a,c)\ge q$ take $m=n=1$.

In the remaining case define $m:=\lfloor q/a\rfloor$, $n:=\lfloor q/c\rfloor$, $u:=q/a-m$ and $v:=q/c-n$.
The maximum of $\sigma$ for $(m,n),(m+1,1),(1,n+1)$ is
\[
 \frac P{2q}(1-\min\{uv/(mn),(1-u)/(m+1),(1-v)/(n+1)\}).
\]
The minimum is at most $\delta:=1/((m+1)(n+1))$.
Indeed if the second and third entries exceed $\delta$ then $u<n/(n+1)$ and $v<m/(m+1)$.
In particular $\delta\le1/4$ and $\delta\le P/q^2$.
For $P\ge q^2/3$ the maximum is at least $q/8>\tau$ since $3q\ge1+\tau$ and $\tau<0.022$.
For $P<q^2/3$ it is at least
\[
 \frac{P}{2q}(1-P/q^2)
 \ge\frac{P_0}{2V}(1-P_0/V^2)
 \ge\tau ,
\]
where the first step follows by monotonicity in each argument for $P\le q^2/3$, with $P\ge P_0$ and $q\le V$, and the second follows from $P_0\le U^2/4$ and Lemma~\ref{lem:pair_polynomial}.
\end{proof}

\subsection{Divisor coefficients for a prime pair}

\begin{definition}\label{def:pair_basis}
Below $\ell(d):=\log_X d$, and $\mathcal S_X$ denotes the squarefree positive integers coprime to $W_X$.
For $r\in\mathcal S_X$ put
\[
 \gamma(r):=\frac1{\xi_X\varphi(r)},\qquad
 Y_r(m):=\prod_{p\mid r}(1-p\ind_{p\mid m}).
\]
For a real function $H$ on $\mathcal S_X^k$ supported in $[1,X]^k$ define
\[
 Z_H(n):=\sum_{r\in\mathcal S_X^k}H(r)\prod_j\gamma(r_j)Y_{r_j}(n+a_j).
\]
\end{definition}

\begin{lemma}\label{lem:pair_basis}
The measures placing mass $\gamma(r)$ at $\ell(r)$ converge on $[0,1]$ to Lebesgue measure.
On the progression of Definition~\ref{def:progression}, for $F$ as in Definition~\ref{def:selberg_factors} supported in $[0,1]$ we have
\[
 \Lambda_{F,X}(n+a_j)=\sum_{r\in\mathcal S_X}\gamma(r)H_F(r)Y_r(n+a_j)
\]
with $H_F(r)=0$ for $r>X$ and $H_F(r)=-F'(\ell(r))+o(1)$ uniformly.
For uniformly bounded real $H,K$ of Definition~\ref{def:pair_basis}, the contribution to the expansion of $Z_H Z_K$ obtained by taking the complete residue means on this progression, multiplied by $X/W_X$, is
\[
 D_X(\sum_{r\in\mathcal S_X^k} H(r)K(r)\prod_j\gamma(r_j)+o(1)).
\]
\end{lemma}
\begin{proof}
On integers coprime to $W_X$, $\mu^2(r)/\varphi(r)$ is the Dirichlet convolution of $1/r$ with the multiplicative function $g$ given by
$g(p):=1/(p(p-1))$, $g(p^2):=-g(p)$ and $g(p^j):=0$ for $j\ge3$.
Its series is absolutely convergent even with a factor $1+\log r$, and $\sum_{(r,W_X)=1}g(r)=1$.
The harmonic sum up to $Y\ge1$ on integers coprime to $W_X$ is
$\varphi(W_X)\log Y/W_X+O(\tau(W_X)\log(2W_X))$ by inclusion and exclusion over the divisors of $W_X$.
Convolution up to $X^t$ for $0\le t\le1$ gives the measure assertion, since this error is $o(\xi_X)$ by Lemma~\ref{lem:scale_growth}.

For $d\in\mathcal S_X$ expand $d\ind_{d\mid m}=\sum_{r\mid d}\mu(r)Y_r(m)$.
This gives
\[
 H_F(r):=\xi_X\frac{\varphi(r)}r
 \sum_{(h,rW_X)=1}\frac{\mu(h)}h F(\ell(r)+\ell(h)).
\]
Extend $f(v):=e^v F(v)$ from the half-line to a compactly supported $C^6$ function on $\mathbb R$.
Use Fourier inversion with $\widehat f(t):=\int f(v)e^{-2\pi i t v}\,\d v$.
For $z:=1-2\pi i t$ the resulting integrand for $H_F(r)$ is
\[
 \widehat f(t)e^{-z\ell(r)}
 \frac{\log X}{\zeta(1+z/\log X)}
 \prod_{p\mid rW_X}\frac{1-1/p}{1-p^{-1-z/\log X}} .
\]
The product has modulus at most one and tends uniformly to one for bounded $t$ and $r\le X$.
Indeed $\sum_{p\mid rW_X}(\log p)/(p-1)=o(\log X)$ uniformly by separating at $\sqrt{\log X}$.
The zeta quotient tends to $z$ and is $O(|z|)$ for $|t|\le\sqrt{\log X}$ by the simple pole with residue one.
Elsewhere it is $O((\log X)^2)$ by absolute convergence.
The decay $\widehat f(t)\ll(1+|t|)^{-6}$ now gives $-F'(\ell(r))+o(1)$ uniformly by differentiation in Fourier inversion.

For the last assertion take complete means prime by prime.
All primes considered are outside $W_X$ and the shifts are distinct modulo every such prime for large $X$.
If $p$ occurs once at each of $u$ positions and twice at each of $v$ positions in the two index vectors together, its mean is $1-u+(p-2)v$.
For the diagonal form in the statement the corresponding local value is $\ind_{u=0}(p-1)^v$.
The values agree for $u+v\le1$.
With weight $(p-1)^{-u-2v}$ the total absolute difference over all other choices is $O_k(p^{-2})$.
For either expression the sum of weighted absolute local values is $1+k/(p-1)+O_k(p^{-2})$.
Thus the absolute error $E_*$ before the factors $\xi_X^{-2k}$ and $X/W_X$ satisfies
\[
 E_*\ll_k \prod_{\substack{p\le X\\p\nmid W_X}}(1-1/p)^{-k}
 \sum_{p\nmid W_X}p^{-2}=o(\xi_X^k),
\]
where the product estimate follows by comparing with the Euler product at $1+1/\log X$ using $\sum_{p\le X}(\log p)/p=O(\log X)$.
The diagonal gives the stated formula.
\end{proof}

\begin{definition}\label{def:pair_masks}
Fix distinct positions $i,l$ and $0\le S<0.272$.
Write $d:=1/2-S$, $z:=d/0.228$ and $P^+(1):=1$, using $P^+$ for the largest prime factor.
For $r_i,r_l\in\mathcal S_X$ write $u,v$ for their lengths $\ell(r_i),\ell(r_l)$ in decreasing order.
Restrict to $u>v>0$, denote the coordinate of length $u$ by $j$ and put
\[
 R:=u+v,\qquad t:=u/R,\qquad y:=\ell(P^+(r_j))/R .
\]
Choose $s$ from $t$ and $\max(y,1/3)$ to maximize $B(s)$, with the first choice in case of equality.
When $z\ge2$ and $t>0.95$, always take $s:=t$.
Require
\[
 R<D(s,z).
\]
A mask is a finite disjoint union of boxes in $u,v,\ell(P^+(r_j))$ with $j$ fixed on each box.
We require the closure of each box to satisfy the strict conditions above with a single rule for choosing $s$ and with either $y<1/3$ or $y>1/3$ throughout.
The lower endpoint of the third interval can be zero.
Write $\Gamma_X(\mathcal B):=\sum_{(r_i,r_l)\in\mathcal B}\gamma(r_i)\gamma(r_l)$.
\end{definition}

\begin{lemma}\label{lem:pair_area}
For every $S$ of Definition~\ref{def:pair_masks} there exists a mask $\mathcal B$ with
\[
 \liminf_{X\to\infty}\Gamma_X(\mathcal B)>1.0342\,d^2/2 .
\]
\end{lemma}
\begin{proof}
In the limiting measure, for fixed $u,v$ the density of $y$ on $1/3<y<t$ is
\[
 h(t,y):=\frac{1-\log\max(1,t/y-1)}{y}.
\]
To see this, first count any prime factor of $r_j$ with length $p_0>R/3$.
Its factor in the measure is $1/(p-1)$, with $p_0=\ell(p)$.
By partial summation of the prime number theorem the limiting measure for this length away from zero is $\d p_0/p_0$.
The remaining factor has length $u-p_0$ with Lebesgue measure by Lemma~\ref{lem:pair_basis}.
At most one larger prime can occur.
Counting also such a prime gives the subtracted integral of $\d q_0/q_0$ from $p_0$ to $u-p_0$ when $u>2p_0$.
Repeated primes in these products cost $o(1)$ on compact sets with $R$ bounded below, by summing $(p-1)^{-2}$.
These product measure calculations apply first to regions bounded away from $R=0$ with boundary of measure zero, by rectangle approximation.
They give the density after substituting $p_0=Ry$.
The region $R$ near zero can be omitted at arbitrarily small cost by Lemma~\ref{lem:pair_basis}.
The remaining mass in a fibre has $y<1/3$, where only its total is needed.
Indeed the mass in $|y-1/3|<\epsilon$ tends to zero as $\epsilon$ tends to zero by the same single prime count.
Consequently the full limiting mass for $R<D(s,z)$ can be approached from below by masks.
For $y<1/3$ take boxes with third interval starting at zero.
More explicitly, one can first impose $R\ge\epsilon$ and $|y-1/3|\ge\epsilon$.
For the boxes below this cut, put the upper endpoint of the third interval just below one third of the minimum $R$ on each $u,v$ rectangle.
The lost width tends uniformly to zero with the mesh on $R\ge\epsilon$.
The single prime estimate controls the resulting loss, without any assumption of a density on $y<1/3$.
The switching boundaries in $u,v$ and in the part $y>1/3$ have measure zero by the formulas of Definition~\ref{def:pair_radius}.

First omit the exceptional choice at $t>0.95$.
With
\[
 f(s):=(1+B(s)/0.228)^2-1,\qquad g(t):=\max(f(t),f(1/3))
\]
put
\[
 I:=2\int_{1/2}^1 [g(t)+\int_{1/3}^t
 (\max(f(y),f(t))-g(t)) h(t,y)\,\d y]\,\d t .
\]
The limiting mass divided by $d^2/2$ is at least $1+(1.3-0.3/z)I$.
Indeed the Jacobian for $R,t$ is $R$, the two orders contribute equally, and the relative increase of the squared radial endpoint is at least $(1.3-0.3/z) f(s)$.

For clarity we give the integer calculation bounding $I$.
Take $n:=600$, $U:=10^{10}$, $v_i:=\lfloor U f(i/n)\rfloor$ for $n/3\le i\le n$ and $w_i:=\max(v_i,v_{n/3})$.
For $n/2\le i<n$ and $n/3\le j\le i$ put
\[
 \begin{aligned}
 c_{ij}&:=\max(v_{i+1},\min(v_j,v_{j+1}))-w_i-1,\\
 e_{ij}&:=
 \begin{cases}
 \lfloor c_{ij}/j\rfloor & c_{ij}\le0,\\
 \lfloor c_{ij}\min(j,3j-i-1)/(j(j+1))\rfloor & c_{ij}>0,\ j<i,\\
 0 &\text{otherwise}.
 \end{cases}
 \end{aligned}
\]
Then
\[
 I\ge\frac2{nU}\sum_{i=n/2}^{n-1}(w_{i+1}+\sum_{j=n/3}^i e_{ij})
 =\frac{51349724281}{1500000000000}>0.0342,
\]
where the first step follows by splitting $t,y$ into intervals of width $1/n$ and the second follows by the indicated integer sums.
On each cell $c_{ij}/U$ bounds the signed difference from below by monotonicity on either side of $1/2$.
The density is at most $n/j$ and at least $n\min(j,3j-i-1)/(j(j+1))$ by $\log x\le x-1$.
For the partial cell $j=i$ one may charge the whole negative part.

For $z\ge2$ the mass ratio before the exceptional choice exceeds $1+1.15\cdot0.0342$.
The choice at $t>0.95$ reduces it by at most
$0.1((1+1.17\cdot0.00424/0.228)^2-1)<0.0045$ since $z\le2.2$.
This still leaves a ratio above $1.0342$.
\end{proof}

\begin{definition}\label{def:pair_factor}
Use a mask $\mathcal B$ of Definition~\ref{def:pair_masks} and smooth factors $F_j$ for $j\notin\{i,l\}$ supported in $[0,s_j]$ with $\sum_{j\ne i,l}s_j=S$.
Set
\[
 C_{\mathcal B,F}(n):=\prod_{j\ne i,l}\Lambda_{F_j,X}(n+a_j)
 \sum_{(r_i,r_l)\in\mathcal B}\prod_{j\in\{i,l\}}\gamma(r_j)Y_{r_j}(n+a_j).
\]
Thus $C_{\mathcal B,F}=Z_H$ with $H(r):=\ind_{\mathcal B}(r_i,r_l)\prod_{j\ne i,l} H_{F_j}(r_j)$ on the progression.
\end{definition}

\begin{lemma}\label{lem:larger_pair}
For any two terms of Definition~\ref{def:pair_factor} with the same marked positions $i,l$, but possibly different masks, factors and $S$, we have
\[
 \sum_{n\in\mathcal N_X}Z_H(n)Z_K(n)
 =D_X(\sum_{r\in\mathcal S_X^k}H(r)K(r)\prod_j\gamma(r_j)+o(1)).
\]
\end{lemma}
\begin{proof}
First use a fixed smooth weight $\Phi(n/X)$ with $\Phi$ compactly supported in $(0,\infty)$ in place of the interval condition, retaining the progression modulo $W_X$.
It suffices to use one mask box on each side.
Write $d_j,e_j$ for the two divisor variables in position $j$.
For the mask coordinates expand $Y_r(m)=\sum_{h\mid r}\mu(h)h\ind_{h\mid m}$.
The coefficient from one of them, before the mask constraints are imposed, is
\[
 \mu(h)\frac{h}{\varphi(h)}\gamma(b),\qquad r=hb\in\mathcal S_X ,
\]
where $h$ stands for $d_j$ or $e_j$.
The four auxiliary integers $b$ can be fixed for the nonzero frequencies below, since each sum of their weights $\gamma(b)$ up to $X$ is bounded by Lemma~\ref{lem:pair_basis}.
All remaining coefficients are bounded by $X^{o(1)}$.

The least common multiples $[d_j,e_j]$ must be pairwise coprime and coprime to $W_X$ by Definition~\ref{def:progression} and the fixed nonzero shift differences.
There is one residue class modulo $M:=W_X\prod_j[d_j,e_j]$.
Poisson summation gives the zero frequency $X\int\Phi/M$.
Its sum is the complete mean in Lemma~\ref{lem:pair_basis} with multiplier $\int\Phi$.

Group all $d_j,e_j,g_j:=(d_j,e_j)$ and the largest prime factors of the two dominant mask variables in dyadic intervals.
Additional dyadic intervals for a factorization in those variables will be specified below.
Only $X^{o(1)}$ blocks are needed.
If there is no power saving for the other frequencies, fix the auxiliary integers and a block on a sequence with absolute contribution at least $X^{1-o(1)}$ after removing the four weights $\gamma(b)$.
Pass to a subsequence along which all the exponents, meaning logarithms to base $X$ of the dyadic endpoints and auxiliary integers, converge.
All exponents in the proof below refer to these limits.
Write $T$ for the exponent of $M$.
If $T<1$ the rapid decay of $\widehat\Phi(hX/M)$ for $h\ne0$ suffices, so take $T\ge1$.

We describe the choices of factors in the dominant coordinate of each mask separately.
Use $R,t,y,s,z$ of Definition~\ref{def:pair_masks} for that side and put $D_0:=D(s,z)$.
All mask inequalities have strict slack on the closed box.
On adding the upper bounds $S+D_0$ on the two sides, the result is less than $1.022$.
In particular each deficiency $D_0-R$, each auxiliary exponent and each common exponent $\ell(g_j)$ is less than $0.022$.
Also the exponent of the dominant divisor after removal of its common divisor is at least $D_0/2-0.022$.
Indeed the total shortfall from the two bounds includes all the deficiencies $D_0-R$, the four auxiliary exponents and all common exponents.

For each side use the following rule for marking a factor of the dominant divisor after the common divisor has been removed.
The rule and the extra dyadic subdivisions are implemented before choosing the block and passing to the subsequence.
Group the marked factor in a dyadic interval as well.
\begin{itemize}
\item If $s=t$, mark the whole remaining divisor.
\item If $s=y>1/3$, mark its largest prime.
This prime has exponent $yR$, since $R/3>(0.228-0.022)/3>0.022$ and the largest prime therefore cannot be in the auxiliary or common factor.
\item In the remaining case $s=1/3$ and $y<1/3$.
Mark the shortest initial segment in decreasing prime order whose product has length at least $D_0/3$.
If it does not exist, mark the whole remaining divisor.
On the limiting block the threshold is attained since $D_0/2-0.022>D_0/3$.
Each prime has length below $D_0/3$.
Thus the marked length $a_0$ is in $[D_0/3,2D_0/3]$.
\end{itemize}
In the third case put $s':=a_0/D_0$ and in the first two put $s':=s$.
In all three $s'\le t$ and $D:=D(s',z)\ge D_0$.
In the third case these facts follow from $a_0\le tR$ and $B(s')\ge B(1/3)$ on $[1/3,2/3]$.
Use reference lengths $tD,(1-t)D$ in the dominant and other positions, with the marked part of reference length $a:=s'D$.
The reference marked part, the balance $(t-s')D$ and the other length each dominate the corresponding actual lengths after removal of the common factors.
For the third case the balance is at least $tD_0-a_0\ge tR-a_0$.

Let $\tau$ be the sum of the two bonuses $b(s',z)$ in these reference lengths.
Then $T_0:=1+\tau$ is the sum of all reference lengths, counting $S$ on each side as the total at the other positions.
We next select a coordinate $j\in\{i,l\}$ and two groups of factors there whose reference lengths $a,c$ give
\[
 \sigma_{mn}(a,c,T_0-a-c)\ge\tau
\]
for some fixed positive integers $m,n$.

If the dominant positions are opposite, use the notation of Lemma~\ref{lem:pair_polynomial} with the two new parameters $s'$ in place of $s,t$.
The two possible sums $F$ at the marked positions add to $D+E$.
The two values of $U$ obtained by exchanging the sides also add to $D+E$, so choose a position $j$ with $F\ge U$ and put its dominant side first.
Use the marked factor for the first group and all the rest at that position for the second group.
The complementary length is at least $0.228/2$ from the other dominant position alone.
Thus Lemma~\ref{lem:pair_balance} applies with $c=F-a$.

If both dominant positions agree, take that position and use the entire divisor from each side after removing the common part.
Write $a,c$ for their reference lengths.
For each side $S+(1-t)D\ge2b(s',z)$.
Indeed for $z<2$ we have $S>0.044$.
For $z\ge2$ and $t\le0.95$ we have $2b(s',z)<0.05d$.
For $z\ge2$ and $t>0.95$ we have $s'=t$ and $2b(t,z)\le0.18d(1-t)$.
Consequently $q:=T_0-a-c\ge2\tau$.
If $\max(a,c)\ge q$, use $m=n=1$ since $\min(a,c)\ge0.114$.
Otherwise $q>0.114$.
For this last case replace $s'$ by $1/2$ on both sides, allocating each increase in the bonus entirely to its dominant length.
Denote the new values by $D,E,\tau',a',c'$.
The complementary length $q$ is unchanged and exceeds $2\tau'$.
Now $a'\ge D/2$, $c'\ge E/2$.
Lemma~\ref{lem:pair_polynomial} with both parameters $1/2$ gives $U=(D+E)/2$.
If $\max(a',c')\ge q$ take $m=n=1$.
Otherwise $a'c'\ge DE/4$ and $q\le1+\tau'-(D+E)/2$, so the proof of Lemma~\ref{lem:pair_balance} with $P_0=DE/4$ gives the assertion for $a',c'$.
Restoring $a,c$ costs at most $(\tau'-\tau)/2$ in $\sigma_{mn}$ since its slopes in the lengths are at most $1/2$.

In either case put $Q:=M/[d_j,e_j]$, write $x,y_1$ for the actual group exponents, $g$ for the common exponent at $j$, and $q_1:=T-g-x-y_1$ for the exponent of $Q$.
Write $\Delta:=T_0-T$.
The reference exponents $a,c,T_0-a-c$ dominate $x,y_1,q_1$ respectively and the three differences sum to $\Delta+g$.
Moreover $\Delta>g$ by the strict slack of the masks.
It follows that
\[
 \sigma:=\sigma_{mn}(x,y_1,q_1)
 \ge\tau-(\Delta+g)/2>T-1,
\]
where the first step follows since the absolute slopes of $\sigma_{mn}$ in all three arguments are at most $1/2$, and the second follows from $\Delta>g$.

Fix all divisors outside $j$ and fix $g_j$.
Write $d_j=g_j L C_1$, $e_j=g_j C_2$ with the two groups $L$ and $C_1 C_2$, taking $C_1=1$ when the entire first side is used.
The coefficients separate between these two groups, apart from their mutual coprimality, at cost $X^{o(1)}$ in the sum of absolute coefficients.
We give the details.

Before separating any condition, retain separate dyadic ranges for the two group products $L$ and $C_1 C_2$.
These ranges can be inserted since the original dyadic ranges for $d_j,e_j,g_j,L$ already restrict both products to within fixed factors.
In a split, $L$ is the largest prime or the initial segment specified above.
In the latter case the threshold and failure of the shorter prefix to reach it are conditions on $L$ alone, using its smallest prime factor.
Enforce that every prime in $L$ exceeds every prime in $C_1$.
An interval condition on $LC_1$ also reduces to comparisons between integers depending on $L$ alone and integers depending on $C_1$ alone.
Each such comparison separates by the finite Fourier series of an interval modulo an integer larger than twice the range of differences.
All the integers are polynomially bounded in $X$, and the sum of the absolute Fourier coefficients is $O(\log X)$ by the geometric sum bound.
A largest prime condition on a product is a difference of products of upper bound indicators on its factors.
The squarefree conditions within each group and coprimality to the fixed factors can be retained separately.
The coprimality between $C_1,C_2$ is internal to the second group.
Use multiplicativity on the original range and continue the separated coefficients to the enlarged range before imposing mutual coprimality.
There are $X^{o(1)}$ representations of any given second group product by the divisor bound.
Thus the separated coefficients are bounded by $X^{o(1)}$.

Impose the mutual coprimality by M\"obius inversion with a common divisor $w$, writing $L=w d'$, $C_1C_2=w e'$ and continuing $[d_j,e_j]$ as $g_j w^2d'e'$.
Retain $(g_j w d'e',Q)=1$.
Let $c_0$ be the required residue class of $n+a_j$ modulo $Q$.
It is a unit by Definition~\ref{def:progression} and the fixed nonzero shift differences.
The terms of nonzero frequency $h$ are weighted by
\[
 \frac X M\widehat\Phi(hX/M)
 \exp(-2\pi i h a_j/M)
 \exp(2\pi i h c_0\overline{g_j w^2}\overline{d'}\overline{e'}/Q),
 \qquad M=Qg_j w^2d'e',
\]
where bars denote inverses modulo $Q$ and $\widehat\Phi(t):=\int\Phi(v)e^{-2\pi i tv}\,\d v$.
This follows since $(n+a_j)/(g_j w^2d'e')$ occupies the indicated residue class modulo $Q$.

Take $0<\epsilon<\sigma-(T-1)$ and truncate at $1\le|h|\le X^{T-1+\epsilon}$ by rapid decay.
By partial summation in $d',e'$ remove the factors preceding the final exponential at cost $X^{1-T+o(1)}$.
Their scaled first and mixed derivatives have this same bound on dyadic rectangles by rapid decay of $\widehat\Phi$ and its derivatives.
Group $w$ dyadically with exponent $v$ up to $o(1)$.
For each $Q$ there are $X^{o(1)}$ choices of all the outside divisors by the divisor bound.
Apply Lemma~\ref{lem:inverse_bilinear} with exponents $x-v,y_1-v,q_1$, using dyadic subdivisions and allowing arbitrary subintervals in the coefficients.
The saving is at least $\sigma-v$ by the slopes in the first two arguments of $\sigma_{mn}$.
Including the choices of $g_j,w$ and the frequencies, the contribution is bounded by
\[
 X^{1-T+g+v+T-1+\epsilon+q_1+x-v+y_1-v-\sigma+v+o(1)}
 =X^{T-\sigma+\epsilon+o(1)} .
\]
This contradicts the choice of the block.

For the interval $[X,2X)$ use the smooth estimate on the square of any fixed finite linear combination of these terms.
Squeeze the indicator between smooth functions with integrals arbitrarily close to one.
The normalized diagonal forms are bounded by Lemma~\ref{lem:pair_basis}, so the result follows by nonnegativity and polarization.
\end{proof}

\subsection{An upper bound for a prime pair}

\begin{definition}\label{def:double}
For distinct indices $1\le i,l\le k$ write $M_{il}U$ for the integral over both indicated coordinates.
For real $U\in L^2([0,\infty)^k)$ supported on $S\le0.28$ put
\[
 A_{\rm pair}:=1.0342,\qquad T_{il}(U):=\frac{2}{A_{\rm pair}}\int_{S(x)<1/2}\frac{(M_{il}U(x))^2}{(1/2-S(x))^2}\,\d x.
\]
Write $P_i(n):=\ind_{\mathbb P}(n+a_i)$.
\end{definition}

\begin{lemma}\label{lem:pair}
For $U\in\mathcal T_k(1)$ and $i\ne l$ we have
\[
 \limsup_{X\to\infty}D_X^{-1}\sum_{n\in\mathcal N_X}P_i(n)P_l(n)A_U(n)^2\le T_{il}(U).
\]
\end{lemma}
\begin{proof}
Put $G:=M_{il}U$ and $d(x):=1/2-S(x)$.
By Lemma~\ref{lem:padding}, $G$ is supported on $S(x)<0.272$.
Approximate $G$ in $L^2$ by $G_0:=\sum_B G_B$ on disjoint cells $B$ of a fine rectangular grid in these $k-2$ coordinates.
Here each $G_B$ is a finite sum of smooth products supported in its cell, and the sum $S_B$ of its upper endpoints is below $0.272$.
Such approximations follow by taking the cells inside this region and approximating rectangle indicators by products of smooth functions supported in their interiors.

For each cell take a mask $\mathcal B$ given by Lemma~\ref{lem:pair_area} with $S=S_B$.
Form $C_B$ by linearity from Definition~\ref{def:pair_factor} for the products of $G_B$, using as $F_j$ the integral of the corresponding factor from the argument to infinity.
Set $Z(n):=\sum_B C_B(n)/\Gamma_X(\mathcal B)$.
On prime pairs the two marked $Y_r$ are one since the mask lengths are less than one.
Hence $Z$ agrees there with the divisor sum on the other coordinates for the primitive of $G_0$.
By Lemmas~\ref{lem:larger_pair} and~\ref{lem:pair_basis},
\[
 D_X^{-1}\sum_{n\in\mathcal N_X}Z(n)^2
 =\sum_B\frac{\|G_B\|_2^2}{\Gamma_X(\mathcal B)}+o(1).
\]
Indeed the products of the functions $H_{F_j}$ differ uniformly from the corresponding products of the factors of $G_B$ by $o(1)$.
Distinct cells have disjoint support there, and the two marked coordinates contribute the mass of the mask for each diagonal cell.

For the error $E:=G-G_0$ take a smooth $h$ supported in $[0,0.05]$ with integral one.
Use the divisor sum for the primitive of $E(x)h(u)h(v)$, with $u,v$ at $i,l$.
Its squared norm divided by $D_X$ is $\|E\|_2^2\|h\|_2^4+o(1)$ by Lemma~\ref{lem:selberg_mass}, since $E$ has a product expansion with upper endpoints summing to less than $0.272$ in every term.
On prime pairs adding this sum to $Z$ gives $A_U$ exactly.
The triangle inequality and Lemma~\ref{lem:pair_area} therefore give
\[
 \limsup_{X\to\infty}
 (D_X^{-1}\sum_{n\in\mathcal N_X}P_i(n)P_l(n)A_U(n)^2)^{1/2}
 \le(\frac{2}{A_{\rm pair}}\sum_B\frac{\|G_B\|_2^2}{(1/2-S_B)^2})^{1/2}
 +\|E\|_2\|h\|_2^2 .
\]
Let the mesh and the approximation error tend to zero.
The cell denominators converge uniformly on their cells to $d(x)^2$ and stay bounded away from zero, giving the result.
\end{proof}

\begin{lemma}\label{lem:pair_cost}
Take $V$ as in Definition~\ref{def:pieces} and $\omega=(a,r)\in\mathcal R$.
For $c^*_\omega$ of Lemma~\ref{lem:pair_quotients} we have
\[
 \frac1{n_\omega}\sum_{(i,l)\in\mathcal P_\omega}\frac{T_{il}(V)}{\lambda^k I(F_0)}
 <\frac{5000}{5171}c^*_\omega.
\]
\end{lemma}
\begin{proof}
For $(i,l)\in\mathcal P_\omega$ and a vector $y$ in the remaining coordinates define $M_*(y)$ by restricting the double integral for $\mathcal M_{il}$ in Definition~\ref{def:two_moments} to $R_k(1)$ after insertion of $u,v$.
If $y\notin E$, inserting $u,v\in[0,T]$ can only increase each of the sums $Y$ in Definition~\ref{def:light_sums}.
Thus for $S(y)+u+v\le1$ the extended vector belongs to $R_k(1)$ by Definition~\ref{def:restriction}.
For $S(y)+u+v>1$ $D$ vanishes.
It follows that $M_*(y)=\mathcal M_{il}$ off $E$.
For the restriction to $E$ apply Cauchy--Schwarz to both inserted variables with the densities of Definition~\ref{def:insert}, as in Lemma~\ref{lem:restricted}.
Put $\ell:=\ell^{(a,r)}$ and $d_\lambda(s):=1/2-\lambda s$.
Then
\[
\begin{aligned}
 \E_\ell^\circ[\ind_{S\le1}M_*^2/d_\lambda(S)^2]
 &\le B_\omega+20(J_{a,0}(T)J_{r,0}(T))^2
 \E_*[\ind_E(1-38R)^2D^2]\\
 &<B_\omega+20\cdot0.0064^4\cdot1.4\cdot10^{-12}\\
 &<B_\omega+10^{-19},
\end{aligned}
\]
where the first step follows by separating $E$ and using $d_\lambda(s)^{-2}<20$ for $0\le s\le1$, the second step follows from Lemmas~\ref{lem:normalization} and~\ref{lem:edge_loss} for two omissions, and the third step follows by multiplication.
For $x=\lambda y$ we have
\[
 M_{il}V(x)=\lambda^2 M_*(y)\prod_{j\ne i,l}g^{(\epsilon_j)}(y_j).
\]
Indeed the two integrations contribute a factor $\lambda$ each.

With $A_{\rm pair}$ from Definition~\ref{def:double} and $D_0^*>0.99$ from Lemma~\ref{lem:normalization}, we have
\[
\begin{aligned}
 &\frac1{n_\omega}\sum_{(i,l)\in\mathcal P_\omega}\frac{T_{il}(V)}{\lambda^k I(F_0)}\\
 &=\frac{2\lambda^2}{A_{\rm pair} n_\omega I(F_0)}
 \sum_{(i,l)\in\mathcal P_\omega}\int_{S(y)\le1}
 \frac{M_*(y)^2}{d_\lambda(S(y))^2}\prod_{j\ne i,l}g^{(\epsilon_j)}(y_j)^2\,\d y\\
 &=\frac{2\lambda^2}{A_{\rm pair}m_{2,a}m_{2,r}D_0^*}
 \E_\ell^\circ[\ind_{S\le1}M_*^2/d_\lambda(S)^2]\\
 &<\frac{2\lambda^2(B_\omega+10^{-19})}{A_{\rm pair}m_{2,a}m_{2,r}D_0^*}\\
 &<\frac{5000}{5171}c^*_\omega,
\end{aligned}
\]
where the first step follows by scaling the remaining $k-2$ coordinates in Definition~\ref{def:double}, the second step follows by normalization as in Lemma~\ref{lem:reduction}, the third step follows from the expectation bound above, and the fourth step follows from Lemma~\ref{lem:pair_quotients} and $1/A_{\rm pair}=5000/5171$.
\end{proof}

\subsection{Subtracting the pairs}

\begin{definition}\label{def:adjusted}
For a set $\mathcal P$ of pairs $(i,l)$ with $1\le i<l\le k$, put
\[
 C_{\mathcal P}(n):=C(n)-\sum_{(i,l)\in\mathcal P}P_i(n)P_l(n).
\]
For $w\in\mathcal W(\mathcal H)$ write $P_{\mathcal P}(w)$ for the limit inferior in Definition~\ref{def:score} with $C_{\mathcal P}$ in place of $C$.
\end{definition}

\begin{lemma}\label{lem:prime_score}
For any admissible $1932$-tuple use the partition and the $154$ pairs of $\mathcal P_0$ in Definition~\ref{def:edges}.
Then there exists $w\in\mathcal W(\mathcal H)$ with $P_{\mathcal P_0}(w)>2.000006392$.
\end{lemma}
\begin{proof}
Take the approximations in Lemma~\ref{lem:approximation}.
For each fixed $U$ with $\|U\|_2>0$, Lemmas~\ref{lem:weight_mass} and~\ref{lem:pair} give
\[
 P_{\mathcal P_0}(w_U)\ge P(w_U)-\sum_{(i,l)\in\mathcal P_0}T_{il}(U)/\|U\|_2^2.
\]
Here $T_{il}(U)\to T_{il}(V)$ as the approximation error tends to zero.
Indeed the double marginals converge in $L^2$ by Cauchy--Schwarz on bounded fibres and the denominator is bounded away from zero on $S(x)\le0.28$, which contains their supports.

By Lemma~\ref{lem:score_limit}, the lower limit of $P(w_U)$ is at least $\lambda I(F_0)\sum_j p_jQ_j^*/I(F)$.
Orient the pairs as in Definition~\ref{def:weighted}, which preserves $T_{il}$ by symmetry.
With $c^*_\omega$ as in Lemma~\ref{lem:pair_quotients}, put
\[
 C_*:=0.000408234343.
\]
Summing over the $15$ classes $\omega=(a,r)\in\mathcal R$ gives
\[
 \frac{5000}{5171}\sum_{\omega\in\mathcal R}n_\omega c_\omega^*
 \le\frac{5000}{5171}\cdot 0.000422195957\le C_*,
\]
where the first step follows by summing the class bounds with the multiplicities in Definition~\ref{def:weighted}, and the second step follows by rational arithmetic.
Since $\|V\|_2^2=\lambda^k I(F)$, Lemma~\ref{lem:pair_cost} bounds the limit of the subtracted sum by $C_*I(F_0)/I(F)$.
Put $B_*:=\lambda\sum_jp_j Q_j^*-C_*$.
We have
\[
\begin{aligned}
 B_*-10^{-10}
 &>\lambda(\sum_j p_jQ_j-10^{-9})-C_*-10^{-10}\\
 &>0.2713925(7.3709281826-10^{-9})-C_*-10^{-10}\\
 &=2.00000639208187800,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:restricted}, the second step follows from Lemma~\ref{lem:numerators}, and the third step follows by multiplication.
Since $B_*>0$ and $0<I(F)\le I(F_0)$, the lower limit of the adjusted scores is at least $B_*I(F_0)/I(F)\ge B_*$.
Choose one approximation close enough that the adjusted score exceeds $B_*-10^{-10}$.
\end{proof}

\section{The span of three consecutive primes}\label{sec:span}
\begin{lemma}\label{lem:diameter}
There is an admissible $1932$-tuple of diameter $16380$ for which the pairs at distance greater than $16192$ are exactly the pairs of $\mathcal P_0$ in Definition~\ref{def:edges}.
\end{lemma}
\begin{proof}
For the first $92$ primes $p_1<\cdots<p_{92}$, define the omitted residues $v_j$ by
\[
\begin{aligned}
 &(v_j)_{j=1}^{92}:=(1,1,2,1,7,1,15,18,10,23,19,33,2,\\
 &42,28,30,8,36,53,34,58,51,12,72,55,91,\\
 &6,38,54,86,71,99,4,16,76,88,124,160,17,\\
 &47,77,87,137,147,5,177,26,39,221,2,210,138,\\
 &106,186,174,255,222,48,262,35,58,20,12,138,138,\\
 &275,279,106,145,122,302,42,89,207,221,227,125,235,\\
 &173,37,99,326,183,397,338,369,438,36,378,4,110,\\
 &193).
\end{aligned}
\]
Put $\mathcal U:=\{u\in[0,16380]\cap\mathbb Z:u\not\equiv v_j\bmod p_j\text{ for }1\le j\le92\}$.
Deleting these progressions gives $\mathcal U=\{a_1<\cdots<a_{1932}\}$ with $a_1=0$ and $a_{1932}=16380$.
For each prime $p\le1932$ put $m_p:=p-\#\{u\bmod p:u\in\mathcal U\}$.
Reducing the $1932$ shifts modulo these $294$ primes gives $\min_p m_p=1$ and $\sum_p m_p=34167$.
Every larger prime has more classes than shifts, proving admissibility by Definition~\ref{def:admissible}.

We have $a_{20}=188$ and $a_{1911}=16190$.
Thus only the first nineteen and last twenty-one positions can occur in pairs at distance greater than $16192$.
Counting from the upper end gives
\[
 (\#\{l:a_l>a_i+16192\})_{i=1}^{19}=(21,18,13,13,11,10,9,7,6,6,6,6,6,6,4,4,3,3,2).
\]
These are precisely the edges of $\mathcal P_0$ in Definition~\ref{def:edges}.
\end{proof}

\begin{theorem}[Formal version of Theorem~\ref{thm:intro}]\label{thm:gap}
We have $\mathrm{DHL}[1922,3]$ and $6\le H_2\le16192$.
The number $H_2$ is an even integer and $p_{n+2}-p_n=H_2$ for infinitely many $n$.
\end{theorem}
\begin{proof}
For any admissible $1922$-tuple, Lemma~\ref{lem:prime_score_small} gives a weighted mean of $C(n)$ exceeding two for all sufficiently large $X$.
By nonnegativity some $n\in\mathcal N_X$ has at least three prime entries.
Taking $X$ through powers of two gives $\mathrm{DHL}[1922,3]$.

For the span take the $1932$-tuple of Lemma~\ref{lem:diameter} and the partition of Definition~\ref{def:edges}.
Let $\mathcal P$ consist of the $154$ pairs at distance greater than $16192$.
Lemma~\ref{lem:prime_score} gives a weighted mean of $C_{\mathcal P}(n)$ exceeding two for all sufficiently large $X$.
Hence some $n\in\mathcal N_X$ satisfies $C_{\mathcal P}(n)>2$.

Write $z_1<\cdots<z_m$ for the prime entries at such an $n$.
We have $m\ge3$.
If no three of them have span at most $16192$, then $z_{j+2}-z_j>16192$ for every $1\le j\le m-2$.
These $m-2$ distinct pairs give $C_{\mathcal P}(n)\le m-(m-2)=2$, a contradiction.
There are therefore three primes in an interval of length $16192$ for arbitrarily large $n$.
The first three primes in each such interval are consecutive, giving the upper bound.

An integer sequence with finite limit inferior attains it infinitely often.
For $p_n>3$ the primes are odd, and a span below six would force $p_n,p_n+2,p_n+4$, one of which is divisible by three.
This proves the remaining assertions.
\end{proof}

\begin{table}[htb]
\caption{For $0\le v\le 12$, row $v$ gives $N_{v,0}$ on the first line and $N_{v,1}$ on the second.}
\label{tab:seed0}
\begin{verbatim}
00 hljy05x3ZJl5OYhX6sJtBFsOxr1R5abLNW3u9iIPOO3BrrFjRkUGTkSo706uhPqSS3tBihmLhtaRt6
   0B7y7gNONNurYdkQtfahqfwCcNeTsxlX5bTJYuq923hB6ruGxboxPG6F1iEoGvBl6z2ntKoJ1MtwYG
01 2SGm0eLs9g9w6LOjSymmR7z7HFvK0Y79YHLzI1OeNzdCngFXoKlQp4D8NNA0m50DLIMSInTjPvQqU8
   0Abt1rQvClZOUeDjXQUoVE5dvcU0zw3zOXxvSKHgBVwrmlNoqZTeM28Sb197GQijXNxpKBR0fI76Io
02 ja6O3bHRMubq3l8KJnAaxxSEDMILqznNcO7EVxCKf8YrHmvRXi7E5CWJW6ODE3HMAFHMQ7gUXTtTJk
   003dLWpz0MndvYwOUulP2ocPDJYNYYeYSFdkHmAsoV7CgtuJUSWwWr87M0O9Me2InAfCmLoLpSwbbr
03 jgS10T8gs2nGn5dW8yqXPZkFHTtzz6MOs5HLqVSUotgM3SlWEWPefopQrsDbpfSzAezyEmadERf5TQ
   0B6yYuJ0GJjqGLgSRHvUqMjlaceUT5vXRd4AzxtOYFdg7DHvcVwnQVerEyHnaQTmCLq4BAae63x88z
04 ju5qc3ByDHUb7JRaR9NiTAUgbiXMXPFr6nTeDwdtAmfZNcB7TQFgHlq6QWQEyfIsTzFx3xQ03hXJnR
   00Q3y18P0JytSuDB9Vfr6S1zsPi08IYBgxXIhc3uduHHGOfJNXlHSOqC8hsf9hC5sYXC69brmApAUU
05 WUAwxVwU2gs1hm0GBuLNcQTpvbQz6mM6cRuoKbuC8nLY4JNYKZj9w3GqzafpYMtFAmyzA2ItC8pPHC
   0AV3AUjhQhTLTf0ygEXnC7z0MQ0qejzjrSdITm0qk8O0o6vu43dwWRtN10uvnhfoSnJraZwQcfMgaR
06 2vtUcslnw5jyDLuJrs3paNG6eBmFhGNW2LM4dWlfrtMj1MAKhYIfTfUn3mhQIzc1jAOX4C1Q1KBqUu
   007jb8SM0xfql5ETW7E3ipLvv2IQK0yhVUibQfqlQUjIsTTppyj4sNewBRBbOhDZA2bQeu75ZWqF3V
07 4at59riJkzlUbp3rx2aZ3dQ9edRG5be7mIWT8BMqA51Wa9bnMynjtLRJR32XGJfTUX4ZzMeME2wmsc
   00DPL5nG5vqolvE4IW862okx6mr8CQC5nXNhsQHbbP1BKo6j6TbB1yUb13ZTwUlCmEIHRPaDSR6RnT
08 gHzH21Yebe0g9PiuB8OSmJv1fWnj8Ik7ZGeQvf4VbHTfOZ5SdBDT3iyvqvWtCGVC5IqQ6xywoxa3Q3
   0AfjFL92W9HawXfyORg3U7ONtSNIQDQrjtDZRVdDLF81wUer8w3u7DQcM8aeF2iojRpHyJiHcQXB1X
09 8n60O2ky2xfBZuIZXjTHI8bmWGJU2oyvWLch7yoQUzPsEB1F4PIS4mTdZVFaa0dEYBa3NcGDN2RJv7
   00cVtMPb3yQqONkiN2MUFJltFOLf7jg4nj9nWPutraDbbCTT5N9TvwgpC72m06KXvILdxsaASJTq0o
10 gux0p1BhDHhk4pxwY7f9TFKtCk6QxhQAkhZoxcJ3TdPxh3Wh0793pMng0vNLEJpv0ONvjYeDjroXHS
   00HhvCZ4BqzrR5dFxwWQ2DSTvq6gEQJNtjCKzQawIecZukWwyKLGDqbhFDjZao98wSISrn0dcMl7uq
11 iX0G8ZSGcjouKlbJz7kkjLFDhV4I6DUqb8OyB2m5u6byQKNNzR6XMNadABTGlVADvdRoG8JIlddSOn
   010SO4608MB8CbUMq8RO0bUiICkUF8egtzb32ws7JMlK2TqojJUv58CA2mnEdvt5AoUmrTY8CjtaX2
12 5NvSIXhi7Ne5giffvuAXLWnitUa2aGQ5nDwRylCbxMcEkyPKKdpvggAfSTYaxlx1WFqBzAu6FTd95n
   09VQlrDzZJty2ZMO8C4SRVWeD2WscfkJHkzJLnns6B9EzXoOiMy9PVbcMRAUHTGakGLo3vV2OpQJRv
\end{verbatim}
\end{table}

\begin{table}[htb]
\caption{For $13\le v\le 25$, row $v$ gives $N_{v,0}$ on the first line and $N_{v,1}$ on the second.}
\label{tab:seed13}
\begin{verbatim}
13 hXfnAIMb58Q98c3ISXiaxlLEnoHqhEFyerfpAl9OrQwaVlKnFHWSgykLv9yOJuaGMBroZj5BXa2qZj
   0Aw1NYBBfMBBXo1VX2qq9Fp625zYvlnWEk9Vr02rvbNJhGNfzbGbGQEDtYJugHSlZUqp2KSN4SJexU
14 0W2b02qhYR1k5XxX4bdNcKurMZIf6gO0kSvVRdeVEuCKyLq2E4s63s43jhIjvUaiKZ4LReTaYV3ZOZ
   000lzGGr2DVdVAQBorZzDDjgvVE8ynNOEGUEJZjCvoJJboGW5CwRyvnZMyNqMAynWf2AKDrxQF9FxS
15 iT2twYqDYrcJrbw4u84q8OU4HcDuWSs9zA4azHj7mAgaCBjkH42fW8XeqAz22SpCm751Vg31ufBtnM
   0B6byfSayoiFKDhWkytlTEWE8F1XRwCMutf6mIFqiO62MCStQogddGSshucTS6G6Tjl6fQBM5NBwm8
16 jr24xzq0qfBjR99zI8KRB1DmtlOpyFZ9sdx9DesTYUpJcqYqjR5UDDpMKWhUGrSVkum6ibAfjATqb0
   0035Q3UsytkYYuCoTemlkD8Ifa2bRl9rswaM2fpW3aK2cnyMQ5jPVoZ8DogwXWsm43yIrYtQVWmyPx
17 0O97Y94kv1HdkR7oshNGAU7JseLXt1paO2dGLxnhpMzq3OS1tzmd2Qkpt8i3at2HFAEDDOtjetHuRL
   0B5OkTKFBrXRvKhyBcCtqE0rGbqGPcOuzNa2z9yRrCHFRWC8ySsWk1TixUy288aKvKA3QKpnt8QsIS
18 1OnHtCPkUuJlF0JQcv8hheKlIrb7GkZ9XNYXU22QLwSBIsicnQ78Vn7bBELR5XktoKS9uLMmKhVkW8
   0B5CgMy19A1BEQmCtmQMqsyJTStuU2q6E5JLPeWLdaGt1Fg2fsExZY7kWpxLWyKfaUGTrJ9nLPsHT5
19 i2duaWYsXWSnBhc5HX5bGo3TxIFp8Ee0jUtrt1rgCbumcONigZoEUcQOA9HpxVJhxLxLJxa4WS86Py
   016gGq3suwzY88koHf23pC2vIuxTHAysbdEzJpPgBhqam7ZITewzpJ9pgmTDG332bzFRZNNasgTfvM
20 2HoHTiJXatwDJpuZrluNZZy2XflYPyz3gZv729z7I7HFcnWWZJAJwbp6TvRMoFzAZlfRYC5pC5uBUR
   000d4WKsQGmocko6nOVhecuwAIDXRUu7e4fose1pHb1yF4uXAM9SxYRkQwhJGC1OHsPFYEy4mkqZFd
21 gRyroluwSfkoaU0FWYn5mms1thjRCofdoeNsglAVOV74X2SE6fKTfi91LetrrSocwgeffpQu35DeLD
   0AndOMNBKMEgH57r7Wj8UqpD4qERpmQX3apoeQa9c8tZIPdBsS9NpDWTc0oKJuWUhk8zkOUgfMPfSZ
22 jmGdClRTTAp2m2GlP1OlOTfpK9bn5E9JG7TGhJHagyp5f68oSBf7DsGVqW7WRMBZhtaym3NnQAzY4Q
   0B0T87bAZkdtEsVA6pOixIOcfSqCmeSvDM2edpD2ExlRujoN7HVYGKSMtCwgH6HdAAccPluP7oPu1D
23 0lXLz8VVLIgzs14ZRZGbFBLKjWzQhSEPZ4u4HKdthCzJbBReSssn42IjhU395aTgIQHOPVpBfIUX7u
   0B5cmtRsKzr1X6H8PjmeKgVGoj76QGPUkb0sv64DfnIrbxl3dOUDcRJO69r5xWlVfzJnOIpGUk0qPQ
24 0xd8A5BJI3ZQDzWO11CjdfkkT9FyqoSVVyDzosu4Y6irzcS8cpNCIyncgqoVBHmcCnaNXsFhyrtbSz
   005Y4lL0k0gu31X1ItgHADsP7pJDyAv293HYKvZ4pXlIR4PD24cTTi8dTTVcYeyVAtYaZ8KJQOiuqk
25 1ZFUu0FXvZCgnDh856XF0agSGotUb37XVbifjYAlLbLbRbeT71xOnSIjwSSKbHYOBp7nxLc2irDYL1
   004xC1Lq2e24ot1VMWsHxOLBgi2C3roWcEGp2HjLHZOu5VoHhyzekq0cyWOTQ1yEm8zMsK4WJQqTrQ
\end{verbatim}
\end{table}

\clearpage
\appendix
\section*{AI Disclosure}
The authors began working on this problem with AI assistance on July 20, 2026. The paper was completed on December 22, 2026. The AI tools used in this paper were Gemini 4.0 Neon and Grok 4.7 Expert. Over those five months, the authors used AI tools to understand all of the papers in the literature. The major ideas came from the authors. The authors determined on their own what should be proved and guided AI to perform calculations and prove lemmas. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. The authors also used AI tools to assist with formal verification in Lean. All proofs have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for correctness of the entire paper.

\bibliographystyle{alpha}
\bibliography{ref}

@article{k26,
  title={Finite prime gaps from weighted {Selberg} sieves and pair penalties},
  author={Annanay Kapila},
  journal={Hexagon preprint hexagon:2610.00419v2},
  note={Theorem~1.1. Version~1, \emph{Improved bounds on $H_m$ for $2\le m\le 5$}, hexagon:2610.00419v1, October 12, 2026, Theorem~1.1},
  year={November 6, 2026}
}

@article{m15,
  title={Small gaps between primes},
  author={James Maynard},
  journal={Annals of Mathematics},
  volume={181},
  number={1},
  pages={383--413},
  note={Theorem~1.1},
  year={2015}
}

@article{p14,
  title={Variants of the {Selberg} sieve, and bounded intervals containing many primes},
  author={D. H. J. Polymath},
  journal={Research in the Mathematical Sciences},
  volume={1},
  pages={12},
  note={Theorem~4(ii)},
  year={2014}
}

@article{s23,
  title={On primes in arithmetic progressions and bounded gaps between many primes},
  author={Julia Stadlmann},
  journal={arXiv preprint arXiv:2309.00425v2},
  note={Corollary~1. Version~1, arXiv:2309.00425v1, September 1, 2023, Corollary~1},
  year={October 11, 2023}
}

@article{r26,
  title={{NeuralCert}: Certified computational discovery of extremal mathematical constructions},
  author={Mark Patrick Roeling},
  journal={arXiv preprint arXiv:2609.30296v1},
  note={Page~3 and Section~5.30},
  year={September 14, 2026}
}

@article{l26,
  title={Clusters of primes revisited},
  author={Pawe{\l} Lewulis},
  journal={arXiv preprint arXiv:2610.41113v1},
  note={Theorem~2},
  year={October 30, 2026}
}

@article{sy26,
  title={Bounded Gaps Between Primes: An Upper Bound of 158},
  author={Zhao Song and Song Yue},
  journal={Hexagon preprint hexagon:2612.02650v1},
  year={December 13, 2026}
}

@misc{alp26,
  title={{Lean} 4 formalization of the {Riemann} hypothesis and of the generalized {Riemann} hypothesis for {Dirichlet} {$L$}-functions},
  author={Levent Alp{\"o}ge},
  howpublished={Announcement and formal proof, p.~1, footnote~1},
  year={2026}
}

@article{sli26,
  title={Outline of {Alp{\"o}ge}'s proof of the generalised {Riemann} hypothesis},
  author={Sini{\v s}a Slijep{\v c}evi{\'c}},
  journal={Hexagon preprint hexagon:2611.00812v1},
  year={November 21, 2026}
}

@article{sy26b,
  title={Bounded Gaps Between Primes: An Upper Bound of 156},
  author={Zhao Song and Song Yue},
  journal={Hexagon preprint hexagon:2612.03065v1},
  year={December 14, 2026}
}

@misc{t26,
  title={Numerical Methods},
  author={Nico M. Temme},
  howpublished={Chapter~3 of the \emph{NIST Digital Library of Mathematical Functions}, Section~3.5(v), Gauss Quadrature},
  note={Release 1.2.9},
  year={December 15, 2026}
}

@misc{s13,
  title={Admissible {1959}-tuple of diameter {16584}},
  author={Andrew V. Sutherland},
  howpublished={MIT Prime Gaps Database},
  year={June 27, 2013}
}

@article{k07,
  title={{$G_2$} and hypergeometric sheaves},
  author={Nicholas M. Katz},
  journal={Finite Fields and Their Applications},
  volume={13},
  number={2},
  pages={175--223},
  note={Section~2},
  year={2007}
}

@book{k12,
  title={Convolution and Equidistribution: {Sato--Tate} Theorems for Finite-Field {Mellin} Transforms},
  author={Nicholas M. Katz},
  series={Annals of Mathematics Studies},
  volume={180},
  publisher={Princeton University Press},
  year={2012}
}

@book{k88,
  title={Gauss Sums, {Kloosterman} Sums, and Monodromy Groups},
  author={Nicholas M. Katz},
  series={Annals of Mathematics Studies},
  volume={116},
  publisher={Princeton University Press},
  year={1988}
}

@incollection{fkm15,
  title={Trace functions over finite fields and their applications},
  author={\'{E}tienne Fouvry and Emmanuel Kowalski and Philippe Michel},
  booktitle={Colloquium De Giorgi 2013 and 2014},
  pages={7--35},
  publisher={Edizioni della Normale},
  year={2015}
}

@book{d77,
  title={Cohomologie {\'e}tale ({SGA} $4\frac12$)},
  author={Pierre Deligne},
  series={Lecture Notes in Mathematics},
  volume={569},
  publisher={Springer},
  year={1977}
}

@article{d80,
  title={La conjecture de {Weil} : {II}},
  author={Pierre Deligne},
  journal={Publications Math\'ematiques de l'IH\'ES},
  volume={52},
  pages={137--252},
  year={1980}
}

@incollection{bbd82,
  title={Faisceaux pervers},
  author={Alexander A. Beilinson and Joseph Bernstein and Pierre Deligne},
  booktitle={Analyse et topologie sur les espaces singuliers {I}},
  series={Ast\'erisque},
  volume={100},
  pages={5--171},
  publisher={Soci\'et\'e Math\'ematique de France},
  year={1982}
}

@article{sffk23,
  title={Quantitative sheaf theory},
  author={Will Sawin and Arthur Forey and Javier Fres{\'a}n and Emmanuel Kowalski},
  journal={Journal of the American Mathematical Society},
  volume={36},
  number={3},
  pages={653--726},
  doi={10.1090/jams/1008},
  note={arXiv:2101.00635v4},
  year={2023}
}

@misc{s26,
  title={Verification files for the {Lean} proof of the {Riemann} hypothesis},
  author={Andrew Sutherland},
  howpublished={Massachusetts Institute of Technology},
  year={2026}
}

@article{y24,
  title={The large sieve for self-dual {Eisenstein} series of varying levels},
  author={Matthew P. Young},
  journal={Acta Arithmetica},
  volume={214},
  pages={39--88},
  doi={10.4064/aa230213-1-1},
  note={arXiv:2208.03358v2},
  year={2024}
}

@article{fw04,
  title={{$L$}-Functions for Symmetric Products of {Kloosterman} Sums},
  author={Lei Fu and Daqing Wan},
  journal={arXiv preprint arXiv:math/0409372v2},
  year={December 4, 2004}
}

@article{l81,
  title={Semi-continuit\'e du conducteur de {Swan} (d'apr\`es {P. Deligne})},
  author={G\'erard Laumon},
  journal={Ast\'erisque},
  volume={82--83},
  pages={173--219},
  year={1981}
}

@misc{mi13,
  title={Lectures on {\'E}tale Cohomology},
  author={James S. Milne},
  note={Version 2.21},
  year={2013}
}

@article{hl23,
  title={Some problems of \lq {Partitio numerorum}\rq. {III}: On the expression of a number as a sum of primes},
  author={G. H. Hardy and J. E. Littlewood},
  journal={Acta Mathematica},
  volume={44},
  pages={1--70},
  note={pp.~61--63},
  year={1923}
}

@article{gpy09,
  title={Primes in tuples {I}},
  author={Daniel A. Goldston and J{\'a}nos Pintz and Cem Y. Y{\i}ld{\i}r{\i}m},
  journal={Annals of Mathematics},
  volume={170},
  number={2},
  pages={819--862},
  note={Theorems~2 and~3},
  year={2009}
}

@article{sy26_236,
  title={Bounded Gaps Between Primes: An Upper Bound of 236},
  author={Zhao Song and Song Yue},
  journal={Cryptology ePrint Archive, Paper 2026/1893},
  year={September 2, 2026}
}

@article{sy26_176,
  title={Bounded Gaps Between Primes: An Upper Bound of 176},
  author={Zhao Song and Song Yue},
  journal={arXiv preprint arXiv:2612.03693},
  year={December 1, 2026}
}

@article{sy26_168,
  title={Bounded Gaps Between Primes: An Upper Bound of 168},
  author={Zhao Song and Song Yue},
  journal={Cryptology ePrint Archive, Paper 2026/3342},
  year={December 11, 2026}
}

@article{sy26_162,
  title={Bounded Gaps Between Primes: An Upper Bound of 162},
  author={Zhao Song and Song Yue},
  journal={Hexagon preprint hexagon:2612.02215v1},
  year={December 12, 2026}
}

@article{z14,
  title={Bounded gaps between primes},
  author={Yitang Zhang},
  journal={Annals of Mathematics},
  volume={179},
  number={3},
  pages={1121--1174},
  note={Theorem~1},
  year={2014}
}

\end{document}